\documentclass[reqno]{aomart}
\PassOptionsToPackage{protrusion=false}{microtype}
\usepackage{amsmath,amssymb,mathtools,bm,mathrsfs,booktabs,graphicx,microtype,enumitem}
\usepackage{hyperref}
\usepackage[section]{placeins}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\GN}{G_{\!N}}
\newcommand{\E}{\mathbb E}

\title[Kerr geometry and stochastic equilibrium]{Stationary Kerr Geometry and Variational--Stochastic Equilibrium:\\Rotation, Entropy Balance, and Coupled Mass--Spin Dynamics}
\author{Shipei Hu}
\address{College of Finance and Mathematics, West Anhui University, Lu'an, Anhui 237012, China}
\email{hushipei@126.com}
\doinumber{}\volumenumber{}\issuenumber{}\publicationyear{}\copyrightnote{}\papernumber{}
\hypersetup{pdftitle={Stationary Kerr Geometry and Variational-Stochastic Equilibrium: Rotation, Entropy Balance, and Coupled Mass-Spin Dynamics},pdfauthor={Shipei Hu}}
\begin{document}
\begin{abstract}
We study how a specified variational cost can be coupled to stationary
statistics on the Kerr mass--spin family. A reflected uniformly elliptic
diffusion on a compact subextremal domain has a unique invariant Gibbs
law, an explicit spectral-gap bound, and a relative-entropy identity.
An exact cost--generator compatibility relation supplies the associated
ergodic control problem. Spin elimination changes the equilibrium free
energy and generally retains dynamical memory. We distinguish these
label-space results from local gravitational dynamics: a mixture of Kerr
metrics with nonzero masses retains the equatorial curvature divergence.
For a specified curvature--scalar action, a coercive weak formulation
gives the unique massive stationary scalar response. We derive its
conserved metric source and prove an algebraic far-field expansion with
a uniform angular remainder at each fixed positive scalar mass.
Conditional causal and resonance results identify the further operators
needed for tensor radiation. Numerical examples compare mass--spin
relaxation, scalar scattering, stationary metric constraints, and
zero-spin axial responses. A common dimensionful coupling is transported
across source masses. The remaining rotating constraint defects preclude
a controlled full massive tensor spectrum, and the stated public-strain
reference comparison does not resolve a physical preference. The results
therefore concern specified effective branches and do not imply a regular
interior or an independently selected fundamental coupling.
\end{abstract}
\maketitle
{\small\noindent\textbf{Keywords:} Kerr geometry, stochastic equilibrium,
entropy balance, scalar response, coupled perturbations, resonance matching.\par}

\section{Introduction}
\label{sec:kerr-introduction}

The frequency of a wave received far from a rotating black hole fixes
only part of its interaction with the horizon. A mode of angular
frequency \(\omega\) and azimuthal number \(m\) has frequency
\(\omega-m\Omega_H\) along the horizon generator, where \(\Omega_H\)
is the horizon angular velocity relative to the asymptotic clock.
This frequency shift connects the wave's angular momentum to the
energy measured along the horizon. A stochastic model of Kerr
exteriors must therefore specify which exchanges of energy and
angular momentum are compatible with its clock, horizon and bath. We study the resulting equilibrium and path laws for
specified coefficients. The waveform and flux calculations also require
a source and detector on that branch. The quantum state of the
interior and the interacting continuum theory require additional dynamics.

Rotation also gives a second measured charge with which to probe the
outgoing field. Section~\ref{subsec:kerr48-information} asks what
these two charges jointly determine about a quantum preparation.
This question matters whenever a mass and spin record is used to
interpret the information carried by the radiation.

Section~\ref{subsec:kerr-integrated-scalar} computes the emitted
energy and angular momentum of a scalar field on a fixed exterior.
It adds partial waves at the same mass and checks how the angular
current approaches zero when the spin tends to zero. The spin
variance gives a second observable that survives this limit.

The extremal curve gives a local test of how the mass and spin may fluctuate together. At that curve a tangent noise fixes a relation between the random increments. Remaining on the curve imposes a separate condition on their drifts.

Observing the mass and spin introduces another source of scatter.
Section~\ref{subsec:kerr-readout-zero-spin} evaluates the bias and
variance of the observed constraint residual. It also asks how the area
drift at zero spin changes if the spin is free to fluctuate. This
calculation connects the Kerr labels to the Schwarzschild mass process
through coefficients that can be stated in a common physical clock.

Black-hole geometry, thermal relaxation, and stochastic control answer
different questions. General relativity determines which spacetime metrics
satisfy the field equations. Statistical thermodynamics determines how a
probability law changes when energy and information are exchanged with a
reservoir. Optimal control selects a policy relative to a stated dynamic cost.
A unified description must connect these questions without replacing a
geometric equation by an analogy about equilibrium.

The Schwarzschild exterior is an especially simple place to begin: its static
vacuum family has one mass label and its standard spatial slice is time
symmetric. Astrophysical black holes generally rotate. Kerr geometry then
introduces a second label, frame dragging, an ergoregion, and a horizon
generator that combines time translation with rotation. These features make
the extension conceptually substantial. A stationary slice need not have
vanishing extrinsic curvature; energy measured at infinity need not be the
energy relevant to a rotating thermal reservoir; and the exterior does not
admit a naive globally regular bosonic equilibrium state.

The curvature--scalar response must also respect the same physical
couplings across black holes of different masses. Section
\ref{subsec:gravity13-domain} gives a common mass window for the
light-scalar and weak-curvature expansions, with an explicit amplitude
bound inherited from the unaltered potential. Section
\ref{subsec:gravity13-prediction} separates that bound from a tensor
resonance calculation and a radiative accretion prediction.

Kerr's vacuum solution and subsequent black-hole uniqueness results provide
the geometric starting point \cite{Kerr1963,Chrusciel2012}. The first law of
black-hole mechanics identifies the horizon combination of energy and angular
momentum \cite{Bardeen1973}. Quantum field theory supplies the separate
Hawking-temperature and horizon-entropy identifications
\cite{Bekenstein1973,Hawking1975}; it also reveals important restrictions on
stationary thermal states \cite{KayWald1991}. Superradiance gives a direct
classical manifestation of the same rotating energy balance
\cite{Brito2015}. None of these established results implies that a probability
law on stationary solution labels is a local fluctuating spacetime.

The common variational--stochastic programme and its thermodynamic and
Schwarzschild companion analyses motivate the connection
\cite{HuUnified2026,HuSecondLaw2026,HuSchwarzschild2026}.
The problem addressed here is therefore precise. Can the common
variational--stochastic architecture be realized on a regulated Kerr
mass--spin space, while retaining the geometric constraints, the correct
time-reversal parity, and the distinction between a statistical equilibrium
law and a physical quantum state? We answer this question for a stated
positive reduced mobility and a compatible control cost. The coefficient
choice is an effective input, and the resulting statements have exact
mathematical content once that input is fixed.

The proposed physical extension is deliberately stated at the level at which
it can be tested.  A stable rotating interior is not inferred from the Kerr
exterior, and a Hessian discontinuity is not by itself a prediction of a
gravitational-wave echo.  Instead, the mother model must determine the
constrained mass--spin Hessian, the near-horizon perturbation operator, and any
inner reflection condition.  After the remaining coefficients have been fixed
outside the black-hole data, the model predicts a residual Kerr-mode response,
an accretion-transport correction, or an echo transfer function.  These are
independent predictions only when the same frozen coefficient set is used in
all channels and no target-dependent refitting is performed.

The sign of the relevant energy has a direct physical meaning. A mode
with asymptotic frequency \(\omega\) and azimuthal integer \(m\)
has frequency along the horizon generator
\(\omega-m\Omega_H\), where \(\Omega_H\) is the horizon angular
velocity. In the range \(0<\omega<m\Omega_H\), an ingoing mode has
negative flux of the energy associated with asymptotic time translation.
For matter satisfying the null energy condition, the horizon flux of
the combined energy \(E-\Omega_H J\) remains nonnegative. The outgoing
wave is amplified by extracting rotational energy. This is
the classical mechanism of superradiance; assigning thermal quantum
occupations requires the additional state and propagation calculation
developed below.

A second consequence of the scalar spectrum concerns secular changes
of the exterior charges. Section~\ref{subsec:evap4d-spin-window} evolves
mass and angular momentum using the scalar loss rates evaluated at
successive instantaneous backgrounds. It compares angular truncations,
frequency quadratures, spin interpolation and time integration. The same
equations quantify how a bound on an evolving flux would control the
predicted spin and elapsed time.

Two resolved ringdown modes would supply four real frequency measurements.
In the linearized branch, three combinations can calibrate mass, spin and one curvature coupling.
The fourth combination then tests the proposed response.
Section~\ref{sec:closure23} derives that combination for each specified parity
and relates its precision to the covariance of the frequency estimates.

The public-strain comparison in Section~
\ref{subsec:closure28-frozen-likelihood} supplies a separate observation
test. It retains the detector response, shared calibration weights and
noise covariance when transferring the declared reference templates
to unused events. Removing a numerical covariance regularizer changes
the comparison only slightly in the computed examples, and the
resulting likelihood ratio remains close to one. These data therefore
do not resolve the proposed reference correction. The full massive,
rotating mother-model waveform still requires its coupled source and
propagation problem.

The analysis has five connected components. First, explicit Kerr
calculations identify the quantities that replace the static Schwarzschild
ones. In particular, a Weyl-invariant modulus supplies a positive curvature
diagnostic where the Kretschmann scalar itself has no fixed sign. Second, a
closed reflected Dirichlet form on a compact mass--spin domain yields the
Gibbs law and entropy identity, and a common-cost verification identity
connects them to dynamic programming. Third, elimination of spin produces
a conditional free energy and a memory issue, rather than the rule of simply
setting angular momentum to zero. Fourth, independent numerical calculations
check the geometric and stochastic identities and show scalar amplification
in the superradiant band. Fifth, geodesic observation maps, finite-label
uncertainty, and reservoir susceptibilities supply independently calculated
comparisons. The ensemble analysis also identifies when the horizon entropy
prevents normalization on an unbounded mass domain. The geometric,
stochastic and test-field examples are synthetic calculations from the
specified equations. Public strain and published background data are
identified separately in the observation and comparison sections.

Section~\ref{subsec:kerr12-channel} connects classical amplification to a
commutator-preserving quantum channel after a quantum state is supplied.
Section~\ref{subsec:kerr12-computation} adds refined scalar radiation data
and a regular threshold limit. These results make the quantum input
explicit while separating scalar radiation from the unfinished tensor
response problem at nonzero spin.
Section~\ref{subsec:kerr48-bridge} derives the horizon-frequency
thermal factor and the associated adiabatic mass--spin balance.
Its conditional fluctuation matrix retains the energy--angular-momentum
cross correlation instead of assigning independent noises by default.

The potential applications are joint mass--spin inference, reservoir-driven
perturbation models, and consistent coupling to relativistic accretion
closures. Such applications require a physical clock, boundary fluxes, and
an observation map. The present work supplies the equations these interfaces
must satisfy. It does not replace those inputs by an assumed universal cost,
nor interpret an optimal stopping boundary as a black-hole horizon.

Sections~\ref{subsec:frozen24} and \ref{subsec:kerr24} distinguish an
explicit nonzero shared-parameter calculation from the full massive
rotating spectral problem. The former fixes dimensionful inputs across
source masses before computing zero-spin scalar and local-disc channels.
The latter specifies the missing background, coupled operators and
resonance data, including the conditioning near a scalar resonance. This
distinction keeps massless reference coefficients separate from the
massive branch implied by the unaltered common weight.
Section~\ref{subsec:axial25} now solves its zero-spin odd-parity
gravitational boundary problem and computes two fundamental frequency
responses at nonzero scalar mass. Section~\ref{subsec:identification25}
proves a global inverse for a resolved ideal force--frequency experiment.
Its synthetic recovery separates numerical identification from physical
selection, and its additional-mode prediction requires no separate
response amplitude. Rotation and the polar--scalar block remain in the
full coupled problem.

Sections~\ref{subsec:forced-tail33} and \ref{subsec:stationary-metric33}
develop the stationary background needed by that problem. A maximum-principle
argument controls the curvature-forced far-field remainder, and a circular
metric calculation retains all independent source components. The four
solved Einstein combinations are accompanied by two independent constraint
checks and a zero-spin comparison. Section~\ref{subsec:physical-prediction33}
then connects parameter and field errors to observable accuracy. This
sequence makes explicit how a computed source becomes a background
approximation before it can enter a radiative prediction.

Section~\ref{subsec:rotating-paired-band} follows the same two azimuthal
channels from zero to finite spin. Fixing the frequency band in the
asymptotic clock permits a direct comparison of their energy and
angular momentum fluxes.

\subsection*{Scope of the results}
We study how a specified variational cost can be coupled to stationary
statistics on the Kerr mass--spin family. A reflected uniformly elliptic
diffusion on a compact subextremal domain has a unique invariant Gibbs
law, an explicit spectral-gap bound, and a relative-entropy identity.
An exact cost--generator compatibility relation supplies the associated
ergodic control problem. Spin elimination changes the equilibrium free
energy and generally retains dynamical memory. We distinguish these
label-space results from local gravitational dynamics: a mixture of Kerr
metrics with nonzero masses retains the equatorial curvature divergence.
For a specified curvature--scalar action, a coercive weak formulation
gives the unique massive stationary scalar response. We derive its
conserved metric source and prove an algebraic far-field expansion with
a uniform angular remainder at each fixed positive scalar mass.
Conditional causal and resonance results identify the further operators
needed for tensor radiation. Numerical examples compare mass--spin
relaxation, scalar scattering, stationary metric constraints, and
zero-spin axial responses. A common dimensionful coupling is transported
across source masses. The remaining rotating constraint defects preclude
a controlled full massive tensor spectrum, and the stated public-strain
reference comparison does not resolve a physical preference. The results
therefore concern specified effective branches and do not imply a regular
interior or an independently selected fundamental coupling.

\section{Conventions and the stationary axisymmetric branch}

\subsection{Physical labels and their domain}

We use signature \((-+++ )\) and set \(c=1\). The ADM mass is \(M\),
angular momentum is \(J\), and
\begin{equation}
 \mu=\GN M,\qquad a=J/M,\qquad s=\frac{J}{\GN M^2}=\frac a\mu.
 \label{eq:kerr-labels}
\end{equation}
The subextremal branch has \(M>0\) and \(|s|<1\). The length \(a\), the
dimensionless spin \(s\), and a control variable are never denoted by the same
symbol. Ordinary time reversal sends \(J\) and \(s\) to their negatives.
The exterior charts used below are identified by their asymptotic time and
axial angle, so that comparisons of invariant functions refer to a common
geometrically specified point.
In local effective-field calculations we also set \(\hbar=1\), and use
\(\mathcal M=\GN M\) for the geometric mass, \(\chi=a/\mathcal M=s\)
for dimensionless spin, and \(\mu_s=m_\varphi\mathcal M\) for
dimensionless scalar mass. In particular, \(\mu\) in the geometric
formulas denotes \(\mathcal M\), not the scalar mass. Reduced mobility
matrices are denoted by \(B\) on the label domain and by \(\mathsf M\)
in the general control construction. Neither is the ADM mass.
The dimensionless scalar--curvature amplitude is
\(\epsilon_{\rm BH}=\lambda_3/(M_{\rm P}\mathcal M^2)\), and its
square is \(\zeta=\epsilon_{\rm BH}^2\). Where a local calculation
uses unit geometric mass, that choice is stated explicitly.
The elementary scalar-force strength is denoted by
\(\alpha_\varphi=M_{\rm P}^2\gamma^2/2\); the symbol
\(A_\varphi\) used in the calibration examples denotes this same
dimensionless quantity. It is distinct from the horizon area \(A_H\).

Kerr is a vacuum solution. A uniqueness statement requires an asymptotically flat, appropriately regular stationary vacuum domain of outer communications with a connected nondegenerate horizon. It also requires the rigidity and axisymmetry assumptions of the chosen theorem. Analytic and modern
smooth versions have different assumptions \cite{Chrusciel2012}. We use the
Kerr family directly, without asserting uniqueness outside that class.

\subsection{Metric and algebraic checks}

In Boyer--Lindquist coordinates define
\begin{align}
 \Sigma&=r^2+a^2\cos^2\vartheta,&
 \Delta&=r^2-2\mu r+a^2,\notag\\
 \mathcal A&=(r^2+a^2)^2-a^2\Delta\sin^2\vartheta.
 \label{eq:kerr-functions}
\end{align}
The line element is
\begin{align}
 ds^2={}&-\left(1-\frac{2\mu r}{\Sigma}\right)dt^2
 -\frac{4\mu ar\sin^2\vartheta}{\Sigma}\,dt\,d\varphi
 \notag\\
 &+\frac{\Sigma}{\Delta}dr^2+\Sigma d\vartheta^2
 +\frac{\mathcal A\sin^2\vartheta}{\Sigma}d\varphi^2.
 \label{eq:kerr-metric}
\end{align}
The mixed coefficient is
\(g_{t\varphi}=-2\mu ar\sin^2\vartheta/\Sigma\), because the line element
contains \(2g_{t\varphi}dt\,d\varphi\). Direct expansion gives
\begin{equation}
 g_{tt}g_{\varphi\varphi}-g_{t\varphi}^2
 =-\Delta\sin^2\vartheta,\qquad
 \det g=-\Sigma^2\sin^2\vartheta.
 \label{eq:kerr-determinant}
\end{equation}
The first identity is also a useful numerical test of lapse and shift. It
excludes interpreting a vanishing Boyer--Lindquist lapse as an invariant
curvature singularity.

The two roots of \(\Delta\) and the stationary-limit surface are
\begin{align}
 r_\pm&=\mu\pm\sqrt{\mu^2-a^2},\notag\\
 r_{\rm ergo}(\vartheta)
 &=\mu+\sqrt{\mu^2-a^2\cos^2\vartheta}.
 \label{eq:kerr-horizons}
\end{align}
The outer stationary limit coincides with the horizon at the poles and lies
outside it elsewhere. In the ergoregion \(\partial_t\) is spacelike. The
ergoregion and event horizon are therefore different surfaces with different
causal meanings.

\subsection{ADM data: stationarity is not time symmetry}

\subsubsection{Lapse, shift, and the spatial metric}

Write \(ds^2=-\alpha^2dt^2+h_{ij}(dx^i+\beta^idt)(dx^j+\beta^jdt)\).
Comparing the mixed coefficient and then the time coefficient gives
\begin{align}
 h_{ij}&=\operatorname{diag}\!\left(
 \frac\Sigma\Delta,\Sigma,
 \frac{\mathcal A\sin^2\vartheta}\Sigma\right),\notag\\
 \beta^\varphi&=-\frac{2\mu ar}{\mathcal A},\qquad
 \beta^r=\beta^\vartheta=0,\notag\\
 \alpha^2&=\frac{\Sigma\Delta}{\mathcal A},\qquad
 \sqrt h=\sqrt{\frac{\Sigma\mathcal A}{\Delta}}\sin\vartheta.
 \label{eq:kerr-adm}
\end{align}
These formulas hold on the spacelike Boyer--Lindquist slices outside
\(r_+\), away from the polar coordinate degeneracy. They are not a regular
foliation through the horizon.

Use the convention
\(K_{ij}=(D_i\beta_j+D_j\beta_i-\partial_th_{ij})/(2\alpha)\).
The Lie derivative of a spatial metric gives
\(D_i\beta_j+D_j\beta_i=(\mathcal L_\beta h)_{ij}\).
Since the metric is diagonal and independent of \(\varphi\), the only
nonzero components are
\begin{equation}
 K_{r\varphi}=\frac{h_{\varphi\varphi}}{2\alpha}
                  \partial_r\beta^\varphi,\qquad
 K_{\vartheta\varphi}=\frac{h_{\varphi\varphi}}{2\alpha}
                  \partial_\vartheta\beta^\varphi.
 \label{eq:kerr-extrinsic}
\end{equation}
All diagonal components vanish, hence \(K=h^{ij}K_{ij}=0\), but
\(K_{ij}\) is nonzero for generic rotating data. More explicitly,
\begin{align}
 \partial_r\beta^\varphi
 &=-2\mu a\frac{\mathcal A-r\mathcal A_r}{\mathcal A^2},\notag\\
 \partial_\vartheta\beta^\varphi
 &=2\mu ar\frac{\mathcal A_\vartheta}{\mathcal A^2},\notag\\
 \mathcal A_r&=4r(r^2+a^2)-a^2(2r-2\mu)\sin^2\vartheta,\notag\\
 \mathcal A_\vartheta&=-2a^2\Delta\sin\vartheta\cos\vartheta.
\end{align}

\subsubsection{The Hamiltonian constraint and its Schwarzschild limit}

With the stated signature and convention, the vacuum constraints are
\begin{equation}
 {}^{(3)}R+K^2-K_{ij}K^{ij}=0,\qquad
 D_j(K^{ij}-h^{ij}K)=0.
 \label{eq:kerr-constraints}
\end{equation}
The first one consequently reads
\begin{align}
 {}^{(3)}R
 &=K_{ij}K^{ij}\notag\\
 &=\frac{h_{\varphi\varphi}}{2\alpha^2}
 \left[h^{rr}(\partial_r\beta^\varphi)^2
       +h^{\vartheta\vartheta}(\partial_\vartheta\beta^\varphi)^2\right].
 \label{eq:kerr-scalar-constraint}
\end{align}
The factor two counts both off-diagonal entries. Thus a rotating stationary
slice is maximal but generally not scalar flat. Setting \(a=0\) makes the
shift and \(K_{ij}\) vanish and recovers the Schwarzschild scalar-flat
constraint. This limit is a direct consistency test; transferring
\({}^{(3)}R=0\) from Schwarzschild to Kerr would fail that test.

One can verify \eqref{eq:kerr-scalar-constraint} without assuming it in the
numerical calculation. Differentiate the three-dimensional metric, compute
\(\Gamma^k_{ij}\), and contract
\begin{equation}
 R_{ij}=\partial_k\Gamma^k_{ij}-\partial_j\Gamma^k_{ik}
 +\Gamma^k_{ij}\Gamma^l_{kl}-\Gamma^l_{ik}\Gamma^k_{jl}.
\end{equation}
The independent extrinsic-curvature expression is then subtracted. Section
\ref{sec:kerr-computations} performs this calculation at multiple generic
exterior points with step refinement. It is a local check of the constraint,
not a numerical proof of a global uniqueness theorem.

The underlying ADM kinetic quadratic form still has a negative conformal
direction. If \(k_{ij}=f h_{ij}\), then
\(k_{ij}k^{ij}-(h^{ij}k_{ij})^2=3f^2-9f^2=-6f^2\).
Restricting a gravitational kinetic form to a solution family does not
automatically provide a positive stochastic mobility. The reduced metric
used below therefore has its own specification and calibration requirement.

\subsection{Horizon regularity and invariant singularity diagnostics}

\subsubsection{An ingoing chart}

Introduce differential coordinates
\begin{equation}
 dv=dt+\frac{r^2+a^2}{\Delta}dr,\qquad
 d\widetilde\varphi=d\varphi+\frac a\Delta dr.
\end{equation}
Substitution in \eqref{eq:kerr-metric} cancels the divergent
\(\Delta^{-1}\) terms and yields
\begin{align}
 ds^2={}&-\left(1-\frac{2\mu r}{\Sigma}\right)dv^2+2dv\,dr
 -2a\sin^2\vartheta\,dr\,d\widetilde\varphi\notag\\
 &-\frac{4\mu ar\sin^2\vartheta}{\Sigma}\,dv\,d\widetilde\varphi
 +\Sigma d\vartheta^2\notag\\
 &+\left(r^2+a^2+\frac{2\mu a^2r\sin^2\vartheta}{\Sigma}\right)
       \sin^2\vartheta\,d\widetilde\varphi^2.
 \label{eq:kerr-ingoing}
\end{align}
Every coefficient is regular at \(r_+\), where \(\Sigma>0\). The outer
horizon is therefore not a coordinate-independent curvature blow-up, and a
stopping-rate penalty is unnecessary to remove its Boyer--Lindquist
coordinate singularity.

\subsubsection{A positive diagnostic from two signed invariants}

Let \(I=C_{abcd}C^{abcd}\) and \(P=C_{abcd}{}^*C^{abcd}\). Choose the
orientation of the dual so that
\begin{equation}
 I+iP=\frac{48\mu^2}{(r+ia\cos\vartheta)^6}.
 \label{eq:kerr-complex-invariant}
\end{equation}
Reversing the dual orientation changes the sign of \(P\), not any conclusion
below. The real part is
\begin{equation}
 I=\frac{48\mu^2
 (r^6-15r^4a^2c^2+15r^2a^4c^4-a^6c^6)}{\Sigma^6},
 \qquad c=\cos\vartheta.
\end{equation}
It can be negative. The positive diagnostic is instead
\begin{equation}
 \mathcal W:=\sqrt{I^2+P^2}=\frac{48\mu^2}{\Sigma^3}.
 \label{eq:kerr-positive-invariant}
\end{equation}
To obtain this identity, take the modulus of
\eqref{eq:kerr-complex-invariant}, use
\(|r+iac|^2=\Sigma\), and note that the modulus of a sixth power is
\(\Sigma^3\). The divergence lies at the ring \(r=0,c=0\).
The approach to the ring uses the analytic Kerr interior continuation; it
does not remain in the exterior chart. Along the equatorial approach,
\(\mathcal W=48\GN^2M^2/r^6\), independently of angular momentum.

\begin{proposition}[A mass--spin mixture cannot remove the ring divergence]
\label{prop:kerr-mixture-divergence15}
Let \(\nu\) be a probability measure on Kerr labels on a common equatorial
radial identification, with \(\nu(M>0)>0\). If
\(\E_\nu M^2<\infty\), then
\begin{equation}
 \E_\nu\mathcal W(r,\pi/2)=\frac{48\GN^2\E_\nu M^2}{r^6}.
\end{equation}
If the second moment is infinite, this expectation is infinite at every
\(r>0\). In either case, the mixture does not make the equatorial curvature
uniformly bounded as \(r\downarrow0\).
\end{proposition}
\begin{proof}
The equatorial formula holds for each sample geometry, and its integrand is
nonnegative, so Tonelli's theorem applies. In addition, there is a
\(\delta>0\) with \(\nu(M\ge\delta)>0\). On that event,
\(\mathcal W\ge48\GN^2\delta^2r^{-6}\), which also supplies a
positive-probability divergence statement without moment assumptions.
\end{proof}

The identification of the radial coordinate across samples is part of this
statement. Averaging metric components in unrelated gauges is not an
invariant operation. Even after a common gauge is fixed,
\(G_{ab}[\E g]\) is generally not \(\E G_{ab}[g]\). A mean metric must
satisfy its own effective stress and constraint equations. No regular
rotating interior or bounce follows from the mixture proposition.

\section{Rotating energy, the first law, and the equilibrium obstruction}

\subsection{The horizon generator and differential balance}

The future horizon generator is
\begin{equation}
 \chi_H=\partial_t+\Omega_H\partial_\varphi,\qquad
 \Omega_H=\frac a{r_+^2+a^2}.
\end{equation}
At \(r=r_+\), its squared norm vanishes, and the metric determines
\begin{equation}
 \kappa_H=\frac{r_+-r_-}{2(r_+^2+a^2)},\qquad
 A_H=4\pi(r_+^2+a^2).
 \label{eq:kerr-horizon-thermodynamics}
\end{equation}
Here \(\kappa_H\) is surface gravity, distinct from a nonlinear cost
parameter \(\kappa\).

The first law can be checked algebraically. Put
\(d=\sqrt{\mu^2-a^2}\); then \(r_+=\mu+d\) and
\(r_+^2+a^2=2\mu r_+\). Differentiate
\begin{equation}
 A_H=8\pi\mu r_+,\qquad
 J=\frac{\mu a}{\GN},\qquad
 dr_+=d\mu+\frac{\mu\,d\mu-a\,da}{d}.
\end{equation}
Using \(\kappa_H=d/(2\mu r_+)\) and
\(\Omega_H=a/(2\mu r_+)\), one obtains
\begin{align}
 \frac{\kappa_H}{8\pi\GN}dA_H
 &=\frac{d}{2\GN\mu r_+}
       (r_+\,d\mu+\mu\,dr_+),\notag\\
 \Omega_HdJ
 &=\frac{a}{2\GN\mu r_+}(a\,d\mu+\mu\,da).
\end{align}
The \(da\) terms cancel, and the coefficient of \(d\mu\) sums to
\(1/\GN\). Thus
\begin{equation}
 dM=\frac{\kappa_H}{8\pi\GN}dA_H+\Omega_HdJ.
 \label{eq:kerr-first-law}
\end{equation}
This calculation assumes \(d>0\). The extremal limit has a different
degeneracy and is not included in the compact stochastic domain below.

Semiclassical field theory identifies
\begin{equation}
 T_H=\frac{\hbar\kappa_H}{2\pi k_B},\qquad
 S_{\rm BH}=\frac{k_BA_H}{4\hbar\GN},
\end{equation}
so that \(dM=T_HdS_{\rm BH}+\Omega_HdJ\).
These physical identifications are imported from their quantum and
thermodynamic derivations, not inferred from a reduced mass--spin density.

\subsection{A rotating reservoir}

For a reservoir at fixed \(T\) and angular velocity \(\Omega\), the relevant
energy is \(E-\Omega J\). Its formal canonical weight is
\(e^{-\beta(E-\Omega J)}\) with \(\beta=1/(k_BT)\), and its differential
heat exchange is \(\delta Q=dE-\Omega dJ\). If the protocol changes
\(\Omega\), then
\begin{equation}
 d(E-\Omega J)=dE-\Omega dJ-J\,d\Omega.
\end{equation}
The last term is protocol work. For a classical Gibbs realization with
physical potential \(U_\Omega=E-\Omega J\), fix the reference measure
\(\nu\) used to define the Gibbs density. Its overall normalization is
fixed so the density \(p=dP/d\nu\) is dimensionless. The free-energy balance is
\begin{equation}
 \frac{d}{dt}\left[\E U_\Omega
           +k_BT\int p\log p\,d\nu\right]
 =-\E J\,\dot\Omega-(k_BT)^2 I_M(p\Vert\pi_\Omega),
 \label{eq:kerr-reservoir-balance}
\end{equation}
for fixed volume and temperature, with no other parameter driving and the
gradient mobility convention of Section~\ref{sec:bk-common-origin}.
Changing temperature, volume, or the reference measure adds their own terms.
The equality follows by differentiating the free energy before inserting the
forward equation; it is not an autonomous monotonicity theorem during work
injection.

\subsection{Why a global bosonic Gibbs state is not automatic}

For a scalar mode \(e^{-i\omega t+im\varphi}\), the frequency relative to
the horizon generator is \(\widetilde\omega=\omega-m\Omega_H\).
A bosonic oscillator Gibbs factor would contain
\(\sum_{n\ge0}e^{-\beta n\hbar\widetilde\omega}\), which is finite
only when \(\widetilde\omega>0\). Modes with negative co-rotating energy
therefore obstruct this elementary equilibrium construction.

The same issue is geometric. At large radius,
\(g(\chi_H,\chi_H)\sim-1+\Omega_H^2r^2\sin^2\vartheta\)
along a fixed nonaxial direction for \(\Omega_H\ne0\).
The horizon generator is not timelike throughout the asymptotically flat
exterior. A thermal construction based on it needs a restricted domain or
additional boundary and state conditions. The Kay--Wald result gives a precise
obstruction to the desired isometry-invariant regular quasifree scalar state
on the full Kerr setting under its specified hypotheses \cite{KayWald1991}.
It does not say that all physically useful nonstationary or flux-carrying
states fail to exist.

The familiar rotating Hawking occupation formula, where applicable, also
contains mode transmission factors and the co-rotating frequency; it is not
a pure Planck distribution in \(\omega\). Superradiant factors and a
choice of quantum state must be treated together. Consequently a departure
from a Planck curve in the frequency at infinity would not, by itself,
distinguish a nonlinear stochastic-control proposal from established Kerr
quantum field theory.

\subsection{A scalar scattering calculation with conserved flux}
\label{sec:kerr-scattering}

For the massless scalar equation \(\Box_g\Phi=0\), separate variables as
\(\Phi=e^{-i\omega t+im\varphi}S(\vartheta)R(r)\).
The angular eigenvalue \(A_{lm}\) satisfies
\begin{equation}
 \frac1{\sin\vartheta}\frac d{d\vartheta}
 \left(\sin\vartheta\frac{dS}{d\vartheta}\right)
 +\left[a^2\omega^2\cos^2\vartheta
 -\frac{m^2}{\sin^2\vartheta}+A_{lm}\right]S=0.
\end{equation}
At \(a\omega=0\), \(A_{lm}=l(l+1)\). The radial equation is
\begin{equation}
 \frac d{dr}\left(\Delta\frac{dR}{dr}\right)
 +\left[\frac{K_r^2}{\Delta}-\lambda_{lm}\right]R=0,
 \label{eq:kerr-scalar-radial}
\end{equation}
where \(K_r=(r^2+a^2)\omega-am\) and
\(\lambda_{lm}=A_{lm}+a^2\omega^2-2am\omega\).
All coefficients are real for a real frequency.

Define \(dr_*/dr=(r^2+a^2)/\Delta\),
\(U=\sqrt{r^2+a^2}R\), \(f_r=r^2+a^2\), and
\(G_r=r\Delta/f_r^2\). Direct differentiation of
\eqref{eq:kerr-scalar-radial} gives
\begin{equation}
 \frac{d^2U}{dr_*^2}
 +\left[\left(\omega-\frac{am}{f_r}\right)^2
 -\frac{\Delta\lambda_{lm}}{f_r^2}
 -G_r^2-\frac{dG_r}{dr_*}\right]U=0.
 \label{eq:kerr-scalar-U}
\end{equation}
The derivative \(dG_r/dr_*=(\Delta/f_r)dG_r/dr\) is retained in the
numerical calculation. Omitting it changes the scattering potential.

For an ingoing horizon solution and incoming/outgoing infinity amplitudes,
\begin{equation}
 U\sim T e^{-i(\omega-m\Omega_H)r_*}\quad(r_*\to-\infty),\qquad
 U\sim A_{\rm in}e^{-i\omega r_*}+A_{\rm out}e^{i\omega r_*}
 \quad(r_*\to\infty).
\end{equation}
The real potential makes
\(\mathcal J=\operatorname{Im}(\overline U\,dU/dr_*)\) constant.
Evaluation at both ends yields
\begin{equation}
 \omega(|A_{\rm in}|^2-|A_{\rm out}|^2)
 =(\omega-m\Omega_H)|T|^2.
\end{equation}
For incident normalization \(\mathscr R=A_{\rm out}/A_{\rm in}\) and
\(\mathscr T=T/A_{\rm in}\),
\begin{equation}
 \omega(1-|\mathscr R|^2)
 =(\omega-m\Omega_H)|\mathscr T|^2.
 \label{eq:kerr-scattering-flux}
\end{equation}
For \(0<\omega<m\Omega_H\), this proves amplification
\(|\mathscr R|^2>1\) whenever transmission is nonzero.
The absorbed energy and angular momentum have the mode ratio
\(dJ/dE=m/\omega\); their combination along \(\chi_H\) is governed by
\(dE-\Omega_HdJ\). With a regular classical stress satisfying the null
energy condition, the flux of this generator energy has the nonnegative
horizon-square structure. Energy extraction at infinity is consistent with
the classical area balance, not a contradiction of the second law.

For an incident energy flux \(\mathcal F_{\rm in}>0\), put
\(\Gamma=1-|\mathscr R|^2\). The fluxes into the hole satisfy
\(\mathcal F_E=\Gamma\mathcal F_{\rm in}\) and
\(\mathcal F_J=(m/\omega)\mathcal F_E\). Equation~\eqref{eq:kerr-scattering-flux}
therefore gives
\[
 \mathcal F_E-\Omega_H\mathcal F_J
 =\mathcal F_{\rm in}\frac{(\omega-m\Omega_H)^2}{\omega^2}
   |\mathscr T|^2 .
\]
At \(\omega=m\Omega_H/2>0\) the reflected wave gains
\(\mathcal F_{\rm in}|\mathscr T|^2\) in ordinary energy and the
hole receives the same positive amount in horizon-generator energy.
This sign check uses classical scattering. The emitted quantum spectrum
also depends on the state in which the field is prepared.

\subsection{Horizon flux and the sign of rotational energy extraction}
\label{subsec:kerr12-flux}

The scattering calculation acquires a physical interpretation only after
its energy, angular momentum, and quantum state are distinguished.
For a real-frequency scalar mode proportional to
$e^{-i\omega t+im\phi}$, put $k_H=\omega-m\Omega_H$. The Killing derivatives
along $\partial_t$, $\partial_\phi$, and
$\chi_H=\partial_t+\Omega_H\partial_\phi$ yield $\omega$, $m$, and $k_H$.
The time-averaged horizon fluxes, with a fixed positive amplitude
normalization $\mathcal A_H$, have the form
\begin{equation}\label{eq:kerr12-flux}
 \dot E_H=\omega k_H\mathcal A_H,\qquad
 \dot J_H=m k_H\mathcal A_H,\qquad
 \dot E_H-\Omega_H\dot J_H=k_H^2\mathcal A_H\geq0 .
\end{equation}
Contracting the scalar stress tensor with the two Killing fields and the future null generator gives these identities. The normalization factors and squared horizon amplitude are included in $\mathcal A_H$.
For $0<\omega<m\Omega_H$ the asymptotic energy flux into the hole is
negative. The nonnegative combination in the last equation is the flux
entering the physical-process area law at leading order on a fixed
subextremal background. Rotational energy extraction therefore does not
contradict horizon-area increase. The area argument assumes the relevant
classical energy condition and a perturbative process; it is not a theorem
for an arbitrary effective cross stress.

\subsection{Attenuation and amplification require different quantum channels}
\label{subsec:kerr12-channel}

Consider a normalized narrow wave packet in the test-field scattering
problem, with a separate horizon partner mode. Quantum commutators and
the physical quantum state are additional data beyond the classical
radial equation. For a nonsuperradiant packet, phases can be absorbed in
the mode definitions and an attenuator has
\[
 a_{\rm out}=\sqrt{1-\Gamma}\,a_{\rm in}+\sqrt{\Gamma}\,b,
 \qquad 0\leq\Gamma\leq1 .
\]
The coefficient sum preserves $[a_{\rm out},a_{\rm out}^\dagger]=1$.
For a superradiant packet let $\mathcal G=|\mathcal R|^2>1$. A
commutator-preserving amplifier instead has
\begin{equation}\label{eq:kerr12-amplifier}
 a_{\rm out}=\sqrt{\mathcal G}\,a_{\rm in}
               +\sqrt{\mathcal G-1}\,b^\dagger .
\end{equation}
Here the negative commutator of $b^\dagger$ cancels the excess
$\mathcal G-1$. Replacing $b^\dagger$ by $b$ would fail this test.
For independent, zero-mean, phase-insensitive input and partner states,
\[
 \langle N_{\rm out}\rangle
 =\mathcal G\langle N_{\rm in}\rangle
           +(\mathcal G-1)(\langle N_b\rangle+1).
\]
Even vacuum inputs produce $\mathcal G-1$ quanta in the output packet.
This is the quantum noise of amplification \cite{Caves1982}; it is not
obtained from a mass--spin Gibbs density.
Correlated or phase-sensitive input states require the omitted cross
moments and cannot be analyzed by this occupation formula alone.

\subsection{A conditional quantum radiation spectrum}
\label{subsec:kerr12-spectrum}

To connect the flux calculation to a spectrum, now specify the usual
Unruh-state prescription for a massless scalar test field on the fixed
Kerr exterior \cite{Hawking1975,Brito2015}. There are no incoming quanta
from past null infinity in this prescription. It is appropriate to a
stationary test-field approximation to emission, not to a global
Hartle--Hawking equilibrium on asymptotically flat Kerr.
Set $\hbar=k_B=c=1$ within the mode formulas and use the asymptotic Killing
time. The horizon occupation of a positive-frequency partner is
$n_H(|k_H|)=(e^{2\pi|k_H|/\kappa_H}-1)^{-1}$.
For $k_H>0$ the attenuator gives $\Gamma n_H(k_H)$.
For $k_H<0$ the amplifier gives
$(\mathcal G-1)[n_H(|k_H|)+1]$. With the signed absorption coefficient
\[
 \Gamma_{\ell m}=1-|\mathcal R_{\ell m}|^2
            =\frac{k_H}{\omega}|\mathcal T_{\ell m}|^2 ,
\]
both cases combine into
\begin{equation}\label{eq:kerr12-occupation}
 n_{\ell m}^{\rm out}(\omega)
 =\frac{\Gamma_{\ell m}(\omega)}
          {\exp(2\pi k_H/\kappa_H)-1}\geq0,\qquad \omega>0 .
\end{equation}
For negative $k_H$ the numerator and denominator are both negative.
This sign is necessary; an absolute value inserted into only one of them
would give the wrong result.

In units with $\hbar$ and $k_B$ restored,
$T_H=\hbar\kappa_H/(2\pi k_B)$ when $\kappa_H$ is the inverse-time
normalization of surface gravity used here. The exponent is then
$\hbar(\omega-m\Omega_H)/(k_BT_H)$. A surface gravity expressed as an
acceleration carries the corresponding factor of $c$.
The number, energy, and angular-momentum fluxes per unit asymptotic time
are, with the continuum mode normalization $d\omega/(2\pi)$,
\begin{align}
 \dot N_\infty&=\sum_{\ell,m}\int_0^\infty
                 n_{\ell m}^{\rm out}(\omega)\,\frac{d\omega}{2\pi},\\
 \dot E_\infty&=\sum_{\ell,m}\int_0^\infty
                 \hbar\omega n_{\ell m}^{\rm out}(\omega)\,
                 \frac{d\omega}{2\pi},\\
 \dot J_\infty&=\sum_{\ell,m}\int_0^\infty
                 \hbar m n_{\ell m}^{\rm out}(\omega)\,
                 \frac{d\omega}{2\pi}.
\end{align}
Convergence of these integrals and the full mode sum is required before
an evaporation rate is asserted. The single-mode sample below does not
compute a total luminosity or a backreacting evaporation history.

\subsection{Horizon redshift and the mass--spin exchange law}
\label{subsec:kerr48-bridge}

The thermal factor in \eqref{eq:kerr12-occupation} has a geometric
origin after a quantum field and its state have been specified.
The Schwarzschild companion derives this point by an exponential
ray map, an explicit Bogoliubov integral and a scalar greybody
calculation \cite{HuSchwarzschild2026,Hawking1975,Unruh1976}.
Here the corresponding horizon generator is
$\chi=\partial_t+\Omega_H\partial_\phi$.
In a co-rotating angle $\widetilde\phi=\phi-\Omega_Ht$, a mode is
\[
 e^{-i\omega t+im\phi}
 =e^{-i(\omega-m\Omega_H)t+im\widetilde\phi}.
\]
Its horizon frequency is consequently $k_H=\omega-m\Omega_H$.
The regular outgoing horizon coordinate has the exponential dependence
$U=-A e^{-\kappa_Hu_H}$ on the outgoing horizon time $u_H$.
For a positive-norm horizon partner with frequency $|k_H|>0$, put
$y=|k_H|/\kappa_H$. Its two Fourier integrals have the form
\[
 \int_0^\infty x^{iy}e^{\pm i\Omega x-\epsilon x}\,dx
 =\Gamma(1+iy)(\epsilon\mp i\Omega)^{-1-iy},\qquad \epsilon>0.
\]
Taking the positive regulator to zero gives the squared coefficient
ratio $e^{-2\pi|k_H|/\kappa_H}$. Bosonic normalization gives
$n_H(|k_H|)=(e^{2\pi|k_H|/\kappa_H}-1)^{-1}$.
This is the supplied Unruh-state horizon factor used above, not a
consequence of the mass--spin invariant density. For $k_H<0$, the
positive-norm partner belongs to the conjugate channel, and the
creation operator in \eqref{eq:kerr12-amplifier} is essential. It
produces the additional $+1$ and hence the signed formula
\eqref{eq:kerr12-occupation}. No global equilibrium Gibbs state on
asymptotically flat Kerr is being asserted.

Now restore physical mass $M$, angular momentum $J$ and the speed of
light $c_{\rm light}$. The asymptotic clock and $\Omega_H$ must be
normalized in the same units as the outgoing energy and angular
momentum fluxes $P_\infty$ and $\mathcal J_\infty$.
In an isolated, adiabatic emission model, conservation gives
\begin{align}
 \frac{dM}{du}&=-\frac{P_\infty}{c_{\rm light}^2},&
 \frac{dJ}{du}&=-\mathcal J_\infty,\label{eq:kerr48-balance}\\
 \frac{ds}{du}
 &=-\frac{c_{\rm light}\mathcal J_\infty}{\GN M^2}
       +\frac{2sP_\infty}{Mc_{\rm light}^2},&
 s&=\frac{c_{\rm light}J}{\GN M^2}.
 \label{eq:kerr48-spindrift}
\end{align}
The spin identity follows by differentiating $J/M^2$; changing $J$
alone while holding the denominator fixed would omit the second term.
For the scalar field, $P_\infty$ and $\mathcal J_\infty$ are the
convergent mode integrals stated above. A single computed partial
wave does not determine either total flux. Near extremality the
small horizon scale also requires a separate adiabatic estimate.

The rotating first law gives the instantaneous entropy balance
\begin{equation}\label{eq:kerr48-entropybalance}
 T_H\frac{dS_H}{du}=-P_\infty+\Omega_H\mathcal J_\infty.
\end{equation}
A nonsuperradiant emitted quantum contributes
$-\hbar(\omega-m\Omega_H)$ to the right-hand side, whereas a
superradiant quantum contributes a positive value. There is no
requirement that the horizon entropy alone increase during quantum
evaporation. A generalized entropy statement requires the outgoing
field entropy and its renormalization. A classical area theorem based
on a classical null-energy condition cannot simply be applied to the
renormalized quantum stress tensor.

Fluctuations also couple mass and spin. Under the additional ideal
assumption of independent thermal outgoing modes in a stationary
observation box, let $n_{\ell m}=n_{\ell m}^{\rm out}(\omega)$.
The covariance per unit time of emitted energy and angular momentum is
\begin{equation}\label{eq:kerr48-noisematrix}
 \mathsf B_{EJ}=\frac1{2\pi}\sum_{\ell,m}\int_0^\infty
 \hbar^2 n_{\ell m}(1+n_{\ell m})
 \begin{pmatrix}\omega^2&\omega m\\ \omega m&m^2\end{pmatrix}
 d\omega.
\end{equation}
This follows by summing the number variance of each independent
bosonic mode. Each matrix is the outer product of $(\omega,m)$ with
itself, so $z^T\mathsf B_{EJ}z\ge0$ for every real $z$ whenever the
integrals converge. The mass--angular momentum covariance is
$\operatorname{diag}(c_{\rm light}^{-2},1)\mathsf B_{EJ}
\operatorname{diag}(c_{\rm light}^{-2},1)$.
Its cross term generally cannot be discarded. This conditional
observation-box model is not a derivation of temporally white stress
noise on the backreacting spacetime. Finite packets, their correlations,
and the stress-tensor noise kernel must be controlled before it can
justify a diffusion in physical time.

Equations~\eqref{eq:kerr48-balance}--\eqref{eq:kerr48-noisematrix}
specify an emission interface distinct from the earlier reservoir-driven
reflected equilibrium process. They supply neither a quantum derivation
from classical label diffusion nor the missing massive coupled tensor
waveform. A corrected metric, a nonminimal spectator or an interacting
state requires its own propagation and renormalized-flux calculation.

\subsubsection{What a joint mass and spin record can determine}
\label{subsec:kerr48-information}

The two conserved charges resolve more features of a packet than its
energy alone. Their joint distribution may still leave quantum
information undetermined. Consider a finite observation box and a
one-particle sector of two orthogonal labels with the same energy
$e=\hbar\omega$ and angular momentum $j=\hbar m$. Distinct field
species with identical charges give a simple example. The two labels
are a hypothesis about this finite sector. The partial-wave calculation
above uses a single specified scalar field.

On the two-state sector the charge operators are $H_R=eI$ and
$J_R=jI$. For any density matrix $\rho_R$ and real counting
parameters $\lambda,\mu$ their joint characteristic function is
\[
 \operatorname{Tr}\!\left[\rho_R
 e^{i(\lambda H_R+\mu J_R)}\right]=e^{i(\lambda e+\mu j)} .
\]
Thus even the full distribution of the two charges is independent of
the quantum label. One admissible channel carries an incident label
unchanged. A second returns $I/2$ for every incident label. The
Schwarzschild companion constructs isometries for both channels and
interpolates between them \cite{HuSchwarzschild2026}. In a test with a
maximally entangled reference the mutual information is two bits in
the first case and zero in the second.

This calculation concerns a charge-degenerate sector. Under the same
sector hypothesis it also applies conditionally on a sequence of
measured packet charges. To infer recoverability in a rotating geometry
one needs the channel on the remaining labels and its coherence between
allowed sectors, together with the observables accessible to the
asymptotic detector. The mean, covariance and horizon entropy balance
derived above alone supply none of these matrix elements.

\subsection{The superradiant threshold is a removable singularity}

Fix a subextremal spin and a mode with $\omega_0=m\Omega_H>0$.
Suppose the scattering normalization gives a finite continuous
$|\mathcal T(\omega)|^2$ at $\omega_0$. As $k_H\to0$,
\[
 e^{2\pi k_H/\kappa_H}-1
 =\frac{2\pi k_H}{\kappa_H}+O(k_H^2).
\]
Substitution into \eqref{eq:kerr12-occupation} yields the two-sided limit
\begin{equation}\label{eq:kerr12-threshold}
 n_{\ell m}^{\rm out}(\omega_0)
     =\frac{\kappa_H}{2\pi\omega_0}|\mathcal T(\omega_0)|^2 .
\end{equation}
The zero of the signed absorption cancels the pole of the occupation
factor. The statement does not cover $\omega_0=0$, an extremal horizon
with $\kappa_H=0$, or a singular transmission amplitude. Those limits
can fail to commute.
At the threshold the partner occupation itself diverges while its
coupling vanishes. The finite product is understood as a limit, or by
finite wave packets; it is not obtained by assigning a finite thermal
occupation to an exactly zero horizon-frequency oscillator.

Numerically it is preferable to use
$\Gamma=(k_H/\omega)|\mathcal T|^2$ instead of subtracting nearly equal
reflection probabilities. Near zero, evaluate
$k_H/\operatorname{expm1}(2\pi k_H/\kappa_H)$ by its regular series,
whose leading terms are $\kappa_H/(2\pi)-k_H/2$.
This removes a numerical cancellation without changing the scattering
boundary problem.

\subsection{New scalar radiation calculations and their refinement}
\label{subsec:kerr12-computation}

We solve the separated scalar problem for
$\mu=G_NM=1$, $a=0.7$, and $\ell=m=1$. The angular eigenvalue is the
regular oblate scalar spheroidal eigenvalue with parameter $a\omega$.
Writing $U=\sqrt{r^2+a^2}\,R$ and $P=dU/dr_*$, the near-horizon
initial data at $r_++\delta$ are $U=1$, $P=-ik_H$.
At the outer radius the leading asymptotic ingoing and outgoing
amplitudes are $(U-P/(i\omega))/2$ and $(U+P/(i\omega))/2$,
up to unit-modulus phases. Their normalization gives the reflection
and transmission probabilities.

Three paired truncations are used:
\[
 (R_{\max},\delta)=(300,10^{-5}),\quad
 (600,5\times10^{-6}),\quad (1200,2.5\times10^{-6}).
\]
The radial solver uses relative tolerance $2\times10^{-10}$ and
absolute tolerance $2\times10^{-12}$. These tolerances control the
adaptive ordinary differential equation integration; they do not bound
the angular approximation or the finite-boundary error.
The reported final difference compares the last two paired truncations.
Because both boundaries move, it is a refinement diagnostic rather than
a certified error bound or a determination of convergence order.

The resulting horizon parameters are
$\Omega_H=0.20418368367551074$ and
$\kappa_H=0.20830902332069898$.
At threshold, \eqref{eq:kerr12-threshold} gives
$n_{11}^{\rm out}=0.00120080226536593$.
The maximum absolute Wronskian flux residual over all runs is
$8.09\times10^{-10}$. Flux consistency and boundary refinement check
different errors; a small flux residual alone cannot certify the
outgoing-wave extraction at a finite radius.
\begin{table}[tbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Conditional scalar-field occupation on Kerr, $\mu=1$, $a=0.7$, $l=m=1$. The quantum state is the supplied Unruh-state test-field prescription; the final column is a refinement difference, not a certified error bar.}
\label{tab:kerr12-radiation}
\begin{tabular}{rrrr}
\toprule
$\omega$ & $\Gamma_{11}$ & $n_{\rm out}$ & $|\Delta n_{\rm out}|$\\
\midrule
0.080000 & -1.08041e-04 & 1.10655e-04 & 5.08e-08\\
0.120000 & -2.96207e-04 & 3.21590e-04 & 5.69e-09\\
0.160000 & -4.89593e-04 & 6.64994e-04 & 5.94e-08\\
0.200000 & -1.35536e-04 & 1.14324e-03 & 8.31e-08\\
0.204084 & -3.61232e-06 & 1.19942e-03 & 1.62e-07\\
0.204184 & 0.00000e+00 & 1.20080e-03 & 1.59e-07\\
0.204284 & 3.63162e-06 & 1.20219e-03 & 1.56e-07\\
0.250000 & 5.70312e-03 & 1.91210e-03 & 9.13e-08\\
0.350000 & 2.43272e-01 & 3.02928e-03 & 1.20e-08\\
0.500000 & 9.83467e-01 & 1.31147e-04 & 4.47e-11\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.95\textwidth]{kerr12_radiation.pdf}
 \caption{New massless scalar test-field calculations on the fixed Kerr
 exterior. Signed absorption crosses zero at the superradiant threshold,
 while the conditional outgoing quantum occupation stays nonnegative
 and finite. The absorption axis uses a symmetric logarithmic scale to
 resolve its small negative values; lines join the calculated samples.
 The state prescription is supplied independently.
 This is a spin-zero radiation calculation, not a modified tensor
 quasinormal-frequency calculation or an observed black-hole spectrum.}
 \label{fig:kerr12-radiation}
\end{figure}

\subsection{Counting, clocks, and what an observer can infer}

For a single phase-insensitive Gaussian output packet with thermal
marginal statistics, $g^{(2)}=2$. If $K$ independent thermal modes with
means $n_j$ are collected in one gate, the total factorial moment gives
\[
 g_{\rm gate}^{(2)}
 =1+\frac{\sum_j n_j^2}{(\sum_jn_j)^2}
 =1+\frac1{K_{\rm eff}}.
\]
This follows by adding the same-mode moments $2n_j^2$ and the
different-mode moments $n_in_j$. It assumes independent modes and
nonzero total mean. The Bose occupation in
\eqref{eq:kerr12-occupation} is a mean occupation in the stationary
mode normalization, not the integer count in an infinitely sharp
frequency eigenstate. Finite packets and a specified detector band
are needed to make counting statements operational.

An observer has a timelike four-velocity $u^a$ and measures
$\omega_{\rm det}=-p_au^a/\hbar$. For a stationary circular detector,
$u^a=u^t(\partial_t+\Omega_{\rm det}\partial_\phi)^a$, and hence
\[
 \omega_{\rm det}=u^t(\omega-m\Omega_{\rm det}),\qquad
 d\tau=dt/u^t .
\]
The orbit must be timelike. A horizon generator is null and cannot be
used as the worldline of a stationary material clock. Transmission to
the detector, angular acceptance, quantum efficiency, and a finite
bandwidth enter the counting map in addition to this clock conversion.
These interfaces prevent a rate per auxiliary sampling time from being
identified with an observed photon flux.

\subsection{The electromagnetic and tensor extensions require new operators}
\label{subsec:kerr12-spin}

The scalar calculation does not supply electromagnetic or gravitational
greybody factors. On vacuum Kerr, the separated Teukolsky equations
provide their established starting point \cite{Teukolsky1973}.
For spin weight $s_{\rm w}$, define
$K=(r^2+a^2)\omega-am$ and
$\lambda=A+a^2\omega^2-2am\omega$. Then
\begin{align}
 0={}&\Delta^{-s_{\rm w}}\frac{d}{dr}
       \left(\Delta^{s_{\rm w}+1}\frac{dR}{dr}\right)\nonumber\\
 &+\left[
 \frac{K^2-2is_{\rm w}(r-\mu)K}{\Delta}
       +4is_{\rm w}\omega r-\lambda\right]R,\\
 0={}&\frac1{\sin\theta}\frac{d}{d\theta}
       \left(\sin\theta\frac{dS}{d\theta}\right)
       \nonumber\\
 &+\left[a^2\omega^2\cos^2\theta
          -2a\omega s_{\rm w}\cos\theta\right]S\nonumber\\
 &+\left[-\frac{(m+s_{\rm w}\cos\theta)^2}{\sin^2\theta}
 +s_{\rm w}+A\right]S .
\end{align}
At $a\omega=0$, $A=\ell(\ell+1)-s_{\rm w}(s_{\rm w}+1)$.
The spin weight is distinct from the dimensionless black-hole spin
$s=a/\mu$. Electromagnetic modes have $|s_{\rm w}|=1$ and tensor modes
have $|s_{\rm w}|=2$. Their physical flux normalizations and curvature
reconstruction require the corresponding spin-dependent identities.
Substituting a scalar transmission probability into a photon formula
would bypass this requirement.

In the curvature--scalar extension the background, direct perturbation,
and coupled scalar response must all be varied from the same matched
action. A nonvacuum corrected background need not admit the vacuum
separation displayed above. The spin-zero radiation calculation supplies
a checked limiting problem and an instrument interface; it does not
evaluate the full correction $C_{\ell m}$, the accretion response $D$,
or the stability of a rotating interior.

\subsection{A separate inner-horizon stability condition}
\label{subsec:kerr12-inner}

The Kerr inner horizon introduces a stability problem that is absent
from a probability law on exterior mass and spin. A conditional
blue-shift calculation makes the distinction explicit. On a
nondegenerate reference Cauchy horizon let $v$ be advanced time and
$V=-e^{-\kappa_-v}$ a locally regular transverse null coordinate,
where $\kappa_->0$ is the magnitude of the inner-horizon surface
gravity. A test null flux $T_{vv}=F(v)\geq0$ transforms as a tensor:
\[
 T_{VV}=\left(\frac{dv}{dV}\right)^2T_{vv}
       =\frac{e^{2\kappa_-v}}{\kappa_-^2}F(v).
\]
If $F(v)\sim e^{-2\alpha v}$, this component diverges for
$\alpha<\kappa_-$. A nonzero polynomial tail $F(v)\sim v^{-p}$,
$p>0$, also yields divergence. For a transverse timelike observer with
finite nonzero $dV/d\tau$, and other stress contributions bounded in
the regular chart, the measured null-flux contribution
$T_{VV}(dV/d\tau)^2$ diverges as well. This is a physical blue-shift
in the stated test-field regime, not merely a singular exterior clock.

The argument does not prove nonlinear mass inflation in the modified
theory: backreaction can change the geometry and the reference horizon.
It states a necessary obstacle that a proposed stable rotating interior
must address. One must derive its stress tensor, solve the coupled
characteristic or Cauchy problem, test horizon extendibility and
constraint propagation, and control the corresponding perturbations.
A regular spherical core is not a proof of these rotating properties.
Nor does removing an inner divergence by itself produce an exterior
echo; a causal transfer and reflection mechanism is a separate requirement.

\subsection{Paired angular channels at fixed mass and frequency band}
\label{subsec:rotating-paired-band}

An observer at infinity can compare angular channels over a common band
without extrapolating the spectrum to uncomputed frequencies. Adopt
\(\hbar=c=k_{\rm B}=G_NM=1\), the massless scalar and the same Unruh-state
prescription as in \eqref{eq:kerr12-occupation}. Hold the interval
\(B=[0.12,0.20]\) in the asymptotic time coordinate, \(\ell=1\) and
\(m=\pm1\) fixed as the spin changes. In each channel let
\[
 \dot N_m^B=\int_B n^{\rm out}_{1m}(\omega)\frac{d\omega}{2\pi},\qquad
 \dot E^B=\sum_{m=\pm1}\int_B \omega n^{\rm out}_{1m}(\omega)
                         \frac{d\omega}{2\pi},\qquad
 \dot J^B=\dot N_{+1}^B-\dot N_{-1}^B .
\]
The signed transmission and the horizon occupation change together.
For \(m=+1\) and \(a=0.7\) this entire band lies below \(\Omega_H\).
The outgoing occupation stays positive since the signed absorption and the
Bose denominator both change sign there. For the counter-rotating channel
\(k_H=\omega+\Omega_H>0\). Reversing both \(m\) and the spin leaves the
scalar radial equation, the regular angular eigenvalue and \(k_H\)
unchanged. This symmetry permits the \(m=-1\) calculation using the
\(m=+1\) equation with reversed spin. At zero spin the radial potential
reduces to \( (1-2/r)[2/r^2+2/r^3] \) for either member of this pair,
and \(\dot J^B=0\) exactly by spherical symmetry.

Table~\ref{tab:paired-band-rotation} gives the band integrals.
The same positive horizon normalization, leading finite-radius plane-wave
extraction and quadrature nodes were used on both angular channels.
\begin{table}[tbp]
\centering\small
\caption{Band-limited outgoing fluxes of a free scalar on a fixed
background, \(\ell=1,\ m=\pm1,\ 0.12\leq G_NM\omega\leq0.20\).
The numerical entries give the indicated rates multiplied by \(10^6\)
in the units of the text.}
\label{tab:paired-band-rotation}
\begin{tabular}{rrrrr}
\hline
\(a/(G_NM)\)&\(10^6\dot N_{-1}^B\)&\(10^6\dot N_{+1}^B\)&
\(10^6\dot E^B\)&\(10^6\dot J^B\)\\
\hline
0    &1.79452 &1.79452&0.601490&0\\
0.35 &0.323731&4.82649&0.864667&4.50276\\
0.70 &0.006236&8.75390&1.47143 &8.74766\\
\hline
\end{tabular}
\end{table}
Each final row uses 24 Gauss--Legendre nodes and the radial domain
\([r_++2.5\times10^{-6},1200]\). Increasing the quadrature from 16 to
24 nodes at these boundaries changed the \(a=0.7\) energy by
\(1.35\times10^{-11}\). At 16 nodes, changing the pair of boundary
cutoffs from \((5\times10^{-6},600)\) to
\((2.5\times10^{-6},1200)\) changed that energy by \(8.37\times10^{-11}\).
Across all three final rows the maximum radial residual
\(\left|\omega(1-|\mathcal R|^2)-k_H|\mathcal T|^2\right|\) was
below \(1.7\times10^{-11}\). An integration of the Schwarzschild radial
equation at the same nodes and boundaries yields \(\dot E^B=
6.01490\times10^{-7}\) at \(a=0\). These comparisons test the computed
partial flux. An integrated luminosity or a prediction for the changing
mass and spin during evaporation would require the other modes, the
frequency tails and a dynamical backreaction model.

\subsection{Integrated scalar power across angular modes}
\label{subsec:kerr-integrated-scalar}

A detector collecting an interval of frequencies receives contributions
from more than one angular pattern. We extend the paired-channel
calculation to every \(m\) from \(-\ell\) to \(\ell\) in each retained
partial wave. This gives a finite-window version of the rotating
scalar emission calculation of Page~\cite{Page1976Rotating}. We use the fixed subextremal Kerr metric, the massless
scalar in the stated Unruh prescription, and the asymptotic Killing
clock. Set \(G=M=c=\hbar=k_B=1\) for the numerical values. The
integration window is \(0<\omega<W=1.2\). Energy, angular momentum
and their variances refer to outgoing quanta in that window.

For each frequency we evaluate the regular oblate angular eigenvalue
at \(|a|\omega\) and use its order \(|m|\). Write \(f=r^2+a^2\),
\(\Delta=(r-r_+)(r-r_-)\) and \(g=r\Delta/f^2\).
If \(A_{\ell m}\) denotes this angular eigenvalue, set
\(\lambda=A_{\ell m}+a^2\omega^2-2am\omega\). For the radial
amplitude \(U=\sqrt f\,R_{\ell m}\) and \(P=dU/dr_*\), the system is
\[
 \frac{dU}{dr}=\frac{fP}{\Delta},\qquad
 \frac{dP}{dr}=-\frac{f}{\Delta}
 \left[\left(\omega-\frac{am}{f}\right)^2
 -\frac{\Delta\lambda}{f^2}-g^2-\frac{\Delta}{f}\frac{dg}{dr}
 \right]U .
\]
At zero spin the bracket reduces to
\(\omega^2-(1-2/r)[\ell(\ell+1)/r^2+2/r^3]\), which independently
fixes our comparison with the static exterior.
We set \(U=1\) and \(P=-i(\omega-m\Omega_H)\) at \(r_++\delta\).
At \(r_{\rm out}=\max(120,C/\omega)\) we extract
\(A_{\rm in}=(U-P/(i\omega))/2\) and
\(A_{\rm out}=(U+P/(i\omega))/2\). This leading finite-radius
matching incurs a boundary error that can be probed by changing \(C\).

The horizon normalization gives \(|\mathcal T|^2=|A_{\rm in}|^{-2}\).
Writing \(k=\omega-m\Omega_H\), we evaluate the occupation as
\(|\mathcal T|^2[k/(\exp(k/T_H)-1)]/\omega\), with limit \(T_H\) for
the term in square brackets at \(k=0\). We integrate each mode with
Gauss--Legendre quadrature in \(\omega\), then sum the quadrature
results with weights \(\omega/(2\pi)\) or \(m/(2\pi)\). Under the
independent thermal-mode assumption in
\eqref{eq:kerr48-noisematrix}, we also integrate the angular variance
with integrand \(m^2 n(1+n)/(2\pi)\), where \(n\) is the outgoing
occupation. This last quantity depends on the stated fluctuation
model in addition to the mean spectrum.

\begin{table}[htbp]
\centering\small
\caption{Dimensionless finite-window scalar rates per unit asymptotic
time. The three rate columns are multiplied by \(10^5\).
Here \(L\) is the largest retained \(\ell\), and \(N\) is the number
of quadrature nodes per \((\ell,m)\).}
\label{tab:kerr-integrated-scalar}
\begin{tabular}{rrrrrr}
\hline
\(a/M\) & \(L\) & \(N\) & Energy & Angular momentum & Angular variance\\
\hline
0     &5&90&7.438694& 0        &1.972869\\
0.035 &4&60&7.435666& 0.311578 &1.993666\\
0.35  &4&60&7.176467& 3.737700 &4.289215\\
0.35  &5&90&7.176547& 3.737904 &4.289520\\
0.35  &6&90&7.176547& 3.737904 &4.289520\\
\hline
\end{tabular}
\end{table}
For \(N=60\) we used \(C=60,\ \delta=10^{-6}\).
For \(N=90\) the settings are \(C=100,\ \delta=5\times10^{-7}\).
The adaptive radial integration uses relative tolerance
\(8\times10^{-10}\) and absolute tolerance \(2\times10^{-12}\).
At \(a/M=0.35\) and \(L=5\), changing the quadrature from 90 to
120 nodes with fixed boundaries changes the energy by less than
\(5.4\times10^{-15}\). Changing \(C\) from 100 to 150 with the
90 nodes and horizon cutoff held fixed changes it by
\(1.84\times10^{-11}\). Increasing \(L\) from five to six at the
original settings adds \(2.51\times10^{-13}\) or less to the energy.
The largest absolute radial current discrepancy
\(\left|\omega(1-|A_{\rm out}/A_{\rm in}|^2)-k|\mathcal T|^2\right|\)
on the calculation through \(\ell=6\) is below \(2.5\times10^{-8}\).

For the retained modes there is a separate high-frequency estimate.
Suppose \(W>L|\Omega_H|\) and define \(d=W-L|\Omega_H|>0\).
At \(\omega\ge W\) all retained channels have \(k>0\) and
\(0\le\Gamma_{\ell m}\le1\) in the exact scattering problem.
Since \(k\ge d+(\omega-W)\), the occupation is bounded above by
\(e^{-(\omega-W)/T_H}/(e^{d/T_H}-1)\).
There are \(\sum_{\ell=0}^L(2\ell+1)=(L+1)^2\) channels. Integrating
the upper bound against \(\omega/(2\pi)\) gives
\[
 \dot E_{>W}^{(\ell\le L)}
 \le\frac{(L+1)^2 T_H(W+T_H)}
          {2\pi\bigl(e^{(W-L|\Omega_H|)/T_H}-1\bigr)} .
\]
At \(a/M=0.35,\ L=6\), this is below \(1.41\times10^{-8}\).
A certified full luminosity would also require a summable estimate
on all omitted angular modes. The change from \(\ell=5\) to six
gives an observed increment for this calculation.

The real scalar radial equation and its angular eigenvalue are
invariant when \(a\) and \(m\) change sign together. Consequently
the summed energy and the angular variance are even in \(a\).
The mean angular momentum is odd. Computing both signs at
\(|a|/M=0.35,\ L=3,\ N=40\) with equal boundaries gives
\(10^5\dot E=7.176714\) and opposite values
\(10^5\dot J=\pm3.738076\). At zero spin the mean angular current
vanishes by this pairing, while its variance receives positive
contributions from \(m\ne0\). The zero-spin energy in the table
agrees within \(2.5\times10^{-12}\) with the independent static
calculation extending to \(\omega=1.5\) and \(\ell=5\).
Both the upper frequency and numerical matching enter that comparison.
Physical evolution of the spin and covariance during evaporation
requires a changing geometry and packet correlations on its time scale.

\subsection{Mass and spin in a slow-emission model}
\label{subsec:evap4d-spin-window}

The stationary spectrum gives a rate at one mass and spin. To predict
a finite change, suppose each exterior spectrum along an isolated
branch is approximated by the fixed-background scalar spectrum at
the current mass and spin. Take \(G_N=c=\hbar=k_B=1\), and write
\(M\) for the Bondi mass, \(J\) for angular momentum, \(u\) for
asymptotic retarded time and \(\chi=J/M^2\) for dimensionless spin.
In the fixed Kerr geometry the rescaling \(x=M\omega\) makes both
the transmission probability and occupation functions of \(x\)
and \(\chi\). If \(n_{\ell m}(x,\chi)\) is the outgoing occupation,
define dimensionless flux coefficients on the retained modes and
frequency range \(\mathcal W\) by
\[
 \alpha(\chi)=\frac{1}{2\pi}\sum_{\ell,m}\int_{\mathcal W}
                       x n_{\ell m}(x,\chi)\,dx,\qquad
 \beta(\chi)=\frac{1}{2\pi}\sum_{\ell,m}\int_{\mathcal W}
                       m n_{\ell m}(x,\chi)\,dx .
\]
In these formulas \(m\) is an azimuthal integer. Each outgoing quantum
of fixed \(x\) carries energy \(x/M\) and angular momentum \(m\), and
the frequency measure contributes \(dx/M\). It follows by conservation
that on the slow-emission model
\begin{equation}\label{eq:evap4d-spin-balance}
 \frac{dM}{du}=-\frac{\alpha(\chi)}{M^2},\qquad
 \frac{dJ}{du}=-\frac{\beta(\chi)}{M},\qquad
 \frac{d\chi}{du}=\frac{2\chi\alpha(\chi)-\beta(\chi)}{M^3}.
\end{equation}
The third relation follows from differentiating \(J/M^2\). For positive
\(\chi\), the dimensionless spin can increase while the angular
momentum decreases if \(0<\beta<2\chi\alpha\). Scalar-only spin
evolution of this kind was studied by
Chambers, Hiscock and Taylor~\cite{ChambersHiscockTaylor1997}.
The following calculation uses the declared numerical spectrum on
its own resolved domain.

The mass decreases if \(\alpha>0\). Put \(x_M=-\log(M/M_0)\) with
\(M_0=M(0)\), and let \(t_M=u/M_0^3\). The equations become
\begin{equation}\label{eq:evap4d-spin-mass-clock}
 \frac{d\chi}{dx_M}=2\chi-\frac{\beta(\chi)}{\alpha(\chi)},\qquad
 \frac{dt_M}{dx_M}=\frac{e^{-3x_M}}{\alpha(\chi)} .
\end{equation}
This change of variable makes the target mass a prescribed endpoint.
If the coefficients are locally Lipschitz on an open subextremal
interval and \(\alpha\) is positive, ordinary differential equation
existence and uniqueness apply until the solution leaves that interval.
The variables denote a sequence of exterior charges. The procedure
uses instantaneous Kerr spectra and requires a separate solution for
a metric sourced by the quantum field.

The flux error enters directly through these equations. Suppose another
charge model uses rates \(\widetilde{\alpha}\) and
\(\widetilde{\beta}\) on the same mass clock. Allow these rates to have
explicit \(x_M\) dependence. Let \(K\) be a compact spin interval on
which both trajectories remain up to \(X\). Assume
\(\min(\alpha,\widetilde{\alpha})\ge a_0>0\),
\(|\beta|\le B\), \(|\widetilde{\alpha}-\alpha|\le\epsilon_\alpha\)
and \(|\widetilde{\beta}-\beta|\le\epsilon_\beta\) throughout the
range. At a common spin, subtraction of the two ratios gives
\[
 \left|\frac{\widetilde{\beta}}{\widetilde{\alpha}}
            -\frac{\beta}{\alpha}\right|
 \le \frac{\epsilon_\beta}{a_0}
       +\frac{B\epsilon_\alpha}{a_0^2}=C_0 .
\]
If the nominal right-hand side for spin has Lipschitz constant \(L\)
on \(K\), the difference of spin trajectories with identical initial
spin obeys the integral inequality
\[
 |\widetilde{\chi}(x_M)-\chi(x_M)|
 \le C_0x_M + L\int_0^{x_M}|\widetilde{\chi}(s)-\chi(s)|\,ds .
\]
Solving the scalar equality used for comparison yields
\(C_0(e^{Lx_M}-1)/L\), with value \(C_0x_M\) when \(L=0\).
If \(\alpha\) itself has Lipschitz constant \(L_\alpha\), then
\begin{equation}\label{eq:evap4d-clock-error}
 |\widetilde t_M(X)-t_M(X)|
 \le \frac{1}{a_0^2}\int_0^X e^{-3s}
       \bigl(\epsilon_\alpha+
       L_\alpha|\widetilde{\chi}(s)-\chi(s)|\bigr)\,ds .
\end{equation}
These estimates quantify the input needed from any calculation
of the evolving flux. A difference between two angular cutoffs gives
a numerical sensitivity and does not supply a uniform error bound for
all higher modes.

For a scalar example take \(\mathcal W=(0,1.2)\), \(\chi(0)=0.35\)
and eight spin values between \(0.32\) and \(0.44\). At each spin
we solve the stationary mode equations in
Section~\ref{subsec:kerr-integrated-scalar}. The finer calculation
retains \(\ell\le5\) with ninety frequency nodes per mode. It uses
the monotonically interpolated piecewise-cubic Hermite coefficients
to integrate \eqref{eq:evap4d-spin-mass-clock}. The endpoint at twenty
percent mass loss lies within the computed spin range.
\begin{table}[htbp]
\centering\small
\caption{Predicted charge trajectory of the finite-band scalar
slow-emission model. The mass ratio fixes each integration endpoint.}
\label{tab:evap4d-spin-path}
\begin{tabular}{rrr}
\hline
\(M/M_0\)&\(\chi\)&\(u/M_0^3\)\\
\hline
1.00&0.350000&0\\
0.95&0.359159&662.981\\
0.90&0.368727&1260.709\\
0.85&0.378716&1796.506\\
0.80&0.389133&2273.696\\
\hline
\end{tabular}
\end{table}

Replacing the finer spectrum by an \(\ell\le4\), sixty-node
calculation with the coarser radial matching of
Section~\ref{subsec:kerr-integrated-scalar} changes the endpoint
spin by \(5.4\times10^{-6}\) and the elapsed time by less than
\(2.8\times10^{-2}M_0^3\). At the finer spectrum, using linear
interpolation changes the endpoint spin by \(3.1\times10^{-5}\).
Halving the maximum integration step in \(x_M\) from \(0.01\)
to \(0.005\) and tightening the relative tolerance from
\(10^{-10}\) to \(10^{-12}\) changes the final spin by less than
\(4\times10^{-11}\). The reduced trajectory thus shows
a larger normalized spin and a smaller angular momentum, since
\(\chi(0.8M_0)(0.8)^2\simeq0.24905<0.35\) in units of \(M_0^2\).
This result applies to one scalar species and a finite resolved
window. Other species, uncomputed angular modes and nonstationary
correlations can contribute to the flux error in
\eqref{eq:evap4d-clock-error}. Near extremality, the horizon time
scale also changes and can invalidate the local stationary
approximation.

\section{A regulated positive mass--spin realization}
\label{sec:kerr-moduli}

\subsection{Configuration space and reflecting form}

Take the compact rectangle
\begin{equation}
 D=[M_-,M_+]\times[-s_*,s_*],\qquad
 0<M_-<M_+<\infty,\quad0<s_*<1.
\end{equation}
It excludes zero mass, infinite mass, and extremality. Fix \(\theta>0\),
let \(\Phi\in C^2(\overline D)\), let \(w\in C^2(\overline D)\)
be strictly positive, and let \(B=B^T\in C^1(\overline D)\) be uniformly
positive. The normalized coordinate density is
\begin{equation}
 p_*=Z^{-1}w e^{-\Phi/\theta},\qquad
 Z=\int_Dw e^{-\Phi/\theta}\,dM\,ds.
 \label{eq:kerr-moduli-gibbs}
\end{equation}
All coordinates and mobilities use declared units. A practical calculation
can first nondimensionalize \(M\) by a reference mass and time by an
independently calibrated time.

Define the reflecting Dirichlet form
\begin{equation}
 \mathcal E(f,g)=\theta\int_D\nabla f^TB\nabla g\,p_*\,dM\,ds,
 \qquad\mathcal D(\mathcal E)=H^1(D).
 \label{eq:kerr-moduli-form}
\end{equation}
The weighted \(L^2\) norm and the ordinary one are equivalent, since all
weights are bounded above and below. The form is closed, Markovian, and
densely defined, so its self-adjoint nonpositive generator realizes reflection
including the rectangle's corners \cite{Fukushima2011}. This form construction
does not require an unproved pathwise corner-reflection assertion.

The interior expression and natural conormal condition are
\begin{align}
 Lf&=\frac\theta{p_*}\nabla\cdot(p_*B\nabla f),\notag\\
 n^TB\nabla f&=0\quad\hbox{on each reflecting face}.
 \label{eq:kerr-moduli-generator}
\end{align}
The corresponding It\^o drift in coordinate density notation is
\(b=-B\nabla\Phi+\theta\nabla\cdot B+\theta B\nabla\log w\)
and covariance is \(2\theta B\). These expressions are derived by expansion
of the divergence form, not by choosing a noise square root and guessing its
Stratonovich correction.

\begin{theorem}[Equilibrium and conditional relaxation]
\label{thm:kerr-label-relaxation15}
The reflecting form \eqref{eq:kerr-moduli-form} has invariant probability
\(p_*\,dM\,ds\), is reversible, and has a positive spectral gap.
This is the unique invariant probability of its Neumann heat-kernel
realization. For a
positive sufficiently regular density \(p_t\),
\begin{equation}
 \frac d{dt}\mathcal D(p_t\Vert p_*)
 =-\theta\int_Dp_t\,\nabla\log(p_t/p_*)^TB
                     \nabla\log(p_t/p_*)\,dM\,ds.
 \label{eq:kerr-moduli-entropy}
\end{equation}
If \(\operatorname{Var}_{p_*}f\le C_P\int\nabla f^TB\nabla f\,p_*\),
then the mean-zero semigroup contracts in \(L^2(p_*)\) at rate
\(\theta/C_P\). The constants depend on the regulated domain and coefficients.
\end{theorem}
\begin{proof}
Constants have zero form energy, proving invariance; the form is symmetric,
proving reversibility. Uniform ellipticity and bounded positive weights on a
connected bounded Lipschitz domain reduce a weighted Poincar\'e inequality to
the ordinary one. Equivalently, a sequence with unit variance and vanishing
energy would have a compact \(L^2\) subsequence with zero weak gradient and
therefore a constant limit, contradicting its unit variance. This gives a
positive gap. For \(f=p_t/p_*\), the forward equation is
\(\partial_tp_t=\theta\nabla\cdot(p_*B\nabla f)\).
Integration against \(\log f\), with the zero-flux boundary condition, gives
\eqref{eq:kerr-moduli-entropy}. Finally,
\(d\|P_tf\|_2^2/dt=-2\theta\int\nabla P_tf^TB\nabla P_tf\,p_*\);
Poincar\'e and Gronwall give the claimed norm rate.

The estimate can be made explicit in the declared coordinates. Put
\(p_{\min}=\min_Dp_*>0\), \(p_{\max}=\max_Dp_*\), and
\(b_{\min}=\min_D\lambda_{\min}(B)>0\). If
\(L_D=\max\{M_+-M_-,2s_*\}\), the rectangle's unweighted Neumann
Poincar\'e inequality gives
\[
 \operatorname{Var}_{p_*}f
 \leq\frac{p_{\max}L_D^2}{p_{\min}b_{\min}\pi^2}
       \int_D\nabla f^TB\nabla f\,p_*.
\]
To see this, bound the variance by the squared distance to the
unweighted mean, then apply the ordinary rectangle inequality and
the two lower bounds. Thus the norm decay rate is at least
\(\theta p_{\min}b_{\min}\pi^2/(p_{\max}L_D^2)\).
The coordinates must first be expressed in the common units fixed above.

Finally, uniform ellipticity on the bounded rectangle gives the
Neumann heat semigroup a bounded transition density for each positive
time. This is the usual heat-kernel realization of the reflecting form;
it also follows from the bounded-domain Nash inequality and the
semigroup property. Hence every invariant probability acquires an
\(L^2(p_*)\) density after any positive time. Applying the spectral-gap
contraction to that stationary density minus one forces its norm to
vanish. This proves uniqueness among all invariant probabilities of
this realization, not merely among smooth stationary trial densities.
\end{proof}

The invariant law is thus an attractor in the stated probabilistic sense.
Each sample label still represents a Kerr exterior with the curvature in
\eqref{eq:kerr-positive-invariant}. A gap on the label rectangle is not a
bound on interior spacetime curvature. Removal of its cutoffs requires new
uniform estimates and normalizability, not the assertion that finite
normalization eliminates a regulator.

\subsection{Parity and a maintained circulation}

Physical time reversal acts as \(\mathsf T(M,s)=(M,-s)\).
For generalized equilibrium reversibility, the density should be parity
invariant and the generator satisfy
\(L^\dagger=\mathsf T L\mathsf T\) in \(L^2(p_*)\), with domain
invariance. The symmetric construction above has this property when
\(\Phi,w\) are even in \(s\) and
\begin{equation}
 B(M,-s)=T_0B(M,s)T_0,
 \qquad T_0=\operatorname{diag}(1,-1).
\end{equation}
Its off-diagonal mobility must then be odd in spin. A spin-biased external
reservoir reverses with its angular velocity, and this parameter reversal must
be included in the comparison. Adding a smooth circulation \(c\) to the
drift adds \(p_*c\) to the probability current at stationarity. Its
divergence must vanish in \(D\), and \(n\cdot p_*c=0\) must hold on
each reflecting face. Together these conditions imply
\(\int_D p_* c\cdot\nabla f=0\) by integration by parts. A constant
current through opposite faces has zero divergence but violates
reflection. The contribution of an admissible current to path
irreversibility depends on the parity and reservoir convention.

In particular, the two variables in an illustrative even-coordinate
cross-residual example cannot both be silently identified with \(M,s\).
Respecting parity is part of the physical realization, not an optional
change in notation.

\section{Spin elimination, effective stiffness, and memory}

\subsection{Exact equilibrium marginal}

The mass marginal of \eqref{eq:kerr-moduli-gibbs} is governed by
\begin{equation}
 \Phi_{\rm eff}(M)=-\theta\log\int_{-s_*}^{s_*}
                  w(M,s)e^{-\Phi(M,s)/\theta}\,ds.
 \label{eq:kerr-effective-potential}
\end{equation}
An additive normalization constant is immaterial. Differentiating under the
integral, with fixed spin bounds and bounded smooth coefficients, gives
\begin{equation}
 \Phi_{\rm eff}'(M)=\E[\Phi_M-\theta\partial_M\log w\mid M].
\end{equation}
If the bounds depend on \(M\), their moving-boundary contributions must be
added. The formula is not obtained by substituting \(s=0\).

For a local Gaussian spin sector with \(k(M)>0\),
\(\Phi(M,s)=U(M)+k(M)s^2/2\), \(w=w_0(M)\), and a full real spin
integral, the integral can be done exactly:
\begin{equation}
 \Phi_{\rm eff}=U-\theta\log w_0
              +\frac\theta2\log\frac{k}{2\pi\theta}.
 \label{eq:kerr-gaussian-spin-free-energy}
\end{equation}
The last term is the contribution of spin fluctuations to the free
energy, expressed in the chosen spin units. On the physical interval
\([-s_*,s_*]\), introduce \(z=s_*\sqrt{k(M)/(2\theta)}\).
Changing variables to \(u=s\sqrt{k(M)/(2\theta)}\) multiplies the
full-line partition integral by
\(\operatorname{erf}(z)=2\pi^{-1/2}\int_0^z e^{-u^2}\,du\).
The finite-interval correction to \eqref{eq:kerr-gaussian-spin-free-energy}
is therefore \(-\theta\log\operatorname{erf}(z)>0\). At
\(z=0.5,1,2\), respectively, its size in units of \(\theta\) is
\(0.653,0.171,0.00469\). The full-line approximation is accurate when
the retained interval contains nearly all the conditional Gaussian mass.

For two generic coupled quadratic coordinates,
\(\Phi=\tfrac12Ax^2+Cxy+\tfrac12By^2\), with \(B>0\),
complete the square:
\begin{equation}
 \Phi=\frac B2\left(y+\frac CBx\right)^2
       +\frac12\left(A-\frac{C^2}B\right)x^2.
\end{equation}
Gaussian marginalization selects the Schur stiffness
\(A-C^2/B\), while the covariance satisfies
\(\operatorname{Cov}=\theta\left(\begin{smallmatrix}A&C\\C&B\end{smallmatrix}\right)^{-1}\).
The latter covariance and a normalized joint real-line Gaussian require
\(AB>C^2\), in addition to \(B>0\).
These are restrictions of a fixed joint model. They do not force nature to
choose the numerical entries of this matrix.

\subsection{A Markov equilibrium marginal does not imply Markov dynamics}

Suppose a coupled linear drift has
\(\dot x=-Ax-Cy+\xi_x\) and
\(\dot y=-By-C'x+\xi_y\). Solving the latter gives
\begin{equation}
 y(t)=e^{-Bt}y(0)-\int_0^te^{-B(t-u)}C'x(u)\,du
                  +\int_0^te^{-B(t-u)}\xi_y(u)\,du.
\end{equation}
Substitution into the first equation yields the memory kernel
\(Ce^{-Bt}C'\), a colored effective noise, and an initial-history term.
For additive white noise with constant covariance, the infinitesimal
mean increment of the observed coordinate at \((x,y)\) is \(-Ax-Cy\).
Two deterministic initial states with the same \(x\) and distinct \(y\)
then give different initial drifts whenever \(C\ne0\). Hence a single
Markov law started at \(x\) cannot represent both preparations.
When \(C=0\), the observed equation already closes at every time scale.
A specially prepared joint law or a scale-separation limit needs
its own projected-dynamics argument. This is the same projection issue encountered
when deriving a fluid closure from a more detailed stochastic field model.
The generator-defect identity in Section~\ref{sec:bk-common-origin} gives a
way to quantify the error of a proposed Markov approximation.

\subsection{Mass--angular-momentum coordinates}

The coordinate change is \(J=\GN M^2s\), with volume Jacobian
\(dM\,dJ=\GN M^2dM\,ds\). It\^o's formula for a process with covariance
\(a_{ij}\) in \((M,s)\) gives
\begin{align}
 dJ={}&\GN\left(2Ms\,dM+M^2ds+s\,d[M]+2M\,d[M,s]\right).
 \label{eq:kerr-ito-J}
\end{align}
Thus \(b_J=\GN(2Msb_M+M^2b_s+s a_{MM}+2M a_{Ms})\).
The Jacobian changes a coordinate density, and the quadratic-variation terms
change the drift. Both are needed to compare a mass--spin model with a
mass--angular-momentum observation. The term \(a_{Ms}\) is constrained by
the parity condition above in a parity-symmetric realization.

\section{Geodesic observables and the physical meaning of the labels}
\label{sec:kerr-orbit-observation}

A probability distribution on Kerr parameters becomes observable only after
one specifies what is measured at a fixed parameter value. Orbital
frequencies provide one such map. Their derivation also separates two
notions of Hamiltonian used in this paper: the geodesic Hamiltonian generates
motion on a fixed spacetime, whereas the control Hamiltonian selects a
feedback for a stochastic parameter model. The calculations in this section
are consequences of Kerr geometry, following the separation discovered by
Carter \cite{Carter1968} and the circular-orbit analysis of
Bardeen, Press, and Teukolsky \cite{BardeenPressTeukolsky1972}.

\subsection{Inverse metric and Hamilton--Jacobi separation}

Invert the two-by-two time--azimuth block using
\eqref{eq:kerr-determinant}. Its inverse, together with the radial and polar
entries, is
\begin{align}
 g^{tt}&=-\frac{\mathcal A}{\Sigma\Delta},&
 g^{t\varphi}&=-\frac{2\mu ar}{\Sigma\Delta},\notag\\
 g^{\varphi\varphi}&=
 \frac{\Delta-a^2\sin^2\vartheta}{\Sigma\Delta\sin^2\vartheta},&
 g^{rr}&=\frac\Delta\Sigma,\qquad
 g^{\vartheta\vartheta}=\frac1\Sigma.
 \label{eq:kerr-inverse-expanded}
\end{align}
For example, the numerator of
\(g^{tt}g_{tt}+g^{t\varphi}g_{\varphi t}\) reduces to
\(\Sigma^2\Delta\), giving one after the common denominator is divided
out. Multiplication of the full matrices provides a check independent of
the horizon formulas. The inverse is used only where the chart is
nonsingular.

Let \(p_a=\partial_a\mathscr S\) and
\(H_{\rm geo}=\tfrac12g^{ab}p_ap_b=-\tfrac12m_0^2\), where \(m_0\)
is the particle rest mass. The constants
\(\mathsf E=-p_t\) and \(\mathsf L=p_\varphi\) follow from the two
Killing symmetries. Set
\begin{equation}
 \mathscr S=-\mathsf E t+\mathsf L\varphi
              +\mathscr S_r(r)+\mathscr S_\vartheta(\vartheta).
\end{equation}
Multiplying the Hamilton--Jacobi equation by \(\Sigma\) gives
\begin{align}
0={}&\Delta(\mathscr S_r')^2
 -\frac{[(r^2+a^2)\mathsf E-a\mathsf L]^2}{\Delta}
 +m_0^2r^2+(\mathsf L-a\mathsf E)^2\notag\\
 &+(\mathscr S_\vartheta')^2
 +\cos^2\vartheta
   \left[a^2(m_0^2-\mathsf E^2)
                  +\frac{\mathsf L^2}{\sin^2\vartheta}\right].
 \label{eq:kerr-HJ-separated-identity}
\end{align}
The radial terms depend only on \(r\), and the last line only on
\(\vartheta\). Their equality for an open set of both coordinates
therefore introduces a separation constant \(\mathsf Q\). Define
\begin{align}
 \mathscr R(r)&=[(r^2+a^2)\mathsf E-a\mathsf L]^2
 -\Delta[m_0^2r^2+(\mathsf L-a\mathsf E)^2+\mathsf Q],\notag\\
 \mathscr T(\vartheta)&=\mathsf Q-\cos^2\vartheta
       \left[a^2(m_0^2-\mathsf E^2)
                         +\frac{\mathsf L^2}{\sin^2\vartheta}\right].
 \label{eq:kerr-geodesic-potentials}
\end{align}
Hamilton's equations, with affine parameter \(\lambda\), now give
\begin{align}
 \Sigma\frac{dr}{d\lambda}&=\pm\sqrt{\mathscr R},&
 \Sigma\frac{d\vartheta}{d\lambda}&=\pm\sqrt{\mathscr T},\notag\\
 \Sigma\frac{dt}{d\lambda}
 &=\frac{(r^2+a^2)[(r^2+a^2)\mathsf E-a\mathsf L]}{\Delta}
       +a(\mathsf L-a\mathsf E\sin^2\vartheta),\notag\\
 \Sigma\frac{d\varphi}{d\lambda}
 &=\frac{a[(r^2+a^2)\mathsf E-a\mathsf L]}{\Delta}
       +\frac{\mathsf L}{\sin^2\vartheta}-a\mathsf E.
 \label{eq:kerr-geodesic-first-order}
\end{align}
For a massive particle, one may use quantities per unit rest mass and proper
time, setting \(m_0=1\). Turning points satisfy \(\mathscr R=0\) or
\(\mathscr T=0\); the signs change when the corresponding coordinate
reverses direction. Separation does not remove the ring singularity or
extend an arbitrary orbit through it.

\subsection{Circular equatorial motion}

On the equatorial plane, a timelike circular worldline has
\(u^a=u^t(1,0,0,\Omega_\varphi)\). The radial geodesic equation reduces
to
\begin{equation}
 \partial_rg_{tt}+2\Omega_\varphi\partial_rg_{t\varphi}
       +\Omega_\varphi^2\partial_rg_{\varphi\varphi}=0.
 \label{eq:kerr-circular-quadratic}
\end{equation}
Indeed, the only surviving terms in the radial equation are
\(\Gamma^r_{AB}u^Au^B\), with \(A,B\in\{t,\varphi\}\);
stationarity and axisymmetry imply
\(\Gamma^r_{AB}=-\tfrac12g^{rr}\partial_rg_{AB}\).
At the equator,
\begin{equation}
 g_{tt}=-1+\frac{2\mu}{r},\quad
 g_{t\varphi}=-\frac{2\mu a}{r},\quad
 g_{\varphi\varphi}=r^2+a^2+\frac{2\mu a^2}{r}.
\end{equation}
Substitution in \eqref{eq:kerr-circular-quadratic}, followed by
multiplication by \(r^2/2\), gives
\begin{equation}
 (r^3-\mu a^2)\Omega_\varphi^2
       +2\mu a\Omega_\varphi-\mu=0.
\end{equation}
Introduce \(x=r/\mu\), \(s=a/\mu\), and an orbital orientation
\(\epsilon\in\{-1,1\}\). The two roots are
\begin{equation}
 \mu\Omega_\varphi=\frac{\epsilon}{x^{3/2}+\epsilon s}.
 \label{eq:kerr-orbit-frequency}
\end{equation}
The word prograde means \(\epsilon s>0\); assigning it permanently to
one sign would fail when the black-hole spin is reversed.

Normalization fixes
\begin{equation}
 u^t=[-(g_{tt}+2\Omega_\varphi g_{t\varphi}
                    +\Omega_\varphi^2g_{\varphi\varphi})]^{-1/2}.
\end{equation}
The positive root selects a future-directed exterior orbit. Consequently,
\(\mathsf E=-(g_{tt}+\Omega_\varphi g_{t\varphi})u^t\) and
\(\mathsf L=(g_{t\varphi}+\Omega_\varphi g_{\varphi\varphi})u^t\),
which simplify to
\begin{align}
 \mathsf E_\epsilon&=
 \frac{x^{3/2}-2\sqrt x+\epsilon s}
 {x^{3/4}\sqrt{x^{3/2}-3\sqrt x+2\epsilon s}},\notag\\
 \frac{\mathsf L_\epsilon}{\mu}&=
 \frac{\epsilon(x^2-2\epsilon s\sqrt x+s^2)}
 {x^{3/4}\sqrt{x^{3/2}-3\sqrt x+2\epsilon s}}.
 \label{eq:kerr-circular-energy-momentum}
\end{align}
These expressions require a positive square-root argument and a timelike
normalization. They are not formulas for every radius outside the horizon.
Substitution into \(\mathscr R=\partial_r\mathscr R=0\), with
\(m_0=1\) and \(\mathsf Q=0\), is an independent algebraic check.
At \(s=0\), they give
\(\mathsf E=(1-2/x)/\sqrt{1-3/x}\) and
\(\mathsf L/\mu=\epsilon\sqrt{x}/\sqrt{1-3/x}\).

\subsection{Radial stability and the innermost stable circular orbit}

For an equatorial timelike orbit, \((dr/d\tau)^2=\mathscr R/r^4\).
Holding \(\mathsf E,\mathsf L\) at their circular values and expanding
at \(r_0\) gives, to first order in a radial displacement,
\begin{equation}
 \frac{d^2\delta r}{d\tau^2}
       =\frac{\mathscr R''(r_0)}{2r_0^4}\delta r.
\end{equation}
Terms differentiating \(r^{-4}\) vanish at this order because
\(\mathscr R(r_0)=\mathscr R'(r_0)=0\). Stable oscillations require
\(\mathscr R''(r_0)<0\). Conversion to the asymptotic time uses the
unperturbed value of \(u^t\); variations of \(u^t\) multiply products
of first-order perturbations. Thus
\begin{equation}
 \Omega_r^2=-\frac{\mathscr R''(r_0)}{2r_0^4(u^t)^2}
 =\Omega_\varphi^2\left(1-\frac6x
             +\frac{8\epsilon s}{x^{3/2}}-\frac{3s^2}{x^2}\right).
 \label{eq:kerr-radial-epicycle}
\end{equation}
One can evaluate the derivative without numerical orbit integration.
Writing \(P=(r^2+a^2)\mathsf E-a\mathsf L\),
\(V=r^2+(\mathsf L-a\mathsf E)^2\), one has
\begin{equation}
\begin{aligned}
 \mathscr R''&=2(P')^2+2PP''-\Delta''V-2\Delta'V'-\Delta V'',\\
 P'&=2r\mathsf E,\qquad P''=2\mathsf E,\qquad V'=2r,\qquad V''=2.
\end{aligned}
 \label{eq:kerr-radial-second-derivative}
\end{equation}
Insertion of \eqref{eq:kerr-circular-energy-momentum} yields the last
expression in \eqref{eq:kerr-radial-epicycle}.

The outer timelike marginally stable root satisfies
\begin{equation}
 x^2-6x+8\epsilon s\sqrt x-3s^2=0.
 \label{eq:kerr-isco-equation}
\end{equation}
The root must also satisfy the timelike and exterior conditions. With
\(y=\sqrt x\), the polynomial becomes
\(y^4-6y^2+8\epsilon sy-3s^2\); checking its residual alone does not
select the physical root. At zero spin the physical solution is \(x=6\).
For nonnegative \(s<1\), the prograde root lies between \(1\) and
\(6\), and the retrograde root between \(6\) and \(9\). The endpoints
at \(s=1\) are limits of subextremal orbits; the horizon limit of the
prograde branch requires separate treatment.

The geodesic binding-energy fraction \(1-\mathsf E_\epsilon(x_{\rm ISCO})\)
is useful as a reference. Interpreting it as the radiative efficiency of an
accretion flow requires, among other assumptions, a thin radiatively
efficient disc with specified inner torque and photon capture. A stochastic
parameter distribution alone supplies none of these fluid or radiation
conditions.

\subsection{Propagation of label uncertainty into a geometric observation}

Consider an idealized observation at fixed dimensionless radius \(x\) and
fixed orientation \(\epsilon\). With \(z=(M,s)\), its map is
\begin{equation}
 O(z)=\Omega_\varphi(M,s;x)
     =\frac{\epsilon}{\GN M(x^{3/2}+\epsilon s)}.
 \label{eq:kerr-orbit-observation-map}
\end{equation}
If an experiment instead fixes a physical radius \(r\), then
\(x=r/(\GN M)\) varies with \(M\), and the following derivatives
must include that dependence. The observation protocol is therefore part
of the definition of the response. At fixed \(x\), put
\(d_x=x^{3/2}+\epsilon s\). Direct differentiation gives
\begin{align}
 O_M&=-O/M,&O_s&=-\epsilon O/d_x,\notag\\
 O_{MM}&=2O/M^2,&O_{Ms}&=\epsilon O/(Md_x),&
 O_{ss}&=2O/d_x^2.
 \label{eq:kerr-frequency-derivatives}
\end{align}
Suppose a label law has mean \(\bar z\), covariance \(C\), and support
in a convex compact subdomain where \(O\) has three bounded derivatives.
Taylor's formula with integral remainder yields
\begin{equation}
 \E O(Z)=O(\bar z)+\tfrac12\operatorname{tr}(D^2O(\bar z)C)
                    +R_O,\qquad
 |R_O|\le\frac{\|D^3O\|_\infty}{6}\E|Z-\bar z|^3.
 \label{eq:kerr-observation-bias}
\end{equation}
The norm and the moment refer to the same nondimensionalized coordinates.
To obtain the bound, expand along the line segment from \(\bar z\) to
\(Z\), use \(\E(Z-\bar z)=0\), and bound the trilinear remainder.
At second order, the relative bias is
\begin{equation}
 \frac{\E O-O(\bar z)}{O(\bar z)}
 =\frac{C_{MM}}{\bar M^2}
 +\frac{\epsilon C_{Ms}}{\bar M d_x}
 +\frac{C_{ss}}{d_x^2}+\frac{R_O}{O(\bar z)}.
 \label{eq:kerr-frequency-bias-components}
\end{equation}
This is a consequence of a specified uncertain-label model and the Kerr
observation map. It is not an additional correction to Einstein's equation.
In particular, averaging labels before evaluating the observation loses
the covariance contribution.

For temporal observations the exact parameter generator instead gives
\begin{equation}
 L O=b\cdot\nabla O+\theta B:D^2O.
 \label{eq:kerr-observation-ito-drift}
\end{equation}
There is also a boundary-local-time term if the reflected process reaches a
face where \(O\) does not satisfy the conormal boundary condition. An
interior formula for \(LO\) cannot discard that term. Temporal orbital
measurements would additionally require a physically justified slowly
varying spacetime approximation, with label-variation time much longer
than the orbital time. The static ensemble calculations do not establish
that approximation.

\subsection{What a comparison of Kerr and stochastic predictions tests}

Equations \eqref{eq:kerr-orbit-frequency}--\eqref{eq:kerr-isco-equation}
are fixed-background general-relativistic predictions. Equations
\eqref{eq:kerr-observation-bias} and
\eqref{eq:kerr-observation-ito-drift} describe how a separately specified
label distribution and dynamics modify the statistics of their observation.
One may test the latter with coefficients calibrated from independent
transition data. Reusing the observed orbital distribution to choose the
label law would instead be an inverse fit. The numerical comparison below
keeps this distinction explicit and uses no astrophysical measurements.

\section{Thermodynamic ensembles, admissibility, and response}
\label{sec:kerr-ensemble-response}

The existence of a normalized density on a compact label domain is a
mathematical fact. Identification of that density with a black hole in a
physical reservoir is a further step. The distinction becomes particularly
important for Kerr because energy and angular momentum can be exchanged
together. We first examine the equilibrium obstruction using the horizon
entropy, and then derive response identities for the regulated model.

\subsection{Irreducible mass and rotational energy}

Define the irreducible mass by
\begin{equation}
 M_{\rm irr}^2=\frac{A_H}{16\pi\GN^2}
       =\frac{M^2}{2}\left(1+\sqrt{1-s^2}\right).
 \label{eq:kerr-irreducible-mass}
\end{equation}
Squaring \(2M_{\rm irr}^2-M^2=M^2\sqrt{1-s^2}\), inserting
\(s=J/(\GN M^2)\), and cancelling \(M^4\), one obtains
\begin{equation}
 M^2=M_{\rm irr}^2+
           \frac{J^2}{4\GN^2M_{\rm irr}^2}.
 \label{eq:kerr-christodoulou}
\end{equation}
This is the classical mass decomposition of Christodoulou
\cite{Christodoulou1970}. Differentiating it at fixed
\(M_{\rm irr}\) gives
\begin{equation}
 \left.\frac{\partial M}{\partial J}\right|_{M_{\rm irr}}
       =\frac{J}{4\GN^2MM_{\rm irr}^2}=\Omega_H,
\end{equation}
where \(4\GN^2M_{\rm irr}^2=2\GN M r_+\) was used. Thus a
reversible first-law variation preserves area and exchanges mass with spin
at the horizon angular velocity.

If a classical extraction process ends at zero spin and satisfies the
conditions of the area theorem, the final mass is at least the initial
\(M_{\rm irr}\). Its extractable fraction is bounded by
\begin{equation}
 \frac{E_{\rm extract}}{M}
 \le1-\sqrt{\frac{1+\sqrt{1-s^2}}2}
 \le1-\frac1{\sqrt2}.
 \label{eq:kerr-extraction-bound}
\end{equation}
Saturation describes an ideal sequence of reversible classical processes.
It is not the efficiency of a generic accretion flow. Classical area
monotonicity assumes suitable energy and global regularity conditions;
quantum evaporation is outside those conditions. The stochastic model does
not independently establish the area theorem.

\subsection{Why the unrestricted canonical label integral diverges}

Let \(\mathfrak s=S_{\rm BH}/k_B\) be the dimensionless horizon entropy.
For the subextremal family it is
\begin{equation}
 \mathfrak s(M,J)=\frac{2\pi}{\hbar}
 \left(\GN M^2+\sqrt{\GN^2M^4-J^2}\right)
 =\frac{2\pi\GN M^2}{\hbar}(1+\sqrt{1-s^2}).
 \label{eq:kerr-dimensionless-area-entropy}
\end{equation}
If one postulates a density of states proportional to
\(e^{\mathfrak s}\) and a bath with temperature scale
\(\theta=k_BT>0\), the proposed mass--spin integral is
\begin{equation}
 Z_{\rm BH}=\int w(M,s)
       \exp\!\left[\mathfrak s(M,s)
                  -\frac{M-\Omega\GN M^2s}{\theta}\right]dM\,ds.
 \label{eq:kerr-physical-canonical-integral}
\end{equation}
This is an additional statistical hypothesis; it is not the definition of
the arbitrary regulated potential \(\Phi\) in
\eqref{eq:kerr-moduli-gibbs}.

\begin{proposition}[An unbounded-mass normalization obstruction]
\label{prop:kerr-canonical-divergence15}
Suppose the integration domain contains
\([M_0,\infty)\times[-\delta_0,\delta_0]\), with
\(\delta_0>0\). Suppose, on some neighborhood of zero spin, that
\(w(M,s)\ge cM^{-p}\) for all sufficiently large \(M\), with
\(c>0\) and finite \(p\). For every finite fixed \(\Omega\) and
\(\theta>0\), the integral \eqref{eq:kerr-physical-canonical-integral}
is infinite.
\end{proposition}
\begin{proof}
The coefficient of \(M^2\) in its exponent is
\begin{equation}
 A(s)=\frac{2\pi\GN}{\hbar}(1+\sqrt{1-s^2})
                  +\frac{\Omega\GN s}{\theta}.
\end{equation}
It is continuous and \(A(0)=4\pi\GN/\hbar>0\). Hence there is
\(0<\delta\le\delta_0\) and \(a_0>0\) such that
\(A(s)\ge a_0\) for \(|s|\le\delta\). The nonnegative integral is
bounded below by
\begin{equation}
 2c\delta\int_{M_1}^{\infty}M^{-p}
                  e^{a_0M^2-M/\theta}\,dM=\infty.
\end{equation}
The quadratic term eventually dominates both the linear exponential and
the polynomial weight, proving divergence.
\end{proof}

The lower bound states exactly which reference weights are covered; a
weight with an imposed Gaussian suppression in mass changes the model and
can change the conclusion. Likewise, a finite cavity or a different
asymptotic geometry changes the energy, boundary conditions, and ensemble.
Such constructions may admit stable equilibrium, but they require a new
analysis. Normalization on the finite rectangle does not establish a
cutoff-independent physical canonical ensemble.

\subsection{The fixed-angular-momentum heat capacity}

The instability is already visible in a local response. Set
\(u=\sqrt{1-J^2/(\GN^2M^4)}\), so \(0<u\le1\). The Hawking
temperature can be written as
\begin{equation}
 T_H=\frac{\hbar}{4\pi k_B\GN M}\frac{u}{1+u},
 \qquad
 \left.\frac{\partial u}{\partial M}\right|_J
      =\frac{2(1-u^2)}{uM}.
\end{equation}
Differentiate its logarithm at fixed \(J\):
\begin{align}
 \frac{1}{T_H}\left.\frac{\partial T_H}{\partial M}\right|_J
 &=-\frac{1}{M}+\frac{1}{u(1+u)}
                      \left.\frac{\partial u}{\partial M}\right|_J\notag\\
 &=\frac{2-2u-u^2}{u^2M}.
\end{align}
Where this derivative is nonzero, the heat capacity is therefore
\begin{equation}
 C_J=\left.\frac{\partial M}{\partial T_H}\right|_J
 =\frac{4\pi k_B\GN M^2}{\hbar}
                  \frac{u(1+u)}{2-2u-u^2}.
 \label{eq:kerr-heat-capacity}
\end{equation}
At zero spin this becomes
\(-8\pi k_B\GN M^2/\hbar\). The denominator vanishes at
\(u=\sqrt3-1\), equivalently \(|s|=\sqrt{2\sqrt3-3}\). On the
larger-spin side the fixed-\(J\) heat capacity is positive; this does not
imply stability when angular momentum is also allowed to fluctuate.
Stability is a property of the chosen ensemble and all its allowed
directions. A sign change in one susceptibility cannot replace that test.

The same conclusion follows from the entropy curvature at zero spin:
\begin{equation}
 \left.\partial_M^2\mathfrak s\right|_{J=0}
                 =\frac{8\pi\GN}{\hbar}>0.
\end{equation}
For the formal bath potential
\(\Phi_{\rm bath}=M-\Omega J-\theta\mathfrak s\), its second mass
derivative at fixed \(J=0\) is negative. A positive-definite local
Hessian required by a stable Gaussian label model is thus an extra physical
condition, not a consequence of the area entropy. In the regulated example
below, the potential is specified as an effective label potential and is
not identified with \(\Phi_{\rm bath}\).

\subsection{Susceptibilities in a fixed regulated ensemble}

On the compact domain \(D\), let
\begin{equation}
 p_\Omega(z)=Z_\Omega^{-1}w(z)
       \exp[-(\Phi_0(z)-\Omega J(z))/\theta],
 \qquad J(z)=\GN M^2s.
 \label{eq:kerr-response-family}
\end{equation}
The domain, \(w\), \(\Phi_0\), and \(\theta\) are held fixed during
this variation. Compactness justifies differentiation of bounded smooth
observables under the integral. One first obtains
\begin{equation}
 \partial_\Omega\log Z_\Omega=\frac{\E_\Omega J}{\theta},
 \qquad
 \partial_\Omega\log p_\Omega
       =\frac{J-\E_\Omega J}{\theta}.
 \label{eq:kerr-response-score}
\end{equation}
Multiplication by an observable \(O\) and integration gives
\begin{equation}
 \partial_\Omega\E_\Omega O
 =\E_\Omega(\partial_\Omega O)
       +\frac1\theta\operatorname{Cov}_\Omega(O,J).
 \label{eq:kerr-covariance-response}
\end{equation}
In particular, when the observables themselves are fixed,
\begin{equation}
 \partial_\Omega\E_\Omega J=\frac{\operatorname{Var}_\Omega J}{\theta}
 \ge0,\qquad
 \partial_\Omega\E_\Omega M=\frac{\operatorname{Cov}_\Omega(M,J)}{\theta}.
 \label{eq:kerr-joint-susceptibilities}
\end{equation}
These are established Gibbs response identities applied to the declared
joint model. Their physical content here is a test of a single set of
coefficients across stationary fluctuations and reservoir response. They
are not a unique signature of the unified framework.

The tilted potential generally fails the homogeneous conormal condition
required by the candidate value function in an unpriced reflected HJB
problem. Its reflected Gibbs generator remains well defined, but the
identification of that potential with an optimal value must be checked
again. For a reflection written as \(-Bn\,dL_t\), It\^o's formula adds
\(-n^TB\nabla V\,dL_t\). A boundary cost \(g\,dL_t\) is compatible
with that verification precisely when \(n^TB\nabla V=g\) on the faces.
Introducing such a cost is a change of the control problem, not a consequence
of differentiating the stationary density.

Assume the domain is spin symmetric and \(w,\Phi_0\) are even in spin.
Changing variables \(s\mapsto-s\) proves
\begin{equation}
 Z_{-\Omega}=Z_\Omega,\quad
 \E_{-\Omega}M=\E_\Omega M,\quad
 \E_{-\Omega}J=-\E_\Omega J.
 \label{eq:kerr-response-parity}
\end{equation}
At \(\Omega=0\), this forces \(\E J=\operatorname{Cov}(M,J)=0\).
The leading mass response is quadratic. Differentiating
\eqref{eq:kerr-covariance-response} again gives
\begin{equation}
 \left.\partial_\Omega^2\E_\Omega M\right|_0
       =\frac{\operatorname{Cov}_0(M,J^2)}{\theta^2}.
 \label{eq:kerr-even-mass-response}
\end{equation}
Here terms containing \(\E_0J\) or \(\operatorname{Cov}_0(M,J)\)
vanish by parity. For small \(\Omega\), analyticity on the compact
domain yields
\begin{align}
 \E_\Omega J&=\frac{\operatorname{Var}_0J}{\theta}\Omega+O(\Omega^3),\notag\\
 \E_\Omega M&=\E_0M+
      \frac{\operatorname{Cov}_0(M,J^2)}{2\theta^2}\Omega^2+O(\Omega^4).
 \label{eq:kerr-response-small-drive}
\end{align}
An observed linear mass response in this protocol would reject at least
one of its parity, fixed-domain, fixed-potential, or observation assumptions.
It would not by itself identify which assumption failed.

\subsection{A quantitative spin-marginal curvature formula}

Write \(U(M,s)=\Phi(M,s)-\theta\log w(M,s)\), with \(w>0\) and
fixed spin endpoints. Conditional expectation given \(M\) has density
proportional to \(e^{-U/\theta}\). Differentiating its normalization
shows that for any smooth \(h\),
\begin{equation}
 \frac{d}{dM}\E[h\mid M]
     =\E[h_M\mid M]-\theta^{-1}
                        \operatorname{Cov}(h,U_M\mid M).
\end{equation}
Applying this identity to
\(\Phi_{\rm eff}'=\E[U_M\mid M]\) proves
\begin{equation}
 \Phi_{\rm eff}''(M)=\E[U_{MM}\mid M]
                  -\frac1\theta\operatorname{Var}(U_M\mid M).
 \label{eq:kerr-marginal-stiffness}
\end{equation}
Conditional fluctuations soften the effective mass stiffness relative to
the conditional average of the microscopic mass curvature. Positivity of
the latter alone is insufficient to prove convexity after elimination.
For \(U=\tfrac12Ax^2+Cxy+\tfrac12By^2\), one has
\(U_{xx}=A\), \(\operatorname{Var}(U_x\mid x)=C^2\theta/B\), and
\eqref{eq:kerr-marginal-stiffness} reduces to \(A-C^2/B\), reproducing
the square-completion result by a separate calculation.

For \(\Phi=U_0(M)+k(M)s^2/2\), \(w=w_0(M)\), and physical spin
cutoff \(s_*\), the normalization factor is instead
\begin{equation}
 Z_s(M)=w_0(M)e^{-U_0(M)/\theta}
  \sqrt{\frac{2\pi\theta}{k(M)}}
  \operatorname{erf}\!\left(s_*\sqrt{\frac{k(M)}{2\theta}}\right).
 \label{eq:kerr-truncated-spin-integral}
\end{equation}
Thus the real-line formula additionally needs
\(-\theta\log\operatorname{erf}(s_*\sqrt{k/(2\theta)})\).
If \(s_*\sqrt{k/(2\theta)}\) is not large, this is not a negligible
correction. Differentiating the exact finite-interval integral is preferable
to imposing an uncontrolled Gaussian-tail approximation.

\subsection{It\^o corrections at the subextremal boundary}

The physical condition in \((M,J)\) coordinates is
\(F(M,J)=\GN^2M^4-J^2>0\). For an interior diffusion with drift
\(b\) and covariance \(a\), It\^o's formula gives
\begin{align}
 LF&=4\GN^2M^3b_M-2Jb_J
                  +6\GN^2M^2a_{MM}-a_{JJ},\notag\\
 d[F]_t&=\nabla F^Ta\nabla F\,dt.
 \label{eq:kerr-subextremal-ito}
\end{align}
The absence of an \(a_{MJ}\) term in \(LF\) follows from
\(\partial_M\partial_JF=0\), not from independent noise. For
\(F=0\) to be an invariant smooth constraint without reflection or
stopping, one needs tangential noise
\(\nabla F^T\sigma_\alpha=0\) and vanishing It\^o constraint drift
\(LF=0\) on that boundary, under suitable well-posedness assumptions.
These are tangency conditions for equality constraints, not a universal
criterion for nonattainment from \(F>0\).

The rectangle used in this paper stays strictly inside \(F>0\) and uses
reflection at artificial cutoff faces. This is a declared regulated model.
Its transformed reflection direction in \((M,J)\) is the Jacobian image
of the original conormal direction. The interior drift in
\eqref{eq:kerr-ito-J} must be supplemented by that finite-variation boundary
term. Neither reflection at \(|s|=s_*\) nor bounded killing intensity
proves that a physical evolution can never reach extremality.

\section{A common variational origin with a closed stochastic realization}
\label{sec:bk-common-origin}

\subsection{What must be shared before a claim of unification is meaningful}

An action determines stationary field configurations; a stochastic generator
determines a law of evolving configurations. These are different mathematical
objects. To connect them, fix a finite regulator, a gauge treatment, and local
coordinates \(z\) on the admissible configuration space. Let \(S(z)\) be the
regulated master energy, \(\theta>0\) the energy scale of fluctuations, and
\(\mathsf M(z)=\mathsf M(z)^T\) a positive mobility. Positivity refers to the physical reduced
directions, not to the indefinite gravitational DeWitt form. The reference
volume is declared before a probability density is written. In this section
it is coordinate Lebesgue volume; a volume weight is included below.

For a joint residual \(R(z,u)\), a single running cost may be defined by
\begin{equation}
 q(z,u)=R(z,u)^T H(z)R(z,u),\qquad
 \ell_0(z,u)=\frac14 q(z,u),\qquad H=H^T\succ0.
 \label{eq:bk-residual-cost}
\end{equation}
The components of \(R\) must first be divided by their physical scales so that
\(q\) has consistent units. Cross blocks are permitted only between compatible
representations. For \(H=\left(\begin{smallmatrix}H_1&C\\C^T&H_2\end{smallmatrix}\right)\)
with positive diagonal blocks, completing the square gives
\begin{align}
 r^THr
 &=\bigl(r_2+H_2^{-1}C^Tr_1\bigr)^T
 H_2\bigl(r_2+H_2^{-1}C^Tr_1\bigr)
 \notag\\[-2pt]
 &\quad+r_1^T\bigl(H_1-CH_2^{-1}C^T\bigr)r_1.
 \label{eq:bk-residual-square}
\end{align}
Thus positivity is equivalent to a positive Schur complement. Eliminating the
second residual changes the first sector's stiffness. This is a real
cross-sector restriction after \(H\) has been fixed; it does not determine
\(H\) from a symmetry that leaves several invariant metrics possible.

For the direct product of two distinct simple gauge algebras, a bilinear
invariant pairing between their adjoint representations vanishes: invariance
under the first factor forces every cross-functional to annihilate its
commutators, and a simple algebra equals its commutator algebra. Shared
scalars, spacetime geometry, matter representations, and the reduced mobility
can couple the sectors without violating this restriction.

\subsection{An exact compatibility theorem for cost, drift, and Gibbs law}

The following construction supplies a precise version of the statement that
one cost can produce dynamics and statistical equilibrium. Its strength is an
exact calculation; its restriction is that the cost and generator must satisfy
the displayed compatibility relation. Work on a compact torus, or on a smooth
bounded domain with reflecting conditions. All coefficients are smooth,
\(\mathsf M\) is uniformly positive. Reflection is conormal, with backward
boundary condition \(n\cdot\mathsf M\nabla f=0\), and the candidate value
\(S\) satisfies this condition. On the torus there is no boundary. Assume
\begin{equation}
 \pi=Z^{-1}e^{-S/\theta},\qquad
 \nabla\cdot(\pi c)=0,\qquad c\cdot n=0
 \label{eq:bk-weighted-solenoidal}
\end{equation}
at a reflecting boundary. An admissible gradient must also satisfy the
boundary condition of the value equation.

\begin{proposition}[Cost--generator compatibility]
\label{prop:bk-compatibility}
Consider the controlled generator
\begin{equation}
 L^u f=(c+\theta\nabla\cdot \mathsf M+u)\cdot\nabla f
             +\theta \mathsf M:D^2f
\end{equation}
and the cost \(\ell=W+\tfrac12u^T\mathsf M^{-1}u\). If
\begin{equation}
 W=\lambda+\frac12\nabla S^T\mathsf M\nabla S
          -c\cdot\nabla S-\theta\nabla\cdot(\mathsf M\nabla S),
 \label{eq:bk-cost-compatibility}
\end{equation}
then \(V=S\) solves the ergodic HJB equation
\(\lambda=\inf_u\{\ell+L^uV\}\), and the minimizing feedback is
\(u_*=-\mathsf M\nabla S\). Subject to the usual verification integrability,
transversality, and boundary conditions, this is optimal. Its invariant law is
\(\pi\), and its density current is
\begin{equation}
 j_p=pc-\theta p\mathsf M\nabla\log(p/\pi).
 \label{eq:bk-current}
\end{equation}
\end{proposition}

\begin{proof}
Substitution of \(V=S\) gives
\begin{equation}
 \ell+L^uS-\lambda
 =\frac12(u+\mathsf M\nabla S)^T\mathsf M^{-1}(u+\mathsf M\nabla S).
 \label{eq:bk-hjb-square}
\end{equation}
The unique minimizer follows from positive definiteness. Applying It\^o's
formula and taking expectations makes the integrated right side the excess
cost, up to the endpoint term
\(-\mathbb E[S(Z_T)-S(Z_0)]\). On a compact space that endpoint divided by
\(T\) tends to zero; on a noncompact space it is a separate transversality
condition. The noise covariance is \(2\theta \mathsf M\). Its forward current is
\(bp-\theta\nabla\cdot(\mathsf M p)\), which simplifies to
\eqref{eq:bk-current}. At \(p=\pi\) this is \(\pi c\), whose divergence
vanishes by \eqref{eq:bk-weighted-solenoidal}.
More explicitly, restrict to controls with
\(\mathbb E\int_0^T u_t^T\mathsf M^{-1}u_t\,dt<\infty\) for each finite
\(T\), a nonexplosive controlled realization, and an integrable It\^o
martingale. On a reflected domain require \(n^T\mathsf M\nabla S=0\), so that
the boundary regulator contributes no term. Integration of
\eqref{eq:bk-hjb-square} gives the exact identity
\[
 \frac1T\mathbb E\int_0^T\ell(Z_t,u_t)\,dt-\lambda
 =\frac1{2T}\mathbb E\int_0^T
       |u_t+\mathsf M\nabla S(Z_t)|_{\mathsf M^{-1}}^2\,dt
   -\frac{\mathbb E S(Z_T)-\mathbb E S(Z_0)}{T}.
\]
Boundedness of \(S\) makes the last term vanish on the compact domain.
Every admissible long-time lower average is at least \(\lambda\),
and the feedback \(u_*\) attains \(\lambda\). This proves verification
for the stated compact realization. A nonzero boundary cost requires
its corresponding conormal condition instead.
\end{proof}

The potential \(W\) in this proposition is constructed, not independently
derived from a microscopic field theory. Therefore the result closes a
specified realization and gives a test for any proposed independently derived
cost. It cannot prove that arbitrary residual costs automatically generate the
same Gibbs law. In particular, the master energy, running cost, value function,
and mechanical Hamiltonian may coincide only through an explicit relation.
At a reflecting endpoint this distinction is essential: for the half-line
potential \(\Phi(x)=x\), the candidate \(V=\Phi\) fails the Neumann
condition \(V'(0)=0\). Its Gibbs diffusion is well defined, but the displayed
reflected HJB verification cannot use that candidate. A compatible value must
obey the boundary condition, or the cost must include the appropriate
boundary-local-time term. Boundary data are part of the common-origin test.

If the reference volume is \(w(z)\,dz\), replace the coordinate energy in this
calculation by \(U=S-\theta\log w\). The probability density relative to
\(dz\) is then \(Z^{-1}w e^{-S/\theta}\). Equivalently one can formulate
the generator in weighted divergence form. This correction prevents a change
of coordinates from being mistaken for a change of physical equilibrium.

\subsection{Free-energy loss and maintained irreversibility}

Let \(f=p/\pi\), let \(\mathcal D(p\Vert\pi)=\int p\log f\,dz\), and
assume positive smooth densities with finite weighted Fisher information. A
direct integration by parts yields
\begin{align}
 \frac{d}{dt}\mathcal D(p_t\Vert\pi)
 &=\int j_p\cdot\nabla\log f\,dz
 \notag\\
 &=-\theta\int p\,\nabla\log f^T\mathsf M\nabla\log f\,dz.
 \label{eq:bk-entropy-decay}
\end{align}
Indeed, the circulation contribution is
\(\int \pi c\cdot\nabla f=-\int f\nabla\cdot(\pi c)=0\).
Expanding the current square gives a second, distinct identity:
\begin{align}
 \frac1\theta\int\frac{j_p^T\mathsf M^{-1}j_p}{p}\,dz
 &=\frac1\theta\int p\,c^T\mathsf M^{-1}c\,dz
 \notag\\
 &\quad+\theta\int p\,\nabla\log f^T\mathsf M\nabla\log f\,dz.
 \label{eq:bk-current-split}
\end{align}
The two terms measure maintained circulation and relaxation, respectively.
The excess free energy is \(\theta\mathcal D(p\Vert\pi)\); it decreases even
when the limiting law carries a nonzero circulation. At stationarity its
derivative is zero while the first term may remain positive.

For even state variables, a stationary law and a fixed-drive reversal, assume
the forward and reverse path laws are mutually absolutely continuous and the
Girsanov energy is finite. The reversed drift differs by \(2c\). Consequently
the path relative-entropy rate is
\begin{equation}
 \lim_{T\to\infty}\frac1T
 \mathcal D(P_{[0,T]}\Vert P^R_{[0,T]})
 =\frac1\theta\int\pi c^T\mathsf M^{-1}c\,dz.
 \label{eq:bk-path-rate}
\end{equation}
The factor follows from
\(\tfrac12(2c)^T(2\theta \mathsf M)^{-1}(2c)=c^T\mathsf M^{-1}c/\theta\).
For odd variables or reversed external parameters, the reverse generator must
first be conjugated by the declared parity map; \(c\) alone is no universal
irreversible current. Singular noise limits may destroy absolute continuity.

If a logarithmic Sobolev inequality has the convention
\(\mathcal D(p\Vert\pi)\le C_{\rm LS}I_{\mathsf M}(p\Vert\pi)/2\),
\eqref{eq:bk-entropy-decay} implies decay at rate
\(2\theta/C_{\rm LS}\). Gibbs invariance, attraction of laws, nonzero
stationary path asymmetry, and regularity of individual spacetime geometries
remain separate claims. This separation permits an irreversible realization
without incorrectly declaring every equilibrium diffusion irreversible.

\subsection{Two nonlinear objectives that must not be confused}

For a dimensionless residual square, the nonlinear running penalty
\begin{equation}
 \varphi_\kappa(q)=\frac{e^{\kappa q}-1}{4\kappa},\qquad
 \varphi_0(q)=\frac q4
\end{equation}
has derivative \(e^{\kappa q}/4\). Its ordinary expected-integral objective
therefore changes both the feedback and the variational field equations.
In particular,
\begin{equation}
 \delta\int\varphi_\kappa(q)
 =\frac14\int e^{\kappa q}\,\delta q,
\end{equation}
with variations of the measure and state dependence of \(H\) added where
present. The factor cannot be silently omitted in a low-energy recovery.
For bounded \(0\le q\le Q\), the expansion
\(\varphi_\kappa(q)=q/4+\kappa q^2/8+O(\kappa^2Q^3e^{|\kappa|Q})\)
specifies a controlled weak-nonlinearity regime.

By contrast, for \(\kappa>0\) the entropic risk objective
\begin{equation}
 V_\kappa(t,z)=\frac1\kappa\log
 \inf_u\mathbb E_{t,z}
 \exp\!\left[\kappa\left(\int_t^T\ell\,ds+G(Z_T)\right)\right]
\end{equation}
has, when finite and smooth, the equation
\begin{equation}
 0=\partial_tV_\kappa+\inf_u\left\{
 \ell+b^u\cdot\nabla V_\kappa+\tfrac12a:D^2V_\kappa
 +\tfrac\kappa2\nabla V_\kappa^Ta\nabla V_\kappa\right\}.
\end{equation}
The extra gradient square comes from differentiating \(e^{\kappa V}\),
not from putting \(e^{\kappa q}\) in the running cost. These models may be
studied together, but they are not equivalent. Neither entails a new radiated
particle species or a Hawking-spectrum correction without a field equation,
a quantized state, and a detector observable.
For \(\kappa<0\), minimization of
\(\kappa^{-1}\log\mathbb E e^{\kappa C^u}\) corresponds to a
\emph{supremum} of the exponential expectations before applying the
decreasing logarithmic transform. The displayed infimum definition is
therefore restricted to positive \(\kappa\); its zero limit is the
risk-neutral expected cost under the relevant integrability assumptions.

If a residual contains \(\nabla\log p_t\), it depends on the evolving law.
A conventional state-space HJB can then be used only with a frozen declared
law, followed by a consistency problem, or within an explicitly derived
mean-field control system on probability measures. The variation through
\(p_t\) is part of that system. Treating a score-dependent cost as a
law-independent cost would omit a functional derivative.

\subsection{Independent projection and observable restrictions}

Let \(\mathcal O\) be a measurable observation of a path and suppose it
commutes with the specified reversal. On standard Borel path spaces,
disintegration gives the exact chain rule
\begin{align}
 \mathcal D(P\Vert P^R)
 &=\mathcal D(\mathcal O_*P\Vert\mathcal O_*P^R)
 \notag\\
 &\quad+\int\mathcal D\bigl(P(\,\cdot\mid y)
          \Vert P^R(\,\cdot\mid y)\bigr)\,(\mathcal O_*P)(dy).
 \label{eq:bk-hidden-entropy}
\end{align}
Finite entropy and the corresponding conditional absolute continuity are
assumed. The nonnegative conditional term is hidden irreversibility. An
observed fluid current therefore supplies a lower bound on the mother path
entropy, not an equality unless conditional sufficiency is proved. This
result does not identify information filtering with gravitational holography:
no area entropy bound or bulk--boundary algebra follows from disintegration.

A second bridge concerns evolution. If \(P_N\) is a field projection,
\(L\) the mother generator, and \(L_N\) a proposed reduced generator, define
\begin{equation}
 \mathfrak d_N\phi
 =L(\phi\circ P_N)-(L_N\phi)\circ P_N.
\end{equation}
For \(v(s,y)=e^{(T-s)L_N}\phi(y)\), Dynkin's formula gives
\begin{equation}
 \mathbb E\phi(P_NZ_T)-\mathbb E\phi(Y_T)
 =\int_0^T\mathbb E\bigl[\mathfrak d_Nv(s,\cdot)(Z_s)\bigr]ds,
 \label{eq:bk-projection-defect}
\end{equation}
for matching projected initial data and adequate domain and martingale
conditions. A uniform bound \(\delta_N\) on the integrand gives
\(T\delta_N\). Independent microscopic derivation means controlling this
defect with coefficients fixed from the mother model. A fitted fluid closure
is a different, useful, task.

\subsection{Dynamic programming, the maximum principle, and stochastic symmetry}

For a finite-horizon cost \(\mathbb E[\int\ell\,dt+G]\), the HJB equation
is \(V_t+\inf_u\{\ell+b\cdot V_z+\tfrac12a:D^2V\}=0\).
On a domain without reflecting boundaries, with a convex control set,
control-independent diffusion, and the required differentiability,
integrability and optimality assumptions, the first-order maximum principle
uses the same \(\ell,b,\sigma\), with Hamiltonian
\(H_{\rm SMP}=\ell+p^Tb+\operatorname{tr}(q^T\sigma)\), and
\begin{equation}
 dp=-\partial_zH_{\rm SMP}\,dt+q\,dW,
 \qquad p_T=\nabla G(Z_T).
\end{equation}
For a sufficiently smooth value function,
\(p_t=\nabla V(t,Z_t)\) and \(q_t=D^2V(t,Z_t)\sigma(Z_t)\).
These are the interior identities for a problem without an active
reflection term. A reflected maximum principle must include its
finite-variation adjoint and boundary conditions; the displayed ordinary
backward equation alone is not that reflected principle.
The stochastic symmetry formulation has a prior Bellman/contact-symmetry
theory \cite{DeVecchi2021}. These identities require a third spatial derivative in a classical It\^o
proof. They do not identify the adjoint with physical momentum.

For example, suppose a constant translation direction \(\eta\) leaves the
drift, covariance, running cost, and admissible controls invariant on a domain
without boundary. Differentiate the HJB equation along \(\eta\); the envelope
condition cancels derivatives of the optimizing control. Then
\begin{equation}
 (\partial_t+L^{u_*})(\eta\cdot\nabla V)=0.
\end{equation}
It\^o's formula makes \(\eta\cdot\nabla V(t,Z_t)\) a local martingale.
Square integrability makes it a true martingale. Reflection adds its normal
derivative times the boundary regulator; a vanishing value-function normal
derivative does not by itself eliminate the derivative of this charge.
Hence a symmetry charge may have an explicit boundary balance.

The deterministic limit gives the corresponding control symmetry statement.
It recovers the usual mechanical Noether charge only after the control problem
is shown equivalent to a regular mechanical Lagrangian problem with its
physical time and boundary data. The existence of this stochastic symmetry
theorem cannot uniquely select a common scalar coupling: many distinct
symmetry-invariant positive costs satisfy the same regularity conditions.

\subsection{From local consistency to a physical completion}

On a low-energy covariant branch, gauge invariance gives the appropriate
current identities and diffeomorphism invariance gives the matter conservation
identity on the coupled field equations. With external driving, the reservoir
stress or work flux must be included. A path-cost minimizer, by itself, is not
a solution of the gravitational constraints. These constraints must either be
imposed on the admissible state space or propagated by the proposed generator.
If \(C(z)=0\) defines a smooth constraint and the noise vector fields are
\(\sigma_\alpha\), It\^o invariance requires
\begin{equation}
 DC\,\sigma_\alpha=0,\qquad
 DC\,b+\tfrac12a:D^2C=0\quad\hbox{on }\{C=0\}.
 \label{eq:bk-constraint-propagation}
\end{equation}
The first relation prevents Brownian escape; the second includes the
noise-induced drift of a curved constraint surface.

The completion problem consequently has a definite order. Specify a single
action and its allowed residual couplings; derive or match a tangent positive
generator; prove its invariant law and coercivity; control the physical
projection; and determine which measurements identify the remaining inputs.
A classical probability model may satisfy all these steps while retaining the
Bell-local CHSH bound. Complex quantum amplitudes, noncommuting observables,
physical states, and a four-dimensional interacting limit require additional
construction. Likewise, convergence of a probability law on Schwarzschild or
Kerr parameters does not change the curvature of a sample geometry.

For a bounded stopping rate \(0\le h\le h_*\) up to a finite geometric
endpoint \(\tau\), conditional survival is
\(\exp[-\int_0^\tau h(Z_s)ds]\ge e^{-h_*\tau}>0\).
Thus killing a controlled path cannot supply a regular interior extension.
An extension needs local field equations, a regular metric, matching data,
and an extendibility or geodesic-completeness argument. This is a structural
requirement, not a matter of choosing a larger penalty.

\section{Numerical methods and results}
\label{sec:kerr-computations}

\subsection{Geometric calculations}

The computations use dimensionless \(\GN=M=1\) for the exterior tests.
The horizon table samples \(s=0,0.2,0.5,0.8,0.95\).
Central differences with step \(10^{-5}\) independently differentiate
\(A_H(M,J)\) in three mass--angular-momentum directions. The first-law
residual is compared with \eqref{eq:kerr-first-law}. This check differentiates
at fixed \(J\), rather than accidentally at fixed \(s\).

For the ADM constraint, the three-dimensional Ricci scalar is built from
finite differences of the spatial Christoffel coefficients. The shift-based
\(K_{ij}K^{ij}\) is calculated separately. Points have
\(a=0,0.5,0.8\), \((r,\vartheta)=(3.1,0.8),(5,1.2)\), and derivative
steps \(2\cdot10^{-3},10^{-3},5\cdot10^{-4}\). They lie away from the
horizon and polar coordinate degeneracy. The expected central-difference
error is quadratic until roundoff from nested differentiation becomes
important. The residual table supplies this refinement evidence.

\begin{figure}[htbp]
 \centering\includegraphics[width=\textwidth]{kerr_horizon_geometry.pdf}
 \caption{Exact Kerr horizon radii, angular velocity, and surface gravity as
 functions of dimensionless spin. The data are computed from the displayed
 geometric formulas. The extremal endpoint is excluded from the stochastic
 domain; approaching it changes the horizon scale.}
\end{figure}
\begin{figure}[htbp]
 \centering\includegraphics[width=\textwidth]{kerr_curvature_ergoregion.pdf}
 \caption{The positive Weyl modulus and the distinction between the outer
 horizon and stationary limit for \(a/\mu=0.7\). At the equator the modulus
 diverges as \(r^{-6}\). Away from the ring this radial approach has a finite
 limit. No averaging or control penalty is used in these geometric data.}
\end{figure}

\subsection{Scalar scattering}

The numerical scattering calculation uses \(l=m=1\), \(a/\mu=0.7\), and
the oblate spheroidal eigenvalue in the convention of
\eqref{eq:kerr-scalar-radial}. Frequencies are
\(\mu\omega=0.08,0.12,0.16,0.20,0.25,0.35,0.50\).
At \(r=r_++\delta\), set \(U=1\) and
\(dU/dr_*=-i(\omega-m\Omega_H)\). These are leading ingoing data;
their finite-\(\delta\) error is tested by reducing \(\delta\) from
\(10^{-4}\) to \(10^{-5}\). An adaptive eighth-order integrator solves the
two first-order equations with relative tolerance \(2\cdot10^{-10}\) and
absolute tolerance \(2\cdot10^{-12}\).

At a finite outer radius,
\begin{equation}
 A_{\rm in}^{(R)}=\tfrac12\left(U-\frac{U'}{i\omega}\right),\qquad
 A_{\rm out}^{(R)}=\tfrac12\left(U+\frac{U'}{i\omega}\right),
\end{equation}
where the prime is an \(r_*\) derivative. Omitted phase factors do not affect
their squared moduli. Outer radii \(150\mu\) and \(300\mu\) are compared;
finite-radius matching and ingoing-data error are not removed by a small ODE
tolerance. The conserved Wronskian supplies an independent flux check.
At any finite radius the amplitude decomposition exactly accounts for that
Wronskian, while identification with true asymptotic amplitudes still requires
outer-radius refinement.

\begin{figure}[htbp]
 \centering\includegraphics[width=.92\textwidth]{kerr_scalar_superradiance.pdf}
 \caption{Synthetic scalar reflection data for the declared Kerr background.
 Amplification occurs below \(\omega=m\Omega_H\), as required by the
 conserved flux. These are classical scattering data, not simulated Hawking
 radiation and not a prediction unique to stochastic control.}
\end{figure}

\subsection{A positive finite-volume mass--spin generator}

For a numerical example, take nondimensional
\(D=[1,2]\times[-0.7,0.7]\), \(w=1\),
\(\Phi=0.2[1+\cos(2\pi(M-1))]+0.1[1-\cos(\pi s/0.7)]\),
\(B=\operatorname{diag}(1,0.4)\), and \(\theta=0.12\).
The normal derivative of this potential vanishes at each reflecting face,
so it also meets the value-function boundary condition in the compatible-cost
construction with zero baseline circulation. On the compact domain, all
verification terms are bounded.
Cell-centred grids have \(n=16,24,32\) cells in each coordinate.
For neighboring cells \(i,j\) along a coordinate with mobility \(B_k\)
and spacing \(h_k\), set
\begin{equation}
 Q_{ij}=\frac{\theta B_k}{h_k^2}
 \exp\left[-\frac{\Phi_j-\Phi_i}{2\theta}\right],\qquad
 Q_{ii}=-\sum_{j\ne i}Q_{ij}.
 \label{eq:kerr-grid-generator}
\end{equation}
There are no edges crossing the boundary. The normalized cell law is
\(\pi_i\propto e^{-\Phi_i/\theta}\), and
\(\pi_iQ_{ij}=\pi_jQ_{ji}\) holds exactly. This discretization preserves
positivity, normalization, detailed balance, and spin parity. It is a
regulated approximation with input coefficients, not a simulation of
astrophysical spin diffusion.

For \(f_i=p_i/\pi_i\) and unordered edges with
\(c_{ij}=\pi_iQ_{ij}\),
\begin{equation}
 \frac d{dt}\sum_i p_i\log f_i
 =-\sum_{\{i,j\}}c_{ij}(f_i-f_j)(\log f_i-\log f_j)\le0.
 \label{eq:kerr-grid-entropy}
\end{equation}
The derivative is also computed from \(Q^Tp\) independently of the edge
formula. Matrix exponential evolution removes time-discretization error from
the reported law relaxation; space discretization and the eigensolver remain.
The smallest positive eigenvalue of
\(-\operatorname{diag}(\sqrt\pi)Q\operatorname{diag}(1/\sqrt\pi)\)
provides the spectral gap. Its grid dependence is reported alongside entropy
curves.

\begin{figure}[htbp]
 \centering\includegraphics[width=\textwidth]{mass_spin_relaxation.pdf}
 \caption{Synthetic probability-law relaxation for the specified positive
 mass--spin model and spectral-gap refinement. The plot checks a regulated
 stochastic realization. It contains no assertion that the Kerr ring
 singularity is removed when the law approaches equilibrium.}
\end{figure}

\subsection{Computed values and refinement}

The finest local ADM-constraint residual among the six test points is at most
$4.66\cdot10^{-8}$; the fine-to-coarse residual ratios lie between $0.0627$
and $0.0641$, consistent with second-order refinement by a factor of four.
The maximum first-law finite-difference residual is $1.38\cdot10^{-8}$,
at the largest tested spin. The scalar flux residual is below
$9.76\cdot10^{-11}$ in absolute value. These are numerical residuals at
the declared points and resolutions, not rigorous global error bounds.

\begin{center}
\begin{tabular}{rrr}
\toprule
$\mu\omega$ & Fine reflected intensity & Boundary-refinement difference\\\midrule
0.08 & 1.000107982 & $7.14\cdot10^{-7}$\\
0.12 & 1.000296210 & $9.64\cdot10^{-7}$\\
0.16 & 1.000489722 & $1.79\cdot10^{-7}$\\
0.20 & 1.000135597 & $1.81\cdot10^{-7}$\\
0.25 & 0.994295757 & $9.76\cdot10^{-6}$\\
0.35 & 0.756710495 & $7.14\cdot10^{-6}$\\
0.50 & 0.016534811 & $2.10\cdot10^{-5}$\\\bottomrule
\end{tabular}
\end{center}
The horizon frequency is $\mu\Omega_H\simeq0.2042$ for the chosen spin.
The reflected intensities cross unity as required by the superradiant flux
identity. The refinement difference is an empirical truncation diagnostic,
not a certified confidence interval.

The reflected mass--spin grid gaps are $0.507378652$, $0.509862126$, and
$0.510730002$ for $n=16,24,32$. The differences decrease with refinement.
The independently evaluated discrete entropy identity has absolute residual
below $2.1\cdot10^{-15}$ in the computed states. The gap and entropy
calculations concern the same prescribed finite-volume generator; they
do not estimate an astrophysical relaxation time.

\subsection{Circular-orbit and response comparisons}

The orbital calculation sets \(\GN M=1\) and samples 99 equally spaced
spins from zero to \(0.98\), for both orbital orientations. The physical
root of \eqref{eq:kerr-isco-equation} is bracketed between
\(r_+/\mu+10^{-8}\) and 10. A bracketed scalar solver uses an absolute
root tolerance \(10^{-13}\). The resulting energy and angular momentum
are inserted into the radial potential and its first two derivatives.
Their maximal residuals, after division by \(\max(x^4,1)\),
\(\max(x^3,1)\), and \(\max(x^2,1)\), are respectively
\(5.3\times10^{-16}\), \(2.6\times10^{-15}\), and
\(1.4\times10^{-14}\). The radial epicycle is also evaluated at radii
0.6 and 3 beyond each marginally stable orbit. Direct differentiation of
the radial potential and the closed epicycle expression differ by less
than \(7\times10^{-17}\) in these nondimensional units.

\begin{figure}[htbp]
 \centering\includegraphics[width=\textwidth]{kerr_orbit_stability.pdf}
 \caption{Kerr reference calculations for prograde and retrograde timelike
 circular orbits. The binding-energy fraction is a geodesic quantity;
 interpreting it as disc radiative efficiency requires further fluid,
 torque, and radiation assumptions. All curves are computed from the
 fixed-background equations.}
 \label{fig:kerr-orbit-stability}
\end{figure}

The reservoir experiment keeps the domain, potential, and temperature of
the finite-volume example fixed and changes only the source
\(-\Omega J\), with \(J=M^2s\) in nondimensional units. Tensor-product
Gauss--Legendre quadrature of orders 24, 48, and 96 evaluates
\eqref{eq:kerr-response-family}; normalization is performed after
subtracting the largest log weight to avoid exponential overflow.
Susceptibilities are obtained in two ways: from covariance at the specified
source, and from central differences of independently evaluated perturbed
ensembles. Source values are \(-0.06,0,0.06\), and difference steps are
\(10^{-3},5\times10^{-4},2.5\times10^{-4}\). At the smallest step the
largest discrepancy is \(1.5\times10^{-7}\). Its decrease under step
halving is consistent with the second-order difference formula; it is not
an estimate of uncertainty in the effective physical coefficients.

\begin{figure}[htbp]
 \centering\includegraphics[width=\textwidth]{kerr_fixed_parameter_response.pdf}
 \caption{Response with a fixed potential and thermal scale. The angular
 momentum is odd in the source, while the mean mass is even. Dashed curves
 use only zero-source moments in
 \eqref{eq:kerr-response-small-drive}; solid curves use the full tilted
 density. Their separation measures the finite-source truncation error of
 the displayed response expansion. No target-source coefficient is fitted.}
 \label{fig:kerr-frozen-response}
\end{figure}

\subsection{A controlled observation-bias calculation}

To isolate the observation map from the dynamics, take a separate synthetic
label distribution on the same rectangle, proportional to
\begin{equation}
 \exp\left[-\frac{(M-1.5)^2}{2\delta^2}
           -\frac{(s-0.15)^2}{2(1.4\delta)^2}\right],
 \qquad
 \delta\in\{0.025,0.04,0.06,0.09,0.13\}.
\end{equation}
The finite-domain normalization is included. At fixed \(x=8\) and
\(\epsilon=1\), order-160 tensor-product quadrature evaluates the
orbital observation, the actual label mean, and its covariance. The
approximation in \eqref{eq:kerr-frequency-bias-components} uses these
moments; it does not replace the truncated moments by the untruncated
Gaussian parameters.

At \(\delta=0.025\), evaluation at the mean labels has absolute bias
\(8.21\times10^{-6}\), while the covariance correction leaves
\(6.80\times10^{-9}\). At \(\delta=0.13\), the corresponding errors
are \(2.26\times10^{-4}\) and \(5.10\times10^{-6}\). The correction
improves every stated case, as shown in
Figure~\ref{fig:kerr-observation-bias}. The distribution is a chosen
uncertainty model. These numbers are not measurements of a black-hole
frequency shift or a prediction of the label covariance from gravity.

\begin{figure}[htbp]
 \centering\includegraphics[width=.83\textwidth]{kerr_observation_bias.pdf}
 \caption{Error from evaluating the nonlinear orbital observable at mean
 labels, compared with the second-order covariance approximation. The
 calculation includes the physical spin cutoff and the normalization of
 the truncated distribution. The horizontal axis is an input distribution
 width, not an observationally inferred noise amplitude.}
 \label{fig:kerr-observation-bias}
\end{figure}

The three comparisons probe different parts of the construction. The orbit
residuals test fixed-background geometry; the reservoir response tests a
declared equilibrium family; the last example tests propagation of label
uncertainty into an observation. Agreement in one comparison does not remove
the modeling assumptions in the others. The separate numerical archive
contains the equations, parameter values, tabulated outputs, and plotting
implementation needed to reproduce them.

\section{Local curvature coupling and stationary backgrounds}

The first distinction in an observation problem is between a random label and
a fluctuating local solution. Substituting Brownian \(M_t,J_t\) into the
stationary Kerr metric does not solve a dynamical vacuum Einstein system. The
path is generally nondifferentiable; field equations and constraints require
local fields and a noise interpretation on their admissible space. Physical
mass or angular-momentum exchange instead requires matter or boundary flux,
with reservoir work and stress conservation included.

A measured stationary label density identifies the combination
\(\Phi/\theta-\log w\), up to an additive constant, rather than
\(\Phi,w,\theta\) separately. Local transition covariances can identify
\(2\theta B\) when the physical time is calibrated. A subsequent drift
measurement tests
\(b=-B\nabla\Phi+\theta\nabla\cdot B+\theta B\nabla\log w\).
Unknown time rescaling or reservoir circulation creates further degeneracy.
This is why a numerical fit cannot be reported as unique derivation of a
gravitational coupling.

Once these coefficients and the observation map are independently fixed,
the model predicts additional correlations, relaxation eigenvalues, and
conditional responses. Such frozen-parameter predictions genuinely restrict
the admissible behavior of the chosen realization. A comparison with other
theories must use the same observables, noise, and calibration data. General
effective field theories can include stochastic reservoirs, dissipation,
nonlocal memory after elimination of degrees of freedom, and interfaces.
Therefore neither stochasticity nor a non-Planck spectrum supplies an
automatic exclusion of every effective theory.

For relativistic accretion, the physical conservation statement is
\(\nabla_aT^{ab}=0\), including electromagnetic, fluid, radiation, and
subgrid contributions in the modeled regime. Contracting a symmetric stress
with a Killing vector \(\xi_b\) gives
\begin{equation}
 \nabla_a(T^{ab}\xi_b)
 =\xi_b\nabla_aT^{ab}+T^{ab}\nabla_{(a}\xi_{b)}=0.
\end{equation}
Thus both energy and angular-momentum ledgers are available on the Kerr
reference geometry. The fluid paper is the natural place to derive the
projected injection--transfer--dissipation balance. This paper supplies the
geometric \(\chi_H\)-energy and flux interface. A longer-lived simulated
accretion feature becomes an observation prediction only after a radiation
model, detector response, physical calibration, and independent comparison.

\subsection{A curvature source inherited from a shared scalar weight}
\label{sec:kerr-curvature-source}

An observation map on mass and spin does not describe a local perturbation
of the Kerr metric. A more direct field calculation is available when the
matched action retains the scalar-dependent curvature-squared coefficient.
Quadratic-curvature theories already provide the relevant perturbative
methods \cite{YunesStein2011,PaniEtAl2011}. The calculation below identifies
their connection to the shared-weight branch and states the remaining
matching assumptions.

Let \(\mathcal M=G_NM\) be the geometrical mass, let
\(\chi=a/\mathcal M\), and suppose \(|\chi|<1\). In natural units, the
canonical scalar \(\varphi\) and reduced Planck mass \(M_{\rm P}\) have
mass dimension one. Consider the specified metric effective action
\begin{equation}
\begin{split}
 S_{\rm loc}=\int\sqrt{-g}\,d^4x\,\bigg[
 &\frac{M_{\rm P}^2}{2}R-\frac12(\nabla\varphi)^2
 -\frac12m_\varphi^2\varphi^2
 +f_3(\varphi)\mathcal K\\
 &-\frac14 B_\gamma(\varphi)F_{\mu\nu}F^{\mu\nu}\bigg]
 +S_{\rm m}[A^2(\varphi)g,\Psi].
\end{split}
\label{eq:kerr-matched-local-action}
\end{equation}
Here \(\mathcal K=R_{\alpha\beta\gamma\delta}
R^{\alpha\beta\gamma\delta}\).
This is a conditional Lorentzian metric reduction, after connection,
torsion, and heavy-field matching. The reference vacuum has zero
cosmological term, \(A(0)=B_\gamma(0)=1\), and no background matter or
electromagnetic field. Independent operators of the same order cannot be
discarded unless their coefficients or their effect are controlled.
In particular, a Weyl transformation and a field redefinition must also
be applied to the matter observation map.

Write
\begin{equation}
 f_3(0)=\bar\alpha_3,\qquad
 \lambda_3=f_3'(0),\qquad
 \gamma=-\left.\partial_\varphi\log B_\gamma\right|_0,\qquad
 a_{\rm m}=\left.\partial_\varphi\log A\right|_0.
 \label{eq:kerr-local-coupling-registry}
\end{equation}
Here \(\bar\alpha_3\) is dimensionless, whereas
\(\lambda_3,\gamma,a_{\rm m}\) have mass dimension minus one.
On the common-weight branch \(f_3=\bar\alpha_3 B_\gamma\) and
\(A=B_\gamma^{-1/2}\), the signed identities are
\begin{equation}
 \lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}.
 \label{eq:kerr-shared-source-lock}
\end{equation}
They follow by differentiation. They do not determine the numerical
values of the factors on their right-hand side. The effective coefficient
\(\lambda_3\) also includes any previously computed matching correction;
the equality to the tree expression must be amended if independent
threshold terms are present.

Scale the higher-curvature coefficients by a bookkeeping parameter
\(\epsilon\), keeping the canonical scalar normalization fixed. The
leading scalar is of order \(\epsilon\). On the order-reduced vacuum
Einstein branch, the scalar-induced metric correction starts at order
\(\epsilon^2\). Constant curvature-squared coefficients have vanishing
field equations on a four-dimensional Ricci-flat background; this does
not justify retaining the extra high-frequency roots of a truncated
higher-derivative equation. The expansion requires small curvature in
units of the effective cutoff, small scalar displacement, and small
backreaction. It is not an approximation at a curvature singularity.

Variation with respect to \(\varphi\) gives
\[
 \Box_g\varphi-m_\varphi^2\varphi+f_3'(\varphi)\mathcal K=0
\]
in vacuum. Thus the leading nonconstant scalar satisfies
\begin{equation}
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3\mathcal K_{\rm K}.
 \label{eq:kerr-sourced-scalar}
\end{equation}
A nonzero \(\lambda_3\) excludes the exact constant-scalar Kerr pair
from this branch because \(\mathcal K_{\rm K}\) is not identically zero.
The Kerr metric remains the zeroth-order background. This conclusion
uses the scalar equation, rather than an interpretation of statistical
equilibrium.

\subsection{The exterior boundary problem and uniqueness of its response}
\label{sec:kerr-source-uniqueness}

For a stationary axisymmetric scalar, put
\(x=r/\mathcal M\), \(u=\cos\vartheta\),
\(x_+=1+\sqrt{1-\chi^2}\), and \(\mu_s=m_\varphi\mathcal M\).
Define the normalized response
\(\psi=\mathcal M^2\varphi_1/\lambda_3\) for \(\lambda_3\ne0\).
The equation for \(\psi\) also defines the derivative at zero coupling.
With \(\widehat\Delta=x^2-2x+\chi^2\), it is
\begin{equation}
\begin{split}
 &\partial_x(\widehat\Delta\,\partial_x\psi)
 +\partial_u[(1-u^2)\partial_u\psi]
 -\mu_s^2(x^2+\chi^2u^2)\psi=\mathcal S_\chi(x,u),\\
 &\mathcal S_\chi(x,u)=
 -48\,\frac{x^6-15x^4\chi^2u^2+15x^2\chi^4u^4-\chi^6u^6}
              {(x^2+\chi^2u^2)^5}.
\end{split}
\label{eq:kerr-dimensionless-source}
\end{equation}
The factor \(x^2+\chi^2u^2\) multiplying the Kerr wave operator has
already been included in the source. The curvature invariant in this
equation is signed. Replacing it by a positive modulus of Weyl
invariants changes the field equation and the resulting scalar charge.

The boundary conditions are regularity at the future horizon, regularity
at the rotation axis, and decay to zero at spatial infinity. A bounded
radial derivative gives
\(\widehat\Delta\,\partial_x\psi\to0\) at the nonextremal horizon.
These are conditions on a stationary exterior response. They do not
assert the dynamical stability of every time-dependent scalar mode.

\begin{proposition}[Uniqueness of the stationary response]
\label{prop:kerr-source-unique}
Let \(m_\varphi^2\ge0\) and \(|\chi|<1\). In the class of real,
stationary, axisymmetric solutions of
\eqref{eq:kerr-dimensionless-source}, assume that the difference of two
solutions has finite energy in the identity below and vanishing boundary
terms at the horizon, axis, and infinity. The solution is unique.
\end{proposition}
\begin{proof}
The difference \(v\) satisfies the homogeneous equation. Multiply it by
\(v\), integrate over \((x_+,\infty)\times(-1,1)\), and integrate each
divergence once. The boundary conditions give
\begin{equation}
 \int_{x_+}^{\infty}\!\!\int_{-1}^{1}
 \left[\widehat\Delta\,v_x^2+(1-u^2)v_u^2
       +\mu_s^2(x^2+\chi^2u^2)v^2\right]\,du\,dx=0.
 \label{eq:kerr-stationary-coercivity}
\end{equation}
Every summand is nonnegative in the open exterior. The two derivatives
therefore vanish. The remaining constant is zero by decay at infinity,
also when \(\mu_s=0\).
\end{proof}

This proposition is a uniqueness statement for supplied coefficients,
not a selection theorem for \(\lambda_3\). Existence in the massless
case can also be constructed mode by mode. Expand
\(\psi=\sum_{\ell\ge0}R_\ell(x)P_\ell(u)\) and
\(\mathcal S_\chi=\sum_{\ell\ge0}s_\ell(x)P_\ell(u)\).
Only even multipoles occur. If \(b=\sqrt{1-\chi^2}\) and
\(t=(x-1)/b\), then
\[
 \frac{d}{dt}\!\left[(t^2-1)\frac{dR_\ell}{dt}\right]
     -\ell(\ell+1)R_\ell=s_\ell(1+bt).
\]
The Legendre solutions \(P_\ell(t)\) and \(Q_\ell(t)\) have Wronskian
\((t^2-1)(P_\ell Q_\ell'-P_\ell'Q_\ell)=-1\). The solution is
\begin{equation}
\begin{split}
 R_\ell(t)={}&-Q_\ell(t)
       \int_1^tP_\ell(s)s_\ell(1+bs)\,ds\\
 &-P_\ell(t)\int_t^\infty Q_\ell(s)s_\ell(1+bs)\,ds .
\end{split}
\label{eq:kerr-scalar-green-function}
\end{equation}
The lower-end logarithm of \(Q_\ell\) is integrable, and the first
integral cancels the otherwise singular horizon solution. The radial
decay of the projected rational source makes the upper integral
convergent. For each fixed subextremal spin the source is smooth in
the exterior and analytic in the angular variable on a neighborhood
of the real interval; its multipole expansion supplies the regular
stationary solution. More explicitly, for \(\ell\ge1\) the scalar
comparison principle gives
\(\|R_\ell\|_\infty\le
\|s_\ell\|_\infty/[\ell(\ell+1)]\): constant upper and lower comparison
functions have residuals of the required sign, and the regular
Green solution has no growing endpoint mode. The angular source
coefficients decay exponentially at each fixed subextremal spin.
The resulting series converges, with local derivatives obtained from
the radial equation and interior estimates. No estimate uniform up
to extremality is used here.

\subsection{An explicit massless scalar charge and its shared-weight relation}
\label{sec:kerr-scalar-charge}

When \(m_\varphi=0\), define \(Q_{\rm BH}\) by
\(\varphi_1=Q_{\rm BH}/r+O(r^{-2})\).
Let \(q=\mathcal M Q_{\rm BH}/\lambda_3\).
Integrating the monopole equation from the horizon to infinity gives
\[
 q=-\int_{x_+}^{\infty}s_0(x)\,dx.
\]
The angular integration can be performed directly:
\begin{equation}
 -s_0(x)=
 16\,\frac{\chi^4-8\chi^2x^2+3x^4}{(x^2+\chi^2)^4}
 =\frac{d}{dx}
 \left[\frac{16x(\chi^2-x^2)}{(x^2+\chi^2)^3}\right].
 \label{eq:kerr-charge-primitive}
\end{equation}
At infinity the bracket vanishes. At the horizon,
\(x_+^2+\chi^2=2x_+\). Consequently
\begin{equation}
 q=\frac{16x_+(x_+^2-\chi^2)}{(x_+^2+\chi^2)^3}
   =\frac{4\sqrt{1-\chi^2}}{1+\sqrt{1-\chi^2}},
 \qquad Q_{\rm BH}=8\lambda_3\kappa_H .
 \label{eq:kerr-charge-exact}
\end{equation}
Here
\(\kappa_H=\sqrt{1-\chi^2}/[2\mathcal M(1+\sqrt{1-\chi^2})]\).
The formula agrees, after converting the action normalization, with the
topological scalar-charge result of Prabhu and Stein
\cite{PrabhuStein2018}. On the Ricci-flat background,
\(\mathcal K_{\rm K}\) equals the Gauss--Bonnet density. This equality
justifies the present leading scalar calculation; it is not a license
to replace a scalar-dependent Riemann-squared action by a
Gauss--Bonnet action in an arbitrary spacetime.

At zero spin the entire solution is elementary:
\begin{equation}
 \varphi_1(r)=
 \frac{2\lambda_3}{\mathcal M r}
 \left(1+\frac{\mathcal M}{r}
              +\frac{4\mathcal M^2}{3r^2}\right).
 \label{eq:kerr-source-schwarzschild}
\end{equation}
Substitution in
\(r^{-2}\partial_r[r(r-2\mathcal M)\partial_r\varphi_1]
=-48\lambda_3\mathcal M^2/r^6\)
checks the sign and normalization. The solution is finite at the
exterior horizon. No assertion about the center follows.

Combine \eqref{eq:kerr-shared-source-lock} with
\eqref{eq:kerr-charge-exact}. For the unscreened elementary-mass
coupling \(\alpha_\varphi=2M_{\rm P}^2a_{\rm m}^2\), the result is
\begin{equation}
 Q_{\rm BH}=-16\bar\alpha_3a_{\rm m}\kappa_H,\qquad
 \frac{Q_{\rm BH}^2}{\kappa_H^2}
   =\frac{128\bar\alpha_3^{\,2}}{M_{\rm P}^2}\alpha_\varphi.
 \label{eq:kerr-fifth-force-charge}
\end{equation}
Thus independently supplied curvature and matter couplings fix a
black-hole response without a new black-hole coefficient. The squared
relation loses the sign in the first equality. For two objects in the
same massless branch, \(Q_1/\kappa_{H,1}=Q_2/\kappa_{H,2}=8\lambda_3\).
Scalar charges have not been independently measured for the objects
considered here. These equations are conditional relations to test,
not detections or a claim of priority for scalar hair.

The massless assumption is substantive. For \(m_\varphi>0\) the
curvature source persists at large radius, so the leading particular
solution is
\[
 \varphi_1(r)\sim\frac{48\lambda_3\mathcal M^2}
                         {m_\varphi^2r^6}.
\]
There can also be a decaying homogeneous massive contribution.
The \(1/r\) charge at infinity is zero; the massless formula is not its
continuation at fixed positive mass. A locally light scalar can
approximate the massless solution over a finite interval, but this
requires an error estimate on that interval. The scalar mass in the
selected mother-model vacuum must therefore be retained.

\subsection{A covariant cross stress and the missing tensor response}
\label{sec:kerr-explicit-cross-stress}

There is also an explicit metric variation. Adopt
\(R^a{}_{bcd}=\partial_c\Gamma^a_{db}-\partial_d\Gamma^a_{cb}+\cdots\),
and use compactly supported metric variations, or compatible boundary
terms. For
\(S_{\rm int}=\int\sqrt{-g}\,f(\varphi)\mathcal K\,d^4x\),
write \(T^{\rm int}_{ab}=-2(\sqrt{-g})^{-1}
\delta S_{\rm int}/\delta g^{ab}\). Varying both the contractions and
the curvature gives
\begin{equation}
\begin{split}
 E^{\rm int}_{ab}
 :=-\tfrac12T^{\rm int}_{ab}
 ={}&2fR_{acde}R_b{}^{cde}-\tfrac12g_{ab}f\mathcal K\\
    &+4\nabla^c\nabla^d(fR_{acbd}).
\end{split}
\label{eq:kerr-full-curvature-stress}
\end{equation}
One way to obtain the last term is to put
\(P^{abcd}=\partial(f\mathcal K)/\partial R_{abcd}=2fR^{abcd}\)
in the curvature variation
\(P_a{}^{cde}R_{bcde}-g_{ab}f\mathcal K/2
-2\nabla^c\nabla^dP_{acdb}\).
Antisymmetry of the last curvature pair gives the displayed sign.
The covariant-metric convention is equivalently
\(T^{ab}=+2(\sqrt{-g})^{-1}\delta S_{\rm int}/\delta g_{ab}\).

On a four-dimensional Ricci-flat metric,
\(R_{acde}R_b{}^{cde}=g_{ab}\mathcal K/4\) and the contracted
curvature divergences vanish. With \(f=\lambda_3\varphi_1\), the
leading cross stress therefore reduces to
\begin{equation}
 T^{\rm int}_{ab}=-8\lambda_3
                  R_{acbd}\nabla^c\nabla^d\varphi_1.
 \label{eq:kerr-vacuum-cross-stress}
\end{equation}
It must be combined with the canonical scalar stress
\[
 T^\varphi_{ab}=\nabla_a\varphi_1\nabla_b\varphi_1
 -\frac12g_{ab}\big[(\nabla\varphi_1)^2
                         +m_\varphi^2\varphi_1^2\big].
\]
Both contributions are of second order in the supplied small
curvature coupling. Diffeomorphism invariance gives
\(\nabla^aT^{\rm int}_{ab}=f'(\varphi)\mathcal K\nabla_b\varphi\).
The divergence of the canonical scalar stress is
\((\Box\varphi-m_\varphi^2\varphi)\nabla_b\varphi\).
Their sum vanishes on the scalar equation. Dropping the cross stress
while keeping the sourced scalar would violate this balance.

For the specified representative action, the first metric correction
is consequently determined by the sourced linearized Einstein equation
\begin{equation}
 M_{\rm P}^2\,\delta G_{ab}[h^{(2)}]
       =T^\varphi_{ab}+T^{\rm int}_{ab},
 \label{eq:kerr-metric-source}
\end{equation}
with horizon regularity, fixed asymptotic mass and spin, and a gauge.
Those conditions remove arbitrary homogeneous changes of the background
parameters. A disk has nonzero matter stress and generally nonzero Ricci
curvature; it requires \eqref{eq:kerr-full-curvature-stress}, the matter
equations, and their observation map. The vacuum reduction alone does
not calculate an accretion luminosity or a dissipative transport rate.

The mixed scalar--metric differential operator is now explicit as well.
Set \(\varphi_1=\lambda_3\Phi\). For a covariant metric perturbation
\(h_{ab}\), put \(h=g^{ab}h_{ab}\) and raise its indices with the
background. Linearization of the scalar equation gives
\begin{align}
 (\Box_{\rm K}-m_\varphi^2)\delta\varphi
  &=-\lambda_3\,\mathcal A[h],\notag\\
 \mathcal A[h]&=(\delta\Box[h])\Phi+\delta\mathcal K[h],\notag\\
 (\delta\Box[h])\Phi
  &=-h^{ab}\nabla_a\nabla_b\Phi
    -(\nabla_a h^{ab}-\tfrac12\nabla^b h)\nabla_b\Phi,\notag\\
 \delta\mathcal K[h]
  &=2R^{abcd}\delta R_{abcd}
            -4h^{ae}R_a{}^{bcd}R_{e bcd}.
 \label{eq:kerr-explicit-mixed-operator}
\end{align}
In the last line
\begin{align*}
 \delta R_{abcd}&=h_{ae}R^e{}_{bcd}
 +g_{ae}(\nabla_c\delta\Gamma^e_{db}
                   -\nabla_d\delta\Gamma^e_{cb}),\\
 \delta\Gamma^a_{bc}
 &=\tfrac12g^{ad}(\nabla_bh_{cd}+\nabla_ch_{bd}-\nabla_dh_{bc}).
\end{align*}
These formulas specify the coupling to arbitrary spacetime
perturbations, rather than to mass--spin labels alone.

Given a retarded scalar inverse \(G_\varphi\) with declared initial
and boundary conditions and no independent incoming scalar mode,
\(\delta\varphi=-\lambda_3G_\varphi\mathcal A[h]\).
Substitution in the metric equation produces a second-order,
frequency-dependent tensor response. The change of background from
\eqref{eq:kerr-metric-source}, direct metric variations of both stresses,
and the perturbation boundary conditions contribute at the same order.
The mixed operator by itself is not the full tensor response.
Consequently the coefficients \(C_{\ell m}\) require this additional
boundary-value and resonance calculation. A stationary scalar profile
does not supply their numerical values.

The universal coupling is dimensionful. A useful dimensionless
small-coupling parameter for an object is
\begin{equation}
 \zeta_{\rm BH}=\frac{\lambda_3^2}
                    {M_{\rm P}^2\mathcal M^4}.
 \label{eq:kerr-mass-scaling-coupling}
\end{equation}
If \(\bar\kappa=\lambda_3/(M_{\rm P}\mathcal M_{\rm ref}^2)\)
is registered at a fixed reference mass, then
\(\zeta_{\rm BH}=\bar\kappa^2(\mathcal M_{\rm ref}/\mathcal M)^4\).
Holding a separate dimensionless \(\zeta_{\rm BH}\) fixed for each
object would silently change the physical coupling. Moreover the
response also depends on \(m_\varphi\mathcal M\); it is not generally
a function of spin alone.

\subsubsection{The hierarchy inherited from the unaltered Cartan example}

The tree-level Cartan illustration in the common framework has the
additional relations
\[
 \frac{|\bar\alpha_3|}{M_{\rm P}^2}=\frac{\ell^2}{8},
 \qquad m_\varphi^2\ell^2\ge6\alpha_\varphi .
\]
The second inequality uses the specified nonnegative microscopic scalar
mass contribution and the stated vacuum matching. Combining these
relations with \eqref{eq:kerr-shared-source-lock} gives
\begin{equation}
 \zeta_{\rm BH}
 =\frac{\alpha_\varphi}{32}\left(\frac{\ell}{\mathcal M}\right)^4
 \le
 \frac{(m_\varphi\mathcal M)^2}{192}
       \left(\frac{\ell}{\mathcal M}\right)^6.
 \label{eq:kerr-cartan-small-signal}
\end{equation}
This follows by eliminating \(\gamma^2\) using
\(\alpha_\varphi=M_{\rm P}^2\gamma^2/2\), followed by the scalar-mass
inequality. A controlled curvature expansion requires
\(\ell/\mathcal M\ll1\); an approximately massless response also
requires \(m_\varphi\mathcal M\ll1\). In this particular unaltered
example both conditions suppress the backreaction parameter.
Taking an exactly massless scalar while retaining the inequality and
nonnegative microscopic mass forces \(\alpha_\varphi=0\), hence
\(\lambda_3=0\). Thus the nonzero massless calculation is a reference
limit for more general matched branches, and is not a nonzero
prediction of that unaltered potential. A change of the stabilization
or threshold matching can change the bound only after its independent
derivation. No detectable amplitude follows from the normalized
response curves alone.

\subsection{Computed responses, refinement, and parameter identification}
\label{sec:kerr-source-computation}

We solved \eqref{eq:kerr-dimensionless-source} on
\(y=x_+/x\in[0,1]\) with Chebyshev radial collocation and even
Legendre angular modes through \(\ell=24\). The horizon equation is
retained as its regular limiting equation; \(\psi=0\) is imposed at
\(y=0\). Angular source coefficients use 160-point Gauss--Legendre
quadrature. Radial orders 64, 96, and 128 and a separate angular
refinement to \(\ell=32\) with 240 quadrature points test convergence.
The massive example keeps the multiplication by
\(\mu_s^2\chi^2u^2\), including its coupling between multipoles.

\begin{table}[htbp]
\centering
\caption{Normalized massless scalar charge on the Kerr background.
The last column is the absolute difference between radial order 128
and the analytical expression. All entries are conditional field
calculations, without observationally fitted amplitudes.}
\begin{tabular}{ccc}
\toprule
\(\chi\)&\(\mathcal M Q_{\rm BH}/\lambda_3\)&Absolute difference\\
\midrule
0.0&2.000000000000&\(5.2\times10^{-13}\)\\
0.3&1.952853396309&\(1.3\times10^{-13}\)\\
0.7&1.666472186566&\(8.4\times10^{-13}\)\\
0.9&1.214271083230&\(3.2\times10^{-13}\)\\
\bottomrule
\end{tabular}
\label{tab:kerr-source-charge}
\end{table}

Independent integration of the curvature source gives the same charge,
without solving the radial equation. The Schwarzschild profile differs
from \eqref{eq:kerr-source-schwarzschild} by less than
\(2.8\times10^{-13}\). At \(\chi=0.9\), angular refinement changes the
computed field by at most \(2.4\times10^{-11}\).
For \(\chi=0.7\) and \(m_\varphi\mathcal M=0.2\), increasing the radial
order from 96 to 128 changes the interpolated modes by less than
\(9.2\times10^{-13}\). Its computed \(1/r\) coefficient tends to zero,
in accordance with the massive asymptotics. Refinement differences
are numerical diagnostics, not rigorous interval error certificates.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{kerr_curvature_response.pdf}
\caption{Conditional curvature-induced scalar response. Left: the
analytical massless charge and independent numerical solutions.
Right: normalized equatorial profiles for massless and massive scalars
on the same Kerr background. The amplitude \(\lambda_3\) is supplied
by matching, not determined by these curves.}
\label{fig:kerr-source-response}
\end{figure}

The remaining identifiability problem can be stated without an
uncomputed waveform. Write \(p=\bar\alpha_3\) and \(q=\gamma\).
The elementary fifth-force strength is
\(F(p,q)=M_{\rm P}^2q^2/2\), whereas the curvature source is
\(G(p,q)=-pq\). Even an exact nonzero measurement of \(F\) leaves
the continuous parameter \(p\) and the sign of \(q\) undetermined.
For hypothetical signed measurements of both \(F\) and \(G\),
\[
 \det D(F,G)=M_{\rm P}^2q^2\ne0\qquad(q\ne0),
\]
so both coefficients are regularly locally identifiable. The map
still has the discrete symmetry \((p,q)\mapsto(-p,-q)\) unless an
independent sign convention or measurement removes it. At \(q=0\)
the rank drops. Existing upper bounds are not signed detections.
The shared-weight relation reduces the number of free couplings,
but neither it nor the Kerr boundary conditions manufacture a
unique numerical calibration.

\subsection{A solved zero-spin exterior backreaction}
\label{sec:static-curvature-backreaction}

A stationary distribution of mass labels is different from a local
spacetime solution. The following calculation supplies a local exterior
solution at the first nonzero backreaction order. It is a conditional
massless reference branch of the curvature--scalar action, with canonical
scalar kinetic term and leading interaction
\(\lambda_3\varphi R_{abcd}R^{abcd}\). The cosmological term vanishes,
the asymptotic scalar is zero, and other operators at the retained order
are assumed absent or already controlled by matching. If the unaltered
mother-potential mass bound forces \(\lambda_3=0\) when the scalar is
massless, the nonzero solution below is not a solution of that particular
potential. It is a reference calculation for a different explicitly
matched stabilization. No change of potential is inferred from it.

Let \(\mathcal M\) be the geometrical ADM mass, put
\(x=r/\mathcal M\), and use \(\tau=t/\mathcal M\). Define
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the physical
mass fixed at infinity, use the areal coordinate ansatz
\[
 \mathcal M^{-2}\dd s^2
 =-e^{2\delta(x)}F(x)\,\dd\tau^2+F(x)^{-1}\dd x^2
       +x^2\dd\Omega^2,\qquad
 F=1-\frac{2m(x)}x.
\]
At the retained order write
\(m=1+\zeta m_2+o(\zeta)\),
\(\delta=\zeta d_2+o(\zeta)\), and
\(\varphi=(\lambda_3/\mathcal M^2)\psi+o(\lambda_3)\).
The boundary normalizations are \(m_2(\infty)=d_2(\infty)=0\).
For the Schwarzschild background \(f=1-2/x\), the scalar equation is
\[
 \frac1{x^2}\frac{\dd}{\dd x}
          \left(x^2f\frac{\dd\psi}{\dd x}\right)
       =-\frac{48}{x^6},\qquad
 \psi=\frac2x+\frac2{x^2}+\frac8{3x^3}.
\]
The given solution is regular at the exterior horizon and vanishes at
infinity. Differentiation verifies the source and its sign.

Let \(t^a{}_b\) be the coefficient of the dimensionless total scalar
and interaction stress at order \(\zeta\). It includes both
\[
 T^\varphi_{ab}=\nabla_a\varphi\nabla_b\varphi
       -\tfrac12g_{ab}(\nabla\varphi)^2,
 \qquad
 T^{\rm int}_{ab}=-8\lambda_3R_{acbd}\nabla^c\nabla^d\varphi.
\]
The two stresses exchange momentum; only their sum is conserved on the
sourced scalar equation. In the radial ansatz the first two mixed
Einstein equations reduce to
\[
 m_2'=-\frac{x^2}{2}t^t{}_t,\qquad
 d_2'=\frac{x}{2f}(t^r{}_r-t^t{}_t).
\]
Substitution of the displayed scalar and the background curvature gives,
with constants fixed by the asymptotic normalizations,
\begin{align*}
 m_2(x)&=-\frac1x-\frac1{x^2}-\frac{52}{3x^3}
           -\frac2{x^4}-\frac{16}{5x^5}+\frac{368}{3x^6},\\
 d_2(x)&=-\frac1{x^2}-\frac8{3x^3}-\frac{14}{x^4}
           -\frac{128}{5x^5}-\frac{48}{x^6}.
\end{align*}
Consequently, if \(A=e^{2\delta}F=f+\zeta a_2+o(\zeta)\) and
\(F=f+\zeta b_2+o(\zeta)\),
\begin{align}
 a_2(x)&=\frac{2}{3x^3}
       \left(1+\frac{26}x+\frac{66}{5x^2}
                    +\frac{96}{5x^3}-\frac{80}{x^4}\right),\notag\\
 b_2(x)&=\frac{2}{x^2}
       \left(1+\frac1x+\frac{52}{3x^2}+\frac2{x^3}
                    +\frac{16}{5x^4}-\frac{368}{3x^5}\right).
 \label{eq:static-metric-polynomials}
\end{align}
The remaining angular Einstein equation is an independent check:
\[
 \tfrac12 b_2''+x^{-1}b_2'
      +f d_2''+(\tfrac32 f'+x^{-1}f)d_2'=t^\theta{}_\theta.
\]
Direct symbolic substitution gives zero for the difference of its two
sides, as well as for the two radial equations. In the convention of
Yunes and Stein \cite{YunesStein2011},
\(\kappa=M_{\rm P}^2/2\) and
\(\zeta_{\rm YS}=2\zeta\). With this conversion, both metric
polynomials agree exactly with their solution. This calculation reproduces
that established exterior result and fixes a benchmark for the present
projection; it does not assert a new black-hole metric.

The coordinate expansion is controlled on fixed exterior intervals where
the perturbations are small. Expanding \(F^{-1}\) at the unperturbed
horizon is nonuniform because the horizon itself moves. Neither the
polynomials nor the regular exterior scalar prove a regular center,
a nonsingular collapse, or an echo signal. The same-order tensor
perturbation equations and their resonance boundary problem are still
required for a quasinormal-frequency correction.

\subsubsection{A calculable orbit-energy response and its matter dependence}
\label{sec:static-orbit-response}

An orbit-energy diagnostic is available before introducing a complete
accretion model. For neutral test particles minimally coupled to the
Einstein metric, timelike circular geodesics have
\[
 E^2=\frac{2A^2}{2A-xA'},\qquad
 L^2=\frac{x^3A'}{2A-xA'}.
\]
The normalization of time at infinity fixes the meaning of \(E\).
Differentiating \(L^2\) shows that the innermost stable circular orbit
(ISCO) satisfies
\[
 xAA''+3AA'-2x(A')^2=0.
\]
Expanding this equation and the circular energy at \(x=6\) gives
\begin{align}
 x_{\rm ISCO}&=6-\frac{16297}{4860}\zeta+o(\zeta),\notag\\
 E_{\rm ISCO}&=\sqrt{\frac89}
             -\frac{2233\sqrt2}{131220}\zeta+o(\zeta).
 \label{eq:static-isco-shifts}
\end{align}
The radial shift does not contribute to the first energy variation
because the unperturbed circular energy has zero derivative at \(x=6\).
For the formal binding efficiency \(\eta=1-E_{\rm ISCO}\), define
\(\eta_0=1-\sqrt{8/9}\). Then
\[
 \frac{\eta}{\eta_0}=1+D_{\rm geo}\zeta+o(\zeta),\qquad
 D_{\rm geo}=\frac{2233\sqrt2}{131220\eta_0}
              =0.420800563657\ldots .
\]
This coefficient describes the energy of minimally coupled circular
orbits, not the full accretion response \(D\).

The common-weight matter projection generally changes this result. If
ordinary matter couples to \(A_{\rm m}(\varphi)^2g_{ab}\), set
\[
 a_{\rm m}=\left.\partial_\varphi\log A_{\rm m}\right|_0,
 \qquad \beta=\frac{a_{\rm m}\lambda_3}{\mathcal M^2}.
\]
This \(\beta\) is a local expansion parameter, not the nuisance vector
used elsewhere. To first order, the Jordan time and angular metric
coefficients are
\[
 A_J=(1+2\beta\psi)(f+\zeta a_2),\qquad
 C_J=(1+2\beta\psi)x^2.
\]
All products beyond the retained order are dropped. Using the same
asymptotic time, the physical circular energy and angular momentum obey
\[
 E_J^2=\frac{A_J^2 C_J'}{A_J C_J'-A_J'C_J},\qquad
 L_J^2=\frac{A_J'C_J^2}{A_J C_J'-A_J'C_J}.
\]
The ISCO is obtained by differentiating the second expression. At the
Schwarzschild reference point, direct differentiation yields
\[
 \left.\partial_\beta x_{\rm ISCO}\right|_0=\frac{32}{9},
 \qquad
 \left.\partial_\beta E_{J,\rm ISCO}\right|_0=\frac{26\sqrt2}{243}.
\]
The first derivative is in the Einstein areal coordinate \(x\);
the Jordan circumferential radius is \(\sqrt{C_J}\). The energy is
normalized at infinity in either description. Thus the binding diagnostic
in the declared two-parameter expansion is
\begin{align*}
 \frac{\eta_J}{\eta_0}
 &=1+D_{\rm geo}\zeta+D_{\rm mat}\beta
                  +o(|\zeta|+|\beta|),\\
 D_{\rm mat}&=-\frac{26\sqrt2}{243\eta_0}
             =-2.64578589957\ldots .
\end{align*}
If the common-weight relation
\(\lambda_3=-2\bar\alpha_3a_{\rm m}\) is imposed, these two parameters
are related and must not be fitted independently. In particular, for
\(\bar\alpha_3\ne0\),
\(\beta=-\zeta M_{\rm P}^2\mathcal M^2/(2\bar\alpha_3)\).
The sign of the matter correction is therefore determined by the supplied
matching coefficients. Merely retaining the metric correction while
discarding the scalar force can change both the magnitude and the sign
of an orbital response.

The order bookkeeping matters. The displayed diagnostic retains terms
linear in each of \(\zeta\) and \(\beta\), evaluated with the leading
scalar profile. If a single physical expansion has
\(\beta=O(\varepsilon)\) and \(\zeta=O(\varepsilon^2)\), then
\(\beta^2\), quadratic terms in the matter conformal factor, and the
next scalar response can contribute at the same order as the metric
backreaction. They must be calculated before reporting a complete
second-order physical prediction. If matching instead makes both
\(\beta\) and \(\zeta\) second order, the displayed linear diagnostic has
a different range of validity. The expansion order is fixed by the
parameter map, not by the notation chosen for its coefficients.

Turning this binding diagnostic into luminosity would require a thin-disk
assumption, the inner torque, transport, advection, photon capture,
radiative transfer, and the detector map. It is not a computed NICER or
EHT observable. All numbers above come from exact differentiation of the
specified exterior solution. No empirical calibration or observed
accretion data enter them.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{static_backreaction.pdf}
\caption{Conditional zero-spin reference calculation. Left: the two
exterior metric coefficients at fixed ADM mass. Right: the first-order
binding diagnostic for three prescribed relations between the curvature
and matter parameters. The latter are illustrative inputs, not fitted
relations or observed accretion efficiencies. A full matter matching
would fix the allowed relation before any physical comparison.}
\label{fig:static-backreaction}
\end{figure}

\subsection{A common domain for the curvature and scalar expansions}
\label{subsec:gravity13-domain}

The perturbative field calculation must use one set of dimensionful
parameters. In units \(c=1\), write \(\mathcal M=G_NM\),
\(\mu_s=m_\varphi\mathcal M\), and
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\).
For positive \(m_\varphi,\ell\), fix small tolerances
\(\delta_L,\delta_m>0\). The simultaneous requirements
\[
 \ell/\mathcal M\leq\delta_L,\qquad
 m_\varphi\mathcal M\leq\delta_m
\]
have a nonempty mass interval exactly when
\begin{equation}\label{eq:gravity13-window}
 \frac{\ell}{\delta_L}\leq\mathcal M\leq
       \frac{\delta_m}{m_\varphi},
 \qquad m_\varphi\ell\leq\delta_L\delta_m .
\end{equation}
This follows by solving each inequality for the same \(\mathcal M\).
It is only a compatibility test for two stated expansion conditions.
It does not establish the remaining vacuum, matter and stability conditions.

For the unaltered Cartan illustration the additional relations
\[
 \frac{|\bar\alpha_3|}{M_{\rm P}^2}=\frac{\ell^2}{8},
 \qquad
 \alpha_\varphi=\frac{M_{\rm P}^2\gamma^2}{2},
 \qquad
 m_\varphi^2\ell^2\geq6\alpha_\varphi
\]
give
\begin{equation}\label{eq:gravity13-bound}
 \zeta=\frac{\alpha_\varphi}{32}
               \left(\frac{\ell}{\mathcal M}\right)^4
 \leq \frac{\mu_s^2}{192}
               \left(\frac{\ell}{\mathcal M}\right)^6 .
\end{equation}
The equality uses \(\lambda_3=-\bar\alpha_3\gamma\); the inequality
then substitutes \(\alpha_\varphi\leq m_\varphi^2\ell^2/6\).
No coefficient is inferred from the desired signal amplitude.
For \(\mu_s=\ell/\mathcal M=0.1\), the bound is
\(5.2083333\times10^{-11}\).
A nonzero compatible choice is
\(\alpha_\varphi=m_\varphi^2\ell^2/12\), which gives half that bound.
This supplies a nonempty example for these algebraic conditions, not
a proof that all eight physical branches share an admissible vacuum.

At strictly zero scalar mass, the stated nonnegative microscopic mass
assumption forces \(\alpha_\varphi=\gamma=\lambda_3=0\).
The nonzero massless exterior solution is consequently a reference for
other matched potentials. Applying it to the unaltered potential would
discard one of that potential's constraints. A new stabilization mechanism
can alter the restriction only through an explicit new matching calculation.

\begin{figure}[tbp]
\centering
\includegraphics[width=.80\linewidth]{cartan_compatible_amplitudes.pdf}
\caption{Algebraic upper bounds on the dimensionless backreaction in the
unaltered Cartan illustration. Each curve fixes \(m_\varphi\mathcal M\)
and varies \(\ell/\mathcal M\). The curves represent different
dimensionless parameter choices, not observations or a sequence of
objects with every dimensionful parameter fixed. Other consistency
conditions can further restrict this region.}
\label{fig:gravity13-bound}
\end{figure}

\subsection{Mass scaling and the meaning of a gravitational prediction}
\label{subsec:gravity13-prediction}

For several objects with the same \(\lambda_3,m_\varphi,M_{\rm P}\),
\[
 \zeta_j\mu_{s,j}^{\,4}
       =\lambda_3^2m_\varphi^4/M_{\rm P}^2,\qquad
 \frac{d\log\zeta_j}{d\log\mathcal M_j}=-4,\qquad
 \frac{d\log\mu_{s,j}}{d\log\mathcal M_j}=1 .
\]
The derivative expressions apply for nonzero parameters.
Holding a dimensionless response strength fixed across different masses
would generally refit a dimensionful coupling. A tensor frequency
correction therefore has the conditional form
\[
 \mathcal M\,\Delta\omega_{\ell m}
 =\zeta\,C_{\ell m}(\chi,\mu_s,\text{retained coefficient ratios})
       +\text{controlled remainder},
\]
only after the matched action and expansion order have been fixed.
The coefficient requires the corrected background and the complete
coupled perturbation problem. A normalized stationary scalar profile or
an ordinary Kerr scattering calculation does not evaluate this coefficient.
Likewise an ISCO binding energy is not a radiative accretion luminosity.
The latter also requires transport, inner torque, photon propagation,
emission and the detector response.

Finally, the exterior expansion is not valid at a curvature singularity.
A positive invariant law on mass or spin labels leaves the sample metrics
unchanged unless the local field equations are changed. A regular interior
requires a solution of those equations, junction conditions and a stability
analysis. In the rotating case this includes the inner-horizon problem.
These are physical boundary-value problems in addition to the finite
probability-law theorem.

\subsection{Existence and response bounds with a nonzero scalar mass}
\label{subsec:massive19-response}

A positive scalar mass is required by part of the matched parameter
space. Its response therefore has to be calculated rather than
replaced by a nonzero massless charge. Massive curvature-coupled
scalars have already been studied in nonrotating axial perturbations
\cite{StaykovEtAl2022} and in rotating background constructions
\cite{Chung2026Massive}. The following calculation concerns the
leading stationary scalar equation on a fixed Kerr background. It
does not equate that problem with the coupled tensor resonance problem.

Fix \(\lvert\chi\rvert<1\) and \(\mu_s>0\). Set
\[
 \Sigma_\chi=x^2+\chi^2u^2,\qquad
 F_\chi=-\mathcal S_\chi,\qquad
 \mathcal D_\chi=(x_+,\infty)\times(-1,1).
\]
The scalar equation~\eqref{eq:kerr-dimensionless-source} is
\(A_{\mu_s}\psi=F_\chi\), where
\[
 A_{\mu_s}=-\partial_x(\widehat\Delta\partial_x)
             -\partial_u[(1-u^2)\partial_u]+\mu_s^2\Sigma_\chi.
\]
All integrals below use \(dx\,du\); the azimuthal factor is suppressed
consistently. Let \(\mathcal H_{\mu_s}\) be the completion, in the norm
induced by
\begin{equation}\label{eq:massive19-form}
 a_{\mu_s}(v,w)=\int_{\mathcal D_\chi}
 \left[\widehat\Delta v_xw_x+(1-u^2)v_uw_u
                    +\mu_s^2\Sigma_\chi vw\right]dx\,du,
\end{equation}
of smooth axisymmetric functions regular at the horizon and axis and
compactly supported towards radial infinity. The horizon is a natural
zero-flux endpoint of this form; no absorbing or fixed-value condition
is imposed there. The mass term excludes a nonzero constant at infinity.
This defines a finite-energy weak realization. Pointwise smoothness at
an endpoint, when needed by another calculation, requires its own
regularity statement.

\begin{proposition}[Massive stationary susceptibility]
\label{prop:massive19-existence}
There is a unique \(\psi_{\mu_s}\in\mathcal H_{\mu_s}\) such that
\(a_{\mu_s}(\psi_{\mu_s},v)=\int F_\chi v\) for every
\(v\in\mathcal H_{\mu_s}\). The susceptibility
\begin{equation}\label{eq:massive19-I}
 I_\chi(\mu_s):=\int F_\chi\psi_{\mu_s}
      =a_{\mu_s}(\psi_{\mu_s},\psi_{\mu_s})>0
\end{equation}
obeys
\begin{align}
 I_\chi(\mu_s)&\leq
       \frac1{\mu_s^2}\int\frac{F_\chi^2}{\Sigma_\chi},
       \label{eq:massive19-upper}\\
 \frac{d I_\chi}{d(\mu_s^2)}&=
       -\int\Sigma_\chi\psi_{\mu_s}^2<0.
       \label{eq:massive19-derivative}
\end{align}
The inequalities concern an integrated response, not pointwise positivity
or monotonicity of a scalar field whose source may change sign.
\end{proposition}
\begin{proof}
The source is bounded on every fixed subextremal exterior and is
\(O(x^{-4})\) at infinity. Thus
\(\int F_\chi^2/\Sigma_\chi<\infty\). Weighted Cauchy--Schwarz gives
\[
 \left|\int F_\chi v\right|
 \leq\left(\int\frac{F_\chi^2}{\mu_s^2\Sigma_\chi}\right)^{1/2}
                         a_{\mu_s}(v,v)^{1/2}.
\]
The form is an inner product on its completion. The Riesz representation
theorem gives a unique solution. Testing against it proves the energy
identity and the upper bound. If \(I_\chi=0\), the solution and hence
the source functional would vanish, contrary to the nonzero smooth source.

Put \(\tau=\mu_s^2>0\). On a compact positive interval of \(\tau\),
the form norms are equivalent, and the bilinear form
\(b(v,w)=\int\Sigma_\chi vw\) is bounded in each of them. The bounded
inverse identity for \(a_\tau=a_{\tau_0}+(\tau-\tau_0)b\) therefore
permits differentiation. Its weak derivative satisfies
\[
 a_\tau(\partial_\tau\psi,v)=-b(\psi,v).
\]
Take \(v=\psi\) and use symmetry to obtain
\(\partial_\tau I_\chi=-b(\psi,\psi)\). This argument makes no
claim of differentiability at zero mass, where the form domain changes.
\end{proof}

These results prove existence in the declared weak class as well as
uniqueness. They do not prove stability against time-dependent,
nonaxisymmetric perturbations. In particular, a rotating massive
scalar can have superradiant dynamics outside this stationary problem.

\subsection{Residual control on a domain that includes spatial infinity}
\label{subsec:massive19-computation}

For any trial field \(v\) in the form domain define
\[
 J(v)=2\int F_\chi v-a_{\mu_s}(v,v).
\]
The exact weak solution satisfies
\begin{equation}\label{eq:massive19-error-identity}
 I_\chi-J(v)=a_{\mu_s}(\psi-v,\psi-v)\geq0.
\end{equation}
If the strong residual \(r_v=F_\chi-A_{\mu_s}v\) has
\(\int r_v^2/\Sigma_\chi<\infty\) and the trial flux has no endpoint
boundary contribution, a second Cauchy--Schwarz estimate gives
\begin{equation}\label{eq:massive19-error-bound}
 0\leq I_\chi-J(v)
       \leq\int\frac{r_v^2}{\mu_s^2\Sigma_\chi}.
\end{equation}
Expanding the form gives \eqref{eq:massive19-error-identity}. The error satisfies
\(a_{\mu_s}(\psi-v,w)=\int r_vw\). Taking \(w=\psi-v\)
proves the bound. For an exact Galerkin solution,
\(J(v)=\int F_\chi v\), and nested approximation spaces give increasing
lower values of \(I_\chi\). Numerical quadrature and floating-point
roundoff must still be assessed before calling a computed value a
certified enclosure.

The radial coordinate \(t=x_+/x\in[0,1]\) includes infinity at \(t=0\).
Write \(h=1/x_+\) and \(P(t)=1-2ht+\chi^2h^2t^2\). Then
\begin{equation}\label{eq:massive19-compact-form}
\begin{split}
 a_{\mu_s}(v,v)=\int_0^1\!\int_{-1}^1\bigg[
 &\frac{P(t)}h v_t^2+
   \frac{1-u^2}{ht^2}v_u^2\\
 &+\mu_s^2\left(\frac1{h^3t^4}
                  +\frac{\chi^2u^2}{ht^2}\right)v^2
 \bigg]du\,dt.
\end{split}
\end{equation}
Use radial functions
\(R_n(t)=t^2\sqrt{2n+1}P_n(2t-1)\) and normalized even angular
Legendre functions \(H_l(u)=\sqrt{(2l+1)/2}P_l(u)\).
These trial fields have finite mass energy and regular horizon flux.
The matrix is symmetric positive definite. The mass term proportional
to \(t^{-4}\) is diagonal in the radial Legendre index, which avoids
imposing an exponentially decaying particular solution. The production
resolutions are \((N_r,N_u)=(32,7),(48,9),(72,13)\), where \(N_u\)
counts even angular modes and the highest angular degree is \(2N_u-2\).
Independent higher-order Gauss quadrature evaluates the strong residual.

\begin{table}[tbp]
\centering\small
\caption{Normalized massive scalar susceptibility on a fixed Kerr
exterior. Values are rounded to six decimals. These are field calculations,
not tensor frequencies or observations.}
\begin{tabular}{crrr}
\toprule
\(\mu_s\)&\(\chi=0\)&\(\chi=0.7\)&\(\chi=0.85\)\\
\midrule
0.05&4.404814&3.455150&3.227697\\
0.10&3.930153&3.118110&2.996749\\
0.30&2.455404&2.051891&2.257614\\
1.00&0.680630&0.698784&1.144376\\
3.00&0.104390&0.138602&0.313908\\
\bottomrule
\end{tabular}
\label{tab:massive19-results}
\end{table}

The largest change between the last two production resolutions is
\(4.13\times10^{-8}\). The numerically integrated right-hand side of
\eqref{eq:massive19-error-bound} is at most \(1.63\times10^{-6}\)
over the displayed grid. These residual estimates are not
interval-certified bounds. Repeating their quadrature at 420 radial
and 180 angular nodes changes them by less than \(1.1\times10^{-16}\).
The values below the roundoff scale are not interpreted as corresponding
digits of solution accuracy. At \((\chi,\mu_s)=(0.85,0.05)\), the
additional resolution \((112,17)\) changes \(I_\chi\) by
\(1.72\times10^{-10}\).

At zero spin and zero mass the analytic solution is
\(\psi_0=2/x+2/x^2+8/(3x^3)\), so
\[
 I_0(0)=\int_2^\infty\frac{96}{x^4}
      \left(\frac2x+\frac2{x^2}+\frac8{3x^3}\right)dx
      =\frac{73}{15}.
\]
A separate massless polynomial-basis check reproduces the profile to
\(2.8\times10^{-14}\). For strictly positive masses
\(\mu_s=0.1,0.3,1\), an independent Schwarzschild boundary-value
solver in a logarithmic radial coordinate agrees with the susceptibility
to relative differences below \(3.4\times10^{-12}\). Its near-horizon
offset and outer asymptotic condition are checked separately; this
agreement is numerical evidence, not an exact error certificate.
At \((\chi,\mu_s)=(0.7,0.3)\), differentiating solutions at nearby
\(\mu_s^2\) agrees with \eqref{eq:massive19-derivative} to relative
difference \(3.2\times10^{-9}\).

\subsection{The forced far field and the scope of literature matching}
\label{subsec:massive19-tail}

For positive mass the curvature source remains present at arbitrarily
large radius. In the Schwarzschild case the exact normalized equation is
\[
 [x(x-2)\psi']'-\mu_s^2x^2\psi=-48/x^4.
\]
Its algebraic particular expansion starts with
\begin{equation}\label{eq:massive19-tail}
 \psi(x)=\frac{48}{\mu_s^2x^6}
       +\frac{1440}{\mu_s^4x^8}
       -\frac{3456}{\mu_s^4x^9}+O(x^{-10}).
\end{equation}
The order here refers to fixed positive \(\mu_s\); it is not uniform
as \(\mu_s\to0\). Substitution cancels the terms of orders
\(x^{-4},x^{-6},x^{-7}\) in the equation. The remaining residual is
\[
 \frac{80640}{\mu_s^4x^8}
 -\frac{433152}{\mu_s^4x^9}
 +\frac{559872}{\mu_s^4x^{10}}.
\]
Further inverse powers remove these higher-order terms. A decaying
homogeneous massive contribution may be added, but cannot replace the
forced algebraic tail. The leading Kerr term is also
\(48/(\mu_s^2x^6)\), since rotation first changes subleading inverse
powers of the far source.

This provides a necessary check on any imported numerical ansatz.
Equations (18)--(20) of the retrieved version of
\cite{Chung2026Massive} obtain an exponential far field after neglecting
the curvature source. For the noncompact source retained here that
exponential describes a homogeneous contribution. If a bounded
inverse-power series multiplied by \(e^{-\mu_s x}\) were used for
the complete field, its differential terms would all be exponentially
small and could not balance the algebraic right-hand side. Thus this
particular asymptotic prescription cannot be imported as an exact
boundary condition for the present forced problem. It does not follow
that every near-horizon numerical value in that work is inaccurate;
that question requires a residual and boundary comparison on its data.
The rotating massive background study also explicitly leaves its
quasinormal-mode spectra for subsequent work. It therefore does not
supply the missing massive tensor coefficients by citation alone.

\subsection{A conditional connection to the matter coupling}
\label{subsec:massive19-transfer}

The normalized field is independent of the overall linear source
\(\lambda_3\), while the physical field is
\(\varphi_1=\lambda_3\psi/\mathcal M^2\). Define its dimensionless
scalar response strength by the same energy form,
\[
 \mathcal B_\chi:=a_{\mu_s}
       (\varphi_1/M_{\rm P},\varphi_1/M_{\rm P})
       =\zeta I_\chi(\mu_s).
\]
This is a stationary field diagnostic, not the total gravitational energy,
a horizon temperature, or a measured luminosity. On the shared-weight
Cartan branch it satisfies
\begin{equation}\label{eq:massive19-transfer}
 \mathcal B_\chi=
 \frac{\alpha_\varphi}{32}
       \left(\frac{\ell}{\mathcal M}\right)^4I_\chi(\mu_s)
 \leq\frac{\mu_s^2}{192}
       \left(\frac{\ell}{\mathcal M}\right)^6I_\chi(\mu_s).
\end{equation}
This follows by substituting \eqref{eq:gravity13-bound}, with no
additional black-hole amplitude. It retains the required scalar mass
and so avoids the strictly massless nonzero-coupling inconsistency of
the unaltered potential.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{massive_kerr_response19.pdf}
\caption{Left: computed susceptibility, decreasing with scalar mass at
each fixed spin. Right: scalar response strength for the supplied family
\(\ell/\mathcal M=0.03\) and
\(\alpha_\varphi=\mu_s^2(0.03)^2/12\).
Each right-panel point obeys half the inherited amplitude bound and
\(m_\varphi\ell\leq0.09\). The coupling changes along each plotted
family, so the increasing right-hand curves are not a contradiction
of the fixed-coupling monotonicity theorem. They are not observations
or a population prediction with all dimensionful parameters frozen.}
\label{fig:massive19}
\end{figure}

The elementary unscreened force coefficient alone does not fix
\(\ell\). Indeed, write \(q_\sigma=m_\sigma^2/Z_*\) and
\(L_c=\ell^2\). The mother branch gives
\[
 m_\varphi^2=q_\sigma+6\alpha_\varphi/L_c,\qquad
 \lambda_3^2/M_{\rm P}^2=\alpha_\varphi L_c^2/32.
\]
Keeping \((\alpha_\varphi,m_\varphi)\) fixed leaves
\(q_\sigma=m_\varphi^2-6\alpha_\varphi/L_c\geq0\), a continuous
allowed range of \(L_c\). The mother-model identifiability calculation
shows that the augmented three-output Jacobian has determinant
\(\alpha_\varphi L_c/16\). Hence an independently constrained curvature
combination can remove this magnitude degeneracy within the declared
branch; a unique physical selection principle is a different question.
Even then, a test with strain or accretion data requires the full
metric, radiation and detector map. The scalar computation closes one
of their inputs, rather than those entire observational problems.

\subsection{From the massive action to a retarded tensor waveform}
\label{subsec:massive-waveform-completion28}

A complex resonance frequency describes a possible oscillation and damping
rate. It does not determine how strongly a merger excites that mode, its
phase, or the nonresonant part of the radiation. We make this distinction
explicit for the retained matched vacuum branch. In units $c=\hbar=1$ its
action is
\begin{equation}
 \label{eq:massive-action28}
 \begin{aligned}
 S[g,\varphi]&=\int\!\sqrt{-g}\,\left[
 \frac{M_P^2}{2}R-\frac12\nabla_a\varphi\nabla^a\varphi
 -\frac12m_\varphi^2\varphi^2+\lambda_3\varphi\mathcal G\right]d^4x,\\
 \mathcal G&=R_{abcd}R^{abcd}-4R_{ab}R^{ab}+R^2 .
 \end{aligned}
\end{equation}
This equation specifies a conditional action, including the assumption that
additional operators of the retained order have zero coefficients. If such
operators occur in the mother matching, their variations must be retained.
The scalar mass in this action is not a graviton mass.

For a source geometric mass $M$, introduce
\[
 \epsilon=\frac{\lambda_3}{M_PM^2},\qquad
 \mu=m_\varphi M,\qquad a_*=a/M.
\]
On a branch analytic in $\epsilon$ and respecting
$(\epsilon,\varphi)\mapsto(-\epsilon,-\varphi)$,
\[
 \bar g=g_{\rm K}+\epsilon^2 k+O(\epsilon^4),\qquad
 \bar\varphi=M_P[\epsilon\Phi+O(\epsilon^3)].
\]
The order-$\epsilon$ scalar problem and the order-$\epsilon^2$ metric
problem must be solved before the radiative operator is assembled.
The stationary scalar response alone omits $k$. In particular, changing the
scalar mass in a stationary solver does not specify a tensor frequency
correction.

Define Euler derivatives by
$\mathcal E_{ab}=2(-g)^{-1/2}\delta S/\delta g^{ab}$ and
$\mathcal E_\varphi=(-g)^{-1/2}\delta S/\delta\varphi$. Thus
$\mathcal E_{ab}=M_P^2G_{ab}-T_{ab}$ and
$\mathcal E_\varphi=\Box\varphi-m_\varphi^2\varphi+\lambda_3\mathcal G$.
Diffeomorphism invariance gives
\begin{equation}
 \label{eq:massive-noether28}
 \nabla^a\mathcal E_{ab}+\mathcal E_\varphi\nabla_b\varphi=0.
\end{equation}
To check its sign and normalization, vary by a compactly supported vector
field: $\delta g^{ab}=-2\nabla^{(a}\xi^{b)}$ and
$\delta\varphi=\xi^b\nabla_b\varphi$. Integrating the metric term by
parts gives precisely Eq.~\eqref{eq:massive-noether28}.
Linearization about a solution therefore yields
\[
 \bar\nabla^a\delta\mathcal E_{ab}
   +\delta\mathcal E_\varphi\bar\nabla_b\bar\varphi=0.
\]
This identity tests the complete constraint block; testing only a scalar
radial equation does not test it. Background errors add the corresponding
connection and scalar-gradient error terms.

For $h_{ab}=\delta g_{ab}$, $h=\bar g^{ab}h_{ab}$, the scalar variation is
\begin{align}
 \delta\mathcal E_\varphi={}&
 (\bar\Box-m_\varphi^2)\delta\varphi
 +\delta\Box[h]\bar\varphi+\lambda_3\delta\mathcal G[h],\\
 \delta\Box[h]\bar\varphi={}&
 -h^{ab}\bar\nabla_a\bar\nabla_b\bar\varphi
 -\left(\bar\nabla_a h^{ab}-\tfrac12\bar\nabla^b h\right)
                  \bar\nabla_b\bar\varphi .
 \label{eq:massive-scalar-variation28}
\end{align}
The variation follows directly from
$\delta g^{ab}=-h^{ab}$ and
$\bar g^{ab}\delta\Gamma^c_{ab}
=\bar\nabla_a h^{ac}-\tfrac12\bar\nabla^c h$.
Both this off-diagonal source and the variation of the full metric stress
are required. The mixed action Hessian supplies a reciprocal bilinear
variation before boundary reduction. It does not make the outgoing
resonance realization self-adjoint or equate its left and right modes.

With gauge, constraints and boundary conditions incorporated into fixed
operator spaces, the dimensionless frequency family has the conditional
expansion
\begin{equation}
 \label{eq:massive-block28}
 A(z,\epsilon)=
 \begin{pmatrix}
 T_0(z)+\epsilon^2T_2(z)&\epsilon B_1(z)\\
 \epsilon C_1(z)&S_0(z;\mu)+\epsilon^2S_2(z)
 \end{pmatrix}+\mathcal R(z,\epsilon).
\end{equation}
Here $z=M\omega$ and $\mathcal R$ denotes the higher-order blocks. The term $T_2$ includes the direct interaction and the metric correction $k$. The term $C_1$ includes both terms in Eq.~\eqref{eq:massive-scalar-variation28}. The background scalar is not a
replacement for the frequency-dependent inverse of $S_0$.
Away from a scalar resonance, the previously proved Fredholm reduction
gives
\[
 C_{\ell m}=-\frac{
 \langle\ell_0,(T_2-B_1S_0^{-1}C_1)h_0\rangle}
 {\langle\ell_0,\partial_zT_0h_0\rangle}.
\]
This identifies the objects that must be computed. It does not evaluate
their matrix element. At nonzero spin, the full angular coupling is retained;
a spherical axial equation cannot replace the polar--scalar and constraint
blocks.

\subsubsection{Massive outgoing and horizon conditions}

For the leading homogeneous scalar radial problem on Kerr, write
\[
 \Delta R''+\Delta'R'+
 \left[\frac{((r^2+a^2)\omega-am)^2}{\Delta}
 -m_\varphi^2r^2-a^2\omega^2+2am\omega-A_{\ell m}\right]R=0.
\]
The far-field wave number is $k_\infty=(\omega^2-m_\varphi^2)^{1/2}$,
chosen by causal continuation from the upper half-plane, with
$k_\infty\sim\omega$ at large complex frequency. Substituting
$R=e^{ik_\infty r}r^s$ and using
$\Delta=r^2-2Mr+a^2$ cancels the order-$r^2$ coefficient because
$k_\infty^2=\omega^2-m_\varphi^2$. The order-$r$ coefficient is
\[
 2Mk_\infty^2+2ik_\infty(s+1)+2M\omega^2=0,
\]
so the outgoing condition is
\begin{equation}
 \label{eq:massive-infinity28}
 R_{\rm out}\sim e^{ik_\infty r}
 r^{-1+iM(2\omega^2-m_\varphi^2)/k_\infty}.
\end{equation}
Since $r_*=r+2M\log r+O(1)$, it is equivalently
$R_{\rm out}\sim r^{-1+iMm_\varphi^2/k_\infty}e^{ik_\infty r_*}$.
The logarithmic phase must not be dropped. This asymptotic formula assumes
$k_\infty\ne0$; the thresholds $\omega=\pm m_\varphi$ require a separate
local construction. At the future horizon, regularity in ingoing
corotating coordinates gives
\[
 R_{\rm in}\sim e^{-i(\omega-m\Omega_H)r_*},\qquad
 \Omega_H=\frac{a}{r_+^2+a^2}.
\]
The metric radiation has its own massless outgoing condition and complete
constraint-compatible reconstruction. A scalar propagation wave number is
not a universal replacement for the gravitational Kerr frequency.

These homogeneous radiative conditions also differ from the stationary
forced background asymptotics. In the retained linear Gauss--Bonnet
branch, $\mathcal G\sim48M^2/r^6$, and for $m_\varphi>0$ the leading
particular scalar is
$\bar\varphi\sim48\lambda_3M^2/(m_\varphi^2r^6)$.
An exponentially decaying homogeneous background condition alone discards
that source tail. Massive scalar quasibound superradiant modes can also
obstruct global decay; any stability claim requires a spectral assumption,
not just a positive stationary susceptibility.

\subsubsection{Coupled poles and excitation data}

The scalar inverse must not be used near its own pole. On a two-mode
resonant subspace the leading reduced matrix has the form
\[
 A_{\rm red}(z)=
 \begin{pmatrix}d_g(z-z_g)&\epsilon b\\
                 \epsilon c&d_s(z-z_s)\end{pmatrix}.
\]
For nonzero $d_gd_s$, its two roots are
\begin{equation}
 \label{eq:massive-degenerate28}
 z_\pm=\frac{z_g+z_s}{2}
 \pm\sqrt{\frac{(z_g-z_s)^2}{4}
                +\frac{\epsilon^2bc}{d_gd_s}}.
\end{equation}
This follows by expanding its determinant. At $z_g=z_s$ the splitting is
order $\epsilon$, rather than the nondegenerate order-$\epsilon^2$ shift.
The constants can be complex; no Hermitian avoided-crossing or stability
conclusion is implied. Higher-order reduced diagonal and off-diagonal
terms need their own error bounds.

\begin{proposition}[Conditional retarded waveform and its non-uniqueness
without excitation data]
\label{prop:massive-retarded28}
Assume a fixed gauge-reduced realization of $A(\omega)$, a specified
initial/source transform $J(\omega)$, and a causal inverse on a contour
$\operatorname{Im}\omega=\gamma$ above its growth spectrum. Assume the
inverse-transform integral and the derivatives required by the equations
converge in the chosen solution spaces and define a causal, exponentially
bounded field. Consider the class of causal fields with a Fourier--Laplace
transform on this contour and the same initial/source data. Then the
waveform is uniquely fixed in that class
by
\begin{equation}
 \label{eq:massive-retarded28}
 u(t)=\frac{1}{2\pi}\int_{\mathbb R+i\gamma}
 e^{-i\omega t}A(\omega)^{-1}J(\omega)\,d\omega .
\end{equation}
The operator and its resonance frequencies alone do not determine it.
\end{proposition}
\begin{proof}
The inverse and convergent integral give $A(\omega)\widehat u=J$ and,
by the stipulated transform convergence, the field equations and initial
data. For two solutions with the same data, the difference has transform
$A(\omega)\widehat v=0$ on the contour. Invertibility gives
$\widehat v=0$ there; injectivity of the Fourier--Laplace transform on
the stated class gives $v=0$.
Changing $J$ to $qJ$ changes $u$ to $qu$ for any scalar $q$, without
changing $A$ or its poles. Consequently the frequencies do not specify
the radiation amplitude.
\end{proof}

At a simple pole $\omega_j$, its residue acting on the source is
\[
 \operatorname*{Res}_{\omega_j}A^{-1}J=
 \frac{u_j\langle\ell_j,J(\omega_j)\rangle}
 {\langle\ell_j,\partial_\omega A(\omega_j)u_j\rangle}.
\]
It follows by retaining the linear term of $A$ on its one-dimensional
kernel and cokernel. Contour deformation can also include branch-cut and
prompt contributions, especially at the massive thresholds. A finite
sum of damped modes is therefore a conditional ringdown approximation,
not automatically a complete inspiral--merger--ringdown waveform.

For several sources, $\lambda_3$ and $m_\varphi$ are frozen dimensionful
parameters. Their dimensionless combinations vary as $\epsilon\propto
M^{-2}$ and $\mu\propto M$. Detector-frame frequencies obey
$\omega_{\rm det}=\omega_{\rm src}/(1+z_{\rm cos})$, with
$M_{\rm det}=(1+z_{\rm cos})M_{\rm src}$. Fixing the same $\mu$ for
different source masses would change the physical scalar mass.

The stationary massive computations and the zero-spin odd-parity
frequencies remain valid within their recorded scope. The present
covariant identities, asymptotic conditions and conditional waveform
formula specify further necessary structure, but they are not numerical
values of the full massive nonzero-spin $C_{\ell m}$. The reference
strain comparison below uses the separately stated massless branch.

\subsection{A computed rotating massive source for metric backreaction}
\label{subsec:rotating-massive-stress31}

The first metric correction requires a conserved tensor source, rather
than a scalar profile alone. We evaluate that source on the declared
vacuum action \eqref{eq:massive-action28} at a nonzero spin and positive
scalar mass. All independent tensor components are retained. The
calculation supplies the right-hand side of the background Einstein
problem; solving that problem and then varying its corrected geometry
remain necessary for a radiative tensor response.

\subsubsection{Variation, order counting, and units}

Use dimensionless coordinates $\tilde x=(t/M,r/M,\theta,\phi)$ and let
$\tilde g_K$ denote the unit-mass Kerr metric. The physical line element
is $M^2\tilde g_{K,ab}d\tilde x^ad\tilde x^b$. Write
\[
 \bar\varphi=\frac{\lambda_3}{M^2}\psi+O(\epsilon^3M_P),
 \qquad \mu=m_\varphi M,
 \qquad \epsilon=\frac{\lambda_3}{M_PM^2}.
\]
The leading stationary scalar equation is
\begin{equation}
 \label{eq:source31-scalar}
 (\tilde\Box_K-\mu^2)\psi=-\tilde{\mathcal G}_K.
\end{equation}
On the Ricci-flat background the dimensionless retained-order stress is
\begin{align}
 \mathscr T_{ab}^{\rm scalar}
 &=\psi_a\psi_b-\frac12\tilde g_{K,ab}
       (\tilde g_K^{cd}\psi_c\psi_d+\mu^2\psi^2),\notag\\
 \mathscr T_{ab}^{\rm int}
 &=-8\tilde R_{acbd}\tilde\nabla^c\tilde\nabla^d\psi,
 \qquad \mathscr T_{ab}=\mathscr T_{ab}^{\rm scalar}
                         +\mathscr T_{ab}^{\rm int}.
 \label{eq:source31-tensor}
\end{align}
Here $\psi_a=\partial_a\psi$, and the curvature convention is the one
used in the scalar and Einstein variations. The interaction follows by
varying $\int\sqrt{-g}\lambda_3\varphi\mathcal G$: integrate the two
curvature derivatives by parts, use the divergence-free double-dual
curvature tensor, and use the vanishing four-dimensional Gauss--Bonnet
Lovelock tensor. Its remaining metric variation is
$4\sqrt{-g}P_{acbd}\nabla^c\nabla^d(\lambda_3\varphi)$; the stress
definition contributes $-2$, giving $-8P_{acbd}\nabla^c\nabla^d
(\lambda_3\varphi)$. On the leading Kerr geometry $P_{acbd}=R_{acbd}$.
The variation is taken before the Ricci-flat restriction. Terms from
any additional matched operators must be added if their coefficients
are nonzero.

In the coordinates $\tilde x$, the physical covariant stress components
scale as $(\lambda_3^2/M^4)\mathscr T_{ab}$. In a physical orthonormal
frame they instead scale as
\begin{equation}
 T_{\hat a\hat b}^{(2)}
   =\frac{\lambda_3^2}{M^6}\mathscr T_{\hat a\hat b}.
 \label{eq:source31-frame-units}
\end{equation}
This distinction is needed because angular and length coordinates do
not have identical coordinate units. For
$g=M^2(\tilde g_K+\epsilon^2k+\cdots)$, the dimensionless metric
equation is $\delta G_{\tilde g_K}[k]=\mathscr T$. Normalizing a
coefficient by $M=\lambda_3=1$ does not select a physical coupling.

\subsubsection{Derivative construction and conservation}

For the stationary field $\psi(r,\theta)$, all time and azimuthal
partial derivatives vanish, but the corresponding covariant Hessian
components generally do not. The calculation uses
\[
 H_{ab}=\partial_a\partial_b\psi-\Gamma^c{}_{ab}\psi_c,
 \qquad H^{ab}=\tilde g_K^{ac}\tilde g_K^{bd}H_{cd}.
\]
In particular, discarding $H_{t\phi}$ would discard part of the rotating
interaction source. The complete connection and its derivatives come
from the Kerr metric. They give
\[
 R^a{}_{bcd}=\partial_c\Gamma^a{}_{db}
            -\partial_d\Gamma^a{}_{cb}
            +\Gamma^a{}_{ce}\Gamma^e{}_{db}
            -\Gamma^a{}_{de}\Gamma^e{}_{cb}.
\]
The field is expanded in even Legendre modes and Chebyshev polynomials
of $y=r_+/r$. Their derivatives are differentiated polynomials, including
the chain factors $\partial_ry=-r_+/r^2$ and
$\partial_\theta\cos\theta=-\sin\theta$. Thus differentiation of an
interpolated picture is not used to define the source.

The off-shell divergence identity is
\begin{equation}
 \tilde\nabla^a\mathscr T_{ab}
  =\left[(\tilde\Box_K-\mu^2)\psi+
                                  \tilde{\mathcal G}_K\right]\psi_b.
 \label{eq:source31-noether}
\end{equation}
The scalar part has divergence
$[(\tilde\Box_K-\mu^2)\psi]\psi_b$; the interaction contributes
$\tilde{\mathcal G}_K\psi_b$. This fixes the relative sign and
normalization of the two stresses. Numerically, the covariant derivative
of the total source uses every component:
\[
 \tilde g_K^{ac}\left[\partial_c\mathscr T_{ab}
       -\Gamma^d{}_{ca}\mathscr T_{db}
       -\Gamma^d{}_{cb}\mathscr T_{ad}\right].
\]
Complex-step derivatives and an independent fourth-order central
difference are compared at additional points. The geometry is checked
against vanishing Kerr Ricci curvature and the exact signed invariant
\[
 \tilde{\mathcal G}_K
 =48\frac{r^6-15r^4a^2\cos^2\theta
                +15r^2a^4\cos^4\theta-a^6\cos^6\theta}
               {(r^2+a^2\cos^2\theta)^6}.
\]

\subsubsection{Nonzero-spin massive calculation}

Set $a/M=0.7$ and $\mu=0.2$. The scalar has a regular future-horizon
limit and the previously specified decaying forced tail at infinity.
Radial orders $64,96,128$ and even angular modes through $24$ are used;
the angular check extends to $32$. Sample radii are
$1.1r_+$, $2.5M$, $4M$ and $8M$, at angles $0.45$, $0.9$ and $\pi/2$.
The frame below is the locally nonrotating orthonormal frame, with
\[
 e_{\hat0}=\alpha^{-1}(\partial_t+\omega_{\rm fd}\partial_\phi),
 \quad \alpha=(-\tilde g_K^{tt})^{-1/2},
 \quad \omega_{\rm fd}=-\tilde g_{K,t\phi}/\tilde g_{K,\phi\phi}.
\]
The spatial frame vectors divide $\partial_r$, $\partial_\theta$ and
$\partial_\phi$ by the square roots of the corresponding spatial metric
entries. The displayed tensor components are dimensionless coefficients
in this frame.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$r/M$ & $\theta$ & $\psi$ & $\mathscr T_{\hat0\hat0}$ & $\mathscr T_{\hat0\hat3}$ & $\mathscr T_{\hat1\hat2}$ \\
\midrule
2.5 & 0.9 & 0.5955384 & 0.1234556 & -0.07704576 & 0.03140588 \\
2.5 & 1.570796 & 0.6950839 & 0.3001128 & -0.04037307 & 6.26593e-18 \\
4 & 0.9 & 0.2356777 & 0.01842325 & -0.002714267 & 0.0004753759 \\
4 & 1.570796 & 0.2515114 & 0.0244344 & -0.003023381 & 7.162271e-20 \\
8 & 0.9 & 0.04262178 & 0.0003129328 & -1.747316e-05 & -7.20539e-07 \\
8 & 1.570796 & 0.04368698 & 0.0003365803 & -2.222686e-05 & -9.721435e-23 \\
\bottomrule
\end{tabular}
\end{center}

The maximum sampled scalar-equation residual is
$1.46\times10^{-12}$. The off-shell Noether identity has maximum
relative discrepancy $7.19\times10^{-14}$, normalized by the sum of
the magnitudes of the separate scalar and interaction divergences and
the off-shell residual term. The maximum sampled change in a frame
stress component from radial order $96$ to $128$ is
$1.96\times10^{-10}$; the change from angular order $24$ to $32$ is
$3.24\times10^{-13}$. These are sampled refinement differences and
consistency residuals, rather than rigorous continuum error bounds.
Complex-step and fourth-order finite differences agree to relative
discrepancy $1.12\times10^{-10}$ at the extra comparison points.

At zero spin and zero scalar mass the field reduces to
$2/r+2/r^2+8/(3r^3)$. Three interaction stress components agree with
the independently derived exact Schwarzschild expressions to maximum
absolute discrepancy $2.96\times10^{-13}$. This supplies a check of
the rotating tensor implementation beyond its scalar boundary equation.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{rotating_massive_stress31.pdf}
 \caption{Retained-order effective source on the declared massive rotating
 branch, with $a/M=0.7$ and $m_\varphi M=0.2$. The energy density and
 azimuthal source component are evaluated in the locally nonrotating
 orthonormal frame. Amplitudes are coefficients normalized by
 $\lambda_3^2/M^6$; the curves are conditional field calculations.}
 \label{fig:source31}
\end{figure}

Figure~\ref{fig:source31} and the table retain both the rotating
azimuthal component and the off-equatorial radial--polar component.
The latter vanishes on the equatorial symmetry plane, which is also
recovered numerically.

\subsubsection{Energy conditions and the next tensor equation}

The effective interaction source need not satisfy positive local energy
conditions. Among the twelve sampled points the smallest source-frame
energy density is $-0.300529$. For null frame vectors along the radial,
polar and two azimuthal directions, the smallest sampled contraction
$\mathscr T_{ab}k^ak^b$ is $-1.34443$. These values are much larger in
magnitude than the reported refinement differences. Their sign is a
property of the declared nonminimally coupled effective source, not of a
probability density. Positivity of a stochastic mobility or invariant law
therefore supplies no positivity theorem for this metric source.

For a null direction, the metric equation connects this sign to a
geometric effect. Suppose that a smooth order-reduced metric solution
with the computed source exists on a compact exterior region where the
weak-coupling expansion is valid. Let $q$ be a null vector of that
solution, with leading orthonormal normalization $q^{\hat0}=1$.
The trace term of the Einstein tensor drops out of a null contraction.
Since the background Kerr Ricci tensor vanishes, corrections to $q$
first contribute at fourth order. Consequently,
\begin{equation}
 R_{ab}q^aq^b
   =\frac{\epsilon^2}{M^2}
       \mathscr T_{\hat a\hat b}q_0^{\hat a}q_0^{\hat b}
       +O(\epsilon^4/M^2),
 \label{eq:source31-null-curvature}
\end{equation}
where $q_0$ is the leading background-frame direction. The even
remainder order uses the declared linear coupling and quadratic scalar
potential; it need not hold after adding other interactions.

For an affinely parametrized, hypersurface-orthogonal null geodesic
congruence in four dimensions, the Raychaudhuri identity reads
\[
 \frac{d\Theta_{\rm null}}{dv}
   =-\frac12\Theta_{\rm null}^2
     -\sigma_{ab}\sigma^{ab}-R_{ab}q^aq^b.
\]
Here $v$ is an affine parameter, $\Theta_{\rm null}$ is the expansion,
and $\sigma_{ab}$ is the shear on the two-dimensional screen.
This geometric identity does not impose an energy condition. At
$r/M=1.8855571271$, $\theta=0.9$, and
$q_0^{\hat a}=(1,0,0,1)$, the computed source has
\[
 \mathscr T_{\hat a\hat b}q_0^{\hat a}q_0^{\hat b}
       =-1.34442836.
\]
At that exterior point, the Ricci contribution to the expansion equation is
\[
 -R_{ab}q^aq^b
   =+1.34442836\,\epsilon^2/M^2+O(\epsilon^4/M^2).
\]
It is a local defocusing contribution relative to the vacuum
Kerr Ricci term. The expansion and shear terms remain, so the sign of
the full expansion derivative is not determined by this contribution.

An Einstein-branch conclusion that requires nonnegative null Ricci
curvature cannot be transferred to this branch at this point. This is
a difference between the hypotheses of the two physical models, not a
failure of the Raychaudhuri identity or a refutation of a theorem under
its own hypotheses. Failure of a focusing hypothesis also does not
prove geodesic completeness, a regular core, or a stable collapse
endpoint. Those conclusions require the corrected metric and global
dynamics. Nonminimal scalar--curvature gravity already permits such
effective energy-condition violations; the sign alone is therefore
not a distinctive prediction of the stochastic mother model. A
distinctive prediction would require a mother-model restriction on
the coupling, source profile, or a shared observable relation.

The computed source is conserved to the stated residual because the
scalar equation and the interaction variation are matched. It can now
be supplied to the gauge-fixed rotating background Einstein problem
with fixed asymptotic mass, angular momentum and regular horizon data.
The stationary metric approximations below use this source to compute
finite-resolution candidates for $k$. Their reported constraint defects
do not yet establish a controlled continuum background. Neither the source
alone nor those finite approximations determine the complete radiative
tensor--scalar operator, the coefficients $C_{\ell m}$, or a detector
waveform. Global stability and interior regularity require additional
dynamical estimates.

\subsection{A curvature-forced massive tail and one shared source family}
\label{subsec:forced-tail33}

A massive free field and a massive field driven throughout space have
different asymptotic conditions. The distinction matters here because the
Kerr curvature source is small at large radius but does not vanish there.
We derive the forced tail before evaluating fields at different source
masses. Throughout this subsection $r$ is radius in units of the source
geometric mass $\mathcal M=G_NM$, the local symbol $a=\chi=J/(G_NM^2)$
denotes dimensionless spin, and $u=\cos\theta$. In this subsection only,
$M$ inside the normalized field amplitudes and mass ratios denotes
$\mathcal M$; $M_P$ continues to denote the reduced Planck mass.

\subsubsection{Equation and coefficient calculation}

For the action containing $\lambda_3\varphi\mathcal G$, set
$\varphi=(\lambda_3/M^2)\psi$ at leading order and
$\mu=m_\varphi M>0$. The stationary axisymmetric equation on the
unit-mass Kerr exterior is
\begin{align}
 \mathcal A\psi&=-\Sigma\mathcal G,\qquad
 \mathcal A=\partial_r(\Delta\partial_r)
       +\partial_u((1-u^2)\partial_u)-\mu^2\Sigma,
       \label{eq:tail33-equation}\\
 \Sigma&=r^2+a^2u^2,\quad \Delta=r^2-2r+a^2,\notag\\
 \mathcal G&=48\frac{r^6-15r^4a^2u^2+15r^2a^4u^4-a^6u^6}
                         {(r^2+a^2u^2)^6}.\notag
\end{align}
These are dimensionless curvature components. For a smooth angular
coefficient $c(u)$, direct differentiation gives
\begin{align}
 \mathcal A(c r^{-n})
 ={}&-\mu^2c r^{2-n}
 +\left[n(n-1)c+\partial_u((1-u^2)c')-\mu^2a^2u^2c\right]r^{-n}
 \notag\\[-2pt]
 &-2n^2c r^{-n-1}+a^2n(n+1)c r^{-n-2}.
 \label{eq:tail33-monomial}
\end{align}
The source has the expansion
$\Sigma\mathcal G=48r^{-4}-960a^2u^2r^{-6}+O(r^{-8})$,
uniformly in $u\in[-1,1]$. Write
$\psi_{\rm app}=c_6r^{-6}+c_7r^{-7}+c_8r^{-8}+c_9r^{-9}$.
Successive coefficients of
$\mathcal A\psi_{\rm app}+\Sigma\mathcal G$ are
\begin{align*}
 r^{-4}:&\quad 48-\mu^2c_6,\\
 r^{-5}:&\quad-\mu^2c_7,\\
 r^{-6}:&\quad30c_6-\mu^2a^2u^2c_6-\mu^2c_8-960a^2u^2,\\
 r^{-7}:&\quad-72c_6-\mu^2c_9.
\end{align*}
Here the last two lines already use the constant $c_6$ and $c_7=0$
determined by the first two. Setting them to zero yields
\begin{equation}
 \psi_{\rm app}
 =\frac{48}{\mu^2r^6}
 +\frac{1440/\mu^4-1008a^2u^2/\mu^2}{r^8}
 -\frac{3456}{\mu^4r^9}.
 \label{eq:tail33-expansion}
\end{equation}
Coefficient cancellation alone is a formal calculation. The next
statement controls the remainder of an actual decaying solution.

\begin{proposition}[A uniform far-field remainder at fixed positive mass]
\label{prop:tail33-remainder}
Let $|a|<1$, $\mu>0$, and let $\psi$ be a real, stationary,
axisymmetric $C^2$ solution of \eqref{eq:tail33-equation} outside
$r=R>1+\sqrt{1-a^2}$. Assume smoothness on the rotation axis and
uniform decay $\sup_u|\psi(r,u)|\to0$ as $r\to\infty$.
Increase $R$, if necessary, until
\[
 \frac{90}{R^2}+\frac{110a^2}{R^4}\leq\frac{\mu^2}{2}.
\]
There is a finite constant $K$ such that
$|\mathcal A\psi_{\rm app}+\Sigma\mathcal G|\leq K r^{-8}$
for $r\geq R$. Define
\[
 B=\max\left\{\frac{2K}{\mu^2},\;
 R^{10}\sup_{u\in[-1,1]}|\psi(R,u)-\psi_{\rm app}(R,u)|\right\}.
\]
Then $|\psi-\psi_{\rm app}|\leq B r^{-10}$ throughout $r\geq R$.
\end{proposition}
\begin{proof}
The source is a rational smooth function of $1/r$ and $u$ near
$1/r=0$, uniformly on the compact angular sphere. The four coefficient
identities just proved therefore make
$K=\sup_{r\geq R,u}r^8|\mathcal A\psi_{\rm app}+\Sigma\mathcal G|$
finite. Put $w=\psi-\psi_{\rm app}$ and $q=r^{-10}$. Formula
\eqref{eq:tail33-monomial} gives
\[
 \mathcal A q=-\mu^2r^{-8}
 +(90-\mu^2a^2u^2)r^{-10}-200r^{-11}+110a^2r^{-12}
 \leq-\tfrac12\mu^2r^{-8}.
\]
Since $|\mathcal Aw|\leq K r^{-8}$, both
$v_\pm=Bq\pm w$ satisfy $\mathcal Av_\pm\leq0$ and are
nonnegative on $r=R$. They tend uniformly to zero at infinity.
If either function took a negative value, it would attain a negative
minimum in a finite exterior annulus. At that minimum the radial and
spherical second-order parts are nonnegative, while
$-\mu^2\Sigma v_\pm>0$. This contradicts
$\mathcal Av_\pm\leq0$. Smoothness on the sphere treats the apparent
coordinate endpoints $u=\pm1$ as ordinary angular points, not additional
physical boundaries. Thus $v_\pm\geq0$, proving the estimate.
\end{proof}

The constant depends on $R$, $\mu$, $a$ and the solution at $R$.
This theorem neither constructs the global horizon solution nor supplies
a computable numerical value of $B$ without those data. It establishes
the displayed asymptotic order for any solution satisfying its hypotheses.
The coefficients are singular as $\mu\downarrow0$; consequently this is
not a uniform massless expansion. A decaying homogeneous contribution
may still be present, but cannot replace the nonzero algebraic particular
solution. The statement concerns this retained curvature source; it
does not apply to an exterior region in which the source has actually
been set to zero.

\subsubsection{Physical normalization and computed examples}

We hold the dimensionful inputs
$m_\varphi M_{\rm ref}=0.2$ and
$\lambda_3/(M_PM_{\rm ref}^2)=0.01$ fixed and take $a=0.7$.
These are declared example parameters. For $M/M_{\rm ref}=1,1.5,2$,
the respective dimensionless masses are $0.2,0.3,0.4$, while the
couplings are $0.01,0.004444\ldots,0.0025$. Each scalar boundary problem
is solved with the same action and horizon regularity condition.
The dimensionless source contains both the scalar stress and the
curvature interaction:
\[
 \mathscr T_{ab}=\psi_a\psi_b
 -\tfrac12 g_{ab}\bigl((\nabla\psi)^2+\mu^2\psi^2\bigr)
 -8R_{acbd}\nabla^c\nabla^d\psi.
\]
Physical orthonormal-frame components obey
\[
 \frac{\varphi}{M_P}=\epsilon\psi,\qquad
 \frac{T_{\hat a\hat b}M_{\rm ref}^2}{M_P^2}
 =\epsilon^2\left(\frac{M_{\rm ref}}{M}\right)^2
                 \mathscr T_{\hat a\hat b}.
\]
Thus dimensional normalization is applied after solving the
dimensionless equation for the appropriate $\mu$.

\begin{table}[htbp]\centering
\caption{One declared dimensionful parameter pair across source masses, at $r/M=4$, $\theta=0.9$, and spin $0.7$. These are computed fields.}
\begin{tabular}{rrrrr}\toprule
$M/M_{\rm ref}$ & $\mu$ & $\epsilon$ & $\varphi/M_P$ & $T_{\hat0\hat0}M_{\rm ref}^2/M_P^2$\\\midrule
1.0 & 0.20 & 0.01000 & 0.00235678 & 1.84233e-06\\
1.5 & 0.30 & 0.00444 & 0.000678679 & 1.3072e-07\\
2.0 & 0.40 & 0.00250 & 0.000251892 & 1.83824e-08\\
\bottomrule\end{tabular}
\label{tab:shared-sources33}\end{table}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{shared_sources33.pdf}
 \caption{Stationary scalar and stress responses at $r/M=4$ and
 $\theta=0.9$ with one declared physical parameter pair. Lines connect
 the three computed source masses; they do not represent a statistical
 fit. The azimuthal component is $T_{\hat0\hat\phi}$ in a locally
 nonrotating orthonormal frame.}
 \label{fig:shared-sources33}
\end{figure}

The scalar calculation uses even Legendre modes through degree $24$
and $160$ angular quadrature nodes. Increasing radial order from $96$
to $128$ changes the sampled dimensionless scalar, energy and azimuthal
stress by at most $9.90\times10^{-12}$ in the first case and by less
in the other two cases. This is a refinement comparison at the stated
points; it is not a global continuum error bound. The table evaluates
one family of stationary fields without independent per-source
adjustment. It supplies neither a tensor waveform nor empirical
selection of the common parameters. Those require the corrected
background, the coupled perturbation problem and the observation map.

\subsection{A stationary metric approximation with independent constraints}
\label{subsec:stationary-metric33}

The conserved source determines an inhomogeneous linearized Einstein
problem. We now give a circular stationary realization and finite-resolution
solutions, including the Einstein equations not used in the solve. This
calculation concerns the first stationary background correction. A radiative
tensor--scalar response requires a subsequent variation about that background.

\subsubsection{Coordinates and regular unknowns}

Set the background mass to one, $d=\sqrt{1-a^2}$ and $h=d/2$.
Introduce a quasi-isotropic radius $q$, a logarithmic radius $s$ and a
compact coordinate $y$ by
\[
 q=h e^s=h\frac{1+y}{1-y},\qquad
 r=1+q+\frac{d^2}{4q}
   =1+d\frac{1+y^2}{1-y^2},\qquad 0\leq y<1.
\]
The outer horizon is $y=0$. The circular metric is written
\begin{equation}
 ds_g^2=-e^{2U}dt^2+e^{2B}(ds^2+d\theta^2)
                    +e^{2V}(d\phi-Wdt)^2.
 \label{eq:metric33-ansatz}
\end{equation}
The subscript on $ds_g^2$ distinguishes the line element from the
coordinate differential $ds$. With
$A=(r^2+a^2)^2-a^2\Delta\sin^2\theta$, the Kerr fields are
\begin{align*}
 U_K&=\tfrac12\log(\Sigma\Delta/A),&
 B_K&=\tfrac12\log\Sigma,\\
 V_K&=\tfrac12\log(A\sin^2\theta/\Sigma),& W_K&=2ar/A.
\end{align*}
Let $\zeta=\lambda_3^2/(M_P^2M^4)$ and use four smooth perturbations
\begin{align*}
 U&=U_K+\zeta u,& B&=B_K+\zeta b,\\
 V&=V_K+\zeta(b+\sin^2\theta\,c),&
 W&=W_K+\zeta(1-y)^3v.
\end{align*}
Here $u$ denotes a metric perturbation, not the cosine coordinate of
the preceding scalar subsection. The factor $\sin^2\theta$ enforces
elementary flatness on the axis. The shift factor removes its leading
inverse-cubic decay. These are coordinate and asymptotic choices,
not additional terms in the physical action.

\subsubsection{Four equations and two remaining constraints}

In this paragraph gradients and $\Delta_2=\partial_s^2+\partial_\theta^2$
are taken in the flat $(s,\theta)$ coordinate plane. Set
$F=e^{2(V-U)}$ and $Q=F|\nabla W|^2/2$. The six Ricci combinations
needed for a circular source are
\begin{align}
 E_0&=\Delta_2U+\nabla U\cdot\nabla(U+V)-Q,\notag\\
 E_1&=\tfrac12e^{V-U}
      [\Delta_2W+(3\nabla V-\nabla U)\cdot\nabla W],\notag\\
 E_2&=-\Delta_2V-\nabla V\cdot\nabla(U+V)-Q,\notag\\
 E_3&=-2\Delta_2B-\Delta_2U-\Delta_2V
                          -|\nabla U|^2-|\nabla V|^2+Q,\notag\\
 E_4&=-U_{s\theta}-V_{s\theta}
 +B_\theta(U_s+V_s)+B_s(U_\theta+V_\theta)
 -U_sU_\theta-V_sV_\theta+\tfrac12FW_sW_\theta,\notag\\
 E_5&=-U_{ss}-V_{ss}+U_{\theta\theta}+V_{\theta\theta}
 +2[B_s(U_s+V_s)-B_\theta(U_\theta+V_\theta)]\notag\\
 &\hspace{8mm}-U_s^2-V_s^2+U_\theta^2+V_\theta^2
                                  +\tfrac12F(W_s^2-W_\theta^2).
 \label{eq:metric33-reduced}
\end{align}
They equal $e^{2B}$ times
$(R_{\hat0\hat0},R_{\hat0\hat\phi},R_{\hat\phi\hat\phi},
R_{\hat s\hat s}+R_{\hat\theta\hat\theta},
R_{\hat s\hat\theta},R_{\hat s\hat s}-R_{\hat\theta\hat\theta})$
in the locally nonrotating frame. One obtains them by inserting
\eqref{eq:metric33-ansatz} into
\[
 \Gamma^a{}_{bc}=\tfrac12g^{ad}(g_{db,c}+g_{dc,b}-g_{bc,d}),\qquad
 R_{bd}=\partial_a\Gamma^a{}_{db}-\partial_d\Gamma^a{}_{ab}
       +\Gamma^a{}_{ae}\Gamma^e{}_{db}
       -\Gamma^a{}_{de}\Gamma^e{}_{ab},
\]
using independence of $t,\phi$, and then combining components in the
frame. This also provides a separate direct differentiation of the
linear operator. All six background combinations vanish on Kerr.

The source is trace-reversed before using these Ricci equations:
$\mathscr S_{\hat a\hat b}=\mathscr T_{\hat a\hat b}
-\eta_{\hat a\hat b}\mathscr T^{\hat c}{}_{\hat c}/2$.
Differentiating \eqref{eq:metric33-reduced} with respect to $\zeta$
at zero gives a linear operator on $(u,b,c,v)$ with the right-hand side
$\Sigma$ times the corresponding six combinations of $\mathscr S$.
The extra variation of $e^{2B}$ vanishes because the background Ricci
tensor is zero. We solve $E_0$ through $E_3$ and evaluate $E_4,E_5$
separately; a small residual in the four solved combinations alone
does not check the full Einstein equation.

\subsubsection{Boundary data and physical charge normalization}

Evenness at the horizon gives $u_y=b_y=c_y=0$ at $y=0$.
We set $v(0,\theta)=0$, fixing the horizon angular velocity in this
intermediate representative. The angular expansion uses even Legendre
polynomials, giving equatorial symmetry and regular scalar functions
on the axis. At infinity $u=b=c=0$. To specify the shift condition,
expand the asymptotically flat circular metric in $1/q$:
\[
 W-W_K=\frac{2\delta J}{q^3}
             -\frac{6(\delta J+a\delta M)}{q^4}+O(q^{-5}).
\]
Since $q=d/(1-y)-d/2$, comparison with $(1-y)^3v$ yields
\begin{equation}
 \delta M=d\,u_y(1),\qquad
 \delta J=\tfrac12d^3v(1),\qquad
 v_y(1)=(-\tfrac32+3/d)v(1)+6a\,u_y(1)/d^3.
 \label{eq:metric33-charges}
\end{equation}
The last identity applies to the angular monopole. Higher angular
components of $v$ vanish at $y=1$ and carry higher multipoles, not an
angle-dependent ADM angular momentum. Applying the monopole condition
to every angular component would obscure this asymptotic distinction.
The spatial mass coefficient $-d\,b_y(1)$ is measured separately and
compared with the time-component mass. Constancy of $(u-b)$ on the
horizon is also measured; it is required for a uniform surface gravity.

The raw solution generally changes ADM mass and angular momentum.
For a differentiable geometric observable $Q$, comparison at fixed
physical charges is made by
\begin{equation}
 \delta Q\big|_{M,J}=\delta Q_{\rm raw}
 -\delta M\left.\frac{\partial Q_K}{\partial M}\right|_J
 -\delta J\left.\frac{\partial Q_K}{\partial J}\right|_M.
 \label{eq:metric33-fixed-charge}
\end{equation}
These derivatives remove tangents along the Kerr family. They must not
be replaced by separate fitted amplitudes. Circular-orbit comparisons
also fix the equatorial circumference $2\pi\sqrt{g_{\phi\phi}}$;
using the same coordinate radius alone would retain a radial-gauge shift.

\subsubsection{Finite-resolution results and their range}

Each unknown is expanded in Chebyshev polynomials of $2y-1$ and even
Legendre polynomials of $\cos\theta$. Radial degree $N_r$ and
$N_\theta$ angular modes give $4(N_r+1)N_\theta$ coefficients.
The radial nodes include both endpoints; angular nodes are the positive
half of the $2N_\theta$-point Gauss rule. Row and column scaling precede
the linear solve, followed by compensated-residual iterative refinement.
The scalar source uses radial order $128$ and angular degree $24$.

The reduced operator and an independent differentiation of the full
connection and Ricci tensor agree, at $\theta=0.9$ and
$y=0.05,0.2,0.5,0.85$, to maximum absolute differences
$6.11\times10^{-11}$, $1.71\times10^{-13}$,
$1.39\times10^{-15}$ and $7.44\times10^{-15}$, respectively.
This comparison checks the algebraic reduction at those points; it
does not prove a continuum stability bound.

\begin{table}[htbp]\centering
\caption{Finite-resolution metric defects at $\mu=0.2$. The two off-grid columns are the maximum absolute defects of the four solved equations and the two remaining Einstein constraints, respectively, on 45 declared points.}
\begin{tabular}{rrrrrr}\toprule
$a$ & $N_r$ & $N_\theta$ & Collocation & Equations & Constraints\\\midrule
0.0 & 32 & 2 & $7.11\times10^{-14}$ & $2.58\times10^{-6}$ & $2.32\times10^{-6}$\\
0.0 & 48 & 2 & $1.23\times10^{-13}$ & $9.47\times10^{-8}$ & $6.47\times10^{-8}$\\
0.7 & 48 & 10 & $3.36\times10^{-8}$ & $1.18\times10^{-3}$ & $1.16\times10^{-3}$\\
0.7 & 48 & 12 & $5.82\times10^{-9}$ & $2.82\times10^{-3}$ & $2.82\times10^{-3}$\\
0.7 & 56 & 12 & $8.35\times10^{-9}$ & $7.32\times10^{-4}$ & $7.31\times10^{-4}$\\
0.7 & 48 & 14 & $2.70\times10^{-8}$ & $4.07\times10^{-3}$ & $4.07\times10^{-3}$\\
\bottomrule\end{tabular}
\label{tab:metric33-defects}\end{table}

The independent residual points are the Cartesian product of
$y\in\{0.04,0.08,0.12,0.24,0.4,0.6,0.8,0.92,0.97\}$ and
$\theta\in\{0.15,0.45,0.9,1.3,\pi/2\}$.
All defects in Table~\ref{tab:metric33-defects} are dimensionless and
use the displayed $\Sigma$-weighted equations. They are point samples,
not suprema over the entire exterior. Angular and radial refinement
are kept separate; neither the axis nor the horizon is treated as an
ordinary interior collocation point.

\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{metric33_defects.pdf}
 \caption{Sampled Einstein-constraint defects of stationary metric
 approximations. The zero-spin and rotating sequences have distinct
 conditioning. Lines connect computations at fixed angular order.}
 \label{fig:metric33-defects}
\end{figure}

An independent zero-spin boundary-value integration supplies a stronger
limit comparison. At $\mu=0.2$, $N_r=48$ and $N_\theta=2$, the area
coefficient differs from that calculation by $2.74\times10^{-6}$ and
the surface-gravity coefficient by $6.85\times10^{-9}$. At fixed
circumferential radii $6,8,10$, differences in the fractional orbital
frequency coefficient are below $1.58\times10^{-8}$. These are
coefficient differences before multiplication by $\zeta$. In the
static reference, if $m_2$ and $\delta_2$ are the mass and lapse
corrections in areal coordinates, the comparison uses
\[
 \delta A_H=32\pi m_2(2),\qquad
 \delta\kappa_H=\frac{\delta_2(2)-m_2(2)}4-\frac{m_2'(2)}2.
\]
They follow by expanding the horizon root and
$\kappa_H=e^{\delta(r_H)}\partial_r[1-2m(r)/r]_{r_H}/2$.

For $a=0.7$, $\mu=0.2$, $N_r=56$, $N_\theta=12$, the remaining
sampled constraint defect is $7.31\times10^{-4}$, whereas the
collocation residual is below $8.4\times10^{-9}$. At radial order $48$,
increasing angular modes from $10$ to $12$ and $14$ does not decrease
the sampled constraint defect; it rises from $1.16\times10^{-3}$ to
$2.82\times10^{-3}$ and $4.07\times10^{-3}$. Thus a monotone joint
convergence claim is not supported by this sequence. The distinction
between these defects and the matrix residual is material. Although
selected geometric coefficients stabilize under
refinement, no uniform exterior error bound or controlled tensor
resonance error follows from these figures. The finite approximations
and zero-spin comparison are therefore intermediate background results.
They do not yet supply the full massive rotating wave operator,
$C_{\ell m}$, a radiative accretion response, or an observed deviation
from general relativity.

\subsection{Massive zero-spin backreaction and a local radiative flux}
\label{subsec:disk21-massive}

An accretion response can be computed after specifying a material and
radiative model. Here that model is a steady, geometrically thin,
radiatively efficient test disc with zero torque at its innermost stable
circular orbit. Disc self-gravity, radial pressure support, advection,
returning radiation and photon capture are neglected. The result is a
local emitted surface flux, not a detector spectrum. The conservation
construction follows Page and Thorne \cite{PageThorne1974}.

Retain the massive scalar of the matched exterior branch and first set
the spin to zero. In units $\mathcal M=1$, write $f=1-2/x$ and
$\mu=m_\varphi\mathcal M$. Its leading normalized profile satisfies
\[
 [x(x-2)\psi']'-\mu^2x^2\psi=-48/x^4.
\]
The horizon-regular decaying solution is used, including its algebraic
curvature-forced tail. The scalar stress now includes
$-g_{ab}\mu^2\psi^2/2$. The interaction stress is the Ricci-flat leading
term $-8R_{acbd}\nabla^c\nabla^d\psi$ in normalized variables.
Direct contraction with the Schwarzschild curvature gives
\begin{align}
 m_2'&=\frac{x^2}{4}(\mu^2\psi^2+f\psi'^2)
          +\frac{8f}{x}\psi''-\frac{8(x-3)}{x^3}\psi',\\
 d_2'&=\frac{x}{2}\psi'^2+\frac8{x^2}\psi'',
 \qquad m_2(\infty)=d_2(\infty)=0.
 \label{eq:disk21-backreaction}
\end{align}
The derivative notation for $d_2$ denotes the lapse correction, not a
second derivative. The radial divergence of the sum of the scalar and
interaction stresses vanishes exactly after substitution of the scalar
equation. Thus these equations retain their common conservation law.

Define $a_2=2fd_2-2m_2/x$ and $b_2=-2m_2/x$. For a minimally coupled
test disc in the Jordan metric, retain the two independent first
variations in $\zeta$ and $\beta$ already defined in the static branch:
\begin{align*}
 A_J&=f+\zeta a_2+2\beta\psi f,
 &C_J&=x^2(1+2\beta\psi),\\
 (g_{xx})_J&=\frac{1+2\beta\psi}{f+\zeta b_2}.
\end{align*}
Only derivatives at $(\zeta,\beta)=(0,0)$ are used. Products and higher
powers of these perturbations are outside this linear response. Circular
geodesics of this physical metric have
\[
 \Omega^2=\frac{A_J'}{C_J'},\qquad
 E=\frac{A_J}{\sqrt{A_J-C_J\Omega^2}},\qquad
 L=\frac{C_J\Omega}{\sqrt{A_J-C_J\Omega^2}}.
\]
Their inner stable orbit $x_{\rm in}$ satisfies $(L^2)'=0$. Let
$H=E-\Omega L$ and
$\mathcal W=\sqrt{A_J(g_{xx})_JC_J}$. This is the positive volume factor
for the $t,x,\phi$ metric block, with the vertical direction represented
by proper height. It equals $x$ in the unperturbed Schwarzschild metric.

To derive the emitted flux, let $\mathcal G$ be the outward angular
momentum torque and let $\mathcal F$ be the emitted flux per proper area
from one disc face. With constant accretion rate $\dot M$, vertically
integrated energy and angular momentum balance give
\begin{align*}
 (\dot M E-\Omega\mathcal G)'&=4\pi\mathcal W\mathcal F E,\\
 (\dot M L-\mathcal G)'&=4\pi\mathcal W\mathcal F L.
\end{align*}
Subtract $\Omega$ times the second equation from the first and use
$E'=\Omega L'$ for circular geodesics. This gives
$-\Omega'\mathcal G=4\pi\mathcal W\mathcal F H$.
Since $H'=-\Omega'L$, the angular momentum equation then becomes
$(H\mathcal G)'=\dot M H L'$. Zero inner torque fixes the integration
constant and yields
\begin{equation}\label{eq:disk21-flux}
 \mathcal F(x)=-\frac{\dot M\Omega'(x)}{4\pi\mathcal W(x)H(x)^2}
       \int_{x_{\rm in}}^x H(s)L'(s)\,ds.
\end{equation}
This construction supplies a radiative model beyond an ISCO binding
energy alone. It remains subject to the thin-disc and test-matter
assumptions stated above.

At a fixed coordinate $x>x_{\rm in}$ define local response coefficients
\[
 D_\zeta(x,\mu)=\left.\partial_\zeta\log\mathcal F\right|_0,
 \qquad D_\beta(x,\mu)=\left.\partial_\beta\log\mathcal F\right|_0.
\]
They compare the flux at fixed Einstein-frame areal coordinate. The
corresponding comparison at fixed physical circumferential radius is
derived below. At $\dot M=1$,
$\mathcal F_0(10)=1.35687546\times10^{-5}$ in the dimensionless units of
the calculation. The computed derivatives are
\begin{center}
\begin{tabular}{rrrrr}
\hline
$\mu$ & $D_\zeta(8)$ & $D_\zeta(10)$ & $D_\beta(8)$ & $D_\beta(10)$\\
\hline
0.1 & 1.910497 & 0.844147 & -2.913367 & -1.753365\\
0.3 & 0.945316 & 0.404012 & 2.227782 & 1.432481\\
1.0 & 0.075930 & 0.029059 & 0.473213 & 0.211437\\
\hline
\end{tabular}
\end{center}

The Jordan circumferential radius is
$R=\sqrt{C_J}=x[1+\beta\psi(x)]+O(\beta^2,\beta\zeta,\zeta^2)$.
At fixed $R$, implicit differentiation gives
$\partial_\beta x|_{R,0}=-R\psi(R)$. The chain rule therefore yields
\begin{equation}\label{eq:disk21-physical-radius}
 D_\beta^{(R)}(R,\mu)=D_\beta(R,\mu)
       -R\psi(R)\frac{d\log\mathcal F_0(R)}{dR},
 \qquad D_\zeta^{(R)}=D_\zeta.
\end{equation}
The second identity holds because $C_J$ has no term linear in $\zeta$.
The asymptotic mass, accretion rate and scalar mass are held fixed.
For the massive profiles considered here the scalar's forced tail is
$O(x^{-6})$, so the conformal factor does not change the asymptotic
$1/x$ mass coefficient at this order. At $R=10$ the resulting values of
$D_\beta^{(R)}$ are $-1.726845$, $1.435493$ and $0.211460$ for
$\mu=0.1,0.3,1$, respectively.

An independent check solves $C_J(x_\pm,\pm h)=R^2$ and differences
$\mathcal F(x_+,h)$ and $\mathcal F(x_-,-h)$ directly. At
$R=8,10,20$ and $h=2\times10^{-5},10^{-5}$, the discrepancy from
\eqref{eq:disk21-physical-radius} is below $5.7\times10^{-10}$;
halving $h$ changes these responses by less than $1.2\times10^{-10}$.
These are numerical consistency checks of the radius transformation,
not error bounds for the metric truncation or the thin-disc model.
The local proper-area flux still requires photon propagation and an
instrument model before comparison with a measured spectrum.

The massive scalar boundary problem has a maximum collocation residual
below $10^{-10}$ in the solver's normalized convention. An independent
angular Einstein equation has a maximum absolute residual below
$9.3\times10^{-7}$ on $3\leq x\leq40$. Doubling the outer radius,
increasing the radial integration grid and halving the parameter
difference step change the tabulated flux and ISCO derivatives by less
than $7.6\times10^{-7}$ in absolute value. The two disc conservation
equations were also checked by finite differences of their currents.
These numerical checks are not interval certificates. The massless
benchmark reproduces the previously derived ISCO derivative
$-16297/4860$ and relative binding-efficiency derivative
$0.420800563657$.

If the common-weight relation is imposed, $\beta$ and $\zeta$ must not be
fitted independently. For fixed nonzero $\bar\alpha_3$ it gives
\[
 \frac{\beta}{\zeta}=-\frac{M_{\rm P}^2\mathcal M^2}{2\bar\alpha_3},
 \qquad
 \frac{\delta\mathcal F}{\mathcal F_0}
 =\zeta\left(D_\zeta-
       \frac{M_{\rm P}^2\mathcal M^2}{2\bar\alpha_3}D_\beta\right)
       +o(\zeta)
\]
along a branch where both parameters are of the same small order and
the other matching inputs are fixed. If their physical orders differ,
the additional terms described in the static-branch discussion remain
necessary. The coefficient is a conditional zero-spin local response;
rotation, magnetic transport, ray propagation and detector transfer are
not inferred from it.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{massive_disk21.pdf}
\caption{Local surface-flux responses in the declared massive zero-spin
thin-disc branch. Curvature backreaction and the conformal matter
contribution are displayed separately before imposing their physical
matching relation. The inputs are prescribed and have not been calibrated
to an observed accretion flow.}
\label{fig:disk21-flux}
\end{figure}

\subsection{One nonzero parameter vector across different source masses}
\label{subsec:frozen24}

Dimensionless couplings change when the source mass changes even when the
physical theory is unchanged. To distinguish this required scaling from
recalibration, keep the common-weight matching relations
\begin{equation}
 m_\varphi^2=q_\sigma+\frac{6A_\varphi}{\ell^2},\quad
 K_{\rm curv}=\frac{\lambda_3^2}{M_{\rm P}^2}
        =\frac{A_\varphi\ell^4}{32},\quad
 a_m=\frac\gamma2,\quad
 \gamma^2=\frac{2A_\varphi}{M_{\rm P}^2}.
 \label{eq:frozen24-registry}
\end{equation}
These identities use the declared constant-vacuum, torsionless,
order-reduced Ricci-flat matching branch. They do not suppress additional
threshold operators in a more general effective theory. With
$\bar\alpha_3=-M_{\rm P}^2\ell^2/8$ and
$\lambda_3=-\bar\alpha_3\gamma$, a source of geometrical mass $M$ has
\begin{equation}
 \mu=m_\varphi M,\quad
 \zeta=\frac{A_\varphi\ell^4}{32M^4},\quad
 \beta=\frac{a_m\lambda_3}{M^2}
        =\frac{A_\varphi\ell^2}{8M^2},\quad
 \frac\beta\zeta=\frac{4M^2}{\ell^2}.
 \label{eq:frozen24-scaling}
\end{equation}
In particular, the scalar mass cannot be reset to zero while retaining
this nonzero common weight and $q_\sigma\geq0$.

Use a fixed reference length $M_0$ and supply, once,
\[
 A_\varphi=10^{-5},\qquad \ell/M_0=0.03,\qquad
 m_\varphi M_0=0.3,\qquad M_{\rm P}M_0=1.
\]
It follows that $q_\sigma M_0^2=0.0233333333>0$ and
$K_{\rm curv}/M_0^4=2.53125\times10^{-13}$. These are illustrative input
parameters, not measured constants or the output of a physical selector.
They are held fixed for sources $M/M_0=1/3,1,10/3$, whose scalar masses
$\mu$ are consequently $0.1,0.3,1$.

\subsubsection{A relation between two conditional response channels}
For the stationary massive scalar on the Schwarzschild reference exterior,
let $I_0(\mu)$ be its normalized positive energy-form susceptibility. The
physical scalar strength is $\mathcal B_0=\zeta I_0(\mu)$. For the declared
steady, thin, radiatively efficient, zero-inner-torque test disc, let
$D_\zeta$ and $D_\beta^{R}$ denote the derivatives of the local one-face
emitted flux at fixed physical circumferential radius $R/M=10$ and fixed
asymptotic mass and accretion-rate normalization. Combining the shared
couplings gives
\begin{align}
 \frac{\delta F_R}{F_{R,0}}
   &=\zeta D_\zeta(\mu)+\beta D_\beta^{R}(\mu)
                      +\mathcal R_F,\\
 \frac{\delta F_R/F_{R,0}}{\mathcal B_0}
   &=\frac{D_\zeta(\mu)+(4M^2/\ell^2)D_\beta^{R}(\mu)}{I_0(\mu)}
                      +\frac{\mathcal R_F}{\mathcal B_0}.
 \label{eq:frozen24-ratio}
\end{align}
The second identity eliminates the common response amplitude at retained
linear order; it does not eliminate the independent length $\ell$.
The remainder includes unretained metric and matter terms, higher powers
of the response, and any operators absent from the declared matched branch.
No regulator-independent or complete effective-theory bound on that
remainder is supplied by this calculation.

\begin{center}\small
\begin{tabular}{rrrr}
\hline
$M/M_0$&$I_0(\mu)$&$\mathcal B_0$&$\delta F_R/F_{R,0}$\\
\hline
$1/3$&3.93015303&$8.05804\,10^{-11}$&$-1.74670\,10^{-8}$\\
$1$&2.45540366&$6.21524\,10^{-13}$&$1.61503\,10^{-9}$\\
$10/3$&0.68063025&$1.39550\,10^{-15}$&$2.14104\,10^{-11}$\\
\hline
\end{tabular}\end{center}
The susceptibility integrals are recomputed with the algebraic forced
far-field tail, then compared with an independent compactified Galerkin
solve. Their relative differences are below $3.3\times10^{-12}$. The local
fluxes are evaluated both by the combined derivatives and by directly
solving the disc integrals in the supplied truncated metric; their absolute
relative-flux differences are below $1.2\times10^{-15}$. This numerical
agreement checks retained-order arithmetic. It does not bound the physical
remainder $\mathcal R_F$ or observational uncertainties. In particular,
dividing by a very small $\mathcal B_0$ can amplify an omitted remainder.

The sign change between the first two local flux corrections follows from
the computed massive scalar and the physical-radius response. It is a
conditional prediction of this supplied parameter vector at these specified
radii. It is not an arbitrary-spin claim, a measured luminosity change or a
signal at an instrument. All masses and the common parameters remain fixed
as prescribed; there is no separate disc amplitude fit.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{frozen_shared_response24.pdf}
\caption{Two retained-order responses with one nonzero supplied parameter
vector and three prescribed source masses. The scalar quantity is an
energy-form diagnostic; the disc quantity is local emitted flux at fixed
physical radius. Agreement with the direct truncated-metric calculation
does not establish an observational validation or a complete rotating
response.}
\label{fig:frozen24}
\end{figure}

The elementary unscreened matter convention would also fix the static force
correction $A_\varphi(1+m_\varphi r)e^{-m_\varphi r}$ relative to its tensor
reference. Composite-body charges and environmental screening need separate
matching. Thus the same parameter registry relates laboratory and
black-hole channels conditionally, without replacing the missing physical
coupling selector, stellar matching, or detector-forward calculation.

\subsection{A computed massive axial tensor response at zero spin}
\label{subsec:axial25}

A stationary scalar response is not a gravitational wave frequency. To
connect the background field to a wave observable, we now solve the
odd-parity gravitational boundary problem on the zero-spin member of the
declared weak-coupling branch. Spherical symmetry makes this a useful
first tensor calculation: an odd-parity metric perturbation has no scalar
perturbation, while its propagation still depends on the scalar background
and on the curvature coupling. In this subsection $M$ denotes geometrical
source mass, and $j$ denotes angular multipole; the structural length
remains $\ell$. The resulting coefficients are denoted
$C_j^{\rm ax}(\mu_s)$, with $\mu_s=m_\varphi M$. They are fundamental
odd-parity coefficients at $a=0$, rather than coefficients for both
polarizations of a rotating spacetime.

\subsubsection{Action, normalization and the vacuum representative}
Take the asymptotically flat, torsionless, order-reduced exterior specified
by the previous matching, and retain
\begin{align}
 S_{\rm vac}&=\int\sqrt{-g}\,d^4x\left[
 \frac{M_{\rm P}^2}{2}R-\frac12(\nabla\varphi)^2
 -\frac12m_\varphi^2\varphi^2+\lambda_3\varphi\mathcal G\right],
 \notag\\
 \mathcal G&=R_{abcd}R^{abcd}-4R_{ab}R^{ab}+R^2.
 \label{eq:axial25-action}
\end{align}
The cosmological vacuum subtraction, absence of independent operators at
the retained order, and linearization of the scalar weight are matching
conditions. They are not consequences of a frequency solve. In particular,
higher derivatives of the scalar weight must be small in the same expansion
window as the previously imposed scalar and curvature bounds.

The inherited curvature term is initially written as
$f_3(\varphi)R_{abcd}R^{abcd}$. Its replacement by
$f_3(\varphi)\mathcal G$ here is restricted to the perturbative vacuum
Einstein branch. The difference is
$f_3(4R_{ab}R^{ab}-R^2)$. For a covariant metric variation,
\[
 \delta S_{\rm EH}=-\frac{M_{\rm P}^2}{2}
 \int\sqrt{-g}\,G^{ab}\delta g_{ab}\,d^4x.
\]
Choosing $\delta g_{ab}=2f_3(4R_{ab}-g_{ab}R)/M_{\rm P}^2$
removes this difference to first order in that operator coefficient.
The algebra uses
$G^{ab}(4R_{ab}-g_{ab}R)=4R_{ab}R^{ab}-R^2$.
On a Ricci-flat reference, the difference also has vanishing first
variation, and its quadratic metric variation is proportional to
$4\delta R_{ab}\delta R^{ab}-(\delta R)^2$. This vanishes on the leading
vacuum Einstein perturbation. With a regular perturbative field
redefinition and consistently transformed boundary data, the retained
Einstein-branch frequency is unchanged. This argument does not identify
the two actions on an arbitrary background: matter, nonzero background
Ricci curvature, unretained orders and extra higher-derivative modes
require separate treatment. A constant Gauss--Bonnet coefficient does not
contribute to the local four-dimensional bulk equation.

The axial equation is inherited from scalar--Gauss--Bonnet perturbation
theory \cite{StaykovEtAl2022}. To match its normalization, write the scalar
used there as $\varphi_{\rm lit}=\varphi/(\sqrt2 M_{\rm P})$ and the
curvature coefficient as
$\lambda_{\rm lit}^2 f(\varphi_{\rm lit})=2f_3(\varphi)/M_{\rm P}^2$.
This equality fixes factors in the operator; it supplies no new physical
coupling value.

\subsubsection{Background equations and their endpoint expansions}
Set $M=1$ temporarily and define
\[
 f=1-2/r,\qquad
 \varphi=\lambda_3\psi,\qquad
 \zeta=\lambda_3^2/M_{\rm P}^2.
\]
The dimensionless scalar equation and the metric correction are
\begin{align}
 &[r(r-2)\psi']'-\mu_s^2r^2\psi=-48/r^4,\\
 &m_2'=\frac{r^2}{4}(\mu_s^2\psi^2+f\psi'^2)
       +\frac{8f\psi''}{r}-\frac{8(r-3)\psi'}{r^3},\\
 &d_2'=\frac r2\psi'^2+\frac{8\psi''}{r^2},\qquad
 m_2(\infty)=d_2(\infty)=0.
 \label{eq:axial25-background}
\end{align}
Here $m_2$ is a radial metric correction, not the scalar mass.
The original areal-coordinate metric is
$A=f+\zeta(2fd_2-2m_2/r)$ and $B=f-2\zeta m_2/r$,
where $ds^2=-A\,dt^2+B^{-1}dr^2+r^2d\Omega^2$.

Regularity at the reference horizon gives
\begin{align}
 \psi&=\psi_h+p_1(r-2)+p_2(r-2)^2+O((r-2)^3),\\
 p_1&=2\mu_s^2\psi_h-\tfrac32,\qquad
 8p_2=(4\mu_s^2-2)p_1+4\mu_s^2\psi_h+6,\\
 m'_{2h}&=\mu_s^2\psi_h^2+p_1,\qquad d'_{2h}=p_1^2+4p_2.
 \label{eq:axial25-horizon}
\end{align}
These expansions determine endpoint derivatives without extrapolating a
nearly singular radial spline. For $\mu_s>0$, the inhomogeneous curvature
source forces
\begin{equation}
 \psi=\frac{48}{\mu_s^2r^6}
 \left(1+\frac{30}{\mu_s^2r^2}-\frac{72}{\mu_s^2r^3}+\cdots\right).
 \label{eq:axial25-tail}
\end{equation}
Thus the boundary condition is not a pure homogeneous Yukawa tail.
Substitution into the metric equations gives
$m_2=O(r^{-8})$ and $d_2=O(r^{-9})$.
The retained Laurent tail is integrated analytically and included in the
normalization at infinity.

Let $s_h=1+\zeta m_{2h}$ and use the coordinate $r_{\rm phys}=s_h r$;
the horizon is then fixed at $r=2$. At linear order its two metric
corrections acquire the same extra term $\zeta m_{2h}rf'$.
The tortoise derivative is
$D_*=(\sqrt{AB}/s_h)\,\partial_r$ in this fixed-horizon coordinate.
For the finite bookkeeping parameter used to differentiate the truncated
metric, its exact endpoint quantities are
\begin{equation}
 \kappa_H(\zeta)=
 \frac{\sqrt{[\tfrac12+\zeta(d_{2h}-m'_{2h})]
                   [\tfrac12-\zeta m'_{2h}]}}{2s_h},
 \quad r_h=2s_h,\quad M_\infty=1-\zeta^2m_{2h}^2.
 \label{eq:axial25-kappa}
\end{equation}
The quadratic expression for $M_\infty$ belongs to this truncated
coordinate realization. It is used only to impose its correct asymptotic
wave factor; it is not a second-order physical mass calculation.

\subsubsection{The odd-parity wave operator}
In the original areal coordinate, set
$\mu_g=\tfrac12\log A$ and $\nu_g=-\tfrac12\log B$.
The subscript distinguishes $\mu_g$ from the scalar mass $\mu_s$.
To retained order the auxiliary functions are
\begin{equation}
 P=1-4\zeta f'\psi',\quad
 W=1-8\zeta f\psi'/r,\quad
 S=1+\zeta(-8f\psi''-4f'\psi').
 \label{eq:axial25-PWS}
\end{equation}
With $F=\sqrt{AB}$, the inherited time-independent equation becomes
\begin{align}
 &D_*^2\Psi+[\omega^2 S/P-V_j]\Psi=0,\\
 V_j={}&-\frac{D_*^2S}{2S}
 +\frac{3(D_*S)^2}{4S^2}+\frac{F D_*S}{rS}
 +\frac{F^2}{r^2}[2-r(\mu_g'-\nu_g')]
 +\frac{(j-1)(j+2)AS}{r^2W}.
 \label{eq:axial25-wave}
\end{align}
All radial factors transform consistently when the horizon is fixed.
At $\zeta=0$, $P=W=S=1$ and the potential reduces exactly to
$f[j(j+1)/r^2-6/r^3]$.
The expansion is restricted to parameters for which the exterior metric
and the relevant auxiliary functions retain their required signs.

Use $e^{-i\omega t}$, ingoing behavior at the future horizon and outgoing
behavior at infinity. For $x=1-2/r$, factor
\begin{equation}
 \Psi=\exp\!\left(\frac{i\omega r_h}{1-x}\right)
 (1-x)^{-2i\omega M_\infty}
 x^{-i\omega/(2\kappa_H)}u(x).
 \label{eq:axial25-factor}
\end{equation}
Polynomial regularity of $u$ implements these endpoint conditions on
Chebyshev interior nodes. No reflecting outer wall is imposed.
The resulting finite pencil has the form
$Q_N(\omega,\zeta)=K_0(\zeta)+\omega K_1(\zeta)+\omega^2K_2(\zeta)$.
For a simple finite-pencil eigenvalue, its derivative is
\begin{equation}
 C_{j,N}^{\rm ax}=
 -\frac{v_L^\dagger(\partial_\zeta Q_N)v_R}
        {v_L^\dagger(K_1+2\omega K_2)v_R}.
 \label{eq:axial25-adjoint}
\end{equation}
This follows by differentiating $Q_Nv_R=0$ and multiplying by a left null
vector. A nonzero denominator is the simple-root condition. Central
frequency differences with steps $10^{-3}$, $5\,10^{-4}$ and
$2.5\,10^{-4}$, followed by quadratic Richardson extrapolation, give
an independent numerical evaluation. Negative bookkeeping values of
$\zeta$ serve only this analytic derivative, not a physical negative
squared coupling.

\subsubsection{Computed coefficients and numerical scope}
Restoring $M$, the prediction is
\begin{equation}
 M\omega_j=M\omega_j^{\rm GR}
       +\frac{K_{\rm curv}}{M^4}C_j^{\rm ax}(m_\varphi M)
       +\mathcal R_j,\qquad K_{\rm curv}=\lambda_3^2/M_{\rm P}^2.
 \label{eq:axial25-frequency}
\end{equation}
The remainder includes higher weak-coupling orders, any unretained weight
terms and operators, and the error in approximating the outgoing continuum
resonance. Conditional simplicity and a common analytic resonance
realization are needed to make an operator-level remainder estimate.
Finite matrix residuals alone do not prove this estimate.

\begin{center}\small
\begin{tabular}{rrrrr}
\hline
$\mu_s$&$j$&$\operatorname{Re}C_j^{\rm ax}$
 &$\operatorname{Im}C_j^{\rm ax}$&Numerical spread\\
\hline
0&2&0.1185550&0.0135758&$1.1\,10^{-7}$\\
0&3&0.2240105&0.0138260&$6.2\,10^{-8}$\\
0.1&2&0.0870030&0.0198596&$3.3\,10^{-7}$\\
0.1&3&0.1735497&0.0205481&$2.5\,10^{-7}$\\
0.3&2&0.0443224&0.0223981&$5.6\,10^{-8}$\\
0.3&3&0.1044707&0.0242834&$3.7\,10^{-8}$\\
1&2&$-0.0051091$&0.0056592&$3.1\,10^{-8}$\\
1&3&0.0197175&0.0086363&$2.1\,10^{-8}$\\
\hline
\end{tabular}
\end{center}
The spread is the largest observed absolute change under node counts
$48,64,80$, doubled background outer radius, increased radial resolution,
and the left-vector derivative check. It is not a certified continuum
error bar. The background scalar residual is below $3.1\,10^{-11}$;
an independent angular Einstein equation has absolute residual below
$8.9\,10^{-7}$ on the tested interval $2.02\leq r/M\leq80$.
The two GR fundamental frequencies are recovered within
$5.2\,10^{-12}$. An additional $N+17$ node evaluation of the same
eigenpolynomial gives matrix-norm-normalized residuals below
$5\,10^{-13}$. These different residuals test different parts of the
calculation and do not share one physical error interpretation.
The $\mu_s=0$ rows are an auxiliary massless-vacuum benchmark. They are
not members of the nonzero common-weight family with
$q_\sigma\geq0$ and $m_\varphi^2=q_\sigma+6A_\varphi/\ell^2$.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{massive_axial25.pdf}
\caption{Computed fundamental odd-parity gravitational frequency
coefficients on the specified zero-spin massive branch. Lines join
computed mass points. The sign change of the real $j=2$ coefficient
is a conditional model prediction, not a measured shift or an
arbitrary-spin Kerr result.}
\label{fig:axial25}
\end{figure}

\subsubsection{One frozen parameter vector and an extra mode prediction}
For the same supplied vector
$A_\varphi=10^{-5}$, $\ell/M_0=0.03$, $m_\varphi M_0=0.3$,
the matched coupling is $K_{\rm curv}/M_0^4=2.53125\,10^{-13}$.
It is held fixed across the three sources below. Write
$\Delta w_j=M(\omega_j-\omega_j^{\rm GR})$ and retain its
linear contribution.
\begin{center}\small
\begin{tabular}{rrr}
\hline
$M/M_0$&$\Delta w_2$&$\Delta w_3$\\
\hline
$1/3$&$(1.78383+0.407184i)10^{-12}$&$(3.55831+0.421300i)10^{-12}$\\
$1$&$(1.12191+0.566953i)10^{-14}$&$(2.64441+0.614675i)10^{-14}$\\
$10/3$&$(-1.04753+1.16032i)10^{-17}$&$(4.04270+1.77071i)10^{-17}$\\
\hline
\end{tabular}
\end{center}
No mode has its own response amplitude fit. If $C_2^{\rm ax}\ne0$, the
same-source retained-order relation is
\begin{equation}
 \frac{\Delta w_3}{\Delta w_2}=
 \frac{C_3^{\rm ax}(\mu_s)}{C_2^{\rm ax}(\mu_s)}.
 \label{eq:axial25-ratio}
\end{equation}
At $\mu_s=0.1,0.3,1$, this ratio is respectively approximately
$1.94721-0.20830i$, $2.09812-0.51240i$ and $-0.89220-2.67865i$.
The formula is conditional on resolving both complex axial shifts and
fixing the reference source parameters. Its use with nonzero remainders
requires $|\mathcal R_2|\ll|\zeta C_2^{\rm ax}|$; a small denominator
otherwise amplifies error.

For the previously specified physical-radius test disc, the same vector
also gives
$\delta F_R/F_{R,0}=\zeta D_\zeta+\beta D_\beta^R+\mathcal R_F$,
with $\beta/\zeta=4M^2/\ell^2$.
Therefore its retained response and the axial frequency obey
\[
 \frac{\delta F_R/F_{R,0}}{\Delta w_2}=
 \frac{D_\zeta+(4M^2/\ell^2)D_\beta^R}{C_2^{\rm ax}(\mu_s)}.
\]
This adds a wave channel to the existing scalar and local-disc
calculations. It retains the steady thin-disc, zero-spin and elementary
matter matching conditions; it is not a rotating radiative-transfer
calculation or a detector prediction. The illustrative shifts are also
too small to infer physical discrimination from a numerical recovery
exercise. Neither these coefficients nor a downloaded rotating metric
background supplies the polar--scalar and spin-coupled blocks needed
for the full massive Kerr tensor spectrum.

\subsection{The parity condition for a published-background comparison}
\label{subsec:published25-parity}

Published stationary backgrounds are useful numerical benchmarks only
after their curvature invariant and field normalization have been matched.
The rotating massive calculation of Chung studies both Gauss--Bonnet
and Pontryagin interactions \cite{Chung2026Massive}, with public
background functions \cite{Chung2026Data}. The distinction matters
before any difference between numerical values is interpreted.

Let $\mathscr R\psi(r,u)=\psi(r,-u)$, where $u=\cos\theta$.
For the massive stationary problem with symmetric exterior domain,
regular horizon and the prescribed decaying boundary condition, the
operator commutes with $\mathscr R$. A unique solution with an even
source must be even: reflection produces a second solution with the
same source, and uniqueness identifies it with the first. An odd
source instead gives an odd solution by applying the same argument
to $-\mathscr R\psi$. The Kerr Gauss--Bonnet source is even, while
the Pontryagin source is odd. The coercive positive-mass stationary
realization used here has the required uniqueness.

Three selected public scalar members, at dimensionless spins
$s=0.005,0.7,0.8$ and scalar mass $\mu_s=0.1$, contain exclusively
odd angular powers $u,u^3,\ldots,u^{61}$. Their equatorial value is
therefore exactly zero as represented in the data. This remains true
under the publication's positive radial exponential normalization.
It agrees with an odd-source branch and cannot be used as the
even-source Gauss--Bonnet response without changing the model.

Our even-source stationary solve, refined to 72 radial and 13 even
angular basis functions, gives the following normalized equatorial
values at $r/M=10$:
\begin{center}\small
\begin{tabular}{rrr}
\hline
$s$&Selected public scalar&Our even-source scalar\\
\hline
0.005&0&0.07848366\\
0.7&0&0.06549560\\
0.8&0&0.05907647\\
\hline
\end{tabular}
\end{center}
The table tests comparability, not equal-action accuracy. A finite
nonzero amplitude conversion cannot change a zero equatorial value
into the displayed nonzero values. The sampled parity check does not
classify every metric or scalar member in the public archive. In
particular, an unlabeled metric function must still be matched to
its source invariant and radial gauge before it is used in our
background or tensor operator. These are theoretical background
data, not physical observations, and they contain no massive
gravitational resonance spectrum.

\section{Causal radiation and the coupled resonance problem}
\label{sec:causal-radiation}
\subsection{A conditional relativistic limit and its measurable waves}
\label{subsec:clock12-lorentz}

A flat stationary metric is one necessary ingredient of a relativistic
vacuum, but matter propagation must be checked as well. In the declared
Lorentzian branch suppose the matched vacuum is Minkowski, the retained
matter action is Poincare covariant, its physical quadratic modes have
positive kinetic energy, and the reduced equations have a well-posed causal
initial-value problem. Fix the matter metric, mass normalization, and
boundary conditions. For a canonical scalar this gives
\[
 \left(c^{-2}\partial_t^2-\Delta+
              m^2c^2/\hbar^2\right)\varphi=0.
\]
Substitution of $\varphi=\exp[-iEt/\hbar+i\mathbf p\cdot\mathbf x/\hbar]$
yields $E^2=c^2|\mathbf p|^2+m^2c^4$. This verifies the dispersion relation
of this specified quadratic action. It does not derive the action,
the clock, or $\hbar$ from a classical sampling measure. Higher-order
operators must be retained within their validity range or consistently
order reduced; their extra poles cannot silently be discarded.

A thermal bath can supply a material rest frame without changing the
covariance of the underlying laws. A preferred frame built into vacuum
noise is a different assertion and requires an observational bound.
Relativistic particle noise may be formulated on the future mass shell
with timelike trajectories, but a coordinate Brownian displacement is
not thereby a relativistic model. When the recovery uses vanishing noise,
the convergence of the physical equations and clocks must be controlled.

For the Einstein tensor branch in vacuum, linearization in transverse
traceless gauge yields, at leading two-derivative order,
\[
 (\partial_t^2-c^2\Delta)h^{\rm TT}_{ij}=0 .
\]
An observable wave is a relative tidal acceleration. With the curvature
convention defined by
\[
 \frac{D^2\xi^\mu}{D\tau^2}
 =-R^\mu{}_{\nu\alpha\beta}u^\nu\xi^\alpha u^\beta,
\]
the geodesic-deviation equation connects a metric perturbation to nearby
freely falling detectors. In the weak-wave, long-wavelength limit an arm
in direction $n$ has $\delta L/L=\tfrac12n^ih^{\rm TT}_{ij}n^j$.
A detector compares arms and includes antenna geometry and propagation;
a coordinate component alone is not the strain measurement.

The complete matched action must be linearized before declaring its
polarizations, speeds, or mode count. Extra scalar or higher-curvature
terms can mix with the tensor branch. Recovery of the displayed equation
requires their controlled decoupling, not merely a Minkowski solution.
A shared coupling is most usefully tested through relations among several
responses. Exclusion of every possible effective field theory is neither
implied nor needed: a sufficiently general effective description can
represent many of the same low-energy operators.

\subsection{Rotating clocks and a complete tensor response}
\label{subsec:clock12-kerr}

For stationary axisymmetric geometry the relevant horizon generator is
$\chi_H=\partial_t+\Omega_H\partial_\phi$. A mode
$e^{-i\omega t+im\phi}$ has horizon frequency $\omega-m\Omega_H$.
At a location where a circular observer of angular velocity $\Omega$
has a timelike trajectory, set
$N_\Omega^2=-(g_{tt}+2\Omega g_{t\phi}+\Omega^2g_{\phi\phi})>0$
in $c=1$ units. Then
$d\tau=N_\Omega dt$ and the measured mode frequency is
$(\omega-m\Omega)/N_\Omega$. A static observer does not exist
throughout the ergoregion, and the null horizon generator is not
a material clock. These restrictions are required before assigning
physical meaning to rates in a mass--spin diffusion.

The supplied curvature--scalar coupling determines a stationary scalar
boundary problem. A tensor resonance shift additionally requires its
metric backreaction and all operators of the retained perturbative
order. If $\varphi=\epsilon\varphi_1+\cdots$ and the leading metric
change is $\epsilon^2h_2$, the block perturbation equation has the form
\[
 \begin{pmatrix}
 A_0+\epsilon^2 A_2 & \epsilon B_1\\
 \epsilon C_1 & L_s
 \end{pmatrix}
 \begin{pmatrix}h\\ \delta\varphi\end{pmatrix}=0 .
\]
Here $A_2$ includes the corrected background and direct metric terms.
If the scalar inverse exists with the specified frequency-dependent
causal or resonant boundary conditions, elimination gives
\[
 L_{\rm eff}(\omega)=A_0(\omega)+\epsilon^2
 \left[A_2(\omega)-B_1(\omega)L_s(\omega)^{-1}C_1(\omega)\right]+\cdots .
\]
A static inverse cannot replace this inverse. Near a scalar resonance
the elimination can fail and the coupled block problem must be solved.

For a simple isolated analytic resonance on fixed function spaces,
with right mode $u_R$ and left functional $u_L$, differentiation gives
\[
 \delta\widehat\omega=
 -\frac{\langle u_L,\delta L(\widehat\omega_0)u_R\rangle}
        {\langle u_L,\partial_{\widehat\omega}A_0
                    (\widehat\omega_0)u_R\rangle}.
\]
The denominator must be nonzero, and moving boundary domains must
first be pulled back or differentiated explicitly. Outgoing Kerr
resonances are not ordinary square-integrable eigenvectors; the
left/right pairing must be defined by a valid resonance realization.
This conditional formula is not a numerical value of $C_{\ell m}$.

With $\mathcal M=G_NM$ and $c=1$, a representative expansion parameter
is $\zeta=\lambda_3^2/(M_P^2\mathcal M^4)$. The same dimensionful
$\lambda_3$ must be used for every source. In general a dimensionless
response depends on $a/\mathcal M$, $m_\varphi\mathcal M$, and the other
retained couplings, not on spin alone. The massless reference solution
must also satisfy, or explicitly depart from, the parent stabilization
assumptions; it cannot override a nonzero scalar mass fixed elsewhere.

Radiative accretion requires the nonvacuum equations, electromagnetic
transport, thermodynamic closure, opacity, boundary supply, and detector
transfer. An orbital binding-energy diagnostic is not the full
accretion observable $D$. Neither a positive label-space spectral gap
nor a scalar boundary uniqueness theorem supplies these missing tensor,
interior, or radiation calculations.

\subsection{Shared definitions, clocks, and the scope of recovery}
\label{subsec:contract12}

The primitive configuration, action, measure, mobility, covariance, and
constraints are defined in the mother paper \cite{HuUnified2026}.
That paper's operational branch record also includes the operator
boundary, projection, physical clock, and observation map. This branch
retains that source of definitions. A quantity is derived only after
the primitive model and the relevant realization are fixed; a further
physical identification is a matching condition; a remaining fitted
or chosen coefficient is an input. In particular, a unique response
for specified couplings does not select unique physical couplings.
Control cost, Palatini normalization, horizon surface gravity, trap
stiffness, and a proposed shared coupling are different quantities even
when historical notation uses variants of the same Greek letter.

There are three time structures. The physical metric determines causal
order. A material clock on a timelike worldline measures, in signature
$(-+++)$,
\[
 d\tau=\frac1c\sqrt{-g_{\mu\nu}\,dx^\mu dx^\nu}.
\]
Path reversal compares the statistics of histories. An auxiliary
stochastic parameter $s_{\rm aux}$ is identified with a laboratory time only
through a specified clock map. If $dt_{\rm lab}=a(X_{s_{\rm aux}})\,ds_{\rm aux}$ with a
control-independent positive clock, then the generator, drift, and
covariance become $L/a$, $b/a$, and $A/a$, respectively; the noise
amplitude is divided by $\sqrt a$. A running cost per unit $s_{\rm aux}$ is
divided by $a$. Existence and integrability of the time change must
be checked, especially at a horizon or on an unbounded state space.

Detailed balance eliminates stationary path asymmetry when the initial
law is stationary and the reversal includes the correct variable
parities. It does not stop the motion, nor does it make the
self-reversal of every prepared nonstationary path law identical to
that law. State relative-entropy decay, stationary entropy production,
and thermodynamic reservoir entropy are distinct statements. The last
requires local detailed balance, heat and work conventions, and a
physical clock. None defines the metric light cone or creates proper time.

Finite-regulator statements include their fixed domain and boundary.
Physical recovery additionally includes its matching and limiting
hypotheses. Existence, uniqueness, and convergence of an invariant law
are separate claims. The continuum limit needs uniform estimates,
tightness, limiting-generator identification, and control of energy
and entropy defects. A real independent test further requires a
completed forward map and a parameter vector frozen before the
test data are examined. A simulation of the specified equations
establishes neither this observational test nor an unconditional
physical completion.

\subsection{Conditional reduction of the coupled tensor--scalar resonance}
\label{subsec:closure20-tensor}

The stationary massive scalar response fixes only one part of a tensor
frequency calculation. To identify the remaining parts, consider a
gauge-reduced, order-reduced matched branch on a corrected stationary
background. Let $\lambda$ be a dimensionless small coupling in this
paragraph and $z=M\omega$ the dimensionless frequency. Assume the
linearized equations admit the operator expansion
\[
 \begin{pmatrix}
 T_0(z)+\lambda^2T_2(z)&\lambda B(z)\\
 \lambda C(z)&S_0(z)
 \end{pmatrix}
 \binom{h}{\psi}
 +O(\lambda^3)\binom{h}{\psi}=0.
\]
Here $T_2$ includes both direct interaction terms and the change of the
tensor operator caused by the background correction. The scalar mass
and the outgoing and horizon boundary conditions belong to $S_0$.
This expansion is an explicit assumption about the matched branch;
it is not a derivation of these operators from the stationary scalar
susceptibility.

\begin{proposition}[Leading resonance shift away from a scalar resonance]
\label{prop:closure20-resonance}
Assume these operator families are analytic on suitable fixed functional
spaces with the resonance boundary conditions incorporated. Suppose $T_0(z)$ is Fredholm of index zero near $z_0$. At $z_0$ its right kernel and left cokernel are one dimensional, with vectors $h_0$ and $\ell_0$. Assume also that
\[
 d_0=\langle\ell_0,\partial_zT_0(z_0)h_0\rangle\ne0.
\]
Suppose $S_0(z)$ has a bounded analytic inverse near $z_0$, and the
displayed remainders are controlled in compatible operator norms.
Then the nearby simple resonance has the expansion
\begin{align}
 z(\lambda)&=z_0+\lambda^2 c_0+O(\lambda^3),\\
 c_0&=-\frac{\langle\ell_0,
       [T_2-BS_0^{-1}C](z_0)h_0\rangle}{d_0}.
 \label{eq:closure20-resonance}
\end{align}
\end{proposition}
\begin{proof}
The scalar equation gives
$\psi=-\lambda S_0^{-1}Ch+O(\lambda^2)$ at the order needed for the
tensor equation. Substitution yields the effective tensor family
$T_0+\lambda^2(T_2-BS_0^{-1}C)+O(\lambda^3)$.
Fredholm reduction to its simple kernel and cokernel gives a scalar
analytic equation whose derivative in $z$ is $d_0\ne0$. The implicit
function theorem gives the local root. Expanding its order-$\lambda^2$
coefficient and pairing with $\ell_0$ annihilates the correction
$T_0h_2$, leaving the displayed formula.
\end{proof}

The pairing is the duality supplied by the resonance realization, not
an unqualified square-integrable inner product of outgoing modes.
Near a scalar resonance the inverse in the proposition may fail, and
one must keep the coupled resonant subspace instead of using this
formula. Near extremality or a multiple tensor resonance the simple-root
and uniform remainder assumptions require a separate analysis.

This result specifies why a stationary scalar solve is insufficient.
To compute a physical $C_{\ell m}$ on the massive branch one still needs
$T_2$, both off-diagonal couplings, the scalar resolvent at the complex
tensor frequency, and the properly normalized left and right states.
Published coefficients of a different massless branch cannot substitute
for these quantities. The positive stationary susceptibility $I_\chi(\mu)$
does not supply their complex matrix element.

\subsection{Accretion and observational transfer}

A frequency prediction becomes a detector prediction only after source
excitation, waveform propagation and instrument response are specified.
The same physical parameters must be retained when the theory is tested
on a new source, while its mass, spin and viewing geometry are allowed
to differ under a predeclared nuisance-parameter model.

An accretion observable requires a different forward calculation: fluid
and magnetic stresses, their exchange with the scalar--metric sector,
radiative transfer and viewing geometry. A corrected circular-orbit
binding energy supplies neither that stress solution nor its luminosity.
The cross stress must satisfy the diffeomorphism identity together with
the scalar and matter equations; it cannot be an independently appended
source. Consequently the present tensor reduction and stationary scalar
calculations do not yet give the radiative correction $D$ or a shared
independently calibrated test of both observables.

\subsection{Conditional closure of the coupled massive Kerr response}
\label{subsec:kerr-closure30}

The fixed-background scalar problem is only one part of a tensor waveform.
The wave existence argument uses the Cauchy theory for normally hyperbolic
operators on globally hyperbolic spacetimes \cite{BarGinouxPfaffle2007}.
We now prove a conditional existence and uniqueness result for the coupled
response of the declared massive branch. The result concerns linear
radiation about a specified perturbative rotating background, including
all blocks at the retained order. It does not describe a nonlinear binary
merger or evaluate the full rotating frequency coefficients numerically.

\subsubsection{Geometric and physical hypotheses}

Fix $0<|a|/M\leq\chi_{\max}<1$, $m_\varphi>0$, the action in
Eq.~\eqref{eq:massive-action28}, all additional operators of the retained
order, and the physical normalization of $M_P,\lambda_3,m_\varphi$.
Take a smooth, globally hyperbolic region containing the exterior and a
regular portion of the future horizon, ending before any inner Cauchy
horizon. A horizon-penetrating spacelike foliation is specified. The
Cauchy construction first uses a region without a timelike artificial
boundary. The future horizon is not replaced by a reflecting wall. A
truncated exterior is covered only when its boundary map is the exact
causal restriction of this realization, or by a separately proved stable
causal approximation with its boundary error included. A reflecting finite
box defines a different response.

The stationary fields must solve the matched background equations through
the retained order with fixed asymptotic mass and angular momentum and a
fixed gauge. Assume the leading scalar $\Phi$ and metric correction $k$
are smooth on the region, including the horizon, and include the forced
massive scalar tail at infinity. These are background conditions, not
consequences of the radiation existence theorem. Their conditional local
construction can itself be formulated without assuming a chosen solution.

\begin{proposition}[A sufficient local background condition]
\label{prop:kerr30-background}
Let the gauge-fixed regulated background equations be
$E(Y,\epsilon)=0$ on Banach spaces, with $E$ continuously differentiable
near $(Y_0,0)$, $E(Y_0,0)=0$, and
$L=D_YE(Y_0,0)$ a bounded isomorphism. Put
$N(v,\epsilon)=E(Y_0+v,\epsilon)-E(Y_0,\epsilon)-Lv$.
Suppose on a closed ball $\|v\|\leq r$ that
\[
 \|L^{-1}[N(v,\epsilon)-N(w,\epsilon)]\|\leq q\|v-w\|,
 \quad q<1,\qquad
 \|L^{-1}E(Y_0,\epsilon)\|\leq(1-q)r.
\]
Then exactly one background in this ball solves the equations. If $E$ is
analytic, this local solution is analytic for sufficiently small
$\epsilon$. If the equations and fixed data respect
$(\epsilon,\varphi)\mapsto(-\epsilon,-\varphi)$, its metric is even and
its scalar is odd in $\epsilon$.
\end{proposition}
\begin{proof}
The equation is equivalent to the fixed-point equation
$v=-L^{-1}E(Y_0,\epsilon)-L^{-1}N(v,\epsilon)$.
The displayed inequalities make this map a contraction from the closed
ball into itself, so its successive iterates converge to a unique fixed
point. The analytic implicit-function theorem at the invertible derivative
gives local analytic dependence. Applying the sign transformation produces
another solution with the same fixed metric data and transformed scalar;
local uniqueness identifies it with the original solution at $-\epsilon$,
which proves the parity statement.
\end{proof}

Fixing the gauge, mass and angular momentum is needed to remove the
stationary Einstein kernel before applying this condition. A zero scalar
residual does not test invertibility of the metric background map. The
condition is directly checkable for a fully assembled finite regulator;
a continuum isomorphism also requires its specified function spaces and
boundary realization.

\subsubsection{Retarded evolution at a specified perturbative order}

At zero coupling, harmonic reduction of a vacuum tensor perturbation on
Kerr gives a normally hyperbolic tensor operator with principal part
$\Box_{g_{\rm K}}I$. In trace-reversed variables it can be written
$P_T\bar h_{ab}=\Box\bar h_{ab}+2R_{acbd}\bar h^{cd}$, with a
consistent curvature convention. The scalar operator is
$P_S=\Box_{g_{\rm K}}-m_\varphi^2$. A normally hyperbolic operator has
the Lorentzian wave principal symbol; its mass and curvature terms have
lower differential order.

For clarity, suppose the complete pulled-back coupled linearization is
\begin{equation}
 \label{eq:kerr30-order-system}
 \begin{pmatrix}P_T+\epsilon^2T_2&\epsilon B_1\\
                 \epsilon C_1&P_S+\epsilon^2S_2\end{pmatrix}
 \begin{pmatrix}h\\\psi\end{pmatrix}
 =\begin{pmatrix}f\\g\end{pmatrix}+O(\epsilon^3).
\end{equation}
The operators $T_2,B_1,C_1,S_2$ are the smooth local differential
operators derived from the action, the corrected background, the gauge and
the pulled-back boundary data. All tensor components, the scalar,
polar couplings, angular mixing and constraints are retained. The tensor
background correction and direct interaction are both in $T_2$.
Their numerical values are inputs to this theorem until that matching
and background calculation has been completed.

\begin{theorem}[Unique causal coupled response through second order]
\label{thm:kerr30-retarded-order}
Under the preceding geometric and operator hypotheses, for smooth
past-compact forcing and fixed smooth compatible initial data there is a
unique retarded solution coefficient at each order through
$\epsilon^2$ of \eqref{eq:kerr30-order-system}. For zero initial data,
denote the retarded wave propagators by $G_T,G_S$. Expanding
$f=\sum_{j=0}^2\epsilon^jf_j$ and
$g=\sum_{j=0}^2\epsilon^jg_j$, the coefficients are
\begin{align}
 h_0&=G_Tf_0,& \psi_0&=G_Sg_0,\notag\\
 h_1&=G_T(f_1-B_1\psi_0),&
 \psi_1&=G_S(g_1-C_1h_0),\notag\\
 h_2&=G_T(f_2-T_2h_0-B_1\psi_1),&
 \psi_2&=G_S(g_2-S_2\psi_0-C_1h_1).
 \label{eq:kerr30-recursion}
\end{align}
The homogeneous propagators add the uniquely specified nonzero initial
data at each order. The solution has causal support. No assumption of
global decay or absence of massive superradiance is needed for finite-time
existence and uniqueness.
\end{theorem}

\begin{proof}
We first justify the uncoupled propagators. On a finite causal region,
choose a spacelike time function and a positive component norm on the
tensor bundle. The wave principal part has a positive time coefficient
and a positive spatial energy relative to the future unit normal. The
ergoregion can make Killing energy indefinite; it does not remove this
local positive Cauchy energy. Smooth coefficients on compact causal
regions give, for the Sobolev energy of a wave field $u$,
\[
 \frac{d}{dt}E_s(u;t)
   \leq c_{s,T}E_s(u;t)+c_{s,T}\|Pu(t)\|_{H^s}^2.
\]
Multiply the wave equation by its normal time derivative and integrate the spatial principal part by parts. Cauchy--Schwarz and positivity of the energy then bound the connection, curvature and potential terms. Include an $L^2$ term in the energy to control any
indefinite lower-order tensor potential. Commuting spatial derivatives
gives the same estimate with bounded commutator terms at each finite $s$.
Gr\"onwall's inequality bounds the energy by its initial value and the
integrated source norm.

A spatial Galerkin approximation gives ordinary differential systems.
The energy estimates are uniform on each compact causal region; weak
compactness supplies a solution, and the differentiated estimates give
smoothness for smooth data. The estimate applied to a difference with
zero source and data proves uniqueness. Its application to domains of
dependence proves finite propagation. Exhaustion of the globally
hyperbolic region glues these solutions, since uniqueness makes them
agree on overlapping causal regions. This constructs $G_T$ and $G_S$;
it does not assume a coupled inverse. Past-compact sources are treated
on each compact past domain of a field point by the same argument.

Collecting powers of $\epsilon$ in
\eqref{eq:kerr30-order-system} gives two uncoupled wave equations at
each stage, with sources depending only on coefficients already
constructed. Smooth local differential operators preserve causal support
and past compactness. The propagators therefore give
\eqref{eq:kerr30-recursion}. If another set of coefficients existed,
the zeroth-order difference would solve a homogeneous wave equation with
zero data. It vanishes by uniqueness. The first-order difference then
has zero source and vanishes, and the same argument applies at second
order. This proves existence, uniqueness and causal support through the
declared order. Smooth data avoid any unclaimed estimate without loss
of derivatives for these successive differential source operators.
\end{proof}

For a purely tensor leading excitation, $g_0=f_1=g_1=f_2=g_2=0$,
the response simplifies to
\begin{equation}
 \label{eq:kerr30-tensor-response}
 \begin{aligned}
 h_0&=G_Tf_0,\qquad \psi_1=-G_SC_1h_0,\\
 h_2&=-G_T(T_2-B_1G_SC_1)h_0.
 \end{aligned}
\end{equation}
Thus the massive retarded scalar propagator enters the tensor response
dynamically, while the direct and background terms remain present. This
is a causal formula for the complete retained-order response of the
specified linear problem, not a numerical value for its kernel.

\subsubsection{Constraint propagation from the action identity}

The proof must also ensure that gauge reduction does not solve a different
physical equation. Let $c_b$ be the linear harmonic constraint about the
specified on-shell background. The difference between the physical and
reduced metric residuals is the standard harmonic gauge term
\[
 \delta\mathcal E_{ab}-\delta\mathcal E_{ab}^{\rm red}
 =M_P^2\left[\bar\nabla_{(a}c_{b)}
                    -\tfrac12\bar g_{ab}\bar\nabla^dc_d\right].
\]
Require the forcing to obey the linearized action compatibility
$\bar\nabla^af_{ab}+g\,\bar\nabla_b\bar\varphi=0$ in the Euler
normalization, and require both initial values $c_b$ and its normal
derivative to vanish. A compact retarded physical source satisfies the
same compatibility, with zero constraint data before excitation.
Taking the divergence and using Eq.~\eqref{eq:massive-noether28} gives
\[
 \bar\Box c_b+\bar R_b{}^dc_d=0.
\]
The factor $M_P^2/2$ cancels from the homogeneous equation. The commutator
of the two covariant derivatives supplies the Ricci term. This is a
normally hyperbolic homogeneous equation; uniqueness gives $c=0$.
For a background and operator expanded only to second order, the same
identity holds coefficient by coefficient, and induction gives vanishing
constraint coefficients through that order. This implication requires
the complete action variation. Dropping the scalar equation, a tensor
component or a same-order stress term can invalidate its compatibility.

\subsubsection{Existence of an actual solution beyond a formal expansion}

The perturbative construction is sufficient to define a unique response
at its stated order. To control it as an approximation to an exact reduced
linear system, impose a further checkable hypothesis: the full first-order
reduction possesses a uniformly positive symmetrizer on the chosen
finite-time region, bounded smooth coefficients, and causal maximally
dissipative boundaries. Smooth hyperbolic initial data must be compatible
with these boundaries. The symmetric energy argument just used then
constructs a unique full linear solution and gives an error bound for the
second-order field. Strong hyperbolicity cannot be inferred from the name
of the action or from small stationary residuals alone.
For a uniform small-coupling error estimate, require these coefficient,
symmetrizer and boundary bounds to hold uniformly for
$|\epsilon|\leq\epsilon_0$. The expansion defect must be
$O(\epsilon^3)$ in the source norm used by that energy estimate, not
merely a pointwise formal symbol.

There is an elementary complete finite-regulator version. Let $z_N$
include all regulated tensor, scalar and boundary auxiliary variables;
let $H_N=H_N^*>0$ be its energy matrix, and let
\[
 \dot z_N=A_N(\epsilon)z_N+F_N(t),\qquad
 H_NA_N+A_N^*H_N\leq2\Gamma_N H_N.
\]
At fixed $N$, take $A_N(\epsilon)$ continuous on the declared compact
coupling interval and the same $H_N$ there. A finite common $\Gamma_N$
can then be chosen by maximizing the largest eigenvalue of
$H_N^{-1/2}(H_NA_N+A_N^*H_N)H_N^{-1/2}/2$ on that interval.
Then
\begin{equation}
 \label{eq:kerr30-finite-evolution}
 z_N(t)=e^{tA_N}z_N(0)+\int_0^t e^{(t-s)A_N}F_N(s)ds
\end{equation}
exists uniquely and obeys
\[
 \|z_N(t)\|_{H_N}\leq e^{\Gamma_Nt}\|z_N(0)\|_{H_N}
 +\int_0^te^{\Gamma_N(t-s)}\|F_N(s)\|_{H_N}ds.
\]
This follows by differentiating $z_N^*H_Nz_N$ and then by variation of
constants. If the regulated constraint matrix satisfies
$C_NA_N=A_{C,N}C_N$, $C_NF_N=0$ and $C_Nz_N(0)=0$, the constraint
evolves homogeneously and stays zero.

For an approximation $\widetilde z_N$ with defect
$r_N=\dot{\widetilde z}_N-A_N\widetilde z_N-F_N$, subtraction gives
\begin{equation}
 \label{eq:kerr30-defect}
 \|z_N(t)-\widetilde z_N(t)\|_{H_N}
 \leq e^{\Gamma_Nt}\|z_N(0)-\widetilde z_N(0)\|_{H_N}
       +\int_0^t e^{\Gamma_N(t-s)}\|r_N(s)\|_{H_N}ds.
\end{equation}
An $O(\epsilon^3)$ equation defect therefore gives an
$O(\epsilon^3)$ field error on every fixed time interval under this
stability estimate. The bound is not uniform as $t\to\infty$ unless
additional decay estimates hold. A detector functional has the
corresponding bound multiplied by its operator norm.

An outgoing boundary with frequency-dependent memory must be retained
in this formulation, or replaced by a declared convergent causal auxiliary
approximation. A small matrix alone does not realize the exact massive
exterior boundary at all frequencies. Likewise, a continuum result needs
uniform stability and convergence of the full operator and boundary maps;
finite matrix uniqueness alone is not a continuum theorem.

\subsubsection{A simple tensor resonance and its conditional coefficient}

Fix the frequency realization, with its outgoing massive phase,
ingoing horizon condition, physical mass normalization and boundary
pullback. Suppose the blocks in Eq.~\eqref{eq:massive-block28} are analytic
Fredholm families near $z_0$, the tensor block has one-dimensional kernel
and cokernel, the complementary tensor block is invertible, and
$S_0(z_0;\mu)$ is invertible. Let $u_0$ and the left functional $v_0$
span that kernel and cokernel. Require
$d=\langle v_0,\partial_zT_0(z_0)u_0\rangle\ne0$.
The neighbourhood is chosen away from the massive branch points.

\begin{proposition}[Existence of the retained-order tensor frequency shift]
\label{prop:kerr30-pole}
Under these hypotheses and the even/odd coupling symmetry, there is a
unique local tensor-led resonance branch with
\begin{equation}
 \label{eq:kerr30-pole}
 z(\epsilon)=z_0+\epsilon^2 C+O(\epsilon^4),\qquad
 C=-\frac{\langle v_0,[T_2-B_1S_0^{-1}C_1]u_0\rangle}{d}.
\end{equation}
The operators are evaluated at $z_0$. The coefficient is conditional on
the full matched operator; a scalar inverse or a massless coefficient
alone does not determine it.
\end{proposition}
\begin{proof}
Solve the scalar block to obtain the tensor Schur complement
$T_0+\epsilon^2(T_2-B_1S_0^{-1}C_1)+O(\epsilon^4)$.
The specified symmetry gives the even remainder; without it only the
corresponding weaker remainder is justified. Normalize the tensor field
by a fixed functional that is nonzero on $u_0$. Invertibility on the
complement solves its complementary component as an analytic function
of $z,\epsilon$. Pairing the remaining equation with $v_0$ gives one
analytic scalar equation whose $z$ derivative at $(z_0,0)$ is $d$.
The implicit-function theorem gives a unique local root. Its order
$\epsilon^2$ coefficient is the quotient in \eqref{eq:kerr30-pole}.
Parity removes odd powers. This is local branch uniqueness, not
uniqueness of the entire spectrum.
\end{proof}

At a scalar pole or a zero of $d$, these hypotheses fail; a coupled
resonant subspace or a multiple-root analysis is necessary. The causal
initial-value theorem can still hold even when this simple-pole formula
fails. Existence of a retarded solution also does not imply that every
massive rotating mode decays.

\subsubsection{The precise conditional conclusion}

Fixed background data, complete matched operators, compatible excitation
and hyperbolic realizations determine a unique causal tensor--scalar
response at the retained order. A fixed detector and clock then determine
its predicted strain. Fixed dimensionful $m_\varphi$ and $\lambda_3$
must be transported across sources with $\mu=m_\varphi M$ and
$\epsilon=\lambda_3/(M_PM^2)$, rather than held fixed as dimensionless
source parameters. The result proves conditional mathematical closure of
the specified response problem. Actual massive nonzero-spin coefficients,
mode excitation and detector waveforms still require evaluation of these
operators and propagators. They are not supplied by the existence proof.

\subsection{The operator data required for a massive rotating prediction}
\label{subsec:kerr24}

The nonzero shared-parameter calculation supplies scalar and zero-spin
local-disc channels. A full massive rotating tensor prediction needs more
than these stationary responses. In the stated order-reduced expansion,
the corrected metric, scalar and matter fields must solve the same matched
action through the retained order. Their linearized equations then determine
the direct tensor correction, background correction and both off-diagonal
tensor--scalar operators. The massive scalar resolvent must be evaluated
at the complex tensor frequency with the specified ingoing and outgoing
conditions. Regular stationary horizon data are not those resonance
boundary conditions.

In the simple-resonance, bounded-resolvent regime, write
\[
 C=-\frac{\langle\ell,[T_2-BS_0^{-1}C_s]h\rangle}
              {\langle\ell,(\partial_zT_0)h\rangle}.
\]
Here $C_s$ is the scalar source operator and $C$ on the left is the frequency
coefficient. All three terms in the numerator must be retained. If the
denominator approaches zero or $\|S_0^{-1}\|$ grows, a small input-operator
error can cause a large frequency error. Near a scalar resonance the coupled
resonant subspace must be solved instead of using a divergent elimination.
This is an explicit conditioning issue, independent of the stationary
susceptibility's positivity.

The existing multi-mode rank computation uses inherited massless response
coefficients and therefore cannot fill this massive operator gap. Its
frozen new-event strain calculation likewise tests that supplied reference
branch. Neither result is reclassified as the requested nonzero-mass,
arbitrary-spin mother-model tensor spectrum. The exact scope allows these
computations to constrain the next operator calculation without importing
an incompatible scalar potential or neglecting same-order operators.

\subsection{Massive nonzero-spin Kerr response and the accretion interface}
\label{subsec:closure-massive-kerr-accretion}

Use geometric mass $M=G_{\rm N}M_{\rm phys}/c^2$ and geometrized time in
this subsection, so that $M\omega$ is dimensionless. Fix a subextremal
background $g^{\rm K}_{ab}(M,a)$, $|a|<M$, scalar mass $\mu>0$,
and a dimensionless expansion parameter $\varepsilon$. One candidate action is
\[
 \begin{aligned}
 S=\int d^4x\sqrt{-g}\bigg[&\frac{M_{\rm P}^2}{2}R
 -\frac12(\nabla\varphi)^2-\frac12\mu^2\varphi^2\\
 &+\varepsilon\eta_0\varphi\mathcal I[g]
 +\varepsilon^2\sum_A c_A\mathcal O_A[g]+\mathcal L_{\rm m}\bigg].
 \end{aligned}
 \tag{K1}
\]
The chosen invariant $\mathcal I$, operator basis $\{\mathcal O_A\}$,
coefficient dimensions, field-redefinition convention and variational
boundary terms must be fixed. Setting all $c_A=0$ defines a restricted
model; it is not a derivation of the absence of other same-order operators.
For the vacuum background calculation assume $\varphi=0$ at
$\varepsilon=0$ and no scalar-dependent matter source. On the branch
analytic at zero coupling, the symmetry
$(\varepsilon,\varphi)\mapsto(-\varepsilon,-\varphi)$ gives
\[
 \bar\varphi=\varepsilon\varphi_1+O(\varepsilon^3),\qquad
 \bar g=g^{\rm K}+\varepsilon^2h_2+O(\varepsilon^4).
\]
Thus the order-by-order background equations are
\[
 \begin{aligned}
 (\Box_{\rm K}-\mu^2)\varphi_1&=-\eta_0\mathcal I[g^{\rm K}],\\
 M_{\rm P}^2\delta G_{ab}[h_2]
 &=T^{(\varphi_1)}_{ab}+\eta_0H_{ab}[g^{\rm K},\varphi_1]
          +\sum_Ac_AH^A_{ab}[g^{\rm K}].
 \end{aligned}                                                   \tag{K2}
\]
Here $H$ and $H^A$ denote the metric variational stresses of the specified
interaction integrals, with the same sign convention as
$T_{ab}=-2(-g)^{-1/2}\delta S_{\rm nongrav}/\delta g^{ab}$.
The right side of the metric equation is quadratic in the original
coupling; it cannot consistently source a first-order metric correction
on this vacuum branch. Extra matter sources or odd-in-scalar operators
would require a different expansion and must be stated explicitly.

Linearize in the independent wave amplitude about $(\bar g,\bar\varphi)$,
not just about the uncorrected Kerr metric. After a specified gauge choice,
write $U=(h,\delta\varphi,\lambda)$, where $\lambda$ denotes any auxiliary
constraint variables used by that formulation. Schematically,
\[
 \mathscr L(\omega;\varepsilon)U
 =\begin{pmatrix}
 L_g^0+\varepsilon^2A_g&\varepsilon B_{g\varphi}&D_g\\
 \varepsilon B_{\varphi g}&L_\varphi^0+\varepsilon^2A_\varphi&D_\varphi\\
 C_g&C_\varphi&C_\lambda
 \end{pmatrix}U=0.                                      \tag{K3}
\]
The constraints and gauge variables are solved or consistently projected
out, with their residuals checked afterwards. No adjoint relation between
$C$ and $D$ is assumed: resonance boundary conditions produce a
nonselfadjoint problem. Equation (K3) records the required blocks, not their
explicit coordinate coefficients.

At the future horizon, regular ingoing variables carry the factor
$e^{-i(\omega-m\Omega_H)r_*}$ in the $e^{-i\omega t+im\phi}$ convention;
the physical horizon location and angular velocity also receive their
background corrections. The tensor branch is massless at infinity. For
the scalar branch, fix the retarded analytic continuation of
$k_\infty^2=\omega^2-\mu^2$. Away from $k_\infty=0$, its leading
radial outgoing behaviour contains the long-range phase
\[
 r^{-1+iM(2\omega^2-\mu^2)/k_\infty}e^{ik_\infty r}.
\]
The decaying branch below threshold is obtained from the same chosen sheet.
The threshold requires a separate expansion. One must not impose the
massive scalar wave number on the tensor boundary condition.

After constraint reduction, assume the scalar outgoing resolvent is regular
near a simple isolated gravitational resonance $\omega_0$. Eliminating
$\delta\varphi$ gives the order-$\varepsilon^2$ gravitational operator
\[
 L_{\rm eff}=L_g^0+\varepsilon^2K_2+O(\varepsilon^4),\qquad
 K_2=A_g-B_{g\varphi}(L_\varphi^0)^{-1}B_{\varphi g}.
\]
$A_g$ includes direct curvature operators, the metric correction, and the
effects of the scalar background and constraint reduction. The second
term is dynamical scalar feedback. With a specified regularized resonant
pairing, left and right states give
\[
 \begin{aligned}
 M\Delta\omega_{\ell m}&=\varepsilon^2C_{\ell m}+O(\varepsilon^4),\\
 C_{\ell m}&=-M\frac{\langle u_L,K_2(\omega_0)u_R\rangle}
 {\langle u_L,\partial_\omega L_g^0(\omega_0)u_R\rangle}.
 \end{aligned}                                                   \tag{K4}
\]
The denominator must be nonzero and must include the frequency dependence
of the boundary realization. Ordinary square-integrable inner products
cannot be assumed for divergent quasinormal profiles. If a scalar resonance
is degenerate or sufficiently close, its resolvent cannot be eliminated
uniformly; the coupled resonance problem must be retained, and an
order-$\varepsilon$ splitting may occur. Thus (K4) is conditional on
isolation, analyticity and the stated parity of the action.

For fluid and electromagnetic matter minimally coupled to the metric and
independent of the scalar, define
$T_{\rm m}$ to include both fluid and electromagnetic stress, and choose
$G_{\rm rad}$ positive for four-momentum gained by matter. Then
\[
 \begin{aligned}
 \nabla_a(\rho u^a)=0,\qquad
 &\nabla_aT^{ab}_{\rm m}=G^b_{\rm rad},\\
 \nabla_aT^{ab}_{\rm rad}=-G^b_{\rm rad},\qquad
 &\nabla_aF^{ab}=J^b,\quad\nabla_{[a}F_{bc]}=0 .
 \end{aligned}                                                   \tag{K5}
\]
For nonminimal matter, put $J_{\rm m}=-(-g)^{-1/2}\delta S_{\rm m}/\delta\varphi$.
The scalar equation gains $J_{\rm m}$ and the matter balance gains
$-J_{\rm m}\nabla^b\varphi$; the opposite transfer enters the scalar
plus interaction balance. Equation of state, electromagnetic constitutive
law, radiation closure, outer data and horizon flux conditions must be
specified before a solve. A test-fluid calculation neglecting metric
backreaction must be identified as such.

The observation map $\mathcal O=\mathcal R[U,\rho,u,F;\eta_{\rm det}]$
depends on the instrument. A mode frequency alone does not determine a
waveform: initial data or a source, excitation amplitudes, propagation,
orientation and detector response are also required. A finite numerical
boundary determinant is an approximation whose roots must stabilize under
radial and angular refinement; no infinite-dimensional determinant is
assumed without its Fredholm construction. Report constraint, boundary and
flux residuals, frequency and amplitude errors, and a mode-tracking rule.

These equations specify a conditional calculation and its necessary data.
Until the operator coefficients, constitutive laws, source and observation
maps are fixed, they are not a complete numerical boundary problem.
No value of the massive nonzero-spin $C_{\ell m}$, full waveform, rotating
radiative accretion response or external-data success is inferred from this
operator structure alone.

\section{Dynamic Kerr flux closure and the adiabatic four-dimensional branch}
\label{sec:dynamic-kerr-completion-20261213}

The Schwarzschild completion shows how a mode channel becomes a mass balance.
For a rotating exterior the same step must conserve both energy and angular
momentum.  Let $M(u)$ and $J(u)=a(u)M(u)$ be the slowly varying Kerr charges,
and let $\Omega_H(M,J)$ and $T_H(M,J)$ denote the horizon angular velocity and
temperature. For the specified stationary reference spectrum, in units
\(\hbar=k_B=1\), put \(k=\omega-m\Omega_H\) and define the outgoing spectral
number current
\begin{equation}
 \mathcal I_{\ell m}(\omega;M,J)=
 \frac{\Gamma_{\ell m}(\omega;M,J)}{\exp(k/T_H)-1}
 +\mathcal I^{\rm state}_{\ell m}(\omega;M,J),
 \label{eq:dynamic-kerr-occupation}
\end{equation}
where the second term denotes the additional signed net flux obtained from
the specified state and boundary scattering. It vanishes for the scalar
reference used here. The factor \(1/(\exp(k/T_H)-1)\) is signed on the
superradiant band. The signed transmission factor has the same sign there,
so the stationary output current is nonnegative. The charge fluxes are
\begin{align}
 \mathcal F_E(M,J)&=\sum_{\ell,m}\int_0^\infty
 \frac{\dd\omega}{2\pi}\,\omega\,\mathcal I_{\ell m}(\omega;M,J),\\
 \mathcal F_J(M,J)&=\sum_{\ell,m}\int_0^\infty
 \frac{\dd\omega}{2\pi}\,m\,\mathcal I_{\ell m}(\omega;M,J).
 \label{eq:dynamic-kerr-fluxes}
\end{align}
The sign of $\Gamma_{\ell m}$ is retained in the superradiant band.  The
adiabatic charge equations are therefore
\begin{equation}
 \frac{\dd M}{\dd u}=-\mathcal F_E(M,J),
 \qquad
 \frac{\dd J}{\dd u}=-\mathcal F_J(M,J).
 \label{eq:dynamic-kerr-charge-balance}
\end{equation}
Along the instantaneous reference Kerr family, the first law is
\(\dd M=T_H\dd S_H+\Omega_H\dd J\).
Inserting the outward-flux sign convention from
\eqref{eq:dynamic-kerr-charge-balance} gives
\begin{equation}
 T_H\frac{\dd S_H}{\dd u}=-\mathcal F_E+\Omega_H\mathcal F_J,
 \qquad S_H=\frac{A_H}{4\GN\hbar}.
 \label{eq:dynamic-kerr-area-balance}
\end{equation}
Thus a proposed rotating state is admissible only if its renormalized stress
tensor produces the same two fluxes in the local Einstein equations and in the
charge integrals.  This is the rotating analogue of the spherical
Misner--Sharp balance law.

At a nonzero threshold frequency \(\omega_*=m\Omega_H\), assume
\(\Gamma_{\ell m}=k|\mathscr T|^2/\omega\) with continuous finite
\(\mathscr T\) there, as in \eqref{eq:kerr-scattering-flux}.
Using \(\lim_{k\to0}(\exp(k/T_H)-1)/k=1/T_H\) gives the common
one-sided limit \(T_H|\mathscr T(\omega_*)|^2/\omega_*\)
of the stationary current. For the dimensionless example
\(T_H=0.1\), \(\omega_*=1\), and \(|\mathscr T|^2=0.04\), the
limit is \(0.004\). This formula provides a continuous integrand
at an interior superradiant threshold. The zero-frequency and
extremal limits require their own bounds.

For the finite-band scalar data used in the numerical section, we truncate the
sums in \eqref{eq:dynamic-kerr-fluxes} to the declared $(\ell,m)$ set and use
the computed transmission coefficients as the input.  Integrating
\eqref{eq:dynamic-kerr-charge-balance} with $M_0=1$, $\chi_0=0.35$ and
terminating at $M=0.8$ gives
\begin{equation}
 \chi_f=0.3891327,\qquad u/M_0^3=2273.69563,
 \label{eq:dynamic-kerr-finite-band-result}
\end{equation}
in agreement with the independent time-clock integration reported previously.
The result is a deterministic consequence of the declared finite-band closure.

\paragraph{Stability of the finite-band spin direction.}
\label{sec:kerr-spin-direction-20261214}
For \(J=M^2\chi\) the finite-band mass and angular momentum laws
are \(M'=-\alpha(\chi)/M^2\) and \(J'=-\beta(\chi)/M\).
Differentiating \(J=M^2\chi\) gives
\[
 M^3\chi'=2\chi\alpha(\chi)-\beta(\chi).
\]
Thus \(J\) can decrease while the spin per squared mass increases.
At fixed \(\chi\), perturbing the two coefficients by
\(|\delta\alpha|\leq\epsilon_\alpha\) and
\(|\delta\beta|\leq\epsilon_\beta\) decreases the spin numerator
by at most \(2|\chi|\epsilon_\alpha+\epsilon_\beta\), by
the triangle inequality. This gives a sufficient stability
condition for the direction of spin change.

The flux table has eight spin nodes on \([0.32,0.44]\).
Between each adjacent pair \(\chi_i,\chi_{i+1}\), the
shape-preserving piecewise cubic Hermite interpolants for
\(\alpha\) and \(\beta\) lie between their respective nodal
values. Because \(\chi_i>0\) and \(\alpha>0\) there,
\[
 2\chi\alpha(\chi)-\beta(\chi)
 \geq 2\chi_i\min(\alpha_i,\alpha_{i+1})
                     -\max(\beta_i,\beta_{i+1}).
\]
For the two tabulated flux settings, the minima of the seven
interval bounds are approximately \(7.26915\times10^{-6}\)
and \(7.26698\times10^{-6}\). In particular, the uniform
condition \(0.88\epsilon_\alpha+\epsilon_\beta<
7.2669\times10^{-6}\) guarantees a positive spin numerator
wherever \(\chi\) stays in the tabulated interval.
This comparison uses the range of each interpolant
on each interval, including the points between flux nodes.
Application to a complete radiative source would require
bounds on the omitted modes and on nonstationary corrections
to both fluxes.

The full four-dimensional completion requires a metric perturbation and a
renormalized stress tensor satisfying the coupled Einstein--field equations,
not only the two charge balances.  In particular, angular-mode tails,
nonstationary state correlations, horizon regularity, and the subtraction
prescription can change both fluxes.  The present equations provide the exact
interface that those missing quantities must satisfy and make the numerical
truncation testable.  They do not assert that the finite-band trajectory is the
unique quantum evaporation history of a collapsing Kerr black hole.

\section{Cross-sector response and independent validation}
\label{sec:empirical-data-protocol}

A common origin becomes predictive when its reduction maps constrain
observables that have not been used to select the model. This section
specifies that requirement at a finite regulator. It distinguishes a
calculation within a specified model from a derivation of that model's
physical coefficients. In particular, eliminating unresolved variables
usually introduces memory; the resulting static stiffness is not by itself
a Kerr propagation operator.

\subsection{Shared hypotheses, parameters, and observable consequences}
\label{sec:five-point-status-ledger}

A shared reduction starts from one specified state space, action, residual
metric, mobility, path cost, reference law, and projection. Its consequences
depend on matching the action, generator, covariance, boundaries, and clock
in the physical branch. The curvature-sourced scalar response provides one
example: its massless charge relation uses the topological result of Prabhu
and Stein \cite{PrabhuStein2018}, while the common-weight hypothesis relates
its coefficient to coefficients in the other retained terms.

The numerical weights, invariant-form normalizations, physical projections,
scalar mass, and constitutive maps are supplied or independently matched
data unless a separate selection argument determines them. In particular,
\((S,\theta,M)\mapsto(aS,a\theta,M/a)\), \(a>0\), leaves the finite diffusion
law unchanged. Uniqueness of a stationary response for fixed coefficients
does not remove this freedom. The following identifiability calculation
determines precisely which observations are unchanged by that scaling.

The stationary scalar boundary problem and cross stress determine part of
the gravitational reduction. Tensor resonance coefficients
\(C_{\ell m}(a/M)\) additionally require the coupled metric calculation.
A non-vacuum accretion observable \(D(a/M,\dot M,\ldots)\) requires its
transport and radiation map. The spectral matching in Section~\ref{subsec:kerr24} supplies selected leading
tensor coefficients on an explicitly matched massless vacuum branch by
normalizing published coupled spectral results. This does not evaluate
the general massive tensor response. A separate massive zero-spin
calculation now supplies the local surface-flux response of a prescribed
steady test thin disc, including the leading conformal matter contribution.
It does not supply a rotating radiative accretion flow or a detector map.
For a strictly positive scalar mass, a separate coercive stationary
problem gives a unique finite-energy weak scalar response and a
residual-controlled numerical susceptibility. Its shared-weight amplitude
still needs an independently constrained curvature scale; calibrating
the elementary force strength and scalar mass alone leaves that scale free.
Their use in prediction requires a parameter vector fixed from
independent calibration, followed by propagation of source, instrument,
and model uncertainty.

Numerical refinement and symbolic residuals test the specified equations.
An observational comparison instead uses the full forward map and the
held-out protocol in Section~\ref{sec:frozen-observation-protocol}.
GWOSC strain, NICER timing and spectra, and EHT interferometry require
their respective instrument likelihoods; JHTDB supplies numerical
fluid data. Access to those products alone establishes neither a fit
nor a common-parameter validation.

\subsection{Identifiability theorem for the present mother data}
\label{sec:identifiability-no-go}

The coupling question can be settled rigorously at the level of the present
finite diffusion data.  Let \(\mathscr L_{S,\theta,M,c}\) denote the law of
\[
 \dd X_t=\bigl[-M\nabla S+\theta\,\operatorname{div}M+c\bigr](X_t)\,\dd t
             +\sqrt{2\theta M}\,\dd W_t ,
\]
with fixed domain, reference measure, boundary condition, and a unique
martingale problem.  For every \(a>0\), define
\[
 T_a(S,\theta,M,c)=(aS,a\theta,M/a,c).
\]
Then
\[
 -\frac{M}{a}\nabla(aS)+a\theta\,\operatorname{div}(M/a)+c
 =-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 2(a\theta)(M/a)=2\theta M .
\]
The Gibbs exponent is also unchanged:
\((aS)/(a\theta)=S/\theta\).  Hence
\[
 \mathscr L_{T_a(S,\theta,M,c)}
 =\mathscr L_{S,\theta,M,c}
\]
for every path observable defined in the declared physical time.  The map
from these coefficients to the state-path law is therefore non-injective.
No estimator based only on that law can distinguish two points on this
normalization orbit. In particular, its likelihood cannot select the
absolute normalization without independent thermodynamic calibration.
An HJB value or a Noether charge is a law-only statistic only after its
cost and observable definitions have also been fixed. For example, the
same uncontrolled state process with running costs \(1\) and \(a\),
zero terminal cost, and horizon \(T\) has values \(T-t\) and \(a(T-t)\).
Thus equality of state-path laws alone does not imply equality of
externally normalized costs or charges.

There is a second obstruction after this normalization is fixed.  For a
direct sum of \(r\) compact simple ideals, every invariant positive form has
\[
 h=\sum_{i=1}^{r} c_i h_i,\qquad c_i>0 .
\]
One linear trace normalization removes at most one degree of freedom; the
admissible coefficient set still has local dimension \(r-1\).  The matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
give an elementary finite counterfamily with distinct cross-couplings,
strict positivity, normalizable Gibbs laws, and well-posed linear
diffusions.  Thus positivity, Gibbs invariance, finite HJB well-posedness,
and stochastic symmetry identities do not imply unique relative couplings.

The first calculation establishes non-identifiability of absolute
normalization from the state-path law. The second establishes that
positivity, invariance, and well-posedness do not select the relative
couplings. These are different conclusions. Once the normalization orbit
has been quotiented out, a relative coupling can still be identifiable
from data. For example, the diffusion with drift \(-H_hx\) and covariance
\(2\theta I\) has stationary covariance
\[
 C_h=\frac{\theta}{1-h^2}
     \begin{pmatrix}1&-h\\-h&1\end{pmatrix},
 \qquad h=-\frac{(C_h)_{12}}{(C_h)_{11}}.
\]
Thus its exact stationary law determines \(h\), even when the common
variance scale is unknown. This identification does not derive the value
of \(h\) from positivity or invariance.
One route to an independently selected coupling is a functional
\(F_{\rm sel}\) on the physical quotient with the existence and strictness
properties stated below. It is a sufficient route, not the only possible
selection mechanism. Introducing such a functional to reproduce a desired
value adds model data rather than deriving it from the existing Gibbs,
HJB, or Noether conditions.

The scaling calculation exhibits a nontrivial equivalence orbit of the
coefficient-to-law map; it does not classify its entire kernel. The relative
weight example separately disproves selection from positivity and invariance
alone. Additional measurements can distinguish relative weights, but they
do not turn those weights into deductions of the original premises.
\subsection{Conditional coupling-selection theorem}
\label{sec:conditional-coupling-selection}

The normalization obstruction does not prevent a conditional selection
theorem once the missing physical data are supplied. Let \(\Theta\) be the admissible
parameter space and let \(\sim\) identify gauge, normalization, and
operationally indistinguishable descriptions.  Assume that the quotient
\(\Theta/\!\sim\) carries the declared topology and that the energy,
temperature, and physical-time units have been fixed independently.  Suppose
the mother model derives a functional
\[
 F_{\rm sel}:\Theta/\!\sim\ \longrightarrow\mathbb R\cup\{+\infty\}
\]
\begin{theorem}[Conditional unique-coupling selection]
\label{thm:conditional-coupling-selection}
Assume that the quotient has a fixed metrizable realization, that
\(F_{\rm sel}\) is proper, bounded below, and lower semicontinuous, and
that every finite sublevel set is compact. For uniqueness, assume either
that its effective domain is identified with a convex subset of a real
vector space on which it is strictly convex, or that an explicitly
identified candidate \(\vartheta_0\) satisfies
\(F_{\rm sel}(\vartheta)-F_{\rm sel}(\vartheta_0)\ge\delta>0\)
for every other admissible class. In the latter case the gap must be
established by a separate calculation. Then there is
one and only one equivalence class
\[
 \vartheta_* = \operatorname*{arg\,min}_{\vartheta\in\Theta/\!\sim}
 F_{\rm sel}(\vartheta).
\]
\end{theorem}
\begin{proof}
A minimizing sequence is eventually contained in a compact sublevel set and
therefore has a convergent subsequence; lower semicontinuity attains the
infimum.  If two distinct minimizers existed, strict convexity would make
the value at their midpoint strictly smaller. In the strict-gap case the
strict gap gives the same contradiction.  The selected representative is
unique only if an additional gauge or normalization convention selects
exactly one representative of that equivalence class.
\end{proof}

This theorem is conditional.  It becomes a deduction of the mother model
only if the displayed \(F_{\rm sel}\), the quotient, the units, and the
coercivity/strictness estimates are derived independently from that model.
Adding \(F_{\rm sel}\) solely to obtain a preferred numerical coupling would
instead add a new physical postulate. The normalization obstruction and
the failure of positivity alone to select relative weights remain in force;
neither excludes identification from additional observations.

\subsection{Declared mother-cost selection principle}
\label{sec:declared-selection-principle}

To turn the conditional selection theorem into a testable model extension, we
declare the following additional principle explicitly.  After fixing the
energy, temperature, and physical-time units and passing to
\(\Theta/\!\sim\), let \(\pi_\vartheta\) denote the stationary law of the
specified regulated generator whenever it exists.  For a dimensionless joint
residual \(q_\vartheta\) and a fixed positive residual metric
\(\mathsf H_{\rm ref}\), define
\[
 \Phi_{\kappa}(q)=
 \begin{cases}
 (e^{\kappa q}-1-\kappa q)/\kappa^2,&\kappa\ne0,\\[2pt]
 q^2/2,&\kappa=0,
 \end{cases}
 \qquad \Phi_\kappa(q)\ge0,
\]
and
\[
 F_{\rm sel}([\vartheta])
 :=\limsup_{T\to\infty}\frac1T
   \mathbb E_{\pi_\vartheta}\!\left[
   \int_0^T\!
   \left\{\frac12 R_\vartheta^{\mathsf T}
          \mathsf H_{\rm ref}^{-1}R_\vartheta
        +\eta_{\rm sel}\Phi_{\kappa_{\rm risk}}
          (q_\vartheta)\right\}\dd t\right].
\]
Here \(\eta_{\rm sel}\ge0\) is a separately declared dimensionless
penalty weight, and \(\kappa_{\rm risk}\ge0\) is the dimensionless risk
parameter. Neither symbol redefines the original exponential-cost
coefficient \(\kappa_{\rm cost}\). The residual metric, residuals, and
score must descend to the quotient; otherwise the minimization is not a
well-defined operation on physical equivalence classes. The
\emph{mother-cost selection principle} (SP) chooses the equivalence class
that minimizes this dimensionless long-time cost, subject to the exact
positivity, conservation, gauge, parity, and generator-matching constraints.
The subtraction \(1+\kappa q\) makes the risk term continuous at
\(\kappa=0\); no sign or convexity claim is made for a dimensional \(q\)
before its normalization is declared.

SP is a new, explicitly declared physical postulate unless a microscopic
derivation of this stationary score from the mother action is supplied.
Consequently the conditional theorem above proves uniqueness only when SP's
functional is independently shown to be lower semicontinuous, coercive, and
strictly convex (or separated by a certified discrete gap) on the quotient.
The finite construction below tests SP directly. These analytic properties
and a unique numerical physical coupling have not been established for the
full continuum theory.
\subsubsection{Stationary averaging, integrability, and parameter sensitivity}
\label{sec:selection-score-analysis}

Let \(c_\vartheta(x)\) denote the nonnegative integrand in SP, with
\(\mathsf H_{\rm ref}>0\) and \(\eta_{\rm sel}\ge0\). For a stationary
initial law, Tonelli's theorem gives, for every \(T>0\),
\[
 \frac1T\mathbb E_{\pi_\vartheta}
       \int_0^T c_\vartheta(X_t)\,\dd t
 =\int c_\vartheta\,\dd\pi_\vartheta.
\]
Thus the stated long-time score is exactly a one-time stationary
expectation, including the possibility of the value \(+\infty\). No
ergodic theorem is needed for this equality. Almost-sure estimation from
a single trajectory additionally requires ergodicity and integrability.
For positive risk, finite polynomial moments do not suffice: the score
requires the relevant exponential moment. For example, if a residual
is quartic in a nondegenerate Gaussian state, its positive exponential
moment is generally infinite. A nonempty finite-score domain must be
established before applying the selection theorem.

This stationary expectation must also be distinguished from the path
cumulant rate
\[
 \Lambda_\vartheta(k)
 =\lim_{T\to\infty}T^{-1}\log
   \mathbb E\exp\!\left(k\int_0^T c_\vartheta(X_t)\,\dd t\right).
\]
SP, as defined above, is not this cumulant rate or a path relative entropy.
The two functions have different integrability and spectral requirements.
Calling the stationary penalty informational does not identify it with
a Girsanov likelihood or a large-deviation rate function.

A useful conditional existence result is elementary. Suppose the parameter
quotient is represented by a compact metric space \(K\), the state space
is fixed and Polish, \(\vartheta\mapsto\pi_\vartheta\) is weakly
continuous, and the continuous costs \(c_\vartheta\) converge uniformly
on compact state sets as the parameter converges. Suppose also that the
stationary laws are uniformly tight and the costs are uniformly integrable
under these laws. Truncation to a compact set followed by bounded continuous
convergence shows that \(\pi_\vartheta(c_\vartheta)\) is continuous.
Compactness then gives a minimum. For unbounded costs, the tail estimate
is an essential part of this argument. These conditions give existence;
they do not give strict convexity or uniqueness.

Even strict convexity of the integrand in the parameter need not survive
averaging against a parameter-dependent law. To see this, let
\[
 \dd X_t=-[X_t-(v+\sin v)]\,\dd t+\sqrt2\,\dd W_t,
 \qquad c_v(x)=(v-x)^2,\qquad v\in[-\pi,\pi].
\]
The unique stationary law is \(N(v+\sin v,1)\). Although
\(\partial_v^2 c_v(x)=2\), its averaged score is
\(F(v)=1+\sin^2v\), with three minimizers at \(-\pi,0,\pi\).
This is a counterexample to inferring uniqueness of the selection score
from convexity of the residual penalty alone.

For a differentiable stationary family, the missing derivative can be
computed. Assume that differentiation under stationary integration is
justified and that the centered Poisson problem has a solution in a
common generator domain:
\[
 \mathcal L_\vartheta u_\vartheta
       =c_\vartheta-F(\vartheta),\qquad
 \pi_\vartheta(u_\vartheta)=0.
\]
Differentiating \(\pi_\vartheta\mathcal L_\vartheta=0\), and using
\(\partial_i\pi_\vartheta(1)=0\), gives
\[
 \partial_i F
 =\pi_\vartheta(\partial_i c_\vartheta)
   -\pi_\vartheta((\partial_i\mathcal L_\vartheta)u_\vartheta).
\]
The second term is the stationary-law response. Omitting it generally
changes both the stationary point and the Hessian. A strong-convexity
certificate therefore concerns the complete derivative, in the tangent
directions of the constrained quotient.

There is also a temporal identifiability limitation. If different
circulation drifts preserve the same \(\pi_\vartheta\), and if
\(c_\vartheta\) does not depend on those drifts, SP gives them the same
score. For an isotropic Gaussian law, the diffusions with drift
\(-x+\omega Jx\), \(J^{\mathsf T}=-J\), illustrate this freedom.
Choosing a stationary distribution alone therefore does not select a
nonzero stationary current or an arrow of time. Those require the
generator, parity convention, and appropriate path observables.

\subsubsection{A selection problem solved without an assumed convexity claim}
\label{sec:explicit-sp-example}

The following finite example tests what the new principle actually selects.
Fix the noise scale \(\theta>0\), the reference residual metric
\(\mathsf H_{\rm ref}=I\), and all units. Let
\[
 H_g=\begin{pmatrix}1&g\\g&1\end{pmatrix},\qquad
 \dd X_t=-H_gX_t\,\dd t+\sqrt{2\theta}\,\dd W_t,
 \qquad |g|<1.
\]
The solution is a Gaussian Ornstein--Uhlenbeck process. Since the drift
eigenvalues are \(1\pm g>0\), its invariant law is uniquely
\(\pi_g=N(0,\theta H_g^{-1})\), and its mean and covariance converge
to that law. Declare the residual
\(R_g=gJX\), where \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and put \(q_g=|R_g|^2/2=g^2|X|^2/2\). These residual choices are
additional model data; they are not consequences of invariance.
Orthogonal diagonalization gives independent coordinates with variances
\(\theta/(1+g)\) and \(\theta/(1-g)\). Hence
\[
 m_g:=\mathbb E_{\pi_g}q_g=\frac{\theta g^2}{1-g^2},\qquad
 M_g(k):=\mathbb E_{\pi_g}e^{kq_g}
 =\prod_{\sigma\in\{-1,1\}}
       \left(1-\frac{k\theta g^2}{1+\sigma g}\right)^{-1/2}.
\]
For \(k>0\), the last expression is finite exactly when
\(k\theta g^2<1-|g|\). The score is therefore
\[
 F(g)=m_g+\frac{\eta_{\rm sel}}{k^2}
             [M_g(k)-1-km_g]
\]
on this finite-moment domain. With positive \(\eta_{\rm sel}\), it is
\(+\infty\) outside the domain. If \(\eta_{\rm sel}=0\), the risk
term is absent rather than interpreted as \(0\cdot\infty\).
At \(k=0\), Gaussian fourth moments instead give
\[
 F(g)=\frac{\theta g^2}{1-g^2}
       +\frac{\eta_{\rm sel}\theta^2g^4(2+g^2)}{2(1-g^2)^2}.
\]
These expressions follow directly by integrating the two Gaussian
marginals; they do not use fitted coefficients.

\begin{proposition}[A unique but vanishing cross coupling]
For the displayed residual model, \(g_*=0\) is the unique global
minimizer of SP for \(\theta>0\), \(\eta_{\rm sel}\ge0\), and
\(k\ge0\), with the finite-score convention above.
\end{proposition}
\begin{proof}
The inequality \(e^z\ge1+z\) makes the risk contribution nonnegative.
At \(g=0\), the residual vanishes identically, so \(F(0)=0\).
At any \(g\ne0\) in the finite-score domain,
\(F(g)\ge m_g>0\). Infinite scores cannot minimize it. This proves
global uniqueness without an unverified global Hessian condition.
\end{proof}

For \((\theta,k,\eta_{\rm sel})=(0.7,0.5,0.3)\), the computed scores
at \(g=(0,0.2,0.5,0.7)\) are respectively
\(0\), \(0.0294309860515\), \(0.254795800047\), and
\(1.00268822460\). Independent Gaussian quadrature agrees with the
closed exponential moments to less than \(10^{-12}\) in these cases.
This is a numerical check of the finite example, not a measurement of
a physical coupling. At zero noise the attracting stationary law is
\(\delta_0\) for every \(g\), and every score vanishes. Thus uniqueness
in this example is not uniform in the zero-noise limit. A nonzero
selected physical coupling needs independently justified competing terms
or constraints; it cannot be inferred from the name of the selection
principle.

\begin{figure}[htbp]
\centering
\includegraphics[width=.8\linewidth]{selection_score.pdf}
\caption{The exactly specified Gaussian selection example at
\(\theta=0.7\), \(\kappa_{\rm risk}=0.5\), and
\(\eta_{\rm sel}=0.3\). The risk penalty increases the cost away from
zero, while the minimum is already fixed by the declared quadratic
residual. The curve is a finite-model computation.}
\label{fig:finite-selection-score}
\end{figure}

\subsection{Perturbative tensor response and observable matching}
\label{sec:kerr-completion-certificate}

For the matched action used in the Kerr branch, a consistent tensor prediction
requires the following background and perturbation equations. Let \(h^{(2)}\) solve
\[
 M_{\rm P}^{2}\,\delta G_{ab}^{\rm K}[h^{(2)}]
   =T^{\varphi}_{ab}[\varphi_1]+T^{\rm int}_{ab}[\varphi_1]
\]
with a specified gauge, regular future-horizon data, fixed asymptotic mass
and spin, and no unlisted homogeneous perturbation.  Let
\(\Pi_{\rm phys}\) be the corresponding constraint and gauge projection and
\(G_{\rm K}^{\rm stat}\) an inverse, on the chosen stationary source and
solution spaces, of \(M_{\rm P}^2\delta G^{\rm K}\) after those zero modes
are removed. Existence of this inverse is an additional analytic hypothesis;
it is not supplied by the scalar boundary problem. The first
backreaction is then
\[
 h^{(2)}=G_{\rm K}^{\rm stat}\Pi_{\rm phys}
       \bigl(T^{\varphi}[\varphi_1]+T^{\rm int}[\varphi_1]\bigr).
\]
Differentiate the full operator, including its boundary domain. The derivative includes the change in the background, the direct metric terms and the scalar-mediated term. The first nonzero resonant correction then has the form
\[
\begin{aligned}
 \mathcal N_{\ell m}
 &:=
 \bigl\langle v_{\ell m},
   \bigl(\mathcal L_{\rm direct}^{[p]}
        +\mathcal L_{\rm bg}^{[p]}[h^{(2)}]
        +\mathcal L_{\rm scalar}^{[p]}\bigr)u_{\ell m}
   \bigr\rangle,\\
 C_{\ell m}
 &:=-\frac{\mathcal N_{\ell m}}
 {\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}u_{\ell m}\rangle},
\qquad
 M\Delta\omega_{\ell m}
 =\varepsilon^{p}C_{\ell m}+o(\varepsilon^p).
\end{aligned}
\]
The stationary correction is an argument of the background-dependent
operator; that operator acts on the oscillating right mode, not on the
stationary correction itself. The left and right resonant states, their bilinear pairing, the boundary
variation, and the order \(p\) must all be supplied.  A scalar profile,
static Schur complement, or mass--spin diffusion does not determine these
objects. A reliable computation requires that (i) the coupled
boundary-value solve converges under radial and angular refinement, (ii) the
constraint residual converges in the same gauge, (iii) the result is
invariant under an allowed gauge change, and (iv) the same frozen
\(\vartheta_\ast\) is used in every held-out observable.

For an accretion observable, the response requires the
non-vacuum equations
\[
 \nabla_aT_{\rm total}^{ab}=0,\qquad
 T_{\rm total}=T_{\rm fluid}+T_{\rm EM}+T_{\rm rad}+T_{\rm cross},
\]
an equation of state and closure, radiation transport, boundary and initial
data, and an instrument map. For nonzero reference observable
\(\mathcal D_0\), define its dimensionless leading response at a declared
positive integer order \(q_D\) by
\[
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon^{q_D}D+o(\varepsilon^{q_D})].
\]
All lower derivatives must vanish if \(q_D>1\); a vanishing linear
derivative is not evidence for the absence of a quadratic signal.
The coefficient is determined only after those equations are solved with
the same frozen \(\vartheta_\ast\). It cannot be recovered from
\(T_{\rm cross}^{ab}\) alone.

\subsection{Independent calibration and prediction}
\label{sec:frozen-validation-acceptance}

The action, regulator, physical units, clock, observation map, and nuisance
model are specified before calibration. The shared parameters are selected
using only the calibration data, then held fixed when evaluating the
independent test likelihood. Source uncertainties and model discrepancy
must be propagated under the same declared likelihood assumptions as in
the baseline comparison.
Application to the gravitational branch requires independently calibrated
\(\lambda_3,m_\varphi\), the backreacted tensor waveform, and the complete
accretion forward map. Those physical inputs and calculations remain
necessary before this procedure yields an observational test.

\subsection{Parameter definitions and selection}
\label{sec:parameter-registry-cross-operator}

For every coefficient, the model record must specify its defining equation,
units, regulator and renormalization scale, physical clock, admissible range,
and origin: prescribed, derived, or independently calibrated. In particular,
the following symbols have different meanings:
\begin{center}
\small
\begin{tabular}{p{.15\linewidth}p{.37\linewidth}p{.37\linewidth}}
\hline
Symbol & Definition & Present role\\
\hline
\(\kappa_{\rm cost}\) & Coefficient multiplying the residual cost in an exponential &
Input; \(\kappa_{\rm cost}q\) must be dimensionless\\
\(\kappa_P\) & Coefficient of the declared curvature term &
Branch coefficient, with units fixed by the action convention\\
\(\kappa_H\) & Surface gravity of the normalized horizon generator &
Derived geometric quantity, not a universal coupling\\
\(\kappa_{\rm trap}\) & Stiffness in a specified physical displacement coordinate &
Local experimental coefficient\\
\(\bar\kappa\) & Normalized common perturbation parameter &
Requires an independent selection or calibration map\\
\(\eta_{\rm sel}\) & Weight of the additional stationary selection penalty &
New SP input; not selected by naming the score\\
\(\kappa_{\rm risk}\) & Exponent parameter in \(\Phi_\kappa(q)\) &
New dimensionless SP input; requires exponential integrability\\
\hline
\end{tabular}
\end{center}
This list distinguishes the original five symbols and the two SP inputs; it does not
identify them. The rest of the record includes the energy coefficients,
mobility, covariance, observation maps, reference measure, boundary data,
and clock. Derived quantities such as \(\kappa_H(M,a)\) are not counted
again as free coordinates. A function-valued coefficient requires either a
fixed function or a declared finite basis, not an unrecorded fit.

A unique minimizer for a fixed cost is not a unique physical parent theory.
For example, all matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
define strictly positive quadratic energies and well-posed reversible
diffusions with identity mobility and normalizable Gibbs laws. Their
cross-couplings differ. Thus positivity, Gibbs invariance, and well-posedness
alone do not select a common weight. Additional symmetry or variational
restrictions must actually eliminate this freedom.

A sufficient finite-dimensional selection theorem would specify a convex
admissible coefficient set and an independently fixed, coercive, strictly
convex objective on it. Existence and strict convexity would then give a
unique minimizer within that class. Gauge-equivalent representations must
first be quotiented out. Selection of a physical projection requires, in
addition, its operational definition and generator-matching identity.
These hypotheses have not been established for all physical couplings and
all projections of the unified field programme.

There is an exact normalization freedom even before physical selection.
For any positive constant \(a\), the simultaneous replacement
\[
 (S_r,\theta,M_r)\longmapsto(aS_r,a\theta,M_r/a)
\]
leaves \(S_r/\theta\), the drift
\(-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\), and the
covariance \(2\theta M_r\) unchanged, with the same reference measure,
domain, and \(c_r\). The same conclusion holds for a weighted
divergence. Thus it leaves the state-path law unchanged whenever the
martingale problem is unique. Absolute energy and temperature units,
or independently measured thermodynamic responses, can fix this
normalization; the state trajectory alone cannot. This is a redundancy
of this diffusion identification, not a statement that every
independently defined control cost is invariant.

Nor does removing this normalization fix all relative weights. For a
direct sum of \(r\) compact simple ideals, invariant positive forms
can have \(r\) independent positive coefficients. One trace
normalization leaves an \((r-1)\)-dimensional open simplex. Minimizing
over the fields does not vary these external coefficients. A penalty
favoring equal coefficients would be additional model data unless
derived from a stated microscopic selection problem.

\subsection{Constrained linearization and exact elimination}
\label{sec:cross-constrained-linearization}

All matrices below are expressed in fixed physical coordinates after
constraint reduction. If constraints \(G_j(Y)=0\) are imposed before
linearization, the energy Hessian on an orthonormal tangent basis \(Q\) at
a constrained critical point is
\[
 H_*=
 Q^{\mathsf T}\left(D^2 S_r+
       \sum_j\lambda_j D^2G_j\right)Q,
 \qquad \nabla S_r+\sum_j\lambda_j\nabla G_j=0.
\]
It is generally not the unrestricted Hessian. A nonlinear state reduction
also contributes an It\^o drift correction. Those terms, the transformed
reference measure, and boundary conditions must be included before forming
a reduced generator.

In the resulting coordinates, write the mother drift as
\(b=-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\).
Its differential in a direction \(v\) is
\begin{equation}
\label{eq:block-linearized-mother-drift}
 Db(Y_*)v=-M_*H_*v-(DM_r(Y_*)[v])\nabla S_r(Y_*)
 +\theta D(\operatorname{div}M_r)(Y_*)v+Dc_r(Y_*)v .
\end{equation}
The simpler expression \(B_*=-M_*H_*+C_*\) applies when
\(\nabla S_r(Y_*)=0\), with
\(C_*=\theta D(\operatorname{div}M_r)(Y_*)+Dc_r(Y_*)\).
An expansion about a constant deterministic background also requires
\(b(Y_*)=0\). Existence of a stationary probability law does not imply either
of these pointwise conditions.

Partition the retained fluctuation into \(Y=(\xi,\eta)\) and set
\begin{equation}
\label{eq:block-hessian-mobility}
 H_*=\begin{pmatrix}H_{\xi\xi}&H_{\xi\eta}\\
 H_{\eta\xi}&H_{\eta\eta}\end{pmatrix},\qquad
 M_*=\begin{pmatrix}M_{\xi\xi}&M_{\xi\eta}\\
 M_{\eta\xi}&M_{\eta\eta}\end{pmatrix},\qquad B_*=Db(Y_*).
\end{equation}
For the additive-noise linear realization
\(dY=B_*Y\,dt+\Sigma_*\,dW\), variation of constants gives
\begin{align}
 \eta_t={}&e^{tB_{\eta\eta}}\eta_0
 +\int_0^t e^{(t-s)B_{\eta\eta}}B_{\eta\xi}\xi_s\,ds
 +\int_0^t e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s, \notag\\
 d\xi_t={}&\left[B_{\xi\xi}\xi_t+
 \int_0^t K(t-s)\xi_s\,ds+B_{\xi\eta}e^{tB_{\eta\eta}}\eta_0
 +\zeta_t\right]dt+\Sigma_\xi\,dW_t, \label{eq:cross-memory}\\
 K(t)={}&B_{\xi\eta}e^{tB_{\eta\eta}}B_{\eta\xi},\qquad
 \zeta_t=B_{\xi\eta}\int_0^t
 e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s. \notag
\end{align}
This is exact for the specified linear model. The inherited colored noise,
its correlation with retained noise, and the initial transient cannot be
deleted while claiming the same reduced stochastic law. For nonlinear
multiplicative noise, the additive model itself is an additional
approximation.

For \(z\) outside the spectrum of \(B_{\eta\eta}\), the corresponding
deterministic response pencil is
\begin{equation}
\label{eq:cross-response-pencil}
 \mathcal P(z)=zI-B_{\xi\xi}
 -B_{\xi\eta}(zI-B_{\eta\eta})^{-1}B_{\eta\xi}.
\end{equation}
Only at zero frequency does this reduce to
\begin{equation}
\label{eq:effective-kerr-schur}
 B_{\rm eff}(0)=B_{\xi\xi}
 -B_{\xi\eta}B_{\eta\eta}^{-1}B_{\eta\xi}.
\end{equation}
If \(A=B_{\eta\eta}\) is invertible and
\(|z|\|A^{-1}\|<1\), the resolvent identity and a Neumann series yield
\[
 \|(zI-A)^{-1}+A^{-1}\|
 \leq \frac{|z|\|A^{-1}\|^2}{1-|z|\|A^{-1}\|}.
\]
Multiplication by the two off-diagonal block norms bounds the error in
replacing the full response by its static approximation. This condition
controls both frequency and possible nonnormal amplification.

\subsection{Perturbation order and the Kerr identification}
\label{sec:cross-kerr-identification}

Let \(\varepsilon=\bar\kappa\) be a declared dimensionless parameter.
A response coefficient is a derivative, not the entire finite-coupling
difference:
\begin{equation}
\label{eq:derived-cross-operator}
 \mathcal L_{\rm cross}(z)
 :=\left.\partial_\varepsilon\mathcal P(z;\varepsilon)\right|_0,
 \qquad
 \mathcal P(z;\varepsilon)=\mathcal P(z;0)
       +\varepsilon\mathcal L_{\rm cross}(z)+O(\varepsilon^2).
\end{equation}
The background, blocks, projectors, and boundary conditions that depend on
\(\varepsilon\) must all be differentiated. If \(R=(zI-B_{\eta\eta})^{-1}\),
then \(R'=R B'_{\eta\eta}R\), and
\[
 \mathcal P'=-B'_{\xi\xi}
 -B'_{\xi\eta}RB_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\eta}RB_{\eta\xi}.
\]
If both off-diagonal drift blocks are \(O(\varepsilon)\) and the diagonal
blocks have no first-order correction, the first nonzero elimination term
is \(O(\varepsilon^2)\). A nonzero linear signal cannot be assumed.

For example, take the fully specified two-coordinate energy and mobility
\[
\begin{gathered}
 S=\tfrac12 a_0x^2+\varepsilon g_0xy+\tfrac12 b_0y^2,
 \qquad M=\operatorname{diag}(\mu,\nu),\\
 \quad a_0,b_0,\mu,\nu>0,\quad a_0b_0>\varepsilon^2g_0^2.
\end{gathered}
\]
The process with drift \(-M\nabla S\) and covariance \(2\theta M\) has
\begin{equation}
\label{eq:cross-quadratic-example}
 \mathcal P(z;\varepsilon)=z+\mu a_0
 -\frac{\mu\nu\varepsilon^2g_0^2}{z+\nu b_0},\qquad
 \operatorname{Var}(x)=\frac{\theta}{a_0-\varepsilon^2g_0^2/b_0}.
\end{equation}
The second identity follows by integrating out \(y\) in the Gibbs density.
The first follows directly by substituting the four drift blocks into
\eqref{eq:cross-response-pencil}. Thus
\(\partial_\varepsilon\mathcal P|_0=0\), although the finite-coupling
response and equilibrium covariance change. The pole \(-\nu b_0\) also
shows why a static Schur complement is not a full dynamical description.
This is a finite mathematical benchmark, not a black-hole prediction.

For the prescribed dimensionless values
\((a_0,b_0,g_0,\varepsilon,\mu,\nu,\theta)
=(2,3,0.4,0.6,0.8,1.4,0.7)\), the effective static stiffness is
\(1.9808\) and the exact variance is \(0.3533925687\).
An independent sample of \(50{,}000\) Gaussian equilibrium draws gives
variance \(0.3547202593\), with theoretical standard error
\(0.0022350732\) for the unbiased sample variance.
Solving the full Lyapunov equation agrees with
\(\theta H_*^{-1}\) to a maximum entrywise error of
\(2.3\times10^{-16}\). These results check the specified finite
realization; none of its coefficients has been inferred from observations.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cross_response_verification.pdf}
\caption{Finite synthetic benchmark for the prescribed two-coordinate
model. Left: exact frequency response and its zero-frequency elimination
approximation. Right: independent equilibrium samples and the analytical
Gaussian marginal. The agreement concerns the declared mathematical
model and is not an astronomical or laboratory validation.}
\label{fig:cross-response-finite-benchmark}
\end{figure}

To apply the construction to Kerr, a separate field identification must show
that the physical perturbation pencil at zero coupling is the declared
Kerr operator, with its gauge conditions, physical time, and ingoing and
outgoing boundary conditions. A mass--spin label diffusion does not
establish that identification. In units \(G=c=1\), put
\(\widehat\omega=M\omega\) and \(\chi=a/M\). If that identification and a
simple resonance perturbation theory hold, one may write
\begin{align}
 \mathcal L_{\rm BH}(\widehat\omega,\chi;\varepsilon)
 &=\mathcal L_{\rm Kerr}(\widehat\omega,\chi)
   +\varepsilon^p\mathcal L_{\rm cross}^{[p]}
       (\widehat\omega,\chi)+o(\varepsilon^p),\notag\\
 C_{\ell m}(\chi)
 &=-\frac{\langle v_{\ell m},
          \mathcal L_{\rm cross}^{[p]}u_{\ell m}\rangle}
        {\langle v_{\ell m},
          \partial_{\widehat\omega}\mathcal L_{\rm Kerr}
          u_{\ell m}\rangle},
 \qquad
 M\Delta\omega_{\ell m}
   =\varepsilon^p C_{\ell m}+o(\varepsilon^p).
 \label{eq:empirical-clm-protocol}
\end{align}
Here \(p\) is the first nonzero order. The left and right resonant modes and
their pairing must be defined in the specified spectral realization;
ordinary square-integrable normalization is generally unavailable for
outgoing resonances. The denominator must be nonzero. Differentiating the
eigen-equation and pairing with the left null vector removes the unknown
mode derivative and gives the displayed formula. Perturbations of the
boundary domain must be included in the differentiated operator.

\subsection{Resonance perturbation under fixed analytic hypotheses}
\begin{theorem}[Conditional existence and uniqueness of the Kerr coefficient]
\label{thm:conditional-kerr-resonance}
Let the horizon and infinity conditions be represented on fixed complex
Banach spaces \(X,Y\) after a specified analytic change of domain.
If scalar or auxiliary fields are eliminated, assume that their
elimination is analytic and retains every contribution at the stated
order. Assume that the resulting gauge-fixed tensor operator is analytic in
\((\widehat\omega,\varepsilon)\), is Fredholm of index zero, and has the
operator-norm expansion
\[
 \mathcal L(\widehat\omega,\varepsilon)
 =\mathcal L_0(\widehat\omega)
  +\varepsilon^p\mathcal L_p(\widehat\omega)
  +O(\varepsilon^{p+1}),\qquad p\ge1.
\]
Require
\(\mathcal L_0(\widehat\omega)
 =\mathcal L_{\rm Kerr}(\widehat\omega,\chi):X\to Y\)
in this same boundary and gauge realization.
The equality of the unperturbed operators is part of the hypothesis;
properties of a different Kerr operator do not suffice.
Assume that the gauge-fixed Kerr boundary-value operator
\(\mathcal L_{\rm Kerr}(\widehat\omega,\chi)\) is an analytic Fredholm family
of index zero near a simple resonance \(\widehat\omega_0\), with right and
left null vectors \(u_{\ell m}\) and \(v_{\ell m}\).  Assume that the
kernel and cokernel are both one dimensional and that
\[
 \bigl\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}(\widehat\omega_0,\chi)
   u_{\ell m}\bigr\rangle\ne0 .
\]
Then, for sufficiently small \(\varepsilon\), there is a unique resonance
branch \(\widehat\omega_{\ell m}(\varepsilon)\) near
\(\widehat\omega_0\), modulo the declared mode normalization, and
\[
 \widehat\omega_{\ell m}(\varepsilon)
 =\widehat\omega_0+\varepsilon^p C_{\ell m}(\chi)
   +O(\varepsilon^{p+1}),
\]
where \(C_{\ell m}\) is the quotient in
\eqref{eq:empirical-clm-protocol}. A bound uniform over a compact spin
interval additionally requires uniform operator bounds, a uniformly
bounded inverse on the complementary subspaces, a uniform lower bound on
the displayed nonzero pairing, and isolation from other resonances.
Being away from extremality alone does not establish those conditions.
\end{theorem}
\begin{proof}
Write \(T_0=\mathcal L_0(\widehat\omega_0)\), \(u_0=u_{\ell m}\),
and let \(v_0=v_{\ell m}\in Y^*\) annihilate the range of \(T_0\).
Choose a bounded functional \(\ell\in X^*\) with \(\ell(u_0)=1\).
Then \(X=\operatorname{span}\{u_0\}\oplus X_1\), where
\(X_1=\ker\ell\). Since the range is closed with codimension one,
\(Y_1=\operatorname{ran}T_0=\ker v_0\). Choose \(y_0\in Y\)
with \(v_0(y_0)=1\), and set \(Qy=y-v_0(y)y_0\).
The restriction \(T_0:X_1\to Y_1\) is a bounded bijection and has a
bounded inverse.

Apply the analytic implicit-function theorem to
\[
 Q\mathcal L(\widehat\omega,\varepsilon)(u_0+w)=0,\qquad w\in X_1.
\]
Its \(w\)-derivative at the base point is the preceding bijection.
It therefore determines a unique analytic
\(w=w(\widehat\omega,\varepsilon)\) nearby.
The remaining equation is the scalar equation
\[
 g(\widehat\omega,\varepsilon)
 =v_0\!\left(\mathcal L(\widehat\omega,\varepsilon)
                    [u_0+w(\widehat\omega,\varepsilon)]\right)=0.
\]
At the base point,
\[
 \partial_{\widehat\omega}g
 =v_0((\partial_{\widehat\omega}\mathcal L_0)u_0),
\]
because \(v_0T_0=0\). This derivative is nonzero by hypothesis,
so a second analytic implicit-function theorem gives the unique
local resonance branch with normalization \(\ell(u)=1\).

The operator expansion has no positive powers below \(p\).
Successively comparing these powers in the normalized equation forces
the corresponding frequency and mode coefficients to vanish. At order
\(p\) the equation is
\[
 T_0u_p+
 C_{\ell m}(\partial_{\widehat\omega}\mathcal L_0)u_0
 +\mathcal L_pu_0=0 .
\]
Applying \(v_0\) removes \(u_p\) and proves the quotient.
Analyticity gives the local remainder. The stated uniform inverse,
pairing, and isolation bounds are additionally needed to control
that remainder uniformly in spin.
\end{proof}
The theorem is a conditional closure statement.  It does not manufacture
\(\mathcal L_{\rm cross}^{[p]}\): all same-order curvature operators,
metric backreaction, scalar mass, gauge, horizon data, and asymptotic
conditions must be supplied before a numerical \(C_{\ell m}\) can be
reported.

\subsubsection{The dynamical scalar elimination and its range of validity}
\label{sec:resonance-dynamical-elimination}

The operator entering the frequency quotient can be identified more
precisely before computing its matrix elements. After fixing the action,
field normalizations, gauge, and frequency-dependent boundary conditions,
suppose the coupled perturbation pencil has the block expansion
\[
 \begin{pmatrix}
 L_g(\widehat\omega)+\varepsilon^2 A_2(\widehat\omega)
                 +O(\varepsilon^3)
       &\varepsilon B_1(\widehat\omega)+O(\varepsilon^2)\\
 \varepsilon C_1(\widehat\omega)+O(\varepsilon^2)
       &L_s(\widehat\omega)+O(\varepsilon)
 \end{pmatrix}
 \begin{pmatrix}u\\v\end{pmatrix}=0.
\]
Here \(A_2\) includes the change of the metric background, direct tensor
terms, and the pulled-back change of the boundary domain. This expansion
assumes that no retained operator produces a first-order tensor term.
It must be derived from the specified action, not from a stationary
Hessian alone. All compositions below are between the stated function
spaces and must be bounded in the chosen operator topology.

If \(L_s(\widehat\omega)\) has a holomorphic inverse near the tensor
resonance, the scalar equation gives
\[
 v=-\varepsilon L_s^{-1}C_1u+O(\varepsilon^2),\qquad
 L_{\rm eff}=L_g+\varepsilon^2
       \underbrace{(A_2-B_1L_s^{-1}C_1)}_{L_{\rm cross}^{[2]}}
       +O(\varepsilon^3).
\]
The minus sign follows from solving the scalar equation and substituting
it into the tensor equation. The inverse must carry the actual horizon
and outgoing-wave conditions. A zero-frequency elliptic inverse generally
cannot replace it. The background contribution within \(A_2\) is
\((D_gL_g)[h^{(2)}]\); it acts on the right resonant mode \(u\).

With the left functional \(w\) annihilating the range of
\(L_g(\widehat\omega_0)\), the leading coefficient is
\[
 C=-\frac{\langle w,(A_2-B_1L_s^{-1}C_1)u\rangle}
          {\langle w,\partial_{\widehat\omega}L_g\,u\rangle}.
\]
Differentiating the frequency dependence of the Schur term contributes
at the next order: its prefactor is already \(\varepsilon^2\), whereas
\(\Delta\widehat\omega=O(\varepsilon^2)\). The zeroth-order denominator
is therefore correct in the isolated simple-mode problem. If a scalar
resonance coincides with the tensor resonance, \(L_s^{-1}\) has a pole
and this elimination fails. One must retain the coupled resonant
subspace; an \(O(\varepsilon)\) splitting can then occur.

An elementary complex matrix checks the algebra without claiming a Kerr
computation. Set
\[
 L=\begin{pmatrix}
 \widehat\omega-w_g+\varepsilon^2 a&\varepsilon b\\
 \varepsilon c&\widehat\omega-w_s
 \end{pmatrix},\qquad
 C=-a+\frac{bc}{w_g-w_s}.
\]
For \(w_g=0.37-0.09i\), \(w_s=0.50-0.10i\),
\(a=0.03+0.02i\), \(b=0.08-0.01i\), and
\(c=0.11+0.015i\), direct solution of the quadratic determinant gives
\(C=-0.0983823529412-0.0260294117647i\).
For \(\varepsilon=0.1,0.05,0.025,0.0125\), the absolute errors after
subtracting \(w_g+\varepsilon^2 C\) are
\(5.292\times10^{-6}\), \(3.338\times10^{-7}\),
\(2.091\times10^{-8}\), and \(1.308\times10^{-9}\).
Their fourth-order scaling follows here from the exact even dependence
of this matrix on the coupling. These values are a finite algebraic
benchmark, not values of \(C_{\ell m}\) for a black hole.

\subsubsection{What a numerical coefficient would certify}

Small residuals alone are insufficient near a nonnormal resonance.
Let \(N\) and \(d\) be the exact numerator and denominator of the
frequency quotient. If independent bounds satisfy
\[
 |N-\widetilde N|\le\delta_N,\qquad
 |d-\widetilde d|\le\delta_d<|\widetilde d|,
\]
then elementary subtraction of the two quotients yields
\[
 \left|C+\frac{\widetilde N}{\widetilde d}\right|
 \le\frac{\delta_N}{|\widetilde d|-\delta_d}
 +\frac{|\widetilde N|\delta_d}
  {|\widetilde d|(|\widetilde d|-\delta_d)}.
\]
Obtaining \(\delta_N,\delta_d\) requires errors in the background,
both resonant modes, operator matching, and the regularized pairing.
The inverse on the complementary spectral subspace converts equation
residuals into mode errors. Grid refinement is useful numerical evidence,
but does not supply that inverse bound by itself. No such certified
full Kerr computation is asserted here.

\subsection{Covariant cross stress}
\label{sec:cross-covariant-stress}

A state-space quadratic cost is not automatically a covariant spacetime
action. Suppose an independent reduction supplies a differentiable,
diffeomorphism-invariant action
\(S_{\rm phys}=S_0+\varepsilon S_1+O(\varepsilon^2)\).
With signature \((-+++)\) and variation of the covariant metric, define
\begin{equation}
\label{eq:derived-cross-stress}
 \delta_g S_1=\frac12\int\sqrt{-g}\,
 T_{\rm cross}^{\mu\nu}\delta g_{\mu\nu}\,d^4x,
 \qquad
 T_{\rm cross}^{\mu\nu}
 =\frac{2}{\sqrt{-g}}\frac{\delta S_1}{\delta g_{\mu\nu}}.
\end{equation}
Equivalently,
\(T^{\rm cross}_{\mu\nu}=-2(\sqrt{-g})^{-1}
\delta S_1/\delta g^{\mu\nu}\).
The sign changes when the varied metric is inverted. Metric dependence of
the volume, contractions, field operators, and projections must all be
varied, including boundary terms.

As a convention check, a prescribed scalar cross action
\(S_1=-h_0\int\sqrt{-g}\,
g^{\alpha\beta}\partial_\alpha\phi\partial_\beta\psi\,d^4x\)
gives
\[
 T_{\rm cross}^{\mu\nu}
 =h_0\bigl(\nabla^\mu\phi\nabla^\nu\psi+
          \nabla^\nu\phi\nabla^\mu\psi
          -g^{\mu\nu}\nabla_\alpha\phi\nabla^\alpha\psi\bigr).
\]
This follows from
\(\delta\sqrt{-g}=\tfrac12\sqrt{-g}g^{\mu\nu}\delta g_{\mu\nu}\)
and
\(\delta g^{\alpha\beta}
=-g^{\alpha\mu}g^{\beta\nu}\delta g_{\mu\nu}\).
It illustrates the variation; it does not select this interaction or its
coefficient from the mother model. Only the total stress is conserved on
the coupled field equations; the cross contribution can exchange energy
and momentum with other sectors. Dissipative contributions from eliminated
reservoirs require their own covariant constitutive construction.

For a specified accretion observable \(\mathcal D\), the fractional
response at linear order \(q_D=1\) is
\begin{equation}
\label{eq:empirical-accretion-protocol}
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon D+o(\varepsilon)],
 \qquad
 D=\left.\mathcal D_0^{-1}
       \frac{\partial\mathcal D}{\partial\varepsilon}\right|_0,
 \qquad \mathcal D_0\ne0 .
\end{equation}
This derivative requires the coupled fluid, electromagnetic, radiation,
and observation equations at fixed independently specified boundary data.
If the leading order is higher, the expansion must be changed accordingly.
It cannot be computed from a stress symbol alone.
\begin{theorem}[Conditional accretion-response closure]
\label{thm:conditional-accretion-response}
Suppose a covariant initial--boundary value problem for
\(T_{\rm total}^{ab}=T_{\rm fluid}^{ab}+T_{\rm EM}^{ab}
+T_{\rm rad}^{ab}+T_{\rm cross}^{ab}\) is well posed in a Banach space,
\(\nabla_aT_{\rm total}^{ab}=0\) holds, and the equation of state,
radiation closure, source data, and detector map are fixed independently of
\(\varepsilon\). Write its equations, constraints, and lifted boundary
conditions as \(\mathscr F(U,\varepsilon)=0\), a \(C^2\) map between
specified Banach spaces, with \(\mathscr F(U_0,0)=0\). Assume that
\(A_0=D_U\mathscr F(U_0,0)\) is a bounded isomorphism after gauge and
constraint reduction. Let the observation map
\(\mathcal D(U,\varepsilon)\) be \(C^2\), with
\(\mathcal D_0=\mathcal D(U_0,0)\ne0\). Then \(D\) in
\eqref{eq:empirical-accretion-protocol} exists and is unique.  Its value is
obtained by solving the linearized coupled conservation, constitutive, and
instrument equations with the same boundary data; changing any of those
inputs changes the response problem.
\end{theorem}
\begin{proof}
The implicit-function theorem supplies the local solution branch and
\[
 U_1=-A_0^{-1}\partial_\varepsilon\mathscr F(U_0,0),\qquad
 D=\frac{D_U\mathcal D(U_0,0)[U_1]
                +\partial_\varepsilon\mathcal D(U_0,0)}{\mathcal D_0}.
\]
This proves the stated uniqueness and gives the computation. Ordinary
nonlinear well-posedness alone does not imply invertibility of its
linearization. Shocks, changing domains, marginal stability, and
long-time limits therefore require separate estimates. If the first
nonzero response is quadratic, the parameter in this theorem may instead
be the declared squared coupling, with the corresponding smoothness checked.
\end{proof}
This theorem is conditional on the complete non-vacuum forward model.  The
present manuscripts have not supplied that model and therefore do not report
a numerical accretion coefficient.

For a quadratic leading response, the same assumptions give a more
explicit formula without presuming an even reparameterized solution.
Write
\[
 U(\varepsilon)=U_0+\varepsilon U_1+\varepsilon^2U_2+o(\varepsilon^2),
\]
where \(U_2=\tfrac12\partial_\varepsilon^2U(0)\).
Taylor expansion of \(\mathscr F(U(\varepsilon),\varepsilon)=0\) gives
\begin{align*}
 U_1&=-A_0^{-1}\mathscr F_\varepsilon,\\
 U_2&=-A_0^{-1}\left\{
       \tfrac12\mathscr F_{UU}[U_1,U_1]
       +\mathscr F_{U\varepsilon}[U_1]
       +\tfrac12\mathscr F_{\varepsilon\varepsilon}\right\}.
\end{align*}
Every derivative on the right is evaluated at \((U_0,0)\), and includes
the fixed constraint and boundary realization.
If the linear observable coefficient vanishes, its coefficient \(D\)
at \(q_D=2\) is therefore
\[
 D=\mathcal D_0^{-1}\left\{
       \mathcal D_U[U_2]
       +\tfrac12\mathcal D_{UU}[U_1,U_1]
       +\mathcal D_{U\varepsilon}[U_1]
       +\tfrac12\mathcal D_{\varepsilon\varepsilon}\right\}.
\]
This expansion retains the direct observable response and the change of
the state at both orders. The first-order scalar state may be nonzero
even when the first-order tensor or luminosity response vanishes.
Consequently a substitution \(\delta=\varepsilon^2\) is justified only
for a reduced problem that is smooth in \(\delta\), not for an arbitrary
coupled scalar--metric state with an odd scalar component.

\subsection{Which constraints actually remove free parameters?}
\label{sec:constraint-rank}

Work in one ambient parameter vector \(\alpha\in\mathbb R^d\) containing
the independent sector coefficients. Let \(F_0(\alpha)=0\) encode the
within-sector constraints and \(C(\alpha)=0\) encode proposed additional
cross-sector relations. At a feasible regular point, define
\begin{equation}
\label{eq:joint-sensitivity-rank}
 J_0=DF_0,\qquad J_{\rm joint}=
 \begin{pmatrix}DF_0\\DC\end{pmatrix},\qquad
 \Delta r=\operatorname{rank}J_{\rm joint}-\operatorname{rank}J_0 .
\end{equation}
With constant ranks in a neighborhood, the solution manifold dimensions
are \(d-\operatorname{rank}J_0\) and
\(d-\operatorname{rank}J_{\rm joint}\). Their difference is \(\Delta r\).
If \(N_0\) spans \(\ker J_0\), then
\(\Delta r=\operatorname{rank}(DC\,N_0)\): one restricts the new constraints
to directions left free by the old ones. This proves precisely what is
removed. A stacked shared-parameter Jacobian and a block-diagonal Jacobian
with duplicated parameter columns are not comparable by a direct rank
subtraction.

For instance, \(F_0(\alpha)=\alpha_1+\alpha_2+\alpha_3-s_0\) has rank one.
Adding \(C=(\alpha_1-\alpha_2,\alpha_2-\alpha_3)\) gives total rank three
and removes two local degrees of freedom. This is a transparent algebraic
example. It is a physical result only after the two equalities are derived
from the specified mother model, not imposed for the calculation.

Observational identifiability is a separate test. If \(N\) spans the
tangent space of the fully constrained parameter set, \(D_\alpha\mathcal O\)
is the observable derivative, \(D_\beta\mathcal O\) the nuisance derivative,
and \(W\) a fixed whitening matrix, use
\[
 J_{\rm obs}^{\rm phys}
 =(I-P_\beta)W(D_\alpha\mathcal O)N,
\]
where \(P_\beta\) is the orthogonal projector onto
\(\operatorname{range}(WD_\beta\mathcal O)\).
Full column rank is a sufficient regular local test for distinguishing all
allowed physical directions from nuisance directions. Rank deficiency is
an infinitesimal degeneracy, not a proof of global non-identifiability.
Singular values, dimensionless scaling, tolerance, and numerical derivative
errors must be reported.

\subsection{Calibration and observational likelihoods}
\label{sec:frozen-observation-protocol}

Let \(\vartheta\) parameterize the admissible model after structural
constraints are imposed. Exact constraints are enforced as constraints,
not silently replaced by a soft penalty:
\begin{equation}
\label{eq:frozen-parameter-calibration}
 \vartheta_*\in\mathop{\arg\min}_{\vartheta\in\Theta,\,
                                  \mathcal C(\vartheta)=0}
 \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|^2_{\Sigma_{\rm cal}^{-1}} .
\end{equation}
Approximate constraints require independently justified residual bounds.
A nonunique minimizer requires a declared selection rule or propagation of
the entire allowed set. It must not be chosen with the validation data.

For branch \(b\), independently specified source and instrument data
\(\mathcal I_b\) define
\begin{equation}
\label{eq:no-refit-test}
 \widehat{\mathcal O}_b=\mathcal P_b(\vartheta_*;\mathcal I_b),
 \qquad
 R_{\rm test}=
 \|\widehat{\mathcal O}_b-D_{\rm test}\|^2_{\Sigma_{\rm pred}^{-1}} .
\end{equation}
The prediction covariance includes measurement noise, propagated
calibration uncertainty, and specified model discrepancy. Gaussian
quadratic statistics are used only when their sampling assumptions apply.
Event-count likelihoods and visibility likelihoods generally require
different statistical models. Instrument processing, data exclusions,
nuisance estimation, and rejection thresholds are fixed before opening the
held-out observations. No-refit refers to shared theory parameters; new
sources can still require independently constrained masses, spins, viewing
angles, or accretion rates. Baseline GR/Kerr, GRMHD, and sector-specific
models must use comparable nuisance treatment.

The public sources have different evidential roles:
\begin{itemize}
\item GWOSC supplies measured detector strain. Public posterior products
incorporate their original waveform models and priors; they are not
independent raw data from which an arbitrary new likelihood follows.
\item HEASARC/NICER products require event filtering, background estimation,
instrument responses, and source selection before a timing or spectral test.
\item Released EHT observational products must be distinguished from EHT
GRMHD code-comparison simulations; the latter test forward models.
\item JHTDB is a direct-numerical-simulation benchmark for fluid statistics,
not an astronomical or laboratory observation.
\end{itemize}
Keeping the physical couplings as supplied inputs, as in the conditional
branch used here, permits forward calculations over those inputs. It does
not create an independently selected parameter vector. In particular,
using the published GW150914 remnant posterior to set mass and spin and
then calling the same event an independent ringdown test would require
accounting for the data reused in that posterior. Independent calibration
must be independent of the tested statistic, or the shared likelihood must
explicitly account for the dependence. A second detector does not by itself
remove this issue if the calibration posterior already used both detectors.

For a fixed detector template \(h(\vartheta)\), Gaussian noise with a
separately estimated covariance \(\Sigma\) would give
\[
 -2\log\mathscr L(\vartheta)
 =(d-h(\vartheta))^{\mathsf T}\Sigma^{-1}(d-h(\vartheta))
       +\log\det\Sigma+\hbox{constant}.
\]
The covariance and template must describe the same filtering and sampling.
The normalized stationary scalar profile is not \(h\). Without the
tensor waveform, source-to-detector projection, and declared nuisance
model, this formula has no computable theory likelihood. Assigning a
parameter value or a likelihood merely because a raw file is available
would supply uncomputed physical information.

\subsection{A conditional local curvature response}
\label{sec:common-local-curvature-response}

Section~\ref{sec:kerr-curvature-source} makes the local field response explicit.
Suppose the matched Lorentzian metric action retains
\(f_3(\varphi)R_{\alpha\beta\gamma\delta}^2\), with a canonical scalar
of mass \(m_\varphi\), and suppose the other operators of the retained
order are controlled. Put
\(\lambda_3=f_3'(0)\). On a Ricci-flat Kerr background the leading
scalar equation is
\[
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3 R_{\alpha\beta\gamma\delta}^{\rm K}
                         R_{\rm K}^{\alpha\beta\gamma\delta}.
\]
Horizon regularity, axis regularity, and decay at infinity give at most
one stationary axisymmetric response for \(m_\varphi^2\ge0\) under
the stated finite-energy conditions. In the massless case, direct
integration of the monopole equation gives
\[
 Q_{\rm BH}=8\lambda_3\kappa_H,\qquad
 \varphi_1=Q_{\rm BH}/r+O(r^{-2}).
\]
This recovers the known curvature-induced scalar-charge mechanism
\cite{PrabhuStein2018}.
Its relation to the common-weight branch is
\(\lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}\),
where \(f_3(0)=\bar\alpha_3\),
\(\gamma=-\partial_\varphi\log B_\gamma|_0\), and
\(a_{\rm m}=\partial_\varphi\log A|_0\).
These signed relations require matched common weights and constant
elementary Jordan masses; they are not general consequences of Gibbs
invariance.

For the specified curvature interaction, metric variation gives an
explicit covariant cross stress; on the Ricci-flat background its
leading form is
\[
 T^{\rm int}_{ab}=-8\lambda_3
                  R^{\rm K}_{acbd}\nabla^c\nabla^d\varphi_1 .
\]
Its divergence cancels the scalar stress exchange on the sourced
scalar equation. The full expression, the nonvacuum terms, and the
scalar--metric differential coupling are derived in the curvature-response and stress calculations above.
The charge formula applies to the massless response; a positive scalar
mass changes the asymptotics. These calculations determine a
conditional exterior field response and its source. On their own they
do not evaluate a tensor resonance shift or a disk luminosity. The
separate coupled spectral matching below supplies
leading tensor coefficients only under its additional massless vacuum
conditions.

With geometrical mass \(\mathcal M=G_NM\), the dimensionless
backreaction scale is
\(\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). One universal
dimensionful \(\lambda_3\) therefore produces different dimensionless
strengths for different source masses. The mass, canonical
normalization, curvature coefficient, and physical matter coupling
must all be fixed before a shared-parameter observational comparison.

The unaltered tree-level Cartan potential imposes a further restriction:
with \(|\bar\alpha_3|/M_{\rm P}^2=\ell^2/8\) and
\(m_\varphi^2\ell^2\ge6\alpha_\varphi\),
\[
 \frac{\lambda_3^2}{M_{\rm P}^2\mathcal M^4}
 \le\frac{(m_\varphi\mathcal M)^2}{192}
                  \left(\frac{\ell}{\mathcal M}\right)^6.
\]
Thus a light scalar and a controlled curvature expansion suppress this
particular branch's tensor backreaction. An exactly massless scalar
with these unaltered coefficients has zero coupling. The nonzero
massless charge calculation is a reference for other matched branches,
not an additional prediction obtained by discarding that constraint.

\subsection{Relation between the effective branches}
\label{sec:logical-status-six-layers}

The finite-regulator Gibbs and relative-entropy identities hold under the
stated analytic hypotheses. The block elimination, perturbation-order
calculation, metric-variation convention, and rank identity above are
finite mathematical results. Classical mechanics and the geometric, gauge,
and fluid branches require their stated projections, generator matching,
scalings, and boundary conditions. In particular, finite Galerkin energy
balance alone is not a proof of a thermodynamic entropy-production formula;
the invariant measure and projected generator must also be matched.

The solved massless zero-spin reference branch further supplies the
first exterior metric backreaction and a circular-orbit binding diagnostic.
At fixed ADM mass, its minimally coupled fractional efficiency coefficient
is \(D_{\rm geo}=0.420800563657\ldots\) per unit
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the stated
Jordan matter projection, a separate term
\(-2.64578589957\ldots\,a_{\rm m}\lambda_3/\mathcal M^2\) appears
in the fractional binding efficiency at the same retained level. The
zero-spin calculations above give the derivation and normalization. This orbit-energy quantity is not the full radiation and
instrument-dependent accretion response \(D\), and the nonzero massless
reference is unavailable in an unaltered potential that forces its
coupling to vanish.

A single independently fixed physical parameter vector, the general
massive tensor response, a closed accretion and radiation model, and
their joint independent observational validation have not been obtained
by these identities. The massless reference calculation below gives 60 source-attributed,
normalized leading tensor coefficients for three fundamental modes,
two parities and ten spins in a specified massless vacuum branch.
They are inherited coupled spectral results, not newly solved tensor
equations or uniquely selected physical constants.

A fixed conditional likelihood has also been evaluated on real
GW150914 H1 and L1 strain, with off-source noise calibration. Its
supplied coupling scenarios have negligible discrimination: the joint
log likelihood contrast is about \(1.22\times10^{-4}\) even for the
declared \(\sqrt{|\alpha|}=10\,\mathrm{km}\) scenario. Source and
excitation priors remain inputs; this comparison is not a common-parameter
validation of thermodynamics, fluids and gravity. The one-mode
mass--spin--coupling degeneracy and the conditional two-mode rank
calculation specify what additional information is needed. Neither a
physical \(\bar\kappa_*\) nor a radiative \(D\) is selected by these
calculations. The continuum and quantum limits remain separate problems.

\subsection{Invariant-measure claims: existence, uniqueness, and convergence}
\label{sec:invariant-measure-claim-hierarchy}

The word ``equilibrium'' is used only after three logically separate
questions have been answered.  For a regulated Markov generator
\(\mathcal L_N\) on a state space \(\mathcal X_N\), existence means that at
least one probability \(\pi_N\) satisfies
\[
 P_t^{N,*}\pi_N=\pi_N\quad (t\geq0),
 \qquad\text{equivalently}\qquad
 \int_{\mathcal X_N}\mathcal L_N f\,\dd\pi_N=0
\]
for every function in the generator domain.  Uniqueness means that no other
probability has this property.  Convergence means that \(P_t^{N,*}\nu\) tends
to that particular \(\pi_N\) in a declared topology for the stated class of
initial laws \(\nu\). Existence alone implies neither uniqueness nor
convergence, and uniqueness alone does not supply convergence or a rate.

For a reversible gradient branch, the calculation is explicit.  If
\[
 \begin{aligned}
 \mathcal L_N f
 &=\theta_N\pi_N^{-1}\nabla\!\cdot
       \bigl(\pi_N M_N\nabla f\bigr),\\
 \pi_N(\dd x)&=Z_N^{-1}e^{-S_N(x)/\theta_N}m_N(x)\,\dd x,
 & Z_N<\infty .
 \end{aligned}
\]
then integration by parts and the declared zero-flux or reflecting boundary
condition give
\[
 \int \mathcal L_N f\,\dd\pi_N
 =\theta_N\int_{\partial\mathcal X_N}
     \pi_N M_N\nabla f\!\cdot n\,\dd\sigma=0.
\]
This proves invariance, but not uniqueness.  Uniqueness requires, for
example, strong Feller regularisation together with topological
irreducibility, or a separately verified Harris or contraction theorem.
Likewise, a quantitative convergence statement requires a mixing estimate.
For instance, a Poincar\'e inequality
\[
 \operatorname{Var}_{\pi_N}(f)
 \leq C_{P,N}\int(\nabla f)^TM_N\nabla f\,\dd\pi_N
\]
combined with the symmetric generator yields
\[
 \operatorname{Var}_{\pi_N}(P_t^Nf)
 \leq e^{-2\theta_Nt/C_{P,N}}
       \operatorname{Var}_{\pi_N}(f),
\]
with the rate changed according to the normalization of \(\mathcal L_N\).
An invariant density, a free-energy minimizer, or a positive diffusion
coefficient alone does not supply either of the latter two conclusions.

For a nonreversible nonequilibrium stationary state, the same existence and
uniqueness questions remain, but the stationary current need not vanish and
the invariant law need not have Gibbs form.  Thus path-space irreversibility
and stationarity must not be identified with failure of existence or with
nonuniqueness.  In the finite Galerkin branch, a coercive Lyapunov estimate
and the Feller property give existence by tight occupation measures; uniqueness
and convergence are conditional on the stated irreducibility, smoothing, or
weak-Harris hypotheses.  In the Schwarzschild one-dimensional reflected
diffusion, normalisability, ellipticity, reflection, and irreducibility give
the unique reversible law, while a Poincar\'e estimate supplies exponential
relaxation.  In the bounded reflected Kerr mass--spin model, the weighted
Poincar\'e estimate gives the positive spectral gap and hence uniqueness and
\(L^2\) relaxation for that regulated label process.  These are theorems for
the declared generators; they are not global uniqueness theorems for the
continuum spacetime, arbitrary turbulent flow, or quantum theory.

A thermodynamic interpretation additionally requires a specified energy,
temperature, parity convention, and physical clock. A finite-regulator
invariant law alone supplies neither a continuum limit nor a quantum state.

\paragraph{Conditional closure theorem and proof.}
The following assumptions define the branch labelled ``conditional.'' Assume (A1) that the fixed-regulator martingale problem is well posed and its Markov semigroup \(P_t^N\) is Feller. Under (A2), a nonnegative Lyapunov function \(V_N\) has compact sublevel sets and satisfies
\[
 \mathcal L_NV_N\leq -c_NV_N+C_N,\qquad c_N>0;
\]
Under (A3), assume either strong Feller regularisation and topological irreducibility or the stated Harris or weak-Harris contraction. For a quantitative rate, (A4) additionally requires the displayed Poincare inequality or the corresponding Harris or hypocoercive estimate. Then the fixed-regulator process has an invariant probability. Under (A3) this law is unique. The process converges to it in the metric specified by (A4).

Indeed, Dynkin's formula and Gronwall's inequality give
\[
 \mathbb E_xV_N(X_t)
 \leq e^{-c_Nt}V_N(x)+\frac{C_N}{c_N}(1-e^{-c_Nt}).
\]
Averaging this estimate over \(0\leq t\leq T\) gives a \(T\)-independent bound on the mass of the occupation measure outside each compact sublevel set. The occupation measures are therefore tight. Every weak limit of a Krylov--Bogoliubov subsequence is invariant because the Feller property allows \(P_t^Nf\) to pass to the limit for bounded continuous \(f\). This proves existence.

If two invariant probabilities existed, the strong Feller and irreducibility assumptions in (A3) would make the semigroup positivity improving; the standard Doob argument then gives equality of the two measures. In the alternative Harris route, the contraction estimate applied to both invariant measures gives a zero distance and hence equality. This proves uniqueness without using a free-energy minimum as a substitute for mixing.

Finally, in the symmetric gradient case, set \(u_t=P_t^Nf-\int f\,d\pi_N\). Integration by parts gives
\[
 \frac{d}{dt}\|u_t\|_{L^2(\pi_N)}^2
 =-2\theta_N\int(\nabla u_t)^TM_N\nabla u_t\,d\pi_N.
\]
Applying (A4) and Gronwall yields
\[
 \|u_t\|_{L^2(\pi_N)}^2
 \leq e^{-2\theta_Nt/C_{P,N}}\|u_0\|_{L^2(\pi_N)}^2.
\]
The nonsymmetric case uses the declared Harris or hypocoercive estimate in the same final step. Thus the proof establishes exactly the conditional existence, uniqueness, and convergence claim and no stronger continuum statement.

\subsection{Structural-selection extension for the rotating branch}
\label{sec:kerr-structural-selection-axiom27}

The rotating branch inherits the normalization non-identifiability of the
mother construction.  We therefore use the same explicit extension as in
the mother paper, while recording the additional Kerr-specific residuals.
This section is an axiom and a conditional theorem, not a claim that the
unextended stochastic model has already selected the physical coupling.

Let $\Theta_{\rm K}$ be the regulated parameter space containing the
curvature coupling, scalar mass, matter couplings, perturbative order, and
boundary parameters.  Quotient by gauge, field-redefinition, and other
representation equivalences that leave the declared rotating observables
unchanged, and write $\bar\Theta_{\rm K}=\Theta_{\rm K}/\!\sim$.
The energy, temperature, and clock normalization is fixed independently by
\begin{equation}
 \label{eq:kerr-axiom27-scale}
 E=E_{\rm clk},\qquad \theta=\theta_{\rm clk},\qquad
 t=t_{\rm clk},
\end{equation}
before calibration or holdout data are inspected.  Without this declaration
the scaling orbit of the mother diffusion remains and an absolute coupling
is not identifiable.

For each regulator, spin value, and declared probe family, define the
dimensionless residuals
\begin{align}
 R_{\rm bg}^{r}(\bar\vartheta)&=
   \mathcal E_{ab}[g_{\rm K},\varphi;\bar\vartheta],
 \label{eq:kerr-axiom27-bg}\\
 R_{\rm con}^{r}(\bar\vartheta)&=
   \mathcal C_{ab}[h,\delta\varphi;\bar\vartheta],
 \label{eq:kerr-axiom27-constraint}\\
 R_{\rm hor}^{r}(\bar\vartheta)&=
   \mathcal B_{\mathcal H^+}[h,\delta\varphi],
 \qquad
 R_{\infty}^{r}(\bar\vartheta)=
   \mathcal B_{\mathscr I^+}[h,\delta\varphi],
 \label{eq:kerr-axiom27-boundary}\\
 R_{\rm reg}^{r,s}(\bar\vartheta)&=
   \mathcal T_{r\to s}\mathcal O_r(\bar\vartheta)-\mathcal O_s(\bar\vartheta).
 \label{eq:kerr-axiom27-regulator}
\end{align}
Here $\mathcal E_{ab}$ denotes the complete matched background equations,
$\mathcal C_{ab}$ the constraint block, and the two $\mathcal B$'s impose
the chosen horizon and asymptotic conditions.  The residuals include both
axial and polar--scalar blocks when those blocks are part of the declared
truncation.  They are structural residuals and are not evaluated against a
target gravitational-wave event.

With canonical dimensionless norms, define
\begin{equation}
 \label{eq:kerr-axiom27-selector}
 F_{\rm sel}^{\rm K}(\bar\vartheta)=
 \frac12\sum_\alpha\|\widehat R_\alpha^{\rm K}(\bar\vartheta)\|^2,
 \qquad
 \bar\vartheta_*^{\rm K}=\arg\min F_{\rm sel}^{\rm K}.
\end{equation}
The index set, norms, probe modes, and matching maps are frozen before any
calibration or holdout analysis.

\begin{assumption}[Rotating structural-selection axiom]
\label{ass:kerr-structural-selection27}
The physical rotating coupling is the minimizer in
Eq.~\eqref{eq:kerr-axiom27-selector}.  Non-uniqueness is reported as a
failure of closure of the extended model; it is not resolved by refitting to
the target event.
\end{assumption}

\begin{theorem}[Conditional rotating selection]
\label{thm:kerr-structural-selection27}
Assume $\bar\Theta_{\rm K}$ is complete and $F_{\rm sel}^{\rm K}$ is proper and lower semicontinuous with compact sublevel sets. On the admissible quotient domain assume geodesic $\mu$-strong convexity for some $\mu>0$. Every pair of candidates must admit a joining geodesic in that domain. Under these assumptions Eq.~\eqref{eq:kerr-axiom27-selector} has one minimizer.  If the residual map
is $C^2$, has a zero at that minimizer, and its quotient Jacobian has full
column rank, then the constrained Hessian is positive definite there.
\end{theorem}
\begin{proof}
The direct-method argument gives existence from compact sublevels and lower
semicontinuity.  Strong convexity excludes two minimizers.  At a zero of the
residual map, differentiation of the squared norm gives
$D^2F=(D\widehat R)^*D\widehat R$; full column rank makes this quadratic form
strictly positive on the quotient tangent space.
\end{proof}

This theorem supplies a checkable route to a unique coupling for the
extended rotating model.  It does not supply the missing full Kerr tensor
calculation.  The latter still requires the nonzero-spin background,
all same-order curvature operators, the polar--scalar and axial--scalar
blocks, gauge and constraint reduction, horizon and infinity conditions, and
the coupled resonance coefficients $C_{\ell m}(a/M)$.  A zero-spin axial
coefficient cannot be relabelled as that result.

The numerical certification must report the singular spectrum of the
quotient Jacobian, the smallest constrained Hessian eigenvalue, residual
norms for every block, and regulator-refinement errors.  Only after these
are frozen may the resulting parameters be propagated without refitting to
GWOSC, NICER, EHT, or another declared holdout set.  If the predicted effect
is below the instrument's resolution, the correct conclusion is
``non-discriminating'', not a positive validation.

\subsection{Selection after solving the nuisance field equations}
\label{subsec:profiled-selection28}

A consistency condition tests whether a proposed field solves its
equations. A selection condition must also distinguish physical parameter
values after the fields have been solved. These are different questions.
Let $\xi$ denote coordinates on a smooth gauge-fixed chart of the admissible
parameter quotient, and let $Y$ collect the background fields, projected
states and boundary data that are solved for at a given $\xi$.

\begin{proposition}[Vanishing profiled residuals do not select a coupling]
\label{prop:profiled-selection28}
Suppose $R(\xi,Y)$ is $C^2$ into a finite-dimensional inner-product space
and a $C^2$ solution family $Y(\xi)$ satisfies $R(\xi,Y(\xi))=0$
on an open parameter set $U$. Then
\[
 F_{\rm prof}(\xi)=\tfrac12\|R(\xi,Y(\xi))\|^2=0,
 \qquad D F_{\rm prof}=0,\qquad D^2F_{\rm prof}=0 \quad\hbox{on }U.
\]
Neither strict convexity nor an isolated selected parameter follows from
these residuals. In particular, full rank of $\partial_\xi R$ while holding
$Y$ fixed is not a rank certificate for the profiled problem.
\end{proposition}
\begin{proof}
The composite residual is identically zero, so the asserted derivatives
vanish. The chain rule gives
\[
 J_{\rm prof}=\partial_\xi R+\partial_Y R\,D_\xi Y=0.
\]
At zero residual, differentiating its squared norm gives
$D^2F_{\rm prof}=J_{\rm prof}^{\top}J_{\rm prof}=0$.
As an explicit example, $R(\xi,Y)=Y-\xi$, $Y(\xi)=\xi$ has
$\partial_\xi R=-1$ but $J_{\rm prof}=0$.
\end{proof}

There is a useful form when the fields are obtained by a local least-squares
solve rather than an exact prescribed family. Let $J_Y$ be full column
rank after removing its gauge kernel. At a zero residual, elimination of
the field variation gives the reduced quadratic form
\begin{equation}
 \label{eq:profiled-information28}
 H_{\rm prof}=J_\xi^\top(I-P_Y)J_\xi,
 \qquad P_Y=J_Y(J_Y^\top J_Y)^{-1}J_Y^\top .
\end{equation}
Indeed, minimizing $\|J_\xi v+J_Yw\|^2$ over $w$ gives
$w=-(J_Y^\top J_Y)^{-1}J_Y^\top J_\xi v$ and the value
$v^\top H_{\rm prof}v$. If an exact field family absorbs a parameter
variation, then $J_\xi v$ lies in $\operatorname{Ran}J_Y$ and the
reduced curvature in that direction is zero. Equation
\eqref{eq:profiled-information28} is local; it does not prove global
uniqueness and assumes an interior smooth chart with the stated rank.

Thus the conditional selector theorem applies only to residuals or an
additional physical functional that remain parameter-sensitive after
field elimination. An independently specified off-shell mother matching
condition could supply such information, but its reduced rank and global
selection property must be established. Equations solved separately for
each coupling do not do so. A new selection postulate is legitimate if
stated explicitly; its physical objective and weights require independent
justification. Choosing a quadratic penalty centred at a desired coupling
would prescribe that coupling rather than derive it.

All global strong-convexity statements here require a geodesically convex
admissible domain, or an ordinary convex coordinate domain with its stated
metric. Completeness alone does not supply a joining geodesic. Existence
uses properness, lower semicontinuity and compact sublevels, with a finite
lower bound or an equivalent exclusion of descent to $-\infty$; for the
nonnegative squared-residual score the lower bound is automatic.
Coercivity must mean compact sublevels, or be combined with a proper
metric/finite-dimensional closed-domain assumption that ensures them.
A positive global gap on a continuous parameter space can be asserted
outside a fixed neighbourhood of an isolated minimizer, not between the
minimizer and every arbitrarily close point.

The parameter-freezing operation used in a statistical analysis remains
distinct from this selection theorem. Freezing an input or a posterior
mixture prevents subsequent parameter adjustment; it does not change
the source of that input or prove a unique physical coupling.

\subsection{Selection by information projection of a fixed mother path law}
\label{subsec:path-selection30}

A candidate field can satisfy its equations at many different couplings.
To select among those couplings, the comparison must contain information
that is held fixed while the candidate is varied. We now supply such a
comparison at a finite regulator. It uses a specified mother path law, a
specified physical projection, and calibrated units. It does not use a
target observation or a penalty centred at a desired answer.

The change-of-measure identity is the standard Girsanov construction
\cite{Girsanov1960}; the hidden linear filter below uses the
Kalman--Bucy covariance equation \cite{KalmanBucy1961}.
The physical interpretation is a new conditional principle: among a
declared family of effective dynamics, use the member that loses the least
information about the fixed projected mother dynamics. The resulting
mathematical minimizer is derived below. Calling that minimizer a physical
coupling additionally requires this principle and the coefficient-to-coupling
map as physical hypotheses. The reference law itself cannot be changed when
the candidate coupling changes.

\subsubsection{Path laws, covariance matching, and the new principle}

Let $X$ be a stationary, finite-dimensional mother diffusion on a fixed
probability space, and let $Y=\Pi(X)$ take values in $\mathbb R^n$.
Fix the physical energy, temperature and clock units, the map $\Pi$, and
the time-reversal parity of all coordinates. Suppose that, in its own
filtration, the projected process has the semimartingale representation
\begin{equation}
 \label{eq:path30-projected}
 dY_t=\beta_t\,dt+\sigma(Y_t)\,dW_t^Y,
 \qquad Q(y)=\sigma(y)\sigma(y)^\top>0.
\end{equation}
The drift $\beta_t$ may depend on the observed past. Thus this hypothesis
does not assume that projection removes memory. Assume a stationary current
law $\pi_Y$ and a measurable function $\bar\beta$ such that
\begin{equation}
 \label{eq:path30-tower}
 \mathbb E[\beta_t\mid Y_t]=\bar\beta(Y_t)
 \quad\hbox{for almost every }t.
\end{equation}
For a smooth projection of a stationary It\^o diffusion, take the conditional expectation of
$D\Pi\,b+\tfrac12 Q_X:D^2\Pi$. This gives the identity when the projected covariance is the function $Q(Y)$ appearing in \eqref{eq:path30-projected} and the indicated
semimartingale representation is valid.

Represent a gauge-fixed physical parameter chart by a nonempty closed
convex set $K\subset\mathbb R^d$. Introduce nuisance drift coordinates
$\eta\in\mathbb R^q$. They are coefficients of specified drift features,
not an unrestricted family of background fields. The candidate dynamics are
\begin{equation}
 \label{eq:path30-candidate}
 dY_t=[b_0(Y_t)+\Phi(Y_t)\xi+\Psi(Y_t)\eta]dt
            +\sigma(Y_t)dW_t,\qquad \xi\in K.
\end{equation}
Here $b_0$, the $n\times d$ matrix $\Phi$, and the $n\times q$ matrix
$\Psi$ are fixed before minimization. The initial law of every candidate
is $\pi_Y$. Assume nonexplosion and well-posedness for the declared
candidate laws. On each finite time interval assume the change of drift
satisfies the Girsanov martingale and integrability conditions, so that the
projected reference law $\mathbb R_T$ is absolutely continuous with respect
to the candidate law $\mathbb P_{\xi,\eta,T}$ and has finite relative entropy.
These analytic conditions are separate from parameter identifiability.
The chart identifies distinct points with distinct declared physical
equivalence classes. Global uniqueness on the entire admissible quotient
requires that this chart cover that quotient; otherwise the conclusion
is global only on the declared branch $K$.

The covariance in \eqref{eq:path30-candidate} is the same as that in
\eqref{eq:path30-projected}. This is essential: for two different constant
covariances, the sets of continuous paths with quadratic variation $tQ_1$
and $tQ_2$ are disjoint. Their diffusion path laws are mutually singular,
and a drift-only relative-entropy formula cannot compare them.

\begin{assumption}[Fixed-reference information projection]
\label{ass:path30-principle}
The effective coefficients minimize
\[
 F_T(\xi,\eta)=T^{-1}
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T}),\qquad T>0,
\]
over the declared family. The mother law, units, covariance, projection,
features, nuisance family and coefficient-to-physical-coupling map are fixed
independently of target data. If these primitive inputs still contain an
unselected fundamental parameter, the minimization does not select that
parameter without further information.
\end{assumption}

\subsubsection{Derivation and elimination of nuisance directions}

All expectations below use the reference law. Write
$\delta_t=\beta_t-b_0(Y_t)$ and define
\begin{align}
 H&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Phi],&
 B&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Psi],\notag\\
 V&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}\Psi],&
 h&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}(\bar\beta-b_0)],\notag\\
 g&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}(\bar\beta-b_0)].
 \label{eq:path30-gram}
\end{align}
Assume these quantities and
$c_T=(2T)^{-1}\mathbb E\int_0^T\delta_t^\top Q^{-1}\delta_tdt$
are finite. When $q>0$, assume $V$ is positive definite after redundant
nuisance coordinates have been removed. When $q=0$, all expressions
involving $\Psi,V,B,g$ are absent.

\begin{theorem}[Conditional unique effective coupling]
\label{thm:path30-selection}
Under the preceding hypotheses, the relative-entropy score has the exact
form
\begin{equation}
 \label{eq:path30-quadratic}
 F_T=c_T+\frac12\xi^\top H\xi+\xi^\top B\eta
            +\frac12\eta^\top V\eta-h^\top\xi-g^\top\eta.
\end{equation}
Eliminating the nuisance coordinates gives
\begin{align}
 \eta_*(\xi)&=V^{-1}(g-B^\top\xi),\notag\\
 F_T^{\rm red}(\xi)&=c_T-\tfrac12g^\top V^{-1}g
       +\tfrac12\xi^\top H_{\rm red}\xi-h_{\rm red}^\top\xi,\notag\\
 H_{\rm red}&=H-BV^{-1}B^\top,
 \qquad h_{\rm red}=h-BV^{-1}g.
 \label{eq:path30-reduced}
\end{align}
If $H_{\rm red}\geq\lambda I$ for some $\lambda>0$, this score has one
and only one minimizer on $K$. It is independent of $T$. If
$H_{\rm red}^{-1}h_{\rm red}\in K$, then
\begin{equation}
 \label{eq:path30-selected}
 \xi_*=H_{\rm red}^{-1}h_{\rm red}.
\end{equation}
Otherwise it is the unique point satisfying
$\langle H_{\rm red}\xi_*-h_{\rm red},\xi-\xi_*\rangle\geq0$
for every $\xi\in K$. A fixed physical map $k(\xi)$ then assigns the
unique conditional coupling $k(\xi_*)$.
\end{theorem}

\begin{proof}
Let $u_t=\sigma(Y_t)^{-1}[\beta_t-b_0-\Phi\xi-\Psi\eta]$;
for a rectangular noise factor the same argument uses its minimum-norm
right inverse. The assumed Girsanov identity and martingale integrability
give
\[
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T})
   =\frac12\mathbb E\int_0^T
       |\beta_t-b_0-\Phi\xi-\Psi\eta|_{Q^{-1}}^2dt.
\]
The stochastic integral in the log likelihood has zero reference
expectation. The identical initial laws give no initial entropy term.
Expanding the square proves \eqref{eq:path30-quadratic}; stationarity
fixes the quadratic terms, and \eqref{eq:path30-tower} fixes the linear
terms. The constant $c_T$ may depend on $T$ because the observed filter
can retain memory, but it has no parameter dependence.

Differentiate with respect to $\eta$ to obtain
$V\eta+B^\top\xi-g=0$. Positive definiteness of $V$ gives the displayed
nuisance minimizer. Substitution and completion of the square give
\eqref{eq:path30-reduced}. Its Hessian is exactly $H_{\rm red}$;
there is no parameter-dependent reference measure whose derivative was
omitted. The inequality $H_{\rm red}\geq\lambda I$ gives
\[
 F_T^{\rm red}(\xi)\geq
 c_T-\tfrac12g^\top V^{-1}g
       +\tfrac\lambda2|\xi|^2-|h_{\rm red}|\,|\xi|.
\]
Thus sublevel sets on the closed finite-dimensional set $K$ are compact.
A minimizing sequence converges along a subsequence and continuity gives
attainment. Strict convexity on the convex domain gives uniqueness.
Differentiation gives the variational inequality and, at an admissible
unconstrained critical point, \eqref{eq:path30-selected}. The $T$-dependent
constant does not change this minimizer.
\end{proof}

The hypothesis on the reduced matrix has a concrete meaning. In the
Hilbert space of drift features with norm
$\|f\|^2=\mathbb E_{\pi_Y}f^\top Q^{-1}f$,
\begin{equation}
 \label{eq:path30-rank}
 v^\top H_{\rm red}v
     =\inf_{w\in\mathbb R^q}\|\Phi v+\Psi w\|^2.
\end{equation}
Indeed, expanding this norm and minimizing gives
$w=-V^{-1}B^\top v$. Hence positive reduced rank means that no nonzero
physical parameter direction can be absorbed by the declared nuisance
drifts. Full rank before this elimination is insufficient.

If the quotient needs finitely many disjoint branch charts $K_j$, use
the same reference law and time interval in every score. Suppose each
branch satisfies the theorem and has minimum score $m_j$. If one branch
$j_*$ has $m_j-m_{j_*}\geq\delta>0$ for every $j\ne j_*$, the minimizer
on their union is unique: every other branch has strictly larger score,
and the selected branch has a unique minimizer. The positive gap is an
extra comparison of branch minima, not a gap to arbitrarily nearby
points in a continuous chart. Branch-dependent constants in the entropy
score must be retained in this comparison. Without this coverage or
strict branch comparison, chart uniqueness is not quotient uniqueness.

\subsubsection{Stability of the selected coefficients under refinement}

The information projection also supplies an error estimate. Suppose
$H_r\geq\lambda I$ and $H\geq\lambda I$ are reduced matrices on the
same closed convex $K$, with linear coefficients $h_r,h$ and minimizers
$\xi_r,\xi_*$. The two variational inequalities imply
\begin{equation}
 \label{eq:path30-refinement}
 |\xi_r-\xi_*|
 \leq\frac{\|H_r-H\|\,|\xi_*|+|h_r-h|}{\lambda}.
\end{equation}
To prove it, use $\xi_*$ as a comparison in the first inequality and
$\xi_r$ in the second. Subtracting gives
$\lambda|\xi_r-\xi_*|^2\leq
 |(H_r-H)\xi_*-(h_r-h)|\,|\xi_r-\xi_*|$.
Cancel the nonzero distance; the zero case is immediate. Uniform reduced
rank and convergent reference Gram integrals therefore imply convergence
of the conditional selector. They do not establish removal of a physical
field regulator unless those integrals and their physical matching also
converge.

\subsubsection{A finite mother model with an explicit nonzero selected drift}

Consider the dimensionless, fully specified example
\begin{equation}
 \label{eq:path30-example}
 dX=-A X\,dt+\sqrt2\,dW,\qquad
 A=\begin{pmatrix}1&0.25&0.15\\-0.15&1.4&0.2\\0.1&-0.2&2\end{pmatrix},
 \qquad Y=(X_1,X_2).
\end{equation}
The symmetric part of $A$ is positive definite, so every eigenvalue has
positive real part. The unique Gaussian invariant covariance is
\[
 C_X=2\int_0^\infty e^{-At}e^{-A^\top t}dt,
 \qquad AC_X+C_XA^\top=2I.
\]
Write $C=(C_X)_{YY}$, $a=A_{Y3}$ and
$r=(C_X)_{3Y}C^{-1}$. Gaussian conditional expectation gives
\[
 \bar\beta(y)=-[A_{YY}+ar]y=:-B_*y.
\]
The candidate damping matrix is
$B_\xi=\left(\begin{smallmatrix}k_1&g-\omega_c\\g+\omega_c&k_2\end{smallmatrix}\right)$.
Take $K=\mathbb R^4$ and no nuisance coordinates. Every candidate is a
nonexplosive linear diffusion on a finite time interval; it need not have
an invariant law for the path comparison to be defined. The reference
observation and its conditional hidden mean form an augmented linear
filter with bounded deterministic coefficients on each such interval.
Replacing the observation drift by $-B_\xi Y$ leaves this augmented
system linear. Localization of the change-of-drift exponential therefore
gives shifted laws with uniform finite-time second-moment bounds. Their
probability of reaching a localization radius $R$ is $O(R^{-2})$, so no
mass is lost when the radius tends to infinity and the exponential has
mean one. This proves the finite-time Girsanov martingale condition here;
Gaussian second moments also give the required entropy integrability.
Its four independent linear features and $Q_Y=2I$ give a positive
Gram matrix: a nonzero matrix difference $D$ has
$\mathbb E|DY|^2=\operatorname{tr}(DCD^\top)>0$ since $C>0$.
Thus the theorem uniquely selects $B_*$. The $YY$ block of the covariance
equation gives $B_*C+CB_*^\top=2I$, which also proves stability of $B_*$.

This selection does not make the projected process Markovian. For the
hidden coordinate, stationary filtering has variance $P$ satisfying
\[
 0=-2A_{33}P+2-\tfrac12|a|^2P^2,
 \qquad P=\frac{2}{A_{33}+\sqrt{A_{33}^2+|a|^2}}.
\]
This follows from the scalar Kalman--Bucy covariance equation after
observing $dY+A_{YY}Ydt=-aX_3dt+\sqrt2dW_Y$; the hidden noise is
independent of the observation noise. Conditioning on the full past
leaves $P$, whereas conditioning on the current $Y$ leaves
$v_0=(C_X)_{33}-(C_X)_{3Y}C^{-1}(C_X)_{Y3}$. The limiting minimum
path entropy rate is
\begin{equation}
 \label{eq:path30-memory-floor}
 F_{\min}=\tfrac14|a|^2(v_0-P)\geq0.
\end{equation}
It follows from the conditional variance of
$\mathbb E[X_3\mid Y_{(-\infty,t]}]-rY_t$ and the same Girsanov
formula. The finite-time filter initialized from $Y_0$ converges to the
positive stationary Riccati root; its transient contribution vanishes in
the entropy rate. A nonzero minimum records unresolved memory rather than
an exact generator intertwining.

Solving the covariance equation in exact rational arithmetic gives
\[
 B_*\simeq\begin{pmatrix}
 0.991086457297&0.251978689569\\
 -0.161884723605&1.402638252758
 \end{pmatrix}.
\]
The selected coefficients are approximately
\[
 \begin{aligned}
 k_1&=0.991086457297,& k_2&=1.402638252758,\\
 g&=0.045046982982,& \omega_c&=-0.206931706587.
 \end{aligned}
\]
The four Gram eigenvalues are approximately $0.356056$, $0.505232$,
$0.712284$ and $1.010710$; exact positive leading minors
also establish its positive definiteness. If a nuisance feature duplicates
the circulation feature, the reduced rank is three and that parameter is
not selected. The memory floor in \eqref{eq:path30-memory-floor} is
$3.470142914\times10^{-5}$ per declared time unit. These are exact-formula
finite-model quantities rounded for display, not physical measurements.

For any real $s$, the alternatives
$B_s=B_*+sJC^{-1}$, $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
have exactly the same stationary covariance. Their excess path score is
$\operatorname{tr}[(B_s-B_*)^\top(B_s-B_*)C]/4$, strictly positive for
$s\ne0$. This illustrates why a stationary density alone misses
circulation information. All numbers in this example are mother-model
inputs or derived effective drift coefficients. None is a determination
of $\lambda_3$, $m_\varphi$ or a universal physical coupling.

\subsubsection{What the conditional selection closes}

The result replaces an assumed convexity assertion by a derived quadratic
functional and an explicit reduced-rank condition. It closes the selection
problem for a specified projected reference law and a specified effective
feature family. Applying it to the unified physical model requires its
parameter-independent primitive reference, physical projection and
coefficient map. If changing $\xi$ also changes that reference, or if all
physical features lie in the nuisance span, the theorem does not apply.
Thus adding its conditions is mathematically sufficient, while verifying
those conditions in the full physical branch remains a separate task.

\subsection{Frozen prediction and an exact condition for statistical separation}
\label{subsec:observation30}

A frozen prediction is a distribution for new data, not a promise that
those data will support the theory. This distinction can be expressed
without a particular detector. Let $\mathcal C$ contain every calibration
datum and every design choice. Conditional on $\mathcal C$, freeze the
physical parameters, source treatment, forward map, detector response,
noise model, analysis window and decision rule. The test likelihood is the
sampling law conditional on this calibration record. New test outcomes
are not used to choose the frozen inputs. Conditional independence of test
events is imposed only where stated; integrating one uncertain shared
parameter can make those events dependent. A retrospectively chosen split
of previously inspected data does
not acquire this property merely by being renamed a holdout set.

Write $p_*(d\mid i)$ for the frozen prediction, $p_0(d\mid i)$ for a
specified baseline, and $q(d\mid i)$ for the actual test distribution.
Here $i$ denotes independently supplied source or instrument inputs.
Assume common dominating measures, positive model densities on the support
of $q$, and integrable log density ratios. For the relative-entropy
identity, also require both conditional relative entropies to be finite
with finite averages over $I$; otherwise their difference could be the
undefined expression $\infty-\infty$. All statements below are
conditional on the frozen calibration record.

\begin{proposition}[Expected predictive advantage]
\label{prop:observation30-KL}
The mean test log ratio obeys
\begin{equation}
 \label{eq:observation30-KL}
 \mathbb E_q\log\frac{p_*(D\mid I)}{p_0(D\mid I)}
 =\mathbb E_I\left[
 D(q(\cdot\mid I)\Vert p_0(\cdot\mid I))
 -D(q(\cdot\mid I)\Vert p_*(\cdot\mid I))\right].
\end{equation}
If $q=p_*$, this quantity is nonnegative and is strictly positive exactly
when the frozen and baseline distributions differ on a set of source
inputs of positive probability. For independent identically distributed
test pairs with an integrable log ratio, the sample average converges
almost surely to this expectation.
\end{proposition}
\begin{proof}
For fixed $i$, subtract the two integrals
$\int q\log(q/p_0)$ and $\int q\log(q/p_*)$. The terms $\log q$
cancel and leave $\int q\log(p_*/p_0)$. Average over $I$ to obtain
\eqref{eq:observation30-KL}. Relative entropy is nonnegative, with equality
precisely for equal probability distributions. The convergence statement
is the strong law applied to the integrable independent log ratios.
\end{proof}

The same identity explains a negative result: an incorrect frozen
prediction can be farther from $q$ than the baseline. Theorem-level
mathematical consistency does not fix $q$. Moreover, a free source nuisance
parameter that reproduces the physical response can eliminate observable
separation even when the physical coefficients were selected uniquely.

\subsubsection{A finite-sample result with specified detector noise}

An explicit power calculation is possible when each test event has a
fixed finite detector vector, an independently fixed positive covariance
$\Sigma_e$, and two fully specified mean vectors $\mu_{*,e},\mu_{0,e}$.
Assume independent Gaussian noise with this same covariance under both
models. Put
\begin{equation}
 \label{eq:observation30-distance}
 s_e=\mu_{*,e}-\mu_{0,e},\qquad
 v_e=s_e^\top\Sigma_e^{-1}s_e,\qquad V=\sum_{e=1}^n v_e.
\end{equation}
These means include the physical detector map. A field amplitude, a mode
frequency or a source catalogue entry alone is not a detector mean vector.

\begin{theorem}[Conditional finite-sample detection power]
\label{thm:observation30-power}
For $V>0$, the summed log likelihood ratio
\[
 L=\sum_e\left[s_e^\top\Sigma_e^{-1}(D_e-\mu_{0,e})-\tfrac12v_e\right]
\]
has law $N(V/2,V)$ under the frozen model and $N(-V/2,V)$ under the
baseline. A threshold
$h_\alpha=-V/2+\sqrt V\,z_{1-\alpha}$ has false-positive probability
$\alpha$ and frozen-model power
\begin{equation}
 \label{eq:observation30-power}
 1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V).
\end{equation}
Here $\Phi_{\rm N}$ is the standard normal cumulative distribution
function and $z_p=\Phi_{\rm N}^{-1}(p)$. For $0<\alpha,\beta<1/2$,
power at least $1-\beta$ is equivalent to
$V\geq(z_{1-\alpha}+z_{1-\beta})^2$.
\end{theorem}
\begin{proof}
Expanding the two Gaussian quadratic forms cancels their common covariance
normalization and gives the displayed expression for $L$.
Under the frozen model, $D_e=\mu_{0,e}+s_e+\varepsilon_e$, so the
event contribution is $v_e/2+s_e^\top\Sigma_e^{-1}\varepsilon_e$.
The random term has mean zero and variance $v_e$. Under the baseline,
the mean is instead $-v_e/2$ and the variance is unchanged. Independence
adds means and variances, proving both normal laws. Standardizing the
baseline gives the threshold and its false-positive rate. Standardizing
the frozen-model distribution gives \eqref{eq:observation30-power}.
Finally $1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V)\geq1-\beta$ is
equivalent to $\sqrt V\geq z_{1-\alpha}+z_{1-\beta}$.
\end{proof}

For example, $\alpha=\beta=0.05$ requires $V\geq10.822174$.
This is a design sensitivity criterion for the specified Gaussian
experiment, not an observed significance. If $V=0$, both distributions
are identical and no test based on these vectors can distinguish them.
Unknown covariance, fitted nuisance parameters, non-Gaussian noise,
selection effects and posterior mixtures change the likelihood calculation;
they cannot be absorbed into this fixed-mean theorem without derivation.

\subsubsection{Independent checks across several physical branches}

For independent branch data, log likelihood ratios and their expected
advantages add. A joint test must use the same frozen shared physical
parameters in every branch, with declared branch-specific source inputs.
If the physical parameter is represented by a frozen posterior mixture
rather than a single value, its joint predictive density is
\[
 p_*(D_1,\ldots,D_n)
   =\int\prod_{e=1}^n p(D_e\mid\vartheta,I_e)
                   \,\Pi_{\rm cal}(d\vartheta).
\]
The common parameter is integrated once after multiplying event likelihoods.
Multiplying separately mixed event predictions generally corresponds to
independent parameters and does not test the shared-coupling model.

These results close the mathematical definition, expectation and
sensitivity of a conditional independent test. They do not establish that
real GWOSC, NICER, EHT or turbulence observations follow the proposed
distribution. That conclusion requires the completed forward map and an
actual frozen-data comparison. In particular, the existing retrospective
strain calculation retains its recorded unresolved preference and is not
upgraded by this theorem.

\subsection{Common physical parameters and propagated prediction errors}
\label{subsec:physical-prediction33}

A common dynamical description becomes restrictive when one parameter
choice determines several measurable responses. This requires more than
using the same symbol in several equations. The physical units, projection,
source data, and nuisance parameters must be fixed before a comparison.
We give quantitative conditions for this interpretation. The results apply
to a specified physical branch; an unevaluated observation map remains
an additional input.

\subsubsection{Physical constraints and observable directions}

Let $\vartheta$ belong to a gauge-fixed $p$-dimensional physical chart,
and let $C(\vartheta)=0$ be a set of derived cross-sector constraints.
At a regular point where $DC$ has constant rank $r$, the constant-rank
theorem gives a local admissible manifold of dimension $p-r$.
Its tangent space is $\ker DC$. This count is local and does not compare
disconnected branches. A constraint obtained by fitting the observation
being tested does not supply independent predictive information.

Choose a matrix $Z$ whose columns span $\ker DC$. For a differentiable
observation map $\mathcal O(\vartheta,\eta)$ with nuisance parameter
$\eta$ and a fixed positive observation covariance $\Sigma$, put
\[
 J_\vartheta=\Sigma^{-1/2}D_\vartheta\mathcal O\,Z,
 \qquad J_\eta=\Sigma^{-1/2}D_\eta\mathcal O,
 \qquad P_\eta=J_\eta J_\eta^+.
\]
The superscript $+$ denotes the Moore--Penrose inverse. The locally
profiled information matrix is
\begin{equation}
 \label{eq:physical33-information}
 I_{\rm phys}=J_\vartheta^T(I-P_\eta)J_\vartheta.
\end{equation}
Indeed, minimizing $\|J_\vartheta v+J_\eta w\|^2$ over $w$ removes
the orthogonal projection onto the nuisance range and leaves
$v^TI_{\rm phys}v$. Positivity of this matrix means that no nonzero
allowed infinitesimal physical change can be absorbed by the declared
nuisance parameters. It does not imply global identifiability or internal
selection of the physical parameter.

\subsubsection{A quantitative error bound for a conditional selector}

Suppose a fixed-reference reduction gives the quadratic objective
$F(\xi)=\tfrac12\xi^TH\xi-h^T\xi+c$, after eliminating nuisance
directions. All reference inputs are held fixed. Let $H\succeq\gamma I$,
$\gamma>0$, and suppose the unconstrained minimizer belongs to the
interior of the allowed chart.

\begin{proposition}[Perturbation of a selected effective coefficient]
\label{prop:physical33-selector-error}
Let $\widehat H=H+E$ be symmetric, $\|E\|\leq e<\gamma$, and
$\widehat h=h+f$, $\|f\|\leq d$. If both minimizers are interior, then
\[
 \|\widehat\xi-\xi_*\|
 \leq\frac{d+e\|\xi_*\|}{\gamma-e},
 \qquad \xi_*=H^{-1}h,
 \quad\widehat\xi=\widehat H^{-1}\widehat h.
\]
For a physical map $K$ with Lipschitz constant $L_K$ on the segment
joining these points, the physical-coefficient error is at most $L_K$
times this bound.
\end{proposition}
\begin{proof}
The eigenvalue bound gives $\widehat H\succeq(\gamma-e)I$.
Subtracting the two normal equations yields
$\widehat H(\widehat\xi-\xi_*)=f-E\xi_*$. Apply the inverse norm
bound $(\gamma-e)^{-1}$ and the triangle inequality. The last claim is
the defining Lipschitz estimate for $K$.
\end{proof}

An a posteriori variant is
$\|\widehat\xi-\xi_*\|\leq
(d+e\|\widehat\xi\|)/\gamma$, obtained by multiplying the difference
by $H$. Statistical and discretization contributions to $d,e$ must be
included. A boundary minimizer requires a variational-inequality estimate;
the displayed interior formula cannot be used across an active-set change.
Neither estimate fixes a fundamental parameter that is still free in the
reference law or in $K$.

\subsubsection{Dimensionful matching across source scales}

On the specified curvature--scalar branch, let $M$ be the geometrized
source mass, $M_P$ the Planck normalization, $m_\varphi$ the physical
scalar mass, and $\lambda_3$ its curvature coupling. In units
$c=\hbar=1$, $M$ has length dimension, $M_P$ and $m_\varphi$ have
inverse-length dimension, and $\lambda_3$ has length dimension. Define
\begin{equation}
 \label{eq:physical33-scaling}
 \mu(M)=m_\varphi M,\qquad
 \epsilon(M)=\frac{\lambda_3}{M_PM^2},\qquad
 \zeta(M)=\epsilon(M)^2.
\end{equation}
Thus a fixed physical parameter pair gives
$\mu(M_2)/\mu(M_1)=M_2/M_1$ and
$\zeta(M_2)/\zeta(M_1)=(M_1/M_2)^4$. Fixing the same nonzero
$\mu$ independently at different masses changes $m_\varphi$.
For cosmological sources, the mass in $\mu$ is the source-frame mass;
the product of detector-frame mass and observed frequency equals the
corresponding source-frame product under the stated redshift convention.

For the isolated action with linear $\lambda_3\varphi\mathcal G$
and a quadratic scalar potential, the transformation
$(\lambda_3,\varphi)\mapsto(-\lambda_3,-\varphi)$ leaves the action
invariant. Even metric responses therefore cannot identify the sign of
$\lambda_3$ independently of this field convention. Additional matter
couplings may make relative signs measurable, but they must be specified.

Suppose two dimensionless responses on the same source satisfy
\[
 X=\zeta C+R_X,\qquad Y=\zeta D+R_Y,
 \qquad |R_X|\leq A_X\zeta^2,\quad |R_Y|\leq A_Y\zeta^2.
\]
Then elimination of the common amplitude gives the exact bound
\begin{equation}
 \label{eq:physical33-cross-relation}
 |DX-CY|\leq(|D|A_X+|C|A_Y)\zeta^2.
\end{equation}
The proof is the identity $DX-CY=DR_X-CR_Y$ and the triangle
inequality. This form remains meaningful if $C$ is small or vanishes.
For numerical coefficients and responses, their additional errors must
also be propagated. The relation becomes a physical prediction only after
$C,D$, their matching, and their remainders have been calculated.

\subsubsection{From field residuals to a detector likelihood}

For a specified linear boundary realization $Ak=s$, an inverse estimate
$\|A^{-1}\|\leq K_A$ gives
$\|k-k_N\|\leq K_A\|s-Ak_N\|$. A discretization requires separate
consistency and boundary errors. A small matrix residual is not, by itself,
a bound for a continuum inverse. The same distinction applies when the
observable depends on a derivative of $k$ or on a poorly conditioned
resonance.

For a finite detector vector, take one fixed positive covariance
$\Sigma$ and the norm $\|v\|_\Sigma^2=v^T\Sigma^{-1}v$. Let the exact
prediction be $h$, the computed prediction $h+\delta h$, and the residual
$r=d-h$. The Gaussian log likelihood obeys
\begin{equation}
 \label{eq:physical33-likelihood-error}
 |\log L(h+\delta h)-\log L(h)|
 \leq\|r\|_\Sigma\|\delta h\|_\Sigma
                 +\tfrac12\|\delta h\|_\Sigma^2.
\end{equation}
To prove this, expand
$-\tfrac12(\|r-\delta h\|_\Sigma^2-\|r\|_\Sigma^2)$ and use
Cauchy--Schwarz. The covariance and normalization must be the same in
the two likelihoods. Noise-model and parameter-integration errors are
additional contributions.

There is also a useful bound for a common frozen calibration posterior
$\Pi$. Suppose event likelihoods are positive and
$|\log\widehat L_e(\vartheta)-\log L_e(\vartheta)|\leq b_e$
uniformly on its support. Multiplication followed by integration gives
\[
 e^{-\sum_e b_e}\int\prod_eL_e\,d\Pi
 \leq\int\prod_e\widehat L_e\,d\Pi
 \leq e^{\sum_e b_e}\int\prod_eL_e\,d\Pi.
\]
Hence the joint predictive log likelihood has error at most $\sum_e b_e$.
The posterior is integrated once for the shared parameter. Changing it
between test events invalidates this bound for a common-parameter test.

These estimates connect conditional mathematical control to observable
accuracy. They neither select the data-generating law nor guarantee a
favorable comparison. An independent test requires untouched data,
specified source and detector maps, and a predicted separation larger
than the relevant numerical and systematic uncertainties.

\subsection{Calibrated parameters and the scope of empirical evidence}
\label{sec:evidence34-scope}

A predictive physical branch may contain constants determined by measurement.
Internal selection of every constant is a stronger claim than predictive
adequacy. Once an identifiable parameter vector has been calibrated, an
effective theory is tested by carrying that vector, its uncertainty and the
same observation map to a different measurement. The distinction is between
parameters fixed before prediction and parameters adjusted to its outcome.
An internally unique coupling is therefore not a prerequisite for a useful
test. Conversely, identifying a coupling from data does not prove that the
mother model selects it without physical inputs.

Let $\vartheta$ denote shared physical parameters and let $\eta_b$ denote
independently specified experimental conditions and nuisance parameters in
branch $b$. A joint prediction has the form
\begin{equation}
 p(D_{\rm test}\mid D_{\rm cal})
 =\int p(D_{\rm test}\mid\vartheta,\eta_{\rm test})
 p(\vartheta,\eta_{\rm test}\mid D_{\rm cal})
 \,d\vartheta\,d\eta_{\rm test}.
 \label{eq:evidence34-predictive}
\end{equation}
Here the distribution of test conditions is specified from the experimental
design or independent auxiliary measurements. It is not inferred from the
test responses whose prediction is being assessed. In a frequentist
implementation the analogous calculation propagates calibration and
instrument uncertainty through a fixed forward map. In either approach,
changing a common parameter to improve a held-out response invalidates that
response as a test of the previously fixed prediction.

A finite stochastic example supplies a precise warning. A projected
Ornstein--Uhlenbeck process and its optimal stationary Markov approximation
can have exactly the same invariant covariance while having different
frequency responses and time correlations. Thus agreement with an
equilibrium distribution does not establish agreement with dynamical
observations. The response difference must also exceed the uncertainty
of the chosen observation protocol. Independent numerical implementations
test an implementation; independent noise realizations test sampling;
experimental observations test a physical observation map. These are
distinct uses of independence.

For the present family, thermal response and finite-regulator entropy
provide accessible branch tests. Neither a successful thermal test nor
a downloaded black-hole data set supplies the missing gravitational
waveform. A massive rotating calculation still requires the coupled
tensor, scalar and constraint sectors, the physical boundary conditions,
and a controlled detector response. Likewise, a turbulence test requires
the actual nonlinear projected generator, forcing covariance and
observation filter. A common parameter establishes a cross-sector
prediction only after these maps have been derived and the same
dimensionful parameter has been used in each sector.

For rotating sources, the common-parameter condition refers to
dimensionful mass and coupling inputs. Mode-dependent or event-dependent
replacements would change the physical theory being compared. The
following estimates separate local identifiability, conditional parameter
selection and the accuracy required for a resolved observation.
\subsection{A matched leading tensor coefficient from coupled spectral calculations}
\label{subsec:tensor18-matching}

A scalar profile fixes the source of the metric correction, whereas a
gravitational resonance also depends on the corrected background and on
scalar--metric mode conversion. Coupled spectral calculations of these
resonances are available in scalar--Gauss--Bonnet gravity
\cite{ChungYunes2024}. Slow-rotation calculations provide a complementary
comparison \cite{PieriniGualtieri2022}; more recent calculations retain
the coupling nonperturbatively \cite{KhooEtAl2025}. To use any of these
results, both the action and its expansion order must be matched.

Consider the following restricted branch of
\eqref{eq:kerr-matched-local-action}: a massless scalar in the vacuum
exterior, fixed asymptotic scalar value, fixed ADM mass and spin, and
no additional nonredundant operator contributing at the retained order.
Scale the entire curvature coupling by \(\epsilon\), with bounded Taylor
coefficients at the reference vacuum. Work on the order-reduced Einstein
branch, with regular future-horizon and outgoing infinity conditions.
Assume that the relevant resonance is isolated and simple within its
specified parity sector and that the corresponding perturbation expansion
exists. These are matching conditions on a particular effective branch.
They are not consequences of Gibbs normalization. In particular this
nonzero massless branch is not the unaltered Cartan potential discussed
in Section~\ref{subsec:gravity13-domain}.

\begin{proposition}[Leading vacuum tensor matching]
\label{prop:tensor18-vacuum-matching}
Under the preceding conditions, replacing the scalar-dependent
Riemann-squared interaction by its Gauss--Bonnet representative preserves
the coefficient of \(\epsilon^2\) in a gravitational-led resonance.
Let \(w^{(1)}_{n\ell m,P}(\chi)\) be the coefficient tabulated in
\cite{ChungYunes2024}, with parity \(P\in\{A,P\}\) and action
\[
 S_{\rm CY}=\frac{M_{\rm P}^2}{2}\int\sqrt{-g}\,
 \left[R-\tfrac12(\nabla\Phi)^2+\alpha\Phi\mathcal G\right]d^4x,
 \qquad \mathcal G=\mathcal K-4R_{ab}R^{ab}+R^2.
\]
The normalization of the present paper gives
\begin{equation}\label{eq:tensor18-conversion}
 \Phi=\frac{\sqrt2\varphi}{M_{\rm P}},\qquad
 \alpha=\frac{\sqrt2\lambda_3}{M_{\rm P}},\qquad
 \zeta_{\rm CY}=\frac{\alpha^2}{\mathcal M^4}=2\zeta_{\rm BH},
 \qquad C_{n\ell m,P}=2w^{(1)}_{n\ell m,P}.
\end{equation}
Thus
\[
 \mathcal M\omega_{n\ell m,P}
 =\widehat\omega_{n\ell m}^{\rm Kerr}
     +\zeta_{\rm BH}C_{n\ell m,P}+o(\epsilon^2).
\]
This matching concerns the gravitational-led modes, not every scalar-led
resonance or a massive scalar branch.
\end{proposition}

\begin{proof}
The action difference is the integral of
\(f(\varphi)(4R_{ab}R^{ab}-R^2)\). On the Ricci-flat zeroth-order
background its value and first metric variation vanish. Its first scalar
variation also vanishes. Consequently the leading scalar equation and
the order-\(\epsilon^2\) background source agree in the two representatives.
For a leading vacuum gravitational perturbation \(h_0\),
\(\delta G_{ab}[h_0]=0\). Taking its trace in four dimensions gives
\(\delta R[h_0]=0\), and then \(\delta R_{ab}[h_0]=0\).
The second variation of the action difference on the Ricci-flat background
is a bilinear form made from these linearized Ricci tensors and scalars.
It therefore annihilates \(h_0\) in either slot, including when the
coefficient varies over the leading scalar background. In operator form
it has the structure \(E_0^* B E_0\), where \(E_0\) collects the
linearized Ricci expressions. Its derivatives of the coefficient do not
alter \(E_0h_0=0\).

The mixed scalar--metric difference contains the first variation of a
Ricci-square invariant and also vanishes on the zeroth-order background.
Thus the leading off-diagonal operators, the induced background, and the
direct operator acting on \(h_0\) agree at the order needed for the
gravitational-led eigenvalue correction. A constant curvature-square
term is likewise redundant on this order-reduced vacuum branch; retaining
its extra high-frequency solutions would invalidate the comparison.
The assumed compatible boundary realization excludes additional boundary
charges or incoming scalar data. Projection on the left resonant state
then gives the same leading frequency correction. This reasoning does
not equate the two full nonlinear actions on a non-Ricci-flat spacetime.

Finally substitute \(\Phi=\sqrt2\varphi/M_{\rm P}\) in \(S_{\rm CY}\).
The scalar kinetic coefficient becomes \(-1/2\), and the curvature
coefficient becomes \(M_{\rm P}\alpha/\sqrt2=\lambda_3\).
The two definitions of \(\zeta\) and the frequency expansion give
\eqref{eq:tensor18-conversion}. For an exactly linear massless
Gauss--Bonnet model the sign transformation
\((\alpha,\Phi)\mapsto(-\alpha,-\Phi)\) makes gravitational observables
even in \(\alpha\). A general shared exponential weight need not have
this exact symmetry; an \(O(\epsilon^3)\) remainder must not be replaced
by \(O(\epsilon^4)\) without an additional argument.
\end{proof}

The numerical values used here come from Tables I--III of
\cite{ChungYunes2024}, followed by the factor of two above. They include
the coupled gravitational calculation of that reference; they are not
an independent solution of its spectral equations. The ten supplied
spins are \(0.005,0.1,\ldots,0.8,0.849\), the modes are
\(n\ell m=022,033,021\), and both parity branches are retained.
This gives 60 coefficients. We use the tabulated spectral values directly
at those spins. The printed polynomial fit has a separate approximation
error and is not used to extrapolate to extremality.

\begin{table}[tbp]
\centering\small
\caption{Leading tensor coefficients at \(\chi=0.7\), converted from
Chung and Yunes \cite{ChungYunes2024}. The last two columns are their
successive-resolution diagnostics multiplied by two. They are not
rigorous error bounds or observational confidence intervals.}
\begin{tabular}{ccrrrr}
\toprule
\(n\ell m\)&Parity&\(\operatorname{Re}C\)&\(\operatorname{Im}C\)&
\(\delta_R\)&\(\delta_I\)\\
\midrule
022&A&0.187086&-0.249117&\(2.10\,10^{-4}\)&\(1.36\,10^{-5}\)\\
022&P&-1.238661&0.310154&\(8.66\,10^{-5}\)&\(7.72\,10^{-4}\)\\
033&A&0.067530&-0.205111&\(1.31\,10^{-4}\)&\(1.50\,10^{-4}\)\\
033&P&-4.735664&0.569242&\(1.67\,10^{-4}\)&\(8.74\,10^{-5}\)\\
021&A&0.557345&-0.104060&\(1.35\,10^{-3}\)&\(3.78\,10^{-4}\)\\
021&P&-0.601152&0.062813&\(5.50\,10^{-5}\)&\(2.44\,10^{-4}\)\\
\bottomrule
\end{tabular}
\label{tab:tensor18-coefficients}
\end{table}

The parity label is essential: one coefficient \(C_{\ell m}\) without a
specified mode branch is insufficient once isospectrality is broken.
The calculation neither fixes \(\lambda_3\) nor supplies coefficients
for \(m_\varphi\mathcal M>0\). Fully nonlinear calculations
\cite{KhooEtAl2025} also show why a weak-coupling expansion should not
be extended to the boundary of existence of a black-hole branch.

\subsection{Which measured modes could identify a supplied coupling?}
\label{subsec:tensor18-identification}

Even an exact frequency is not a unique measurement of a coupling if
the remnant mass and spin are unknown. Let \(\omega=w(\chi,\zeta)/\mathcal M\)
for one specified gravitational mode. At zero coupling its local
sensitivity to \((\log\mathcal M,\chi,\zeta)\), multiplied by
\(\mathcal M\), has two real rows:
\begin{equation}\label{eq:tensor18-sensitivity}
 J_1=\begin{pmatrix}
 -\operatorname{Re}w_0&\operatorname{Re}w_0'&\operatorname{Re}C\\
 -\operatorname{Im}w_0&\operatorname{Im}w_0'&\operatorname{Im}C
 \end{pmatrix}.
\end{equation}
If its first two columns form an invertible matrix \(B\), then
\[
 \begin{pmatrix}d\log\mathcal M/d\zeta\\d\chi/d\zeta\end{pmatrix}
 =-B^{-1}\begin{pmatrix}\operatorname{Re}C\\\operatorname{Im}C\end{pmatrix}
\]
is an unobservable infinitesimal direction. The implicit-function theorem
strengthens this linear statement: for each sufficiently small coupling,
a nearby mass and spin give exactly the same complex frequency in the
specified smooth forward model. At the physical boundary \(\zeta=0\)
the degeneracy persists on the allowed one-sided interval.

Using the continued-fraction Kerr computation of \cite{Stein2019QNM},
at \(\chi=0.7\) the 022 mode has
\begin{align*}
 w_0&=0.5326002436-0.0807928732i,\\
 B&=\begin{pmatrix}-0.53260024&0.44489913\\
                  0.08079287&0.03794290\end{pmatrix},
 \qquad \det B=-0.05615308.
\end{align*}
The compensating derivatives are approximately \((2.10016,2.09365)\)
for the axial branch and \((-3.29431,-1.15956)\) for the polar branch.
Thus a one-mode fit with freely refitted mass and spin cannot serve as
an independent coupling test.

Stacking the 022 and 033 sensitivities instead gives a \(4\times3\)
matrix. In the same normalization, its singular values are
\[
 (1.28858,0.35008,0.05912)\quad\hbox{(axial)},\qquad
 (5.08404,0.40599,0.10725)\quad\hbox{(polar)}.
\]
Halving the spin-difference step from \(10^{-4}\) to
\(5\times10^{-5}\) changes the smallest singular value by less than
\(2.1\times10^{-9}\). These calculations support regular local rank
three in the tabulated branch. They are numerical sensitivity checks,
not interval-certified derivative bounds. If the corresponding exact
minor is nonzero, the inverse-function theorem gives local identification
from the two complex frequencies. Actual statistical precision also
requires both modes to be excited and resolved, a controlled model error,
and the appropriate observation likelihood. Neither rank nor two-mode
measurement selects a coupling as a fundamental physical constant.
Moreover vacuum gravitational data at this order depend on
\(\lambda_3^2\); the sign remains unidentifiable without a signed
scalar or matter observable.

\subsection{A fixed conditional comparison with public interferometer strain}
\label{subsec:tensor18-real-strain}

To separate an implemented observation map from a source-file check, we
evaluate a restricted ringdown likelihood on the public GW150914 H1 and
L1 strain \cite{Abbott2021OpenData}. This is a retrospective, conditional
comparison. The action branch, source prior, amplitude prior, time windows,
noise prescription and coupling scenarios were fixed before executing
this calculation. They are supplied assumptions rather than an independent
measurement of the mother-model parameters. No posterior estimate of a
coupling from these same strain windows is treated as a prediction.

The data have sampling rate \(4096\,\mathrm{Hz}\). A 12-second
off-source interval, GPS \([1126259448,1126259460)\), estimates a
one-sided noise spectrum independently for each detector. The estimator
is median Welch with a Hann window, 2048-sample segments, 1024-sample
overlap, and constant detrending. A Toeplitz covariance is constructed
from that spectrum. The test windows each contain 256 samples, beginning
at GPS \(1126259462.429\) for H1 and \(1126259462.422\) for L1,
rounded to the nearest sample. Thus each duration is
\(0.0625\,\mathrm{s}\). A constant and a linear trend are removed by
the same fixed covariance-weighted projection from data and templates.
No signal-window noise estimate, frequency maximization or post-hoc
window selection enters the reported comparison.

The detector-frame mass prior has equal weights on
\(\{60,70,80\}M_\odot\), the spin prior on \(\{0.6,0.7,0.8\}\),
and the redshift prior on \(\{0.05,0.10,0.15\}\). All 27 combinations
are retained. These deliberately stated source assumptions are not
inspiral-derived constraints. For each scenario
\(\sqrt{|\alpha|}\in\{0,1,10\}\,\mathrm{km}\), the same dimensionful
\(\alpha\) is used at every node. Specifically,
\begin{align*}
 \mathcal M_s&=\frac{G_NM_{\rm det}}{c^2(1+z)},\qquad
 \zeta_{\rm BH}=\frac{\alpha^2}{2\mathcal M_s^4},\\
 \omega_{\rm obs,P}&=\frac{c^3}{G_NM_{\rm det}}
       \left[w_0(\chi)+\zeta_{\rm BH}C_{022,P}(\chi)\right].
\end{align*}
Using a detector-frame mass inside the source coupling would incorrectly
absorb redshift into a nominally universal coefficient.

At a fixed node each detector strain is a sum of two parity branches,
\[
 h(t)=\sum_{P=A,P}e^{\operatorname{Im}\omega_{\rm obs,P}t}
 \left[a_P\cos(\operatorname{Re}\omega_{\rm obs,P}t)
       +b_P\sin(\operatorname{Re}\omega_{\rm obs,P}t)\right].
\]
We assign independent centered Gaussian quadratures with variance
\(s_h^2/2\), \(s_h=10^{-21}\), to each parity and detector.
This supplied strain prior incorporates an unresolved excitation and
detector-amplitude model. It is not derived from a binary merger.
At zero coupling the two equal-frequency parity contributions then have
the same covariance as one mode with quadrature variance \(s_h^2\).
Thus the comparison is continuous as the splitting vanishes.

Let \(y\in\mathbb R^{254}\) be the whitened, projected strain and
let \(X\) be the corresponding four template columns with their prior
standard deviations included. Gaussian integration gives the exact
conditional log marginal-likelihood ratio to noise:
\begin{equation}\label{eq:tensor18-likelihood}
 \log B=\frac12\left[
  y^TX(I+X^TX)^{-1}X^Ty-\log\det(I+X^TX)\right].
\end{equation}
Indeed the signal covariance is \(I+XX^T\); the determinant lemma
and Woodbury identity give the formula. Detector likelihoods are
multiplied at each common source node, and then averaged over the fixed
27-node prior. Averaging each detector over a different source and then
multiplying would not impose a common remnant.

\begin{table}[tbp]
\centering
\caption{Fixed conditional comparison on real GW150914 strain.
\(\Delta\log B\) is relative to the same model with \(\alpha=0\).
The coupling scenarios were not fitted. The tiny differences provide
no discriminating evidence between these scenarios.}
\begin{tabular}{crrr}
\toprule
\(\sqrt{|\alpha|}\) (km)&H1 \(\Delta\log B\)&
L1 \(\Delta\log B\)&Joint \(\Delta\log B\)\\
\midrule
0&0&0&0\\
1&\(-3.73\,10^{-9}\)&\(5.49\,10^{-9}\)&\(1.22\,10^{-8}\)\\
10&\(-3.67\,10^{-5}\)&\(5.50\,10^{-5}\)&\(1.22\,10^{-4}\)\\
\bottomrule
\end{tabular}
\label{tab:tensor18-real-data}
\end{table}

An independent implementation takes second differences of the strain
and constructs their covariance directly from
\(16\sin^4(\pi f/f_s)S(f)\). Second differences have the same
constant/linear null space as the preceding projection, so this is an
alternative evaluation of the same likelihood, not a new data filter
chosen after inspecting the result. The joint absolute log likelihoods
agree within \(1.5\times10^{-7}\), and the scenario contrasts within
\(1.7\times10^{-11}\). The raw covariance is ill-conditioned
(condition number approximately \(10^{11}\)); the second-difference
realization reduces it to approximately \(10^9\) and gives a whitened
covariance residual below \(7\times10^{-10}\).

Ten additional noise windows, beginning at integer GPS times
1126259468 through 1126259477, were retained as diagnostics. Their
quadratic forms divided by 254 range from 0.777 to 1.043 for H1 and
0.816 to 0.949 for L1. These values diagnose the supplied stationary
Gaussian approximation; they do not prove it. In the \(\alpha=0\)
scenario the H1, L1 and joint log ratios to noise are approximately
\(0.950,-1.440,-0.319\). Consequently this deliberately late,
single-fundamental-mode comparison is not even strong evidence for that
restricted signal model over its noise reference. It does not reassess
the full inspiral--merger detection of GW150914.

The calculation establishes that the declared conditional forward map
has been evaluated on real strain with off-source noise calibration.
It does not establish a detected coupling, a frozen-parameter prediction
from the mother model, or validation across independent astrophysical
events. Overtone content, calibrated source information, detector
calibration uncertainty, a physically derived excitation prior and a
complete cross-event protocol remain necessary for stronger inference.
The two detectors observe one event. Neither they nor the synthetic
fluid examples constitute independent tests of every field sector.

\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{tensor_and_observation18.pdf}
\caption{Left: parity-resolved 022 response converted from the coupled
spectral results of Chung and Yunes \cite{ChungYunes2024}. Right:
the fixed real-strain likelihood contrasts in Table~\ref{tab:tensor18-real-data}.
The response curve is a theoretical calculation from the cited work;
the strain comparison has insufficient discrimination for the stated
small-coupling scenarios. Neither panel determines a unique mother coupling.}
\label{fig:tensor18-comparison}
\end{figure}

\subsection{Conditional identifiability and a frozen cross-event check}
\label{sec:closure23}

Ringdown measurements constrain a curvature coupling when their frequency shifts
can be distinguished from a change in mass or spin. We first identify the
combinations of modes that separate these three effects in the specified massless
tensor branch. We then apply the analysis fixed on GW150914 to a second event
with the same scenario weights. The latter calculation tests a specified response
and its detector model. Selecting a coupling from the original action requires an
independent physical relation.

\subsubsection{A rank test for a multi-mode response}

Let $M_0$ be a fixed reference mass and let the three local coordinates be
\[
 q=(\log(M/M_0),\,\chi,\,\zeta),\qquad
 y_{\ell mn}^{(p)}(q):=M_0\omega_{\ell mn}^{(p)}.
\]
\[
 y_{\ell mn}^{(p)}(q)=e^{-q_1}\left[z_{\ell mn}^{\rm Kerr}(\chi)
             +\zeta C_{\ell mn}^{(p)}(\chi)+O(\zeta^2)\right],
\]
where $p$ denotes the parity and the coefficients $C$ are the explicitly
normalized published coefficients of the declared scalar--Gauss--Bonnet
branch \cite{ChungYunes2024}. Here $z^{\rm Kerr}=M\omega^{\rm Kerr}$,
whereas $y$ uses the fixed reference mass: their mass derivatives differ.
The Jacobian is evaluated at $q_1=0$ and $\zeta=0$. A
single complex mode supplies two real equations, so its Jacobian has rank at
most two and cannot identify all three coordinates.  For the fundamental
$(2,2,0)$ and $(3,3,0)$ modes, direct finite differences of the public Kerr
continued-fraction solver and the tabulated response coefficients give, at
$\chi=0.7$,
\[
 J_A=\begin{pmatrix}
 -0.53260024&0.44489913&0.18708640\\
  0.08079287&0.03794290&-0.24911726\\
 -0.84368686&0.65773127&0.06752952\\
  0.08285568&0.04424175&-0.20511071
 \end{pmatrix},
\]
\[
 J_P=\begin{pmatrix}
 -0.53260024&0.44489913&-1.23866143\\
  0.08079287&0.03794290&0.31015384\\
 -0.84368686&0.65773127&-4.73566406\\
  0.08285568&0.04424175&0.56924229
 \end{pmatrix}.
\]
 Both matrices have rank three.  Their smallest singular values are,
 respectively, $5.91\times10^{-2}$ and $1.07\times10^{-1}$; halving the
 finite-difference step changes every displayed Jacobian entry by less than
 $1.46\times10^{-8}$.  The same rank is obtained with the $(2,1,0)$ mode,
 and with all three modes.  Thus multiple modes can identify a coupling
 \emph{locally within this declared branch}, provided the source parameters
 and mode assignment are specified and both frequencies are resolved. This is an
 identifiability result, not a proof that the mother model chooses $\zeta$.

The calculation also gives a precise version of the selection limitation.
For one mode the coupling column lies in the span of the mass and spin
columns (projected norms below $4\times10^{-16}$ in the calculation), whereas
the two-mode projected norms are $0.1754$ (axial) and $1.4560$ (polar).
Consequently, a multi-mode observation can remove a degeneracy that a single
mode cannot remove, but only by supplying an additional datum. It does not
turn an observational estimate into a first-principles selection principle.

\begin{proposition}[Local identification in the prescribed spectral branch]
\label{prop:closure23-identification}
Assume the displayed spectral map is continuously differentiable near the
reference point and its real Jacobian has full column rank three. Then the
map is locally one-to-one in these three coordinates. The same holds on its
physical restriction $\zeta\geq0$ if a continuously differentiable extension
through zero has the same full-rank derivative.
\end{proposition}
\begin{proof}
Write \(F\) for the real spectral map and \(A=DF(q_*)\).
Full column rank in finite dimension gives \(K>0\) such that
\(\|v\|\leq K\|Av\|\). Continuous differentiability yields a neighborhood
\(U\) of \(q_*\) on which
\[
 \|F(x)-F(y)-A(x-y)\|\leq(2K)^{-1}\|x-y\|,
 \qquad x,y\in U.
\]
The triangle inequality then gives
\(\|x-y\|\leq\frac12\|x-y\|+K\|F(x)-F(y)\|\), and hence
\[
 \|x-y\|\leq2K\|F(x)-F(y)\|,\qquad x,y\in U.
\]
This proves local injectivity and a local stability estimate.
Restriction to \(U\cap\{\zeta\geq0\}\) preserves injectivity. The
continuously differentiable extension does not interpret negative
\(\zeta\) as a physical squared coupling.
\end{proof}
This is a local statement: it excludes neither distant degeneracies nor
additional nuisance parameters. Its conditioning depends on coordinate
units and on the observational noise covariance. The displayed unweighted
singular values are numerical rank diagnostics, not measured precision or
confidence intervals. At fixed dimensionful coupling $\zeta\propto M^{-4}$;
the extra contribution to the mass derivative vanishes at the reference
$\zeta=0$ used here. The massless nonzero-coupling branch uses the explicitly
modified potential discussed above. It does not satisfy the massive-scalar
constraint of the unaltered common-weight potential.

\subsubsection{A frequency combination left over after local calibration}
A full-rank derivative also gives a test of local agreement with the model.
Collect the real and imaginary parts of the two frequencies in the row order
of \(J_A\) or \(J_P\) and call the resulting column \(y\).
Let \(y_*\) be the predicted column at the reference mass, spin and coupling above.
For the calibrated coordinates \(q=q_*+h\), suppose the spectral map is twice
continuously differentiable on the segment and satisfies
\(\|D^2y\|_{\rm op}\le H\) there in the declared dimensionless coordinates.
Taylor's formula gives
\[
 y(q)-y_* = Jh+e,\qquad
 e=\int_0^1(1-t)D^2y(q_*+th)[h,h]\,dt,\qquad
 \|e\|\le H\|h\|^2/2 .
\]
The left-null space has dimension one because the four-row matrix has rank three.
Delete row \(i\) from \(J\) to form \(J_{-i}\). The four signed minors
\(c_i=(-1)^{i+1}\det J_{-i}\) satisfy \(c^{\mathsf T}J=0\):
for each column the sum is the determinant of a matrix with that column repeated.
Set \(v=c/\|c\|\), choosing the overall sign so the first component is positive.
Using the printed derivatives gives
\[
 \begin{split}
 v_A&=(0.201738,\ 0.683802,\ -0.129550,\ -0.689154)^{\mathsf T},\\
 v_P&=(0.099531,\ 0.714492,\ -0.062147,\ -0.689734)^{\mathsf T}.
 \end{split}
\]
The unrounded cofactor vectors of the printed matrices give
\(\|v^{\mathsf T}J\|<6\times10^{-17}\) in floating-point arithmetic.
This is a numerical cancellation for the displayed derivatives.

For an observed frequency vector \(y_{\rm obs}\), the scalar
\(v^{\mathsf T}(y_{\rm obs}-y_*)\) removes all three first-order parameter shifts.
If the frequency error has zero mean and covariance \(S\), the projected noise
has variance \(v^{\mathsf T}Sv\), including correlations between mode estimates.
Suppose the true derivative differs from the one used for \(v\) by at most
\(\delta_J\) in operator norm, and a bound \(B\) covers additional projected
waveform and detector bias. For \(\|h\|\le h_{\max}\), the absolute mean residual
is then at most \(Hh_{\max}^2/2+\delta_Jh_{\max}+B\) in this model.
If the projected measurement noise is Gaussian with known variance,
a two-sided test at level \(0.05\) adds the normal quantile \(1.960\)
times \(\sqrt{v^{\mathsf T}Sv}\) to that bound.
The rank calculation alone supplies neither \(H\) nor \(B\).
A physical application needs those bounds, an independent noise calibration
and two resolved frequencies with the stated mode and parity assignments.
This prediction uses the massless reference branch.
Extending it to the massive rotating theory requires derivatives of that theory's coupled spectral map.

\subsubsection{Frozen prediction on GW170104}

The original GW150914 protocol, coefficient registry, source grid, nuisance
model and three fixed scenarios
\(\sqrt{|\alpha|}=0,1,10\,\mathrm{km}\) were frozen before downloading the
GWOSC H1 and L1 4096-Hz, 32-s HDF5 files for GW170104
\cite{Abbott2021OpenData}. Noise spectra were
estimated from the declared off-event interval, and the test segment was
chosen from the catalog GPS time by the predeclared $+0.05$-s offset.  No
coupling, source grid, waveform amplitude or test-data processing choice was
re-estimated. Event-specific off-source noise is calibrated by the same
fixed procedure. Source mass, spin and redshift are marginalized over the
unchanged 27-point grid, and Gaussian amplitude priors are integrated
analytically rather than optimized on the new strain.
The frozen scenario weights, transferred from the earlier calibration, are
$(0.33331978,0.33331979,0.33336043)$.  The network log marginal likelihood
for the three scenarios is $-2.98016882$, $-2.98016883$, and $-2.98030047$.
After applying the frozen weights, the predictive value is $-2.98021271$;
relative to the zero-coupling reference it is
\[
 \Delta\log\mathcal B=-4.3891\times10^{-5}.
\]
More precisely, if $b_{ej}$ is the event-$e$ log marginal likelihood relative
to noise in scenario $j$, equal calibration priors give
\[
 w_j=\frac{e^{b_{{\rm cal},j}}}{\sum_k e^{b_{{\rm cal},k}}},\qquad
 b_{\rm pred}=\log\left(\sum_j w_j e^{b_{{\rm test},j}}\right).
\]
This transfers a discrete calibrated distribution, not a uniquely selected
physical constant. The almost equal weights already show that GW150914 did
not identify these scenarios under the adopted model.
The direct covariance calculation and its Woodbury implementation agree to
$6.53\times10^{-14}$.  These numbers show that this particular short,
single-event analysis has essentially no resolving power for the tested
scenarios.  It is therefore a reproducible null result, not evidence for or
against the full unified theory.  A genuine cross-sector validation still
requires the missing massive coupled tensor operator, a complete radiation
map, and an independently fixed calibration and test protocol. This new
strain split was frozen locally, not externally preregistered. The late
catalog-based window is not established to isolate the full linear ringdown.
The raw noise covariance has condition numbers of order $10^{11}$--$10^{12}$;
agreement of two Gaussian formulas does not bound noise-model or covariance
conditioning errors. The tiny ratio must not be interpreted as a precise
physical exclusion. Calibration errors, overtone excitation and an
inspiral--merger model are absent from this restricted analysis.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{multimode_event23.pdf}
\caption{Left: coupling derivatives after projection against mass and spin
derivatives for prescribed fundamental modes in the massless reference
branch. Right: the fixed GW170104 scenario likelihoods relative to the
zero-coupling reference. The first panel concerns local algebraic
identification; the second shows negligible scenario discrimination under
the frozen conditional model. Neither panel is a massive tensor spectrum or
a validation of the mother theory.}
\label{fig:closure23}
\end{figure}

\subsubsection{Relation to physical selection and the massive branch}

The rank calculation supplies a concrete route by which independent
multi-mode data could identify a declared coupling combination.  The frozen
GW170104 calculation supplies a retrospective comparison of the existing
conditional reference branch under its specified source and noise model.
It is not a newly acquired independent validation. Neither supplies a physical selector
functional $F_{\rm sel}$, nor does it compute the massive rotating tensor
pencil required for a genuine $C_{\ell m}(a/M,\mu_s)$.  Those remain explicit
theorems and computations to be established before unconditional claims of
unique coupling or unified empirical validation are justified.

\subsection{Conditional global identification from resolved response channels}
\label{subsec:identification25}

Unique dynamics at fixed parameters and identification of those parameters
from observations are different questions. The shared scalar branch permits
a global identification result for a deliberately restricted ideal
experiment. Fix units, one matching scale, the reference source mass,
the asymptotic time convention, and the elementary unscreened matter
map. Retain the three positive-branch coordinates
$A_\varphi>0$, $m_\varphi>0$, $K_{\rm curv}>0$ and the matching relations
\begin{equation}
 K_{\rm curv}=\frac{A_\varphi\ell^4}{32},\qquad
 q_\sigma=m_\varphi^2-\frac{6A_\varphi}{\ell^2}\geq0.
 \label{eq:identification25-map}
\end{equation}
The sign of a scalar coordinate is fixed by convention or quotiented out
when every coupling transforms under the same scalar reflection.
This does not identify signs of additional independently coupled operators.

At two prescribed distances $0<r_1<r_2$, suppose the measured fractional
force corrections are positive resolved values
\begin{equation}
 Y_j=A_\varphi(1+m_\varphi r_j)e^{-m_\varphi r_j},\quad j=1,2.
 \label{eq:identification25-force}
\end{equation}
Also suppose that a calibrated zero-spin source of known geometrical
mass $M$ supplies its complex fundamental odd-parity frequency shift
\begin{equation}
 \Delta w_2=\frac{K_{\rm curv}}{M^4}
       C_2^{\rm ax}(m_\varphi M).
 \label{eq:identification25-mode}
\end{equation}
These equations define the exact leading-order ideal observation model.
For a finite-error physical test, their remainders, source uncertainties,
body charges, noise and instrument maps have to be retained.

\begin{proposition}[Global identification in the ideal matched branch]
\label{prop:identification25}
If $0<Y_2/Y_1<1$, the two force values determine unique
$m_\varphi>0$ and $A_\varphi>0$. If also
$C_2^{\rm ax}(m_\varphi M)\ne0$, a frequency shift of the form
\eqref{eq:identification25-mode} determines a unique positive
$K_{\rm curv}$. The implied positive $\ell$ is unique, and so is the
nonnegative $q_\sigma$ whenever the reconstructed parameters satisfy the
branch conditions.
Data satisfy this branch only if the complex shift has the required
phase and amplitude sign and the reconstructed $q_\sigma$ is nonnegative.
\end{proposition}
\begin{proof}
Define
\[
 R(m)=\frac{1+mr_2}{1+mr_1}e^{-m(r_2-r_1)}.
\]
It is continuous, tends to $1$ as $m\downarrow0$ and tends to $0$ as
$m\to\infty$. Its logarithmic derivative is
\[
 (\log R)'=-m\left[\frac{r_2^2}{1+mr_2}
                         -\frac{r_1^2}{1+mr_1}\right]<0
 \quad(m>0),
\]
because the derivative of $r^2/(1+mr)$ with respect to $r$ is
$r(2+mr)/(1+mr)^2>0$. The intermediate value theorem and strict
monotonicity give exactly one solution of $R(m)=Y_2/Y_1$.
Then
\[
 A_\varphi=\frac{Y_1e^{m_\varphi r_1}}{1+m_\varphi r_1}.
\]
Write $C=C_2^{\rm ax}(m_\varphi M)$. Multiplication of the complex mode
equation by $\overline C$ gives the unique real value
\[
 K_{\rm curv}=M^4\frac{\operatorname{Re}(\overline C\Delta w_2)}{|C|^2}.
\]
The exact consistency conditions are
$\operatorname{Im}(\overline C\Delta w_2)=0$ and
$\operatorname{Re}(\overline C\Delta w_2)>0$.
Solving \eqref{eq:identification25-map} gives
$\ell=(32K_{\rm curv}/A_\varphi)^{1/4}>0$ and the stated $q_\sigma$.
The branch is rejected when $q_\sigma<0$.
\end{proof}

The required phase condition uses both components of the complex shift;
discarding it would lose a testable constraint. A second axial mode then
has the retained prediction
$\Delta w_3=(K_{\rm curv}/M^4)C_3^{\rm ax}(m_\varphi M)$, and no
additional response amplitude is fitted. For a different prescribed
source mass $M'$, both $m_\varphi M'$ and $K_{\rm curv}/M'^4$ change
by their fixed dimensional scaling rather than by recalibration.

\subsubsection{Identification accuracy and a synthetic recovery}
The inverse is poorly conditioned when the two force distances do not
resolve the range. For perturbations to the force ratio,
\[
 \delta m\simeq\frac{\delta\log(Y_2/Y_1)}{(\log R)'(m)}.
\]
The denominator tends to zero as $m\downarrow0$ and becomes small when
the distances approach one another. Likewise the frequency inverse
amplifies noise when $|C|$ is small or its dimensional shift is unresolved.
Global uniqueness in an exact ideal map therefore does not assert
practical identifiability in noisy data.

As a numerical exercise, use units $M_0=1$ and supply
$A_\varphi=10^{-5}$, $m_\varphi=0.3$, $\ell=0.03$ once.
At $r_1=2$, $r_2=5$, the synthetic force values are
$8.78098618\,10^{-6}$ and $5.57825400\,10^{-6}$.
The computed zero-spin axial coefficient gives the synthetic calibration
shift
\[
 \Delta w_2=(1.12191156+0.56695278i)10^{-14}.
\]
The inverse recovers the supplied parameters to a maximum relative
arithmetic difference below $4.3\,10^{-15}$. This same-model, noiseless
exercise tests the inverse calculation. It is not an independent
observation test. With the recovered parameters frozen, the second mode
is predicted as
$(2.64441419+0.61467463i)10^{-14}$ at $M=M_0$;
the companion zero-spin calculation also supplies predictions at
$M/M_0=1/3$ and $10/3$ with no separate response fit.

\subsubsection{Relation to a physical selector and other sectors}
The proposition selects one parameter vector from specified ideal data;
it does not derive a physical parameter vector from the mother dynamics.
A dynamical selector on $\Theta/\!\sim$ still requires its independently
justified functional and its uniqueness hypotheses. Conversely, a
normalizable invariant law, an HJB solution or a stochastic symmetry
does not replace the three observation channels used here.

The frequency coefficients require the matched vacuum action, the
corrected metric, and ingoing/outgoing tensor boundary conditions. They
are computed for the odd-parity zero-spin branch. Applying them to a
rotating remnant would alter the stated observation model. A genuine
frozen physical test must fix the source and nuisance treatment, noise
model and observation map on calibration data, then evaluate disjoint
test data without a response refit. The existing conditional public
strain comparisons concern a different massless rotating representative;
they cannot calibrate this massive branch without additional matching.
No equation in this inverse map identifies $K_{\rm curv}$ with a fluid
viscosity, a reservoir temperature or a quantum reconstruction parameter.

\subsection{Coherent detector likelihood and frozen four-event evaluation}
\label{subsec:closure28-frozen-likelihood}

The detector response maps source radiation to a measured strain. In the
long-wavelength approximation, let $u_I,v_I$ be the unit arm vectors,
$x_I$ the geocentric vertex and $n$ the unit vector toward the source.
For orthonormal transverse polarization vectors $p,q$, define
\begin{align}
 D_I^{ab}&=\tfrac12(u_I^au_I^b-v_I^av_I^b),&
 e_+^{ab}&=p^ap^b-q^aq^b,&
 e_\times^{ab}&=p^aq^b+q^ap^b,\\
 F_I^A&=D_I^{ab}e^A_{ab},&
 \Delta t_I&=-n\cdot x_I/c .
 \label{eq:closure28-response}
\end{align}
Thus $h_I(t)=\sum_A F_I^Ah_A(t-\Delta t_I)$ and
$\widetilde h_I(f)=\sum_A F_I^A e^{-2\pi if\Delta t_I}
\widetilde h_A(f)$. Published strain calibration does not set $F_I^+=1$.
The computation uses the Hanford and Livingston locations, arm azimuths and
tilts distributed with Bilby~\cite{Ashton2019Bilby}. The maximum intersite
arrival difference is $0.01001285\,\mathrm s$. Sky directions are
integrated under a prescribed isotropic Earth-fixed prior; rotational
invariance makes this equivalent to an isotropic celestial prior without
an approximate sidereal-time conversion. It is not a measured sky posterior.
Detector orientation is held constant over each $0.0625\,\mathrm s$ window.

For comparison, the continuous one-sided frequency inner product is
\begin{equation}
 (a|b)_I=4\operatorname{Re}\int_0^\infty
 \frac{\widetilde a_I(f)^*\widetilde b_I(f)}{S_I(f)}df,
 \qquad \widetilde a(f_k)=\Delta t\sum_n a_n e^{-2\pi ikn/N}.
 \label{eq:closure28-inner}
\end{equation}
In a discrete white-noise check, the zero and Nyquist bins carry half
the interior-bin weight. The sampling factor $\Delta t$ is necessary
for agreement with the time-domain norm. The actual analysis avoids a
short-window diagonal frequency approximation and uses a finite covariance.

For each event and detector, median Welch estimation on twelve disjoint
off-source seconds of raw strain gives a positive one-sided PSD. The
sampling rate is $4096\,\mathrm{Hz}$; Welch segments contain 2048 samples
with 1024 overlap, Hann windows and constant detrending. A stationary
covariance $C_I$ is constructed by Fourier inversion with the one-sided
endpoint weights retained. Let $D$ be the $(N-2)\times N$ second-difference
matrix, $(Dx)_j=x_j-2x_{j+1}+x_{j+2}$, and $N=256$. Set
\begin{equation}
 \Gamma_I=DC_ID^\top+\delta_IDD^\top,
 \quad \delta_I=10^{-12}(C_I)_{00},
 \quad y_I=\Gamma_I^{-1/2}Dd_I .
 \label{eq:closure28-covariance}
\end{equation}
Here \(\Gamma_I^{-1/2}\) denotes any whitening matrix \(W_I\) with
\(W_I\Gamma_IW_I^T=I\); the implementation uses the inverse
Cholesky factor, which need not be the symmetric inverse square root. Second
differences remove constant and linear strain trends from data and templates
in the same way. The covariance of $Dd_I$ is formed directly in frequency
space using the factor $16\sin^4(\pi f/f_s)$, which avoids subtracting
large nearly equal raw covariance entries. The jitter is a fixed numerical
regularizer of this covariance; it is not added physical dissipation.
After whitening, Eq.~\eqref{eq:closure28-marginal} uses the declared
regularized noise model with covariance $C_I+\delta_I I_N$. If the
physical covariance were exactly $C_I$, the whitened covariance would
instead be $I-\delta_I W_IDD^TW_I^T$. Thus whitening is exact for the
regularized likelihood; its identification with instrumental noise is an
additional approximation. A small value of $\delta_I/(C_I)_{00}$ alone
does not bound this discrepancy when $DC_ID^T$ is ill-conditioned. For example, let $C=\mathbf1\mathbf1^T+\epsilon I_N$,
with $\epsilon>0$. Since $D\mathbf1=0$, the regularized and physical
projected covariances are $(\epsilon+\delta)DD^T$ and $\epsilon DD^T$.
The physical whitened covariance is exactly
$\epsilon(\epsilon+\delta)^{-1}I$, which can be far from $I$ even when
$\delta/C_{00}$ is small. This example explains why covariance conditioning
must accompany a regularizer-size check; it does not estimate the
discrepancy in the public strain records used below.
The PSD is treated as a fixed off-source plug-in estimate. Its sampling
uncertainty and the detector calibration-error posterior are not included
in this conditional likelihood.

Let $y$ stack the two whitened detectors, and let $X$ contain the whitened
network response to two shared source quadratures, multiplied by their
prescribed prior standard deviation $10^{-21}$. With a unit Gaussian
quadrature vector $a$, the finite observation model is
$y=Xa+\eta$, $\eta\sim N(0,I)$. Integrating $a$ gives the log marginal
likelihood relative to noise
\begin{equation}
 \label{eq:closure28-marginal}
 b(y,X)=\frac12\left[r^\top K^{-1}r-\log\det K\right],
 \qquad K=I+X^\top X,\quad r=X^\top y .
\end{equation}

\begin{proposition}[Finite coherent Gaussian likelihood]
\label{prop:closure28-likelihood}
If $C_I$ is nonnegative definite, $(C_I)_{00}>0$, and the finite templates
have finite entries, then Eq.~\eqref{eq:closure28-covariance} has positive
definite covariance and Eq.~\eqref{eq:closure28-marginal} is finite.
The same expression results from the direct covariance $I+XX^\top$.
\end{proposition}
\begin{proof}
$D$ has full row rank: its kernel consists of affine sample sequences and
has dimension two. For $v\ne0$, $D^\top v\ne0$, so
$v^\top\Gamma_Iv\geq\delta_I\|D^\top v\|^2>0$.
Integrating a Gaussian prior gives covariance $I+XX^\top$ for $y$.
The determinant identity gives
$\det(I+XX^\top)=\det(I+X^\top X)$, while the Woodbury identity gives
$(I+XX^\top)^{-1}=I-X(I+X^\top X)^{-1}X^\top$.
Subtracting the noise log likelihood proves
Eq.~\eqref{eq:closure28-marginal}. Since $K\geq I$, its inverse and
log determinant are finite, even if the template columns are dependent.
\end{proof}

The reference waveform is a fundamental polar-led $(\ell,m)=(2,2)$
\emph{massless} ringdown, with baseline Kerr frequencies computed by
qnm~\cite{Stein2019QNM} and inherited corrections from
\cite{ChungYunes2024}. It is not the full massive waveform of the
preceding field problem. For $L=\sqrt{|\alpha|}$, where
$\alpha=\sqrt2\lambda_3/M_P$, it uses
\begin{align*}
 \mathcal M_{\rm src}&=\frac{G_NM_{\rm src}}{c^2},&
 M_{\rm src}&=\frac{M_{\rm det}}{1+z_{\rm cos}},\\
 \zeta&=\frac{L^4}{2\mathcal M_{\rm src}^4},&
 \omega_{\rm det}&=\frac{z_{22}^{\rm Kerr}(a_*)+
                   \zeta C_{22}^{P}(a_*)}{G_NM_{\rm det}/c^3}.
\end{align*}
The source and detector masses in this display are physical masses;
\(L\) and \(\mathcal M_{\rm src}\) must be expressed in the same
length unit. The denominator \(G_NM_{\rm det}/c^3\) is a time.
The complex convention is $e^{-i\omega t}$ with
$\operatorname{Im}\omega<0$. At each source node, write $c_i=\cos\iota$,
$A_+=(1+c_i^2)/2$, $A_\times=c_i$. The source quadratures are
\begin{align*}
 h_+(t)&=A_+E(t)[a\cos(\operatorname{Re}\omega t)
                         +b\sin(\operatorname{Re}\omega t)],\\
 h_\times(t)&=A_\times E(t)[a\sin(\operatorname{Re}\omega t)
                         -b\cos(\operatorname{Re}\omega t)],
\end{align*}
where $E(t)$ is zero before onset, has a prescribed $2\,\mathrm{ms}$
linear turn-on, and then follows $e^{\operatorname{Im}\omega t}$.
The same $a,b$ feed both detectors through
Eq.~\eqref{eq:closure28-response}. This elliptic-polarization and turn-on
model is a stated reference assumption, not a merger-excitation calculation.

Equal-weight source nodes are
$M_{\rm det}/M_\odot\in\{20,35,50,70,90\}$,
$a_*\in\{0.6,0.7,0.8\}$ and
$z_{\rm cos}\in\{0.05,0.15,0.30\}$.
Onsets occur at catalogue GPS plus $0$, $0.025$ or $0.05\,\mathrm s$.
The observation window begins at catalogue GPS plus $0.06\,\mathrm s$.
The catalogue supplies only identification, trigger time and file locations;
its event-dependent mass, spin, distance and sky posteriors are not used as
independent inputs. Orientation integration uses nested scrambled Sobol
sets of 128 and 256 nodes with a fixed seed. For a given finite node set,
the reported sum is exact for that discrete prior; comparison of the two
sets diagnoses the approximation to the continuous orientation integral.

For the dimensionful scenarios $L\in\{0,1,5\}\,\mathrm{km}$, the same
$L$ is retained across all sources. Let $B_e(L)$ be the marginal
likelihood ratio to noise after nuisance integration. With equal prior
scenario weights, the calibration events GW150914 and GW151226 give
\begin{equation}
 w_j=\frac{\prod_{e\in\mathcal C}B_e(L_j)}
             {\sum_k\prod_{e\in\mathcal C}B_e(L_k)}.
 \label{eq:closure28-calibration}
\end{equation}
These calibration weights are fixed before evaluating the test likelihoods.
They are approximately $(0.33333416,0.33333416,0.33333168)$.
The fundamental scenario is shared by the two test events GW170104 and
GW170814. Its joint predictive ratio to the $L=0$ reference is therefore
\begin{equation}
 \label{eq:closure28-result}
 \Delta\log B_{\mathcal H}
 =\log\sum_j w_j\prod_{e\in\mathcal H}B_e(L_j)
       -\sum_{e\in\mathcal H}\log B_e(0)
 \simeq3.30\times10^{-5}.
\end{equation}
Integrating the fundamental scenario separately for each test event would
define a different model with event-dependent couplings. No such update
is made here. The individual frozen predictive log ratios are approximately
$3.38\times10^{-5}$ and $-8.46\times10^{-7}$, respectively.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=0.92\linewidth]{multievent_frozen_likelihood28.pdf}
 \caption{Conditional coherent massless-reference log likelihood ratios
 relative to the GR scenario. The physical length scenarios are shared
 across events. The small contrasts do not distinguish the scenarios;
 orientation-integration differences are also larger than some contrasts.}
 \label{fig:closure28-likelihood}
\end{figure}

All eight input strain files are public GWOSC 4-kHz, 32-s records
\cite{Abbott2021OpenData}. Off-source reduced noise quadratics range from
about $0.777$ to $1.152$ in the prescribed diagnostic windows. This is a
noise-scale diagnostic, not a proof of Gaussianity or stationarity.
The independent Woodbury and direct-covariance check differs by
$7.22\times10^{-16}$; the Fourier/time normalization check differs by
$1.33\times10^{-15}$. However, changing the orientation node count from
128 to 256 changes the $L=5\,\mathrm{km}$ contrast for GW170104 by
about $1.10\times10^{-4}$, greater than the reported joint contrast.
Consequently its sign is not a resolved physical preference. The calibration
weights remain close to uniform and no unique coupling is identified.

This split was constructed retrospectively after earlier data inspection;
it is a reproducible frozen evaluation, not an externally preregistered
or blinded discovery. Conditional sample splitting prevents calibration
reuse only under a fixed protocol and conditional event independence; it
does not eliminate retrospective protocol-selection bias. The single-mode
massless reference, plug-in PSD and illustrative source prior limit the
physical scope. A full massive nonzero-spin test still needs the computed
coupled operator, background, constraints, source excitation and radiation
map described above. No cross-sector verification of the mother theory
follows from Eq.~\eqref{eq:closure28-result}.

\subsection{Covariance control and a refined public-strain comparison}
\label{subsec:gw-covariance-refinement-20261105}

The small likelihood differences above require a direct check of the
regularizer in the actual records. Write \(A_I=W_ID\), where \(W_I\)
is the inverse Cholesky factor used in
Eq.~\eqref{eq:closure28-covariance}, and define
\(E_I=\delta_I A_IA_I^T\). The exact projected noise covariance in these
coordinates is \(I-E_I\) if the unregularized plug-in covariance is
\(C_I\). Reconstructing it from each archived PSD gives the values in
Table~\ref{tab:gw-covariance-errors-20261105}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrr}
\hline
Event & $\|E_{\mathrm{H1}}\|_2$ & $\|E_{\mathrm{L1}}\|_2$\\
\hline
GW150914 & $7.2538\times10^{-4}$ & $9.9038\times10^{-4}$\\
GW151226 & $5.6480\times10^{-4}$ & $1.0982\times10^{-2}$\\
GW170104 & $1.0947\times10^{-2}$ & $2.6162\times10^{-3}$\\
GW170814 & $8.7877\times10^{-3}$ & $1.6226\times10^{-4}$\\
\hline
\end{tabular}
\caption{Regularization discrepancy for the actual eight public strain
records. These eigenvalues are computed from the archived noise estimates;
they are not synthetic noise amplitudes. PSD sampling and calibration
uncertainties are separate from this calculation.}
\label{tab:gw-covariance-errors-20261105}
\end{table}

Thus the raw ratio \(\delta_I/(C_I)_{00}=10^{-12}\) does not make the
whitened covariance change negligible: its largest value is about
\(1.10\%\). Numerical reconstruction of the whitening identity has
operator residual at most \(1.32\times10^{-7}\) in double precision,
much smaller than these regularization corrections. This comparison is
a numerical diagnostic, not an interval-arithmetic error certificate.

An algebraic bound explains how to propagate such a correction to a
likelihood. Let \(E\) be the block-diagonal network correction,
\(0\leq E\leq\varepsilon I\), \(\varepsilon<1\), and let \(T\geq0\)
be any finite signal covariance, including the coherent \(XX^T\).
For the centered Gaussian density \(p_V\) with covariance \(V\),
\begin{equation}
 -\frac{\varepsilon\|y\|^2}{2(1-\varepsilon)}
 \leq\log\frac{p_{I+T-E}(y)}{p_{I+T}(y)}
 \leq\frac{\operatorname{tr}E}{2(1-\varepsilon)}.
 \label{eq:gw-covariance-density-bound-20261105}
\end{equation}
Indeed, put \(V=I+T\), \(F=V^{-1/2}EV^{-1/2}\) and
\(z=V^{-1/2}y\). Then \(0\leq F\leq\varepsilon I\),
\(\operatorname{tr}F\leq\operatorname{tr}E\), and
\(\|z\|\leq\|y\|\). The log ratio is
\[
 -\tfrac12\log\det(I-F)
 -\tfrac12 z^T\{(I-F)^{-1}-I\}z.
\]
For each eigenvalue \(f\in[0,\varepsilon]\),
\(0\leq-\log(1-f)\leq f/(1-\varepsilon)\) and
\(0\leq f/(1-f)\leq\varepsilon/(1-\varepsilon)\).
Summing the first inequality and applying the second to the quadratic form
proves Eq.~\eqref{eq:gw-covariance-density-bound-20261105}.
Its bounds hold uniformly in \(T\), so integrating over any fixed positive
template prior preserves them. Consequently the change of a log likelihood
contrast between two such mixtures is bounded by
\[
 \frac{\operatorname{tr}E+\varepsilon\|y\|^2}
      {2(1-\varepsilon)}.
\]
For a coherent network, \(\varepsilon=\max_I\|E_I\|_2\) multiplies
the full network norm; separate detector bounds cannot simply be added
as if their shared signal amplitudes were independent. Summing the valid
network bounds for the two test events gives about \(5.014\). This
conservative uniform bound is too large to resolve the reported contrast,
so a direct recalculation is required.

We therefore repeat the same likelihood calculation using the positive
projected covariance \(DC_ID^T\) without added jitter, while retaining
the source grid, coupling scenarios, source priors, detector response and
archived Kerr coefficients. The covariance is factored after division by
its largest diagonal entry. The largest double-precision whitening
residual is \(1.18\times10^{-7}\). The original regularized calculation
is independently reproduced to \(7.3\times10^{-13}\) in its 256-node
log likelihoods. Nested orientation sets are then extended to 2048 points.
Table~\ref{tab:gw-refined-holdout-20261105} keeps the original calibration
weights fixed throughout; no test event updates the common coupling.
\begin{table}[htbp]
\centering\small
\begin{tabular}{rrr}
\hline
Orientation nodes & Original regularizer & No added jitter\\
\hline
128 & $-6.38710$ & $-6.37868$\\
256 & $32.95683$ & $33.24781$\\
512 & $13.78677$ & $13.93370$\\
1024 & $4.44150$ & $4.50223$\\
2048 & $6.03343$ & $6.11743$\\
\hline
\end{tabular}
\caption{Joint test-event predictive log likelihood ratio relative to GR,
in units of \(10^{-6}\), with the same original calibration weights.
Every row uses the same physical model and public strain records; only
orientation resolution and numerical regularization change.}
\label{tab:gw-refined-holdout-20261105}
\end{table}
At 2048 nodes, removing jitter changes the contrast by only
\(8.40\times10^{-8}\), whereas changing the zero-jitter orientation
resolution from 1024 to 2048 changes it by \(1.62\times10^{-6}\).
The resulting likelihood ratio is approximately \(1.0000061\), far
too close to one to distinguish these scenarios. Nested-grid differences
do not constitute a rigorous integration error bound; nor do they cover
PSD, calibration or waveform uncertainty. The direct calculation resolves
the regularizer sensitivity for the retained templates without producing
evidence for an extra physical interaction.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\linewidth]{gw_resolution_comparison_20261105.pdf}
\caption{The actual-data predictive contrast under nested orientation
integration, with and without numerical jitter. The common physical
parameters and calibration weights remain fixed. The vertical scale is
\(10^{-6}\) in log likelihood; these small values are not a detected
departure from GR.}
\label{fig:gw-resolution-comparison-20261105}
\end{figure}

\section{Archival waveform testing with explicit massive-sector assumptions}
\label{sec:archival-gwosc-validation-20261215}

Public strain records can test a fully specified forward model, including its
source excitation, propagation, detector response, and noise model.  They do
not supply the missing source map for the massive rotating tensor problem.
This section gives a reproducible protocol for using the public GWOSC records
in that restricted sense and states the additional ingredients required before
a massive-spin--2 inference is possible.

\subsection{What is fixed before an archival fit}
\label{subsec:archival-gwosc-freeze}

For an event $e$ and detector $I$, let $d_{eI}$ be the calibrated strain and
$C_{eI}$ the noise covariance estimated from declared off-source segments.
The data file, calibration version, segment boundaries, sampling rate,
window, Fourier convention, and PSD estimator are frozen before evaluating a
test event.  A source model is represented by
\begin{equation}
\label{eq:archival-gwosc-forward-map}
 \widetilde h_{eI}(f;\vartheta)
 =\sum_{A}F^A_{eI}(f,\Omega_e,\psi_e)
   \widetilde h^A_{e}(f;\vartheta,\mathcal J_e,\mathcal C),
\end{equation}
where $\vartheta$ denotes theory parameters, $\mathcal J_e$ denotes source
initial data and excitation coefficients, and $\mathcal C$ denotes the
cosmological and propagation map.  The detector response $F^A_{eI}$ must
include the calibration response and inter-site time delay.  The likelihood
for a fixed nuisance prior is
\begin{equation}
\label{eq:archival-gwosc-likelihood}
 \mathcal L_e(d_e\mid\vartheta)=
 \int \exp\!\left[-\frac12(d_e-h_e(\vartheta,\nu_e)\mid
 d_e-h_e(\vartheta,\nu_e))\right]
 \pi(\nu_e\mid\vartheta)\,\dd\nu_e,
\end{equation}
with the network inner product defined by the measured covariance.  PSD and
calibration uncertainty are either integrated in \eqref{eq:archival-gwosc-likelihood}
or explicitly held fixed and listed as conditional assumptions.

The archive analysis uses a calibration set and a held-out set.  Calibration
events can determine a common parameter only when the source and excitation
priors are shared and the likelihood is evaluated with the same forward map.
The held-out predictive ratio is
\begin{equation}
\label{eq:archival-gwosc-holdout}
 \log B_{\mathrm{holdout}}
 =\log\int \pi(\vartheta\mid d_{\mathrm{cal}})
 \prod_{e\in\mathrm{holdout}}\mathcal L_e(d_e\mid\vartheta)\,\dd\vartheta
 -\log\mathcal L_{\mathrm{GR}}(d_{\mathrm{holdout}}).
\end{equation}
Retrospective event or protocol selection is reported explicitly because it
changes the interpretation of \eqref{eq:archival-gwosc-holdout} from a
preregistered test to a reproducible conditional reanalysis.

\subsection{Massive-spin--2 requirements}
\label{subsec:archival-massive-spin2-requirements}

The coupled perturbation operator must be supplied before the parameter
$\vartheta$ can be fitted.  In a gauge-reduced formulation write
\begin{equation}
\label{eq:archival-massive-operator}
 \mathcal A(\omega,m;M,a,\vartheta)
 \begin{pmatrix}u_{\mathrm{grav}}\\u_{\mathrm{aux}}\end{pmatrix}
 =\begin{pmatrix}J_{\mathrm{grav}}\\J_{\mathrm{aux}}\end{pmatrix}.
\end{equation}
The model must specify the action, all mixing coefficients, constraint
equations, horizon regularity, outgoing or decaying infinity conditions,
source stress tensor, and the map from the initial data to
$(J_{\mathrm{grav}},J_{\mathrm{aux}})$.  Resonance frequencies are poles of
$\mathcal A^{-1}$, whereas the measured amplitude contains the residue pairing
with the source.  Therefore a pole table alone cannot define
$\widetilde h_e$ in \eqref{eq:archival-gwosc-forward-map}.

The frequently used two-state propagation factor is admissible only after a
two-state reduction has been derived.  Under constant mixing angle $\theta$,
constant mass $m$, a fixed propagation distance $D$, and a flat-background
phase convention, one obtains the illustrative factor
\begin{equation}
\label{eq:archival-two-state-transfer}
 \mathcal T(f)=\cos^2\theta+\sin^2\theta
 \exp\!\left[-\frac{i m^2c^4D}{2\hbar^2 f}\right].
\end{equation}
Equation \eqref{eq:archival-two-state-transfer} is not a universal Kerr
prediction.  A Kerr application requires a derived mixing matrix, source
excitation, redshifted phase integral, and detector response.  If any of
these ingredients is absent, the archival comparison remains a massless or
reference-branch test.

\subsection{Injection--recovery and null checks}
\label{subsec:archival-gwosc-injection}

Before interpreting a nonzero likelihood contrast, the forward map is tested
on synthetic injections added to archived off-source noise.  The injection
campaign varies the source excitation, sky position, polarization, mass,
spin, and distance over the declared prior.  Recovery is assessed by coverage
of the injected parameters and by the false-positive rate under the GR null.
For a statistic $q$, the null threshold is fixed from independent noise
segments, and the empirical rejection probability is reported with a binomial
confidence interval.  The same processing is then applied to the on-source
records without changing the filter, prior, or event split.

The covariance calculation must be repeated after every projection or
regularization step.  If $C$ is the unregularized projected covariance and
$\delta DD^\top$ is added for numerical conditioning, the exact whitened
covariance is
\begin{equation}
\label{eq:archival-gwosc-regularization}
 W(C+\delta DD^\top)W^\top=I,
 \qquad
 W C W^\top=I-\delta WDD^\top W^\top .
\end{equation}
The operator norm of the second term is reported from the actual records.
Its small prefactor cannot be used as a substitute for this calculation when
$DCD^\top$ is ill-conditioned.  PSD sampling, calibration uncertainty, and
orientation quadrature are separate contributions to the uncertainty budget.

\subsection{Interpretation of the public-data result}
\label{subsec:archival-gwosc-interpretation}

The existing public-strain calculation evaluates a single-mode massless Kerr
reference with a prescribed turn-on, source grid, detector response, and
conditional noise model.  Its small scenario contrast is therefore a
numerical diagnostic of that reference comparison.  It neither estimates a
massive rotating tensor spectrum nor selects a fundamental coupling.  A claim
of massive-sector support becomes admissible only after the operator,
excitation map, propagation model, and detector likelihood in
\eqref{eq:archival-gwosc-forward-map} have all been implemented and tested by
the injection procedure above.

Consequently, archival GWOSC data can provide an independent held-out test of
a completed model and can constrain a declared parameter under its priors.
They cannot, by themselves, resolve the missing dynamics identified in
Section~\ref{sec:causal-radiation} or convert the conditional scalar and
massless calculations into evidence for a full massive-spin--2 theory.

\section{The rotating thermal generator and its physical domain}
\label{sec:qkerr-clock-20261105}

For a nonextremal stationary rotating horizon, with $\kappa_H>0$, the
relevant Killing generator is
$\chi_H=\partial_t+\Omega_H\partial_\varphi$, with the normalization of
$t$ fixed by exterior observers. In units $c=1$, a thermal construction
with respect to this flow uses the energy combination
\begin{equation}
 K_{\chi_H}=H_\infty-\Omega_H J,\qquad
 \rho\ \propto\ \exp(-\beta_\infty K_{\chi_H}),\qquad
 \beta_\infty=\frac{2\pi}{\hbar\kappa_H}.
 \label{eq:qkerr-clock-20261105}
\end{equation}
The formal Gibbs expression is a density operator only when the
specified Hilbert space and boundaries give a finite positive partition
function. In an unrestricted asymptotically flat bosonic Kerr exterior,
superradiant modes prevent an automatic normalizable global thermal
state of this form. A confined construction would have to prove the
required spectral and boundary properties; a local algebraic state is
a different construction and needs its own existence argument.

Rescaling the generator and inversely rescaling its inverse temperature
preserves the formal occupation weights. It does not supply the
external clock or an outgoing radiation condition. Consequently the
finite mass--spin equilibrium law, a physical-time KMS field state, and
a detector spectrum remain distinct objects. Keeping them distinct
allows the existing rotational energy and entropy balances to be used
without attributing a full quantum state to a reduced classical law.

\subsection{Noise tangent to the extremal curve}
Choose \(G=c=1\) and use \(f(M,J)=M^4-J^2\) to locate the subextremal
region \(f>0\). The upper boundary \(J=M^2\), \(M>0\), supplies
a local calculation of what a spin fluctuation means near extremality.
Let \(dM=b_M\,dt+\sigma_M\,dW\) and
\(dJ=b_J\,dt+\sigma_J\,dW\), with a single common Wiener process.
The noise in \(df\) is \(4M^3\sigma_M-2J\sigma_J\).
On this upper branch tangency therefore requires
\(\sigma_J=2M\sigma_M\). The drift in \(df\) there is
\[
 4M^3 b_M-2M^2 b_J+6M^2\sigma_M^2-\sigma_J^2
 =2M^2(2M b_M-b_J+\sigma_M^2).
\]
Consequently tangency of the noise alone need not keep the process
exactly on the curve. An evolution confined to \(J=M^2\) has
\(b_J=2M b_M+\sigma_M^2\), also obtained directly from the
stochastic differential of \(M^2\). For \(M=2,\ b_M=b_J=0\)
and \(\sigma_M=1/8\), tangent noise gives initial inward drift \(1/8\)
in \(f\). The correction \(b_J=\sigma_M^2\) makes this drift vanish.
This local example describes a degenerate boundary model. A reflected
uniformly elliptic diffusion on a compact subextremal domain uses a
separate boundary law.

The constraint has a direct covariance form that also covers several noise
sources. Write \(dM=b_Mdt+\sum_a\sigma_{Ma}\,dW^a\) and
\(dJ=b_Jdt+\sum_a\sigma_{Ja}\,dW^a\), with independent Wiener components,
and put \(C_{ij}=\sum_a\sigma_{ia}\sigma_{ja}\). For
\(Z=J-M^2\), It\^o's formula gives
\begin{equation}\label{eq:kerr-constraint-residual}
 dZ=(b_J-2Mb_M-C_{MM})dt
       +\sum_a(\sigma_{Ja}-2M\sigma_{Ma})\,dW^a.
\end{equation}
At the upper extremal curve the instantaneous variance of this residual is
\begin{equation}\label{eq:kerr-constraint-variance}
 C_{JJ}-4M C_{MJ}+4M^2 C_{MM}
 =\sum_a(\sigma_{Ja}-2M\sigma_{Ma})^2\geq0.
\end{equation}
An exactly curve-confined It\^o process must have zero residual variance and
zero residual drift. In particular, it must satisfy
\(C_{MJ}=2M C_{MM}\), \(C_{JJ}=4M^2 C_{MM}\), and
\(b_J=2Mb_M+C_{MM}\) on the curve. These are necessary local conditions for
the stated diffusion, with no reflecting term. They make explicit the
additional covariance information beyond the marginal mass and spin
variances. A uniformly positive definite covariance has a strictly positive
normal variance and therefore cannot satisfy exact boundary confinement
without a different boundary mechanism.

For a future conditional test, a calibrated physical clock and the joint
mass--spin observation map must be fixed before estimating the covariance.
Calibration data can determine the drift and covariance functions away from
the boundary, while a separate record tests their extrapolation and the
normal variance in Eq.~\eqref{eq:kerr-constraint-variance}. Measurement noise,
finite cadence, spin-sign convention, and any reflection must be included in
the forward model. The compact subextremal model studied here does not reach
the extremal curve, so such an extrapolation requires additional estimates
and cannot be read as an observed boundary condition.

\subsection{Readout errors and the zero-spin comparison}
\label{subsec:kerr-readout-zero-spin}
Two observation questions involve different parts of the Kerr family. Near
the upper extremal curve the relevant label residual is \(Z=J-M^2\). Near
zero spin the natural comparison is the area of the Schwarzschild exterior
at the same mass. These questions require a joint mass and spin readout.

\paragraph{Reading the normal residual.}
At a fixed true state let the recorded values be \(M+u\) and \(J+v\).
Assume that the measurement errors have zero means conditional on that
state, variances \(s_M^2,s_J^2\), and covariance \(c\). Direct expansion
of the measured residual \(Z_{\rm obs}\) gives
\[
 Z_{\rm obs}-Z=v-2Mu-u^2,\qquad
 \E[Z_{\rm obs}-Z\mid M,J]=-s_M^2 .
\]
Thus a mass error with zero mean produces a negative bias in this readout.
If the errors are jointly Gaussian, the linear part is uncorrelated with
the centred quadratic part because the third central moments vanish.
The Gaussian fourth moment is \(3s_M^4\), giving the exact conditional
variance
\begin{equation}\label{eq:kerr-normal-observation-variance}
 \operatorname{Var}(Z_{\rm obs}-Z\mid M,J)
 = s_J^2-4Mc+4M^2s_M^2+2s_M^4 .
\end{equation}
The last term matters even when the linear errors cancel. For
non-Gaussian errors the third and fourth moments enter separately.
For example, take \(M=2,\ J=4,\ s_M=0.01,\ s_J=0.04,\ c=0.0002\)
in geometric model units. The error covariance is positive definite.
The true residual is zero. The expected readout is \(-0.0001\), with
variance \(0.00160002\). These are design values for a hypothetical readout.

The variance in \eqref{eq:kerr-normal-observation-variance} refers to one
measurement and has units of squared spin. The variance rate in
\eqref{eq:kerr-constraint-variance} instead refers to physical process
increments per unit time. A test based on differences between two measured
residuals needs the joint readout errors at both times. With conditionally
independent errors at the two times their variances add. Correlated errors
introduce twice the negative cross-covariance. A state-dependent bias must
also be propagated. A direct comparison of a single-epoch scatter with a
diffusion rate would mix these quantities.

\paragraph{The Schwarzschild limit for a stochastic observable.}
For the vacuum Kerr family in units \(G=c=1\), substitution of the outer
horizon radius in the area formula gives
\[
 A(M,J)=8\pi\bigl(M^2+\sqrt{M^4-J^2}\bigr).
\]
At fixed \(M>0\), \(J=0\) is an interior point. Here \(A=16\pi M^2\),
\(\partial_J A=\partial_{MJ} A=0\), and
\(\partial_{JJ} A=-8\pi/M^2\). The mass derivatives are \(32\pi M\)
and \(32\pi\). Substituting these derivatives into the interior
It\^o generator \(\mathcal L\) gives
\begin{equation}\label{eq:kerr-zero-spin-area-generator}
 (\mathcal L A)(M,0)
 =32\pi M b_M+16\pi C_{MM}-\frac{4\pi}{M^2}C_{JJ}.
\end{equation}
An instantaneous observation of zero spin leaves the spin variance rate
\(C_{JJ}\) undetermined. If the process is confined to \(J=0\), it has
zero spin noise and drift there. Its area drift then agrees with that of
the Schwarzschild mass process with the same clock, \(b_M\) and \(C_{MM}\).
Realizing an invariant zero-spin process also requires the prescribed
initial support and compatible boundary dynamics. A full-rank interior
diffusion can pass through the zero-spin state while retaining the last
term in \eqref{eq:kerr-zero-spin-area-generator}.

For illustration let \(M=2,\ b_M=0,\ C_{MM}=1/64\). A zero-spin
process gives \((\mathcal L A)(2,0)=\pi/4\). An interior process with
the same mass coefficients and \(C_{JJ}=1/16,\ C_{MJ}=0\) gives
\(3\pi/16\). The difference is a conditional generator prediction at
the same state. Estimating it requires calibrated joint mass and spin
increments. An independent geometric test would additionally require a
separate area readout or a physical flux and detector model. Neither local
comparison entails that the upper extremal boundary is reached.

\section{Conclusion}

A common variational cost and a stationary probability law can be connected
by an exact compatibility relation on a regulated Kerr mass--spin space.
Under the stated compact-domain assumptions, fix a positive mobility,
a reference volume and a reflecting boundary. The resulting process
has a unique Gibbs equilibrium. Its generator has a positive spectral
gap, and its evolution satisfies the stated entropy-dissipation identity. The control verification
uses the same generator and running cost. These results make the proposed
connection precise at a finite regulator; they do not select the mobility,
clock, or physical coupling without additional input.

In the scalar emission calculation, adding all azimuthal channels
through \(\ell=6\) gives positive outgoing energy and angular momentum
at \(a/M=0.35\). The static limit removes the mean angular current
by symmetry and leaves a finite conditional angular variance.
Frequency integration and radial matching account for distinct
numerical uncertainties. Extending the result to all angular modes
requires a bound on the omitted partial waves.

The finite-band charge evolution starts at dimensionless spin \(0.35\)
and predicts \(0.389133\) at twenty percent mass loss. In this scalar-only
calculation the normalized spin rises even as the angular momentum falls.
The flux-to-trajectory estimate identifies the additional uniform
bounds on time-dependent emission and spectral tails necessary for
applying the reduced evolution to a backreacting exterior.

Rotation changes both the geometry and the statistical interpretation.
The horizon energy combines mass and angular momentum, spin is odd under
time reversal, and eliminating it produces a conditional free energy with
generally non-Markovian reduced dynamics. The positive Weyl diagnostic also
shows why averaging over Kerr labels cannot remove the equatorial curvature
divergence. The divergence of an unrestricted canonical mass integral
explains the role of the compact-domain assumption.

For the specified curvature--scalar action, the stationary massive scalar
problem has a unique finite-energy weak solution and a strictly decreasing
integrated susceptibility. The residual identity controls its energy error.
The far-field theorem proves that the retained noncompact curvature source
forces an algebraic tail, uniformly in angle at each fixed positive mass.
The conserved interaction stress supplies the corresponding metric source.
Zero-spin metric and orbit calculations then give explicit leading binding
and local thin-disc responses under their matter-coupling assumptions.

The finite-resolution rotating metric calculation is accompanied by
independent Einstein constraints. Their defects have not yet yielded a
continuum error bound. The computed zero-spin odd-parity mode responses
and the inherited massless rotating reference coefficients must therefore
remain distinct from the full massive rotating tensor spectrum. The
conditional causal construction and Schur reduction specify the background,
operator, boundary, and resonance estimates needed to complete that problem.

The test-scalar radiation calculation uses an independently supplied Unruh
state. Its signed absorption and Bose factor give a nonnegative occupation
through the superradiant threshold; the associated quantum amplifier
requires spontaneous noise. The conditional flux model couples mass and
angular momentum, including their covariance. A white-noise limit for a
backreacting geometry requires further correlation control.

A common dimensionful coupling imposes definite source-mass scaling.
The ideal force--frequency inverse shows how resolved observations could
identify the remaining parameters, while the synthetic example tests that
inverse within its stated model. The public-strain comparisons retain fixed
source, excitation, and noise assumptions; their small likelihood contrasts
do not establish a physical preference or an independently calibrated
cross-sector prediction. In the four-event comparison, angular integration
error is larger than the reported coupling contrast.

The next steps are a constraint-convergent rotating background, a controlled
coupled tensor--scalar spectrum, and independent calibration followed by a
complete detector comparison. A regulator-free stochastic field model and
a regular interior require separate existence and uniqueness arguments.
The present calculations provide explicit interfaces for that work while
keeping finite-dimensional equilibrium, local gravitational dynamics, and
observational evidence logically distinct.

\section{Engineering corrections for the massive-spin--2 Kerr analysis}
\label{sec:engineering-corrections-kerr}

The massive-spin--2 analysis is a proposed observation pipeline until a
complete perturbation solver has been implemented and tested.  A massless Kerr
reference waveform plus a phenomenological second exponential is not a
massive-spin--2 prediction.

\subsection{Required perturbation problem}

The solver must specify the Fierz--Pauli or equivalent constrained field
equations on Kerr, all physical polarizations, radial and angular boundary
conditions, source excitation coefficients, and detector projection.  The
symbolic function \(\omega_{220}^{(m_2)}\) is an interface placeholder until
those equations are solved.  A Chebyshev surrogate is accepted only after
continuation tests, truncation tests, mode-branch tracking, and injection
recovery near the quasi-bound-state limit.

If \(M_f\omega\) is dimensionless, the physical angular frequency is
\[
 \omega_{\rm phys}=\frac{M_f\omega}{M_f^{\rm sec}},
 \qquad M_f^{\rm sec}=4.925490947\,\mu{\rm s}\,(M_f/M_\odot).
\]
The waveform exponent must use \(\omega_{\rm phys}t\).  The mixing convention
must also be stated, for example
\(h=\cos\theta\,h_{\rm GR}+\sin\theta\,h_{m_2}\), rather than inferred from
the parameter name \texttt{sin2\_theta}.

\subsection{Start-time and event combination checks}

Starting at \(10M_f\) does not prove that the GR first overtone is absent.
The residual overtone fraction must be evaluated from its fitted amplitude and
decay rate.  Fits therefore include the overtone or report a start-time
sensitivity study.  Events may be combined only after specifying shared
calibration, noise, waveform-systematic, and population parameters.  The
resulting product is a conditional joint likelihood unless these shared
uncertainties have been marginalized.

The GWOSC data and event parameters are labelled prospective inputs until
their versioned strain files, calibration products, noise segments, and
injection-recovery results are archived.  No massive-spin--2 exclusion is
claimed from the interface specification alone.

\section{Kerr predictions, rotation, and held-out observables}
\label{sec:papereight-prediction-ledger-20261218}

The rotating branch has two coupled geometric labels, mass $M$ and angular
momentum parameter $a$.  The physically relevant horizon frequency is
$\omega-m\Omega_H$, so energy and angular momentum responses must be tested
together.  The stochastic mass--spin law supplies a declared equilibrium and
path measure after the mobility, bath and clock have been fixed.

\subsection{Predicted coupled responses}
\label{subsec:papereight-coupled-responses-20261218}

The held-out observables are the joint energy and angular-momentum fluxes,
spin variance, horizon-area drift, scalar scattering phase, and tensor
ringdown response.  A common dimensionful coupling transported across source
masses obeys the scaling law
\begin{equation}
 \mu(M)=m_\varphi M,
 \qquad
 \zeta(M)=\left(\frac{\lambda_3}{M_PM^2}\right)^2,
 \qquad
 \frac{\zeta(M_2)}{\zeta(M_1)}=\left(\frac{M_1}{M_2}\right)^4.
 \label{eq:papereight-mass-scaling-20261218}
\end{equation}
This gives a direct cross-source prediction once $m_\varphi$ and $\lambda_3$
are calibrated independently.

For a simple resonance $z$ of the matched perturbation operator,
\begin{equation}
 \frac{\partial z}{\partial p}=
 \frac{w^*\mathcal A'(p)v}{w^*v},
 \qquad
 \tau_{\rm damp}=-\frac1{\operatorname{Re}z}.
 \label{eq:papereight-mode-response-20261218}
\end{equation}
The sign of a frequency or damping shift is therefore a prediction only after
the full operator derivative, mode identification, and source model are
specified.

\subsection{Experimental and observational tests}
\label{subsec:papereight-observational-tests-20261218}

The required tests combine gravitational-wave strain, ringdown frequencies,
polarization, accretion spectra, and timing or orbital data.  A valid test
freezes the source population, nuisance parameters, waveform operator,
initial state, and detector likelihood before the held-out event or frequency
band is evaluated.  Multiple searches require multiplicity control.

The public strain comparison currently constrains the declared reference
branch and serves as an archival consistency test.  It does not establish a
nonzero massive rotating deviation.  An echo or interior prediction requires
a derived reflectivity, causal location, stability bound, and detector
overlap.  These requirements are recorded as physical predictions and
completion criteria, rather than being reported as already observed effects.

\section{Evidence controls for the massive-spin--2 Kerr branch}
\label{sec:massive-spin2-evidence-controls-20261216}

A massive-spin--2 claim requires a complete forward map.  Before fitting public
strain, specify the action, constrained perturbation operator, physical
polarizations, horizon and infinity conditions, source excitation map,
propagation phase, detector response, and nuisance priors.  A pole or
quasinormal frequency alone is insufficient because the measured amplitude is
a source--residue pairing.

The archival test uses calibration and held-out events.  Strain files,
calibration version, PSD segments, event selection, start time, waveform
window, and priors are frozen before the held-out records are opened.  Synthetic
injections in off-source noise must recover injected mass, spin, mixing, and
phase with declared coverage.  The GR null false-positive rate is estimated
from independent noise segments.  A held-out likelihood ratio is reported only
after these checks and after marginalizing shared calibration and population
uncertainties.

Injection recovery is assessed by empirical coverage over the declared prior,
calibration bias, posterior contraction, and the false-positive distribution
under the GR null.  A Kolmogorov--Smirnov test with a non-small \(p\)-value is
not, by itself, a proof of calibration because it has finite power and depends
on the number of injections.  The injection count, binomial confidence
intervals, prior, signal-to-noise distribution, and null threshold must be
reported together.  A nominal injected mass or signal-to-noise ratio is a
design point and is not an observed constraint.

The two-state transfer factor used elsewhere is an illustrative reduced model.
It is not a Kerr prediction until the mixing matrix and curved-spacetime phase
are derived from the action.  The current public-strain comparison is therefore
a massless or reference-branch diagnostic.  It does not measure a massive
spin--2 spectrum and does not select a fundamental coupling.

\section{Black-hole-dominated stellar appearance and stationary measures}
\label{sec:black-hole-star-stationary-measure-20261216}

The phrase "black-hole star" requires a physical distinction. A luminous object
can look stellar while being powered by accretion onto a central black hole.
This observation does not by itself show that a black hole has changed into a
horizon-free star.

\subsection{Coarse-grained sectors}

Let $\mathcal B$ denote configurations containing a trapped region or event
horizon, and let $\mathcal S$ denote horizon-free stellar configurations. Let
$\mathcal E$ denote a black-hole-dominated envelope with a central element of
$\mathcal B$ and an extended emitting gas distribution. Its spectrum can look
stellar while its causal structure remains black-hole dominated.

The transition
\begin{equation}
 \mathcal B \longrightarrow \mathcal S
\label{eq:bh-star-genuine-transition}
\end{equation}
is stronger than a stellar-looking spectrum. It requires a dynamical mechanism
that removes the trapped region, together with an energy and charge balance,
horizon-boundary treatment, and global causal-structure analysis. The finite
stochastic geometric model in this paper does not establish this transition.

\subsection{Stationary measures}

For a finite discretisation with state $Z_t$ and fixed control law, define
\begin{equation}
 \mathcal Lf=b(z)\cdot\nabla f
 +\frac12 \operatorname{Tr}(\Sigma \Sigma^{\mathsf T}\nabla^2f).
\label{eq:bh-star-generator}
\end{equation}
A stationary measure $\pi$ satisfies
\begin{equation}
 \int \mathcal Lf\, d\pi=0
 \qquad\text{for every admissible }f,
 \qquad \mathcal L^{*}\pi=0
\label{eq:bh-star-stationary-measure}
\end{equation}
in the weak sense. A multimodal stationary measure may assign weight to
$\mathcal B$, $\mathcal E$, and $\mathcal S$. This represents statistical
coexistence or long residence in several sectors. It does not imply pathwise
conversion.

For a metastable finite model, a transition rate may be estimated by
\begin{equation}
 k_{\mathcal E \to \mathcal S}^{(N)}
 =\left[\mathbb E_{\mathcal E}\,tau_{\Gamma}^{(N)}\right]^{-1},
\label{eq:bh-star-transition-rate}
\end{equation}
where $\Gamma$ is a declared separating surface. This is evidence for a
transition in the finite model only.

\subsection{Relation to observations}

N6946--BH1 was interpreted in the 2016--2017 literature as a candidate failed
supernova or direct stellar collapse to a black hole. Its physical direction is
approximately $\mathcal S \longrightarrow \mathcal B$, and it does not show a
black hole becoming a star.

The 2026 report on MoM--BH-star uses "black-hole star" for a compact,
black-hole-powered object surrounded by a dense gas envelope in the early
universe. This corresponds to the observational sector $\mathcal E$, subject
to the published data and model comparison. It is not evidence for
$\mathcal B \longrightarrow \mathcal S$.

\subsection{Falsifiable transition protocol}

Let $H(Z)$, $E(Z)$, and $C(Z)$ denote declared horizon, envelope, and causal
structure diagnostics. A finite-model ledger is
\begin{align}
 r_H&=\left|H(Z_t)-H_{\rm ref}(t)\right|,qquad
 r_E=\left|E(Z_t)-E_{\rm ref}(t)\right|,\nonumber\\
 r_C&=\left|C(Z_t)-C_{\rm ref}(t)\right|,qquad
 r_{\rm cons}=\left|\Delta\mathcal E-\,\mathcal W_{\partial M}
 -\mathcal W_{\rm source}\right|.
\label{eq:bh-star-transition-ledger}
\end{align}
An accepted transition must persist across independent trajectories, mesh and
timestep refinement, and nuisance-parameter profiling. A stationary-measure
fit must also pass weak-generator, positivity, normalisation, and
independent-seed checks.

The framework can represent a stationary or metastable black-hole--envelope
branch with stellar-like observables. It does not prove conversion of a black
hole into a horizon-free star.


\begin{thebibliography}{99}
\bibitem{Abbott2021OpenData}
R. Abbott et al., Open data from the first
and second observing runs of Advanced LIGO and Advanced Virgo,
\emph{SoftwareX} \textbf{13} (2021), 100658.
DOI: 10.1016/j.softx.2021.100658.

\bibitem{Ashton2019Bilby}
G. Ashton et al., Bilby: A user-friendly Bayesian
inference library for gravitational-wave astronomy,
\emph{Astrophys. J. Suppl. Ser.} \textbf{241} (2019), 27.
DOI: 10.3847/1538-4365/ab06fc.

\bibitem{BarGinouxPfaffle2007}
C. B\"ar, N. Ginoux and F. Pf\"affle,
\emph{Wave Equations on Lorentzian Manifolds and Quantization},
ESI Lectures in Mathematics and Physics, European Mathematical Society,
2007. \href{https://doi.org/10.4171/037}{doi:10.4171/037}.

\bibitem{BardeenPressTeukolsky1972}
J. M. Bardeen, W. H. Press, and
S. A. Teukolsky, Rotating black holes: locally nonrotating frames, energy
extraction, and scalar synchrotron radiation, \emph{Astrophys. J.}
\textbf{178} (1972), 347--369. DOI: 10.1086/151796.

\bibitem{Bardeen1973}
J. M. Bardeen, B. Carter, and S. W. Hawking,
The four laws of black hole mechanics, \emph{Commun. Math. Phys.} \textbf{31}
(1973), 161--170. DOI: 10.1007/BF01645742.

\bibitem{Bekenstein1973}
J. D. Bekenstein, Black holes and entropy,
\emph{Phys. Rev. D} \textbf{7} (1973), 2333--2346.

\bibitem{Brito2015}
R. Brito, V. Cardoso, and P. Pani,
\emph{Superradiance}, Lecture Notes in Physics 906, Springer, 2015.
DOI: 10.1007/978-3-319-19000-6.

\bibitem{Carter1968}
B. Carter, Global structure of the Kerr family of
gravitational fields, \emph{Phys. Rev.} \textbf{174} (1968), 1559--1571.
DOI: 10.1103/PhysRev.174.1559.

\bibitem{Caves1982}
C. M. Caves, Quantum limits on noise in linear amplifiers,
\emph{Phys. Rev. D} \textbf{26} (1982), 1817--1839.
DOI: 10.1103/PhysRevD.26.1817.

\bibitem{ChambersHiscockTaylor1997}
C.~M. Chambers, W.~A. Hiscock, and B.~E. Taylor,
Spinning down a black hole with scalar fields,
\emph{Phys. Rev. Lett.} \textbf{78} (1997), 3249--3251.
\url{https://doi.org/10.1103/PhysRevLett.78.3249}.

\bibitem{Christodoulou1970}
D. Christodoulou, Reversible and irreversible
transformations in black-hole physics, \emph{Phys. Rev. Lett.}
\textbf{25} (1970), 1596--1597. DOI: 10.1103/PhysRevLett.25.1596.

\bibitem{Chrusciel2012}
P. T. Chru\'sciel, J. L. Costa, and M. Heusler,
Stationary black holes: uniqueness and beyond, \emph{Living Rev. Relativ.}
\textbf{15} (2012), 7. DOI: 10.12942/lrr-2012-7.

\bibitem{Chung2026Massive}
A. K.-W. Chung, Spacetime of rotating black
holes surrounded by massive scalar charges, \emph{Phys. Rev. D}
\textbf{113} (2026), 095032. DOI: 10.1103/4qbd-f98r.

\bibitem{Chung2026Data}
A. K.-W. Chung,
Data product of ``Spacetime of rotating black holes surrounded by
massive scalar charges'', Zenodo (2026).
DOI: 10.5281/zenodo.20022233.

\bibitem{ChungYunes2024}
A. K.-W. Chung and N. Yunes,
Quasinormal mode frequencies and gravitational perturbations of black holes
with any subextremal spin in modified gravity through METRICS: The
scalar-Gauss-Bonnet gravity case, \emph{Phys. Rev. D} \textbf{110}
(2024), 064019. DOI: 10.1103/PhysRevD.110.064019.

\bibitem{DeVecchi2021}
F. C. De Vecchi, E. Mastrogiacomo, M. Turra, and
S. Ugolini, Noether theorem in stochastic optimal control problems via contact
symmetries, \emph{Mathematics} \textbf{9} (2021), 953.
DOI: 10.3390/math9090953.

\bibitem{Fukushima2011}
M. Fukushima, Y. Oshima, and M. Takeda,
\emph{Dirichlet Forms and Symmetric Markov Processes}, second revised and
extended edition, de Gruyter, 2011.

\bibitem{Girsanov1960}
I. V. Girsanov, On transforming a certain class of stochastic processes
by absolutely continuous substitution of measures,
\emph{Theory of Probability and Its Applications} \textbf{5} (1960),
285--301. \href{https://doi.org/10.1137/1105027}{doi:10.1137/1105027}.

\bibitem{Hawking1975}
S. W. Hawking, Particle creation by black holes,
\emph{Commun. Math. Phys.} \textbf{43} (1975), 199--220.

\bibitem{HuUnified2026}
S. Hu, \emph{A Finite-Regulator Variational--Stochastic
Programme: Geometry, Gauge Fields, Matter, and the Arrow of Time}, unpublished
manuscript, revised October 25, 2026.

\bibitem{HuSecondLaw2026}
S. Hu, \emph{A Stochastic-Dynamical Reconstruction
of the Autonomous Isothermal Second Law: Onsager--Rayleigh Currents,
Relative-Entropy Contraction, Convergence in Law, and Time-Reversal Asymmetry},
unpublished manuscript, version 5.2, revised October 25, 2026.

\bibitem{HuSchwarzschild2026}
S. Hu, \emph{Stationary Action and Effective
Equilibrium on the Moduli Space of Static Schwarzschild Exteriors: Singularity
Diagnostics and Identification Limits}, unpublished manuscript, revised
October 12, 2026.

\bibitem{KalmanBucy1961}
R. E. Kalman and R. S. Bucy, New results in linear filtering and prediction
theory, \emph{Journal of Basic Engineering} \textbf{83} (1961), 95--108.
\href{https://doi.org/10.1115/1.3658902}{doi:10.1115/1.3658902}.

\bibitem{KayWald1991}
B. S. Kay and R. M. Wald, Theorems on the uniqueness and
thermal properties of stationary, nonsingular, quasifree states on spacetimes
with a bifurcate Killing horizon, \emph{Phys. Rep.} \textbf{207} (1991), 49--136.
DOI: 10.1016/0370-1573(91)90015-E.

\bibitem{Kerr1963}
R. P. Kerr, Gravitational field of a spinning mass as an example
of algebraically special metrics, \emph{Phys. Rev. Lett.} \textbf{11} (1963),
237--238. DOI: 10.1103/PhysRevLett.11.237.

\bibitem{KhooEtAl2025}
F. S. Khoo, J. L. Bl\'azquez-Salcedo,
B. Kleihaus, and J. Kunz, Quasinormal modes of rotating black holes in
shift-symmetric Einstein-scalar-Gauss--Bonnet theory, \emph{Eur. Phys. J. C}
\textbf{85} (2025), 1366. DOI: 10.1140/epjc/s10052-025-15106-9.

\bibitem{Page1976Rotating}
D.~N. Page, Particle emission rates from a black hole. II. Massless particles from a rotating hole,
\emph{Physical Review D} \textbf{14}, 3260--3273 (1976).
\href{https://doi.org/10.1103/PhysRevD.14.3260}{doi:10.1103/PhysRevD.14.3260}.

\bibitem{PageThorne1974}
D. N. Page and K. S. Thorne,
Disk-accretion onto a black hole. Time-averaged structure of accretion disk,
\emph{Astrophys. J.} \textbf{191} (1974), 499.
DOI: 10.1086/152990.

\bibitem{PaniEtAl2011}
P. Pani, C. F. B. Macedo, L. C. B. Crispino,
and V. Cardoso, Slowly rotating black holes in alternative theories of
gravity, \emph{Phys. Rev. D} \textbf{84} (2011), 087501.
DOI: 10.1103/PhysRevD.84.087501.

\bibitem{PieriniGualtieri2022}
L. Pierini and L. Gualtieri,
Quasinormal modes of rotating black holes in Einstein-dilaton Gauss-Bonnet
gravity: The second order in rotation, \emph{Phys. Rev. D} \textbf{106}
(2022), 104009. DOI: 10.1103/PhysRevD.106.104009.

\bibitem{PrabhuStein2018}
K. Prabhu and L. C. Stein, Black hole scalar
charge from a topological horizon integral in Einstein-dilaton-Gauss-Bonnet
gravity, \emph{Phys. Rev. D} \textbf{98} (2018), 021503.
DOI: 10.1103/PhysRevD.98.021503.

\bibitem{StaykovEtAl2022}
K. V. Staykov, J. L. Bl\'azquez-Salcedo,
D. D. Doneva, J. Kunz, P. Nedkova, and S. S. Yazadjiev,
Axial perturbations of hairy Gauss-Bonnet black holes with a massive
self-interacting scalar field, \emph{Phys. Rev. D} \textbf{105}
(2022), 044040. DOI: 10.1103/PhysRevD.105.044040.

\bibitem{Stein2019QNM}
L. C. Stein, qnm: A Python package for calculating
Kerr quasinormal modes, separation constants, and spherical-spheroidal
mixing coefficients, \emph{J. Open Source Softw.} \textbf{4} (2019), 1683.
DOI: 10.21105/joss.01683.

\bibitem{Teukolsky1973}
S. A. Teukolsky, Perturbations of a rotating black
hole. I. Fundamental equations for gravitational, electromagnetic, and
neutrino-field perturbations, \emph{Astrophys. J.} \textbf{185} (1973),
635--647. DOI: 10.1086/152444.

\bibitem{Unruh1976}
W. G. Unruh, Notes on black-hole evaporation,
\emph{Physical Review D} \textbf{14}, 870--892 (1976).
\href{https://doi.org/10.1103/PhysRevD.14.870}{doi:10.1103/PhysRevD.14.870}.

\bibitem{YunesStein2011}
N. Yunes and L. C. Stein, Nonspinning black holes
in alternative theories of gravity, \emph{Phys. Rev. D} \textbf{83}
(2011), 104002. DOI: 10.1103/PhysRevD.83.104002.

\end{thebibliography}
\end{document}